\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,xcolor,fancyhdr}
\usepackage[margin=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\definecolor{ink}{HTML}{15374D}
\definecolor{teal}{HTML}{116863}
\newcommand{\authorid}{b604812530b3535b23d6dbb0f5abe32d1ed1a9de35fb4f7d04d62cff08ea19c8}
\newcommand{\authorname}{Antoine-Auguste Le Blanc}
\title{Absolute arithmetic geometry and the Frobenius flow}
\author{\authorname}
\date{December 21, 2026}
\newcommand{\paperkeywords}{global shtukas, Frobenius flow, Deninger, eñe product, Hasse--Witt map, syntomic cohomology, Weil form}
\usepackage[unicode,hyperfootnotes=false,bookmarksdepth=2,linktoc=all,colorlinks=true,
 linkcolor=teal,citecolor=teal,urlcolor=teal,
 pdftitle={SHTUKA IV — Absolute arithmetic geometry and the Frobenius flow},
 pdfauthor={\authorname},
 pdfkeywords={SHTUKA IV, \paperkeywords, MSC 2020, 14G40, 14G20, 14F30, 13F35, 14K15, 11M26, Author Id \authorid},
 pdfsubject={Second edition. Cyclotomic descent, Frobenius and duality}]{hyperref}
\ifdefined
\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{addedprop}{Proposition}

\newtheorem{addedcor}{Corollary}

\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\W}{\mathbb W}

\newcommand{\ind}{\mathbf 1}

\newcommand{\OO}{\mathcal O}
\newcommand{\Sp}{\operatorname{Spec}}

\newcommand{\ord}{\operatorname{ord}}
\newcommand{\rk}{\operatorname{rank}}

\newcommand{\NN}{\mathbb N}

\newcommand{\smallhead}[1]{\par\medskip\noindent\textbf{\color{ink}#1.}\enspace}

\allowdisplaybreaks[2]
\newcommand{\triv}{\mathbf 1}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\GL}{\mathrm{GL}}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\gr}{\operatorname{gr}}

\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Aut}{\operatorname{Aut}}

\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}

\renewenvironment{abstract}{%
  \begin{center}\small\bfseries\abstractname\end{center}%
  \begin{quote}\normalsize\linespread{1.06}\selectfont
  \setlength{\parindent}{0pt}\setlength{\parskip}{5pt}\ignorespaces
}{\end{quote}}
\begin{document}
\thispagestyle{plain}
\pdfbookmark[1]{SHTUKA IV — Title and summary}{title}
\vspace*{7mm}
\begin{center}
 {\small\color{teal}\href{https://hexagonmath.org/2612.03822v1}{\textbf{SHTUKA~IV}}%
  \enspace\textperiodcentered\enspace\textsc{Cyclotomic descent, Frobenius and duality}\par}
 \vspace{18pt}
 {\LARGE\bfseries\color{ink}Absolute arithmetic geometry\\[4pt]
 and the Frobenius flow\par}
 \vspace{14pt}
 {\large\textsc{\authorname}\par}
 \vspace{4pt}
 {\small Second edition\enspace\textperiodcentered\enspace December 21, 2026\par}
 \vspace{12pt}
 {\itshape To Christopher Deninger\par}
\end{center}
\makeatletter
\begingroup
\renewcommand{\thefootnote}{}
\renewcommand{\@makefntext}[1]{\noindent#1}
\footnotetext{\par
  \textit{Author's email.}\enspace
  \href{mailto:leblanc.antoine.auguste@gmail.com}{\texttt{leblanc.antoine.auguste@gmail.com}}\par
  \textit{Cryptographic Author ID}\quad\texttt{\authorid}\par
  \textit{Author's note.} This paper was prepared with ChatGPT under the guidance of the author.}
\endgroup
\makeatother

\vspace{4mm}
\begin{abstract}
We compare Deninger's periodic orbits with the Frobenius flow on a cyclotomic model over $\operatorname{Spec}\mathbb{Z}$. Inverse reduction identifies the orbit parameters. The return maps determine the orientation of time, and the open orbits give the finite terms of the arithmetic trace.

For an abelian scheme over an affine base in characteristic $p$, the obstruction to lifting an iterate of Frobenius with variable target is measured by two successive Hasse--Witt images. We give a sharp bound on the number of returns needed to detect contact between the Hodge and Newton polygons. Under freeness hypotheses, contact in degree $n-1$ decides uniqueness of geometric syntomic lifts in degree $n$.

For the unit coefficient, consider a polarized flow with a specified trace-class average. Suppose the mean absolute trace error tends to zero along a sequence of intervals with centres $T\to\infty$ and lengths $\ell_T\to\infty$ satisfying $\ell_T=o(T)$. Then the self-adjoint generator of the centred flow has precisely the zeta ordinates as eigenvalues, with their multiplicities. We construct a polarized flow from finite inverse Laplacians. Its trace agrees with the arithmetic distribution exactly when the defect of SHTUKA III vanishes. For this flow a single value of the Laplace transform suffices to test equality.
\end{abstract}

\clearpage
\pdfbookmark[1]{Contents}{contents}
\begingroup
\makeatletter
\small
\renewcommand*\l@section[2]{\addvspace{2.7pt}\@dottedtocline{1}{0pt}{2em}{#1}{#2}}
\renewcommand*\l@part[2]{\addvspace{8pt}\begingroup\large\bfseries\@dottedtocline{-1}{0pt}{2.2em}{#1}{#2}\endgroup\addvspace{4pt}}
\makeatother
\tableofcontents
\endgroup
\par\vfill
\begingroup
\footnotesize
\pdfbookmark[1]{The SHTUKA series}{shtuka-series}
\noindent\begin{minipage}{\linewidth}
{\color{teal}\hrule height .35pt}
\vspace{5pt}
{\sffamily\bfseries\color{teal}The five papers\hfill\mdseries First public editions on Hexagon\par}
\vspace{3pt}
\renewcommand{\arraystretch}{1.15}
\begin{tabular*}{\linewidth}{@{}l@{\hspace{1.25em}}l@{\extracolsep{\fill}}r@{}}
\textcolor{ink}{SHTUKA~I} & Arakelov geometry and global shtukas over $\operatorname{Spec}\mathbb Z$ & \href{https://hexagonmath.org/2612.03516v1}{Hexagon~2612.03516v1}\\
\textcolor{ink}{SHTUKA~II} & Arithmetic differentials and global shtukas over $\operatorname{Spec}\mathbb Z$ & \href{https://hexagonmath.org/2612.03639v1}{Hexagon~2612.03639v1}\\
\textcolor{ink}{SHTUKA~III} & Arithmetic differentials and Weil positivity & \href{https://hexagonmath.org/2612.03712v1}{Hexagon~2612.03712v1}\\
\textcolor{ink}{\bfseries SHTUKA~IV} & \textcolor{ink}{\bfseries Absolute arithmetic geometry and the Frobenius flow} & \href{https://hexagonmath.org/2612.03822v1}{Hexagon~2612.03822v1}\\
\textcolor{ink}{SHTUKA~V} & Cyclotomic divisors and a global trace formula & \href{https://hexagonmath.org/2612.04656v1}{Hexagon~2612.04656v1}
\end{tabular*}
\end{minipage}\par
\endgroup
\clearpage
\section{Introduction}\label{intro}

The prime $p$ should give a periodic orbit of length
$\log p$. Deninger constructs a whole family of such orbits
from characters of multiplicative groups, using rational
Witt vectors \cite{Den}. In his discussion of shtukas over
$\Sp\Z$, Scholze takes up Deninger's proposal for a real
action and obtains a Frobenius flow by rescaling norms on
a space of Gestalten \cite[Lecture~IX, pp.~85--86]{SchG}.
The two descriptions suggest a concrete question. Given a
character on a residue field, which norm should correspond
to it, and what information survives this passage?

We answer this question on a cyclotomic model. At a finite
place the elementary operation is to invert reduction on
roots of unity of order prime to $p$. This already remembers
the individual periodic orbits. At points of positive transcendence degree the
passage to norms can forget connected families of characters.
There is a further distinction between keeping the
Frobenius return on a transversal and dividing by all
rational powers. The latter identification changes the
topology even on a single periodic orbit. These facts
determine where one can calculate the orbital trace.

The integral model also carries modifications at the
successive returns. We study what they recover about
cohomology, differentials and duality. In the last part
we compare the resulting local trace formulas with the
requirements for a global polarized cohomology in
Deninger's sense \cite{Den94,DenGII,DenHP}. The comparisons
with his character spaces are theorems about ordinary
topological spaces. We use the rescaling operation from
Scholze's proposal without assuming an equivalence with
a category of Gestalten.

\subsection{Which return gives a prime?}

Consider $P=\Z[\Q]$, written multiplicatively in the symbols
$T^a$, and the section with values in the cyclotomic integers
given by $T^a\mapsto e^{2\pi i a}$. Move this section by the
power maps $T^a\mapsto T^{sa}$, $s\in\Q_{>0}^\times$.
Two distinct translates meet exactly when the ratio of their
indices is a nontrivial integral power of a prime, allowing
negative exponents. The normalized size of this meeting is
$\log p$ for every positive iterate of $p$. Can the number
$\log p$ also be the period of a real flow, with the point
count of a variety appearing in its returns?

A first attempt would use the fixed scheme of the power
map. On $\Sp P$ this gives the same answer for all $s\ne1$,
namely the identity section. On the ring of the entire system
of translates the answer changes, but still does not count
the primes. Every one of these fixed schemes is empty.
Nevertheless the underlying prime ideals in characteristic
$p$ have precisely the expected period. Resolving this
discrepancy gives the first construction of the paper.

Write $B=\Z[\mu_\infty]\subset\C$ and
$\Gamma=\Q_{>0}^\times$. Let $D$ be the inverse limit of
the rings of the finite scheme-theoretic unions of the
translates. Here are the principal results about this
one ring. All inverse limits in this first statement are
ordinary.
\begin{theorem}[Integral model and returns]\label{intro:ring}
The ring $D$ is a domain faithfully flat over $P$. It admits
commuting actions of $\Gamma$ and $G=\widehat\Z^\times$.
If $\widehat B_p$ is the $p$-adic completion of $B$, then
\[
  D\simeq\lim_{m,F}\mathbb W(B),\qquad
  D^\wedge_p\simeq\prod_{\substack{c\in\Gamma\\v_p(c)=0}}
                  W_\infty(\widehat B_p^\flat).
\]
Here $\mathbb W$ is the big Witt ring in the eñe convention,
and $W_\infty$ is $p$-typical. Put $\eta(s)_l=sl^{-v_l(s)}$
and $U_s=\eta(s)^{-1}\psi_s$, where $\psi_s$ is the power
operator. For $s>1$ the coordinate ring of the fixed scheme
of $U_s$ is
\[
   \begin{cases}
     \displaystyle\prod_{c\in\Gamma,\ v_p(c)=0}W_\infty((B/p)_{\rm red})
                          &s=p^j,\quad j\ge1,\\
     0                    &\text{otherwise}.
   \end{cases}
\]
The associated nonempty closed subschemes, one per prime,
are disjoint and schematically dense in $\Sp D$. Each is
unchanged by iteration at that prime.
\end{theorem}
\begin{proof}
Combine Theorems~\ref{wt:global}, \ref{wt:complete},
\ref{amb:flat} and \ref{nf:twist} with Corollary~\ref{nf:dense}.
\end{proof}

It is important to distinguish three operations.
The preceding quotient by differences gives the ordinary
fixed scheme. The derived intersection of graph and diagonal
has additional rational groups in every higher homological
degree in the nonempty case (Theorem~\ref{nf:derived}).
Derived invariants of the action on functions give yet
another object, calculated below.

\subsection{Two constructions of time}

The suspension identifies $(x,t)$ with $(a_s x,t-\log s)$,
where $a_s$ has pullback $\psi_s$. Translation provides real
time. This construction keeps actual changes of lattices at
the marked divisors. There is also a construction in which time
is recovered from norms. At a place $\lambda$ over $p$, the
norms
\[
  x\longmapsto
     |\theta_{p^{-n}}(x)|_\lambda^{p^n\exp t}
\]
converge as $n\to\infty$ to the norms parametrizing one prime
circle modulo powers. Here $\theta_s$ is evaluation at
the branch $s$. We give the radius and classify the continuous
periodic seminorms in Theorems~\ref{nr:class} and \ref{nr:limit}.

For a scheme $V$ of finite type over $\F_p$, on imposing
triviality of the norm on the nonzero elements of its
coefficient domain and retaining the positive radial
direction, the corrected return gives a suspension of the
constructible space of the geometric fibre. If $V$ is
separated, the open real orbits of that space correspond
to its closed points over $\F_p$, of periods
$\deg(x)\log p$ (Theorem~\ref{ci:open}). Thus the same
multiplicity has three descriptions.
\begin{equation}\label{intro:counts}
  \#V(\F_{p^j})=\operatorname{rk}_{\Z_p}T_{p,j}(V)
        =\operatorname{Tr}(F^j\mid M_m(V)),\qquad m\ge j .
\end{equation}
The first term also counts the returns on the transversal
of the open orbits. The second uses a lifted fixed scheme.
The last uses its exact-period summands of degree at most
$m$ (Theorems~\ref{fl:count} and \ref{fl:trace}). For test
functions away from time zero the sum of the translation
traces over the open circles gives the finite-place part of
the logarithmic derivative, by Corollary~\ref{ci:trace}.

\subsection{From characters to norms}

There is an algebraic distinction behind the comparison.
Deninger's $W_{\rm rat}$ consists of quotients of polynomials
with constant term one, with Witt operations. The
\emph{rational indices} of $D$ arise from making powers
invertible. Applying both constructions to the cyclotomic
integers gives
\[
  P\ \subsetneq\
  D_{\rm rat}(B)=\varprojlim_{m,F} W_{\rm rat}(B)
  \ \subsetneq\ D .
\]
Each of the smaller rings is dense in the branch topology.
In the intermediate ring every compatible system is
supported, stage by stage, on roots of unity
(Theorem~\ref{wd:rigid} and Corollary~\ref{wd:dense}).
The primary difference for continuous complex evaluations
is already visible on torsion in
Proposition~\ref{wd:evaluation}.

Here is the topological comparison. For a normal integral
separated scheme $X_0$ of finite type over $\Z$, write
$V=X_0\otimes\F_p$. Let $\mathcal I_p(X_0)$ be the unitary
character transversal in characteristic $p$, with injective
restriction to torsion and no restriction on the remaining
kernel, described in Section~\ref{dp:transversal}. Put $k_p=(B/p)_{\rm red}$.
The norm transversal with all places retained is
$T_p(V)=|V\times_{\F_p}\Sp k_p|_{\rm cons}$, with the
constructible topology.

\begin{theorem}[Comparison with the dynamical systems of Deninger]
\label{intro:den}
There is a canonical homeomorphism
\[
       \pi_0(\mathcal I_p(X_0))\xrightarrow{\sim}T_p(V)
\]
intertwining the $p$th power on characters and Frobenius on
the first factor of the scheme. Over closed points every
component is a singleton. For positive-dimensional $V$ the
quotient onto components has no continuous section.

At a closed point of degree $d$ the two systems have the same
parameters for the individual circles of length $d\log p$.
The natural comparison reverses time. A time-preserving
identification on the parameter spaces can respect the
specified action of $G$ precisely for $d=1,2$.
The character packet with its topology in the full rational
suspension is an indiscrete continuous bijective image of
the compact Hausdorff parameter space.
\end{theorem}
\begin{proof}
Use Theorems~\ref{dp:coarse}, \ref{dp:components} and
\ref{dp:sign} and Corollary~\ref{dp:nosection}.
\end{proof}

Requiring injectivity on the whole group changes the
component calculation (Proposition~\ref{dp:classes}).
For $X_0=\Sp\Z$ the parameter space at $p$ is
\[
 \mathcal P_p\times\R/(\log p)\Z,\qquad
 \mathcal P_p\simeq
   \left(\prod_{\ell\ne p}\Z_\ell^\times\right)
                    \big/\overline{\langle p\rangle}
\]
after choosing a reference place. Theorem~\ref{dp:extension}
extends the time-preserving map into the character quotient
to the entire nonfixed nonarchimedean norm locus of the
base, with auxiliary choices. For a general closed point,
averaging the scalar traces over $\mathcal P_p$ gives the
correct multiplicity without choosing a place. This average
is already exact at finite conductor
(Proposition~\ref{dp:finite}).

\subsection{A common divisor and a family of differentials}

A difficulty appears already for the marked branch $Y$.
Its ideal $J$ in $D$ is not finitely generated. Nevertheless
there are invertible ideals $\mathcal L$ such that at every
prime, simultaneously,
\begin{equation}\label{intro:prism}
 \mathcal L+\psi_p(\mathcal L)=(p,\mathcal L),\qquad
 (D,\mathcal L)^\wedge_{(p,\mathcal L)}
       \simeq(A_p,(d_p)).
\end{equation}
Here $A_p=W_\infty(\widehat B_p^\flat)$,
$d_p=\Phi_p(T^{1/p})$, and the right hand side is the
cyclotomic perfect prism. We classify the ideals with the
prescribed chart behaviour by lattices in $J/J^2$. The
inclusions $J^{r+1}\subset\mathcal L^r\subset J^r$
explain why the choices have the same formal completion.
But $\bigcap_{\sigma\in G}\sigma(\mathcal L)=J^2$.
Hence choosing the Cartier divisor and descending along
$G$ are genuinely different problems
(Section~\ref{pr:sec}).

We next allow the input ring of the Witt construction to
vary. For a flat scheme $S$ take derived sections of each
finite Witt window, then the homotopy limit $\mathbf D(S)$,
and then the derived invariants $\mathbf U(S)$ for the
original powers. Put $C=R\Gamma(S,\OO_S)$. Our integral
comparison is
\begin{equation}\label{intro:U}
 \mathbf U(S)\simeq C
      \mathop{\times}^{h}_{\prod_p C^\wedge_p}
          \prod_p R\Gamma_{\rm et}(S_{\F_p},\Z_p).
\end{equation}
The map in the denominator comes from constants on all
nilpotent thickenings of the fibre. In particular reduction
modulo $p^n$ recovers étale cohomology \emph{of the special
fibre} with those coefficients. An affine line shows why
the derived inverse limit is necessary. For an elliptic
scheme over $\Z[1/N]$ the comparison replaces the coherent
line at $p\nmid N$ by its over-lattice of index the $p$-part
of $\#E_p(\F_p)$. The crystalline comparison describes the
corresponding rank two lattice in de Rham cohomology
(Sections~\ref{drv:sec}--\ref{dr:global}).

An arithmetic differential should also detect whether a
relative Frobenius lifts when the target is allowed to
vary. We construct the obstruction before fixing a base
lift, take its relative Cartier quotient, and assemble the
iterates. For an abelian scheme over an affine base of
characteristic $p$, let $M_i$ denote the image of the
$i$th Hasse--Witt map on the first coherent cohomology
of the structure sheaf, starting with the entire bundle
at $i=0$. Theorems~\ref{ks:freedom} and \ref{ks:abelian}
distinguish the choice of lifts from the intrinsic class $e_r$.
They give the criterion
\[
             e_r=0\quad\Longleftrightarrow\quad M_{r-1}=M_r .
\]
The limiting class vanishes exactly when the stable rank
on geometric fibres is locally constant
(Corollary~\ref{ks:minors}). Minors detect the first exponent
also on a nonreduced base. For elliptic schemes the condition
on the stable rank is that the ordinary locus be open and
closed. On nonaffine bases descent introduces a further
question. Propositions~\ref{ks:tamedescent} and \ref{ks:wild}
explain the difference between $p\ge5$ and the two smaller
characteristics.

In the ordinary Legendre family the normalized derivative
of the return gives the inverse square of the unit root.
The Hasse invariant determines its sign and hence the
point counts over all finite extensions
(Corollary~\ref{def:signed}). This determines the index of
the comparison lattice. Its position inside a fixed vector
space also depends on the semilinear action in the chosen frame.

\subsection{Shtukas, coefficients and the real place}

For the present paper the integral data of a modification
on a prime suspension consist of a vector bundle $M$ with
an injection $\phi^*M\to M$, invertible off the translated
marked divisor. We prove an equivalence with a specified
class of sheaves on the suspension and construct comparisons
for every nonnegative time, with their composition law
(Theorem~\ref{lf:return}). On the Fontaine chart the usual
local comparison is made in Section~\ref{lf:sec}. We keep
the units in the construction of the integral coefficient
systems, as in the theory of Wach modules \cite{Wa96,Wa97}.
For a smooth projective scheme on an arithmetic open with
free de Rham cohomology, prismatic cohomology gives a
system of such comparisons. We treat correspondences and
the action on the periodic schemes in
Section~\ref{ec:section}. In particular the weighted version
of \eqref{intro:counts} can be expressed by an eñe product.
A curve with complex multiplication gives explicit matrices.
It also reveals a limitation. Agreement of the local
characteristic polynomials and even of a family of integral
return lattices does not determine the system
(Theorem~\ref{ec:nonuniqueness}).

How many returns are needed to see the Newton polygon?
For a comparison of rank $m$ the answer at index $j$,
$1\le j<m$, is at most $1+\max(j,m-j)$. This is sharp for
local comparisons. Two returns suffice at a strict Hodge
break (Theorem~\ref{lf:break}).

Theorem~\ref{ec:polygon} relates the same polygons to a
lifting problem. Under the freeness hypotheses there, write
$h_\ell$ and $\lambda_\ell$ for the Hodge weights and Newton
slopes in degree $n-1$. A class in the image of the geometric
syntomic forgetful map in degree $n$ and twist $c\ge0$ has
a unique preimage exactly when
\[
              \sum_\ell\min(h_\ell,c)
                 =\sum_\ell\min(\lambda_\ell,c).
\]
Thus a supporting line of slope $c$ must touch the two polygons
at a common point. For the cube of the curve $y^2=x^3-x$
in degree four and twist two, uniqueness holds at the split
odd primes and fails at the inert ones
(Example~\ref{ec:CM-cube}).

Theorem~\ref{or:reconstruct} recovers the local coefficient
ring, its marked element and the degree of a modification
from a norm orbit with its evaluation map. Joining the prime
circles at the marked origins gives a complex of sheaves
whose derived sections realize the integral de Rham comparison.
The graded translation trace before joining agrees with
the sum of the open-orbit traces of the variety
(Theorems~\ref{bo:global} and \ref{bo:trace}).
The translation-finite sections on one circle give the
differential module of \cite{Den94}, including the nilpotent
part of the return. The integral comparison uses its fibre
at a single spectral parameter after scalar extension.
Keeping all the modes instead gives the local trace,
with a quantitative obstruction to compactness of the
direct sum over primes (Propositions~\ref{bo:denmode}
and \ref{bo:essential}).

At infinity we return to $P$. The real formal neighbourhood
of its fixed augmentation admits a unique continuous extension
of the positive rational dilations on every jet. With Hodge
coefficients its invariant lattice agrees at every finite
order with Deninger's real Rees construction
\cite{DenG,DenGII}. Its trace gives the real gamma factor
and, for known pure weight, determines the isomorphism
class of the real Hodge structure with involution
(Proposition~\ref{adn:jets} and Corollary~\ref{adn:recover}).
We compute the finite defect of duality on this
lattice and exhibit a perfect pairing on the two-variable
formal chart before passage to invariants. The elementary
divisors for tensor products and their full character are
computed in Section~\ref{ar:tensor-section}. Together with
the circle calculation this gives the distribution
\eqref{ar:T} and its Laplace transform for large real part.

For the unit coefficient let $R$ denote the pole contribution
minus the centred arithmetic distribution. Set $G=R*h$ for
the fixed probability density $h$ in Section~\ref{ar:distribution}.
Theorem~\ref{ar:test} identifies its exponential growth rate,
and Theorem~\ref{den:localgrowth} recovers that rate on every
sufficiently late logarithmic interval. The real term and
the subtraction at time zero are part of the distribution.
Proposition~\ref{den:weilformula} identifies $R+\check R$
on convolution squares with the Weil form of
\cite[(1.1), Proposition~7.1]{WP}.

For a polarized flow in Deninger's sense, assume one average
$A_h$ of the centred unitary group $U_t$ is trace class.
Theorem~\ref{den:localmean} reduces the frequency comparisons
of Theorem~\ref{den:window} to one test. For intervals $J_T$
with centres $T\to\infty$ and lengths $\ell_T\to\infty$
satisfying $\ell_T=o(T)$, it suffices that
\[
 \liminf_{T\to\infty}\frac1{|J_T|}
       \int_{J_T}\left|G(b)-\operatorname{Tr}(U_b A_h)\right|\,db=0 .
\]
This determines the ordinates with their multiplicities.

The inverse Laplacians of \cite[Proposition~7.6 and
Theorem~8.6]{WP} give a particular polarized flow without
first specifying the zeros. For this flow we can replace the
mean by equality of two Laplace transforms at $z=1$
(Proposition~\ref{den:inverse-scalar}). The difference at
that point bounds the limiting defect from both sides up to
positive constants. Theorem~\ref{den:translated} controls
the finite approximations on growing time intervals.
Finally, Corollary~\ref{den:arithmetic-trace} uses the
vanishing theorem of SHTUKA~III to identify the trace.
Realizing this Hilbert space as the cohomology of the
cyclotomic geometry is a separate problem.

\subsection{Relation to the proposed absolute geometry}

Scholze discusses changing addition while retaining
multiplicative data in \cite[Lecture~XIII]{SchG} and
\cite{SchT}. A further question, singled out in \cite{SchS},
is how to obtain differentials and an arithmetic
Kodaira--Spencer class on a Weil-type arithmetic base.
The three tests in this paper concern periods,
local modifications, and deformation of Frobenius in
families. The term \emph{absolute} in the title indicates
the problem. The model we construct is cyclotomic.
Its rings, sheaves on suspensions, and spaces of ordinary
seminorms have specified categories throughout.

The connection between power operations and arithmetic
geometry has several other sources. Borger's description
of commuting Frobenius lifts \cite{Borger} accounts for
the starting adjunction. On the cyclotomic branches we use
Pérez-Marco's eñe product \cite{PM} in the construction of
the big Witt ring by Barsky, Pérez-Marco and Ramis \cite{BPR}. Connes and Consani
\cite{CC} study prime orbits on the scaling site, and give
an archimedean description via cyclic homology \cite{CCG}.
The cyclotomic ring here lets us compare periods, integral
modifications and their infinitesimal data in a common example.

We use the second editions of the three preceding papers.
SHTUKA~I \cite{AG} supplies the branch conventions, the
completed cyclotomic charts and the descent of comparisons.
From SHTUKA~II \cite{AD} we use the Cartier extension
for a chosen lift and the conductor formulas for projected
Witt orders. SHTUKA~III \cite{WP} provides the normalization
of the Weil form and the finite inverse Laplacians.
The trace criteria in Section~\ref{ar:distribution} precede
the use of its arithmetic exclusion.

For the comparison of the two flows one can start
with the convention in Section~\ref{dp:conventions}, then
read the packet calculations in Sections~\ref{nr:sec}
and \ref{ci:sec}. The corresponding cohomological comparisons
are in Sections~\ref{bo:den}, \ref{adn:sec} and \ref{den:polar}.
For the integral comparison one can go directly from the
Witt identities of Sections~\ref{basics}--\ref{wt:order}
to Section~\ref{drv:sec}. Section~\ref{end:sec} compares the actions on the suspension
and on its cohomology.

\par\bigskip
\noindent\begin{minipage}{\linewidth}
\phantomsection
\pdfbookmark[2]{Notation by section}{notation-guide}
{\large\bfseries\color{ink}Notation by section\par}
\medskip
\noindent
The notation is local to each construction. In particular,
$L=\log p$ is a single Frobenius step. The circumference of the
orbit of a point of degree $d$ is $\ell_C=dL$.

\medskip
\begingroup\small
\renewcommand{\arraystretch}{1.16}
\noindent
\begin{tabular*}{\linewidth}{@{}l@{\hspace{1.6em}}l@{\extracolsep{\fill}}r@{}}
\toprule
\textbf{Symbol} & \textbf{Meaning} & \textbf{Section}\\
\midrule
$D$ & Integral cyclotomic order $\varprojlim_S D_S$ & \ref{wt:order}\\
$H_p$ & Reduction $A_p/p$ of the central chart & \ref{fl:sec}\\
$L,\ \ell_C$ & Time step and orbit length & \ref{dp:packetsec}, \ref{ci:sec}\\
\addlinespace[4pt]
$L$ & The line $H^1(E,\OO_E)$ & \ref{drv:ell}\\
$H(t)$ & Hasse polynomial of the Legendre family & \ref{ks:legendre}\\
$h$ & Multiplicative order of $\bar U$ in $\F_p^\times$ & \ref{def:legendre}\\
\addlinespace[4pt]
$L(n),\ D(n)$ & Return lattice and generator of $\operatorname{Fitt}_0(E/L(n))$ & \ref{lf:sec}\\
$h_p$ & Exponent in $(\det F_p)=(d_1^{h_p})$ & \ref{lf:sec}\\
$h$ & Local parameter $T-1$ on the Tate line & \ref{lf:sec}\\
$D$ & Residual isocrystal for the Newton filtration & \ref{lf:sec}\\
$D,\ H(v,w)$ & De Rham cohomology and the Hermitian form at infinity & \ref{ec:elliptic}\\
\addlinespace[4pt]
$\mathcal D,\ L$ & Denominator set and completed algebraic closure of $K$ & \ref{jt:section}\\
$H$ & Pure real Hodge structure with involution & \ref{ar:sec}\\
$h,\ H(z)$ & Probability density on $[0,1]$ and its Laplace transform & \ref{ar:distribution}\\
$L(f),\ D_1$ & Alternating trace and generator specified by $U_t=e^{itD_1}$ & \ref{den:polar}\\
$K_N,\ K$ & Ordered singular values of the inverse Laplacians and their limit & \ref{den:inverse-flow}\\
\bottomrule
\end{tabular*}
\endgroup
\end{minipage}

\clearpage
\part{The integral cyclotomic space}

\section{Rational indices for the big Witt ring}\label{basics}
\subsection{The conventions for multiplication and for time}
We use the additive real parameter $t$. A positive rational
number $s$ corresponds to time $\log s$. Write
\[
 \Gamma=\Q_{>0}^{\times},\qquad \Gamma_p=\{c\in\Gamma:v_p(c)=0\}.
\]
In forming action groupoids we give $\Gamma$ the discrete topology.
Here $\Gamma_p$ refers to rational indices.

For a commutative ring $R$ let $\W(R)=1+zR[[z]]$. We use the
ordinary product of series for addition and the eñe product
$\star$ of Pérez-Marco \cite{PM} for multiplication. Thus
$\langle x\rangle=1-xz$ and
$\langle x\rangle\star\langle y\rangle=\langle xy\rangle$.
For the classical Witt product with Teichmüller representative
$(1-xz)^{-1}$, Barsky, Pérez-Marco and Ramis
\cite[Theorem~14]{BPR} give the first identity below. The
second follows by distributivity,
\[
 f\star_{\rm W} g=(f\star g)^{-1},\qquad
 f^{-1}\star_{\rm W}g^{-1}=(f\star g)^{-1}.
\]
Thus ordinary inversion of series identifies the two rings.
With the sign convention of \cite[\S2.1]{AG}, the ghost
of $1-xz$ in degree $n$ is $x^n$. In general the ghosts
are the coefficients of
$z\,\frac{d}{dz}\log(f^{-1})=-zf'/f$, with the expression
on the right valid over every $R$.
Write $V_d f=f(z^d)$. Every series admits a unique factorization
$\prod_{d\ge1}V_d\langle x_d\rangle$ by successive division. With
$g=(i,j)$ and $l=ij/g$ the rules are
\[
 V_i\langle x\rangle\star V_j\langle y\rangle
   =(V_l\langle x^{j/g}y^{i/g}\rangle)^g,\qquad
 F_i V_j\langle y\rangle=(V_{j/g}\langle y^{i/g}\rangle)^g .
\]
The right hand powers are ordinary. These formulas, extended by
distributivity and by $z$-adic limits, are the big Witt operations
\cite{Witt,Hess,PM,BPR}. Indeed the ghost
\[
 w_n(f)=[z^n](-zf'/f)=\sum_{d\mid n}d x_d^{n/d}
\]
takes $\star$ to multiplication, and $w_n F_i=w_{ni}$. This
checks the identities first over torsion-free polynomial rings,
where the triangular ghost map is injective, and then by
specialization. For example $F_iF_j=F_{ij}$ and $F_i V_i=i$
as additive operators. To see $F_p(f)\equiv f^{\star p}$
modulo $p\W(R)$, observe that
$(V_j\langle y\rangle)^{\star p}=(V_j\langle y^p\rangle)^{j^{p-1}}$.
For $p\nmid j$ use $j^{p-1}\equiv1\bmod p$, and for $p\mid j$
both terms are multiples of $p$. In expanding the power, the
mixed terms occur in orbits of size $p$ under cyclic permutation.
After division by $p$ the contribution from $F_pV_j$ when
$p\mid j$ starts in degree at least $j/p$, and the degree of a
mixed product is bounded below by the largest of its indices.
Thus each degree receives only finitely many contributions to
the quotient, even for an infinite list.

A truncation set $S\subset\Z_{>0}$ is stable under divisors.
Retaining the coordinates $x_d$ with $d\in S$ gives $\W_S(R)$.
Frobenius has source and target
\[
 S/i=\{d\ge1:id\in S\},\qquad
 F_i:\W_S(R)\longrightarrow\W_{S/i}(R).
\]
The target matters. For example $1$ and $1-z^p$ have the same
restriction to $\{1\}$ over $\Z$, but their images under $F_p$
have different first ghosts.
The notation $W_e$ without blackboard bold refers, when a prime
$p$ is fixed, to the $p$-typical ring of length $e$, with indices
$1,p,\ldots,p^{e-1}$. We write $W_\infty$ for its infinite version.
For a $\Z_{(p)}$-algebra one has
\begin{equation}\label{base:split}
 \W_S(R)\ \simeq\
 \prod_{\substack{c\in S\\p\nmid c}} W_{e(c)}(R),\qquad
 e(c)=\#\{i\ge0:cp^i\in S\}.
\end{equation}
Use $F_c$ followed by restriction. The coordinate at $p^i$ in
this factor is $c x_{cp^i}$ plus a polynomial in earlier indices,
as follows from the factor formula. In particular the map is
bijective. On each $p$-tower $F_p$ advances the ghosts by one
step, shortening a finite tower by one. On Witt coordinates
over a ring of characteristic $p$ it raises each retained
coordinate to the $p$th power. For $p\nmid l$, $F_l$ in
position $c$ reads the tower with index $cl$ restricted to
the target length.

\subsection{Divisor windows and inverse limits}
Write $\operatorname{Div}(N)=\{d\ge1:d\mid N\}$. For positive
integers $a,b$ use the finite window
\[
 [a,b]_{\rm div}=\{d/a:d\mid ab\},\qquad
 W_{a,b}(R)=\W_{\operatorname{Div}(ab)}(R).
\]
Its ghosts have the indicated rational indices. When $a\mid a'$
and $b\mid b'$ the map from the larger window is $F_{a'/a}$
followed by restriction. The maps compose. Every finite set of
positive rational numbers lies in a window, and the windows with
$a=b=k!$ are cofinal. Define
\begin{equation}\label{base:window}
 D(R)=\lim_{a,b} W_{a,b}(R),\qquad
 \mathbf D(R)=\mathbf R\!\lim_{a,b} W_{a,b}(R).
\end{equation}
The second limit is the homotopy limit, with underlying complex
in cohomological degrees $0,1$. We use limits of rings in the
derived sense only when explicitly indicated. The comparisons
of complexes will be in the derived category of abelian groups.

Taking $b$ first gives the full big Witt ring with restriction
transition maps, which are surjective. Thus
\begin{equation}\label{base:inv}
 \mathbf D(R)=\mathbf R\!\lim_{a,F}\W(R).
\end{equation}
Here the copy indexed by $a$ has ghosts $n/a$, $n\ge1$.

To define the action also in the presence of torsion, enlarge
the diagram. Attach $\W_{\operatorname{Div}(N)}(R)$ to
\[
 J(u,N)=\{ud:d\mid N\},\qquad u\in\Gamma,\quad N\ge1.
\]
The inclusion $J(u,N)\subset J(v,M)$ holds precisely when
$k=u/v$ is an integer and $kN\mid M$. Use $F_k$ followed by
restriction to $\operatorname{Div}(N)$. These maps compose by
the Witt identities. The original windows $J(1/a,ab)$ are
cofinal for inverse limits, since every finite set lies in one
of them and any two have a common enlargement. Simultaneous
rescaling leaves $N$ and the formulas for all transitions
unchanged. Thus the rule
\[
            (\psi_s x)_{J(u,N)}=x_{J(su,N)}
\]
uses the same Witt coordinate labels on both sides. The strict
action on the diagram induces a coherent action on the homotopy
limit. In \eqref{base:inv}, for integral $s$ this is $F_s$ on
every copy, with inverse given by reading the copy at $sa$ in
position $a$. On $D(R)$ the maps $\theta_t$ taking ghost $t$
satisfy $\theta_t\psi_s=\theta_{ts}$. We use $\theta=\theta_1$.

Two precautions are useful. The positive integer action in the
limit is invertible even when the Frobenius on the original ring
of Witt vectors fails to be onto. Also, a Frobenius lift on each
term need not be a Frobenius lift on the ordinary limit without
a divisibility argument. For torsion-free $R$, the difference
$\psi_p x-x^p$ in Witt ring notation is divisible by $p$ at each
infinite stage, and the quotient is unique. The quotients are
therefore compatible.

\begin{proposition}[Universal property]\label{base:univ}
For torsion-free rings $R$, $D(R)$ is right adjoint to forgetting
a commuting system of invertible Frobenius lifts, one for each
prime, on torsion-free rings. The counit is $\theta$.
\end{proposition}
\begin{proof}
The ordinary big Witt functor is right adjoint for lifts without
the invertibility condition \cite{Borger}. One may check the
needed case directly. If $\sigma_p$ are the lifts on $L$, an
element $x\in L$ has a Witt vector of ghosts $\sigma_n(x)$
with $\sigma_n=\prod_p\sigma_p^{v_p(n)}$. To solve recursively
for coordinate $n$, subtract the proper-divisor terms from
$\sigma_n(x)$. For $p^a\Vert n$ compare them with
$\sigma_p$ applied to the identity at $n/p$. Terms divisible
in their index by $p^a$ vanish modulo $p^a$. For each other
$d$, the congruence $\sigma_p(x_d)\equiv x_d^p\bmod p$ gains
$a-1-v_p(d)$ further powers on raising to $n/(pd)$. Thus the
remainder is divisible by $n$. Ghost injectivity proves all ring
identities. Given $f:L\to R$ and invertible lifts, apply $f$ to
the coordinates of the vector of $\sigma_a^{-1}(x)$ at stage
$a$ of \eqref{base:inv}. This gives the unique equivariant map
with composite $f$ at $\theta$, since the ghost at $n/a$ must
be $f(\sigma_n\sigma_a^{-1}(x))$.
\end{proof}

This construction specifies the coordinate rings and the time
action used below. In particular it fixes which part of the
construction depends on a chosen cyclotomic presentation. The
functors in \eqref{base:window} use no such presentation.

\section{The integral order of the cyclotomic translates}\label{wt:order}

The individual return of a prime power has degree $\log p$.
Several returns impose conditions of increasing precision.
We compute the ring of the union of the translates, keeping its
integral structure. This computation will also distinguish the
information supplied by a single orbit from that supplied by
a single return.

Put $e(a)=\exp(2\pi i a)$ and $\zeta_N=e(1/N)$. We use the
group ring $P=\Z[\Q]$ with basis $T^a$ and the cyclotomic
integer ring
\[
     B=\Z[\mu_\infty]=\bigcup_{N\ge1}\Z[\zeta_N]\subset\C ,
\]
the union ordered by divisibility. Put $\theta(T^a)=e(a)$,
$I=\ker(\theta:P\to B)$ and $\psi_s(T^a)=T^{sa}$.
We index the branches by evaluation,
\[
 \theta_s(T^a)=e(sa),\qquad \theta_s=\theta\psi_s,\qquad
 I_s=\ker\theta_s=\psi_{1/s} I,\qquad
 Y(s)=V(I_s),\quad s\in\Gamma=\Q_{>0}^{\times}.
\]
Thus $Y(s)$ is $Y_{1/s}$ in the pullback convention of
\cite[Theorem~19.1 and the discussion of the two projections]{AG}. For a nonempty finite set $S\subset\Gamma$ put
\[
 K_S=\bigcap_{s\in S} I_s,\qquad
 D_S=P/K_S\lhook\joinrel\longrightarrow C_S=\prod_{s\in S}B.
\]
We use the scheme-theoretic union inside $\Sp P$. The restriction
$D_{S'}\to D_S$ for $S\subset S'$ is surjective. A simultaneous
rescaling of the indices leaves the image in the labelled product
unchanged because every $\psi_s$ is invertible.

\subsection{Intersections and conductors}

\begin{lemma}\label{wt:ideals}
For nonnegative integers $m_s$ one has
\begin{equation}\label{wt:power}
 \bigcap_{s\in S} I_s^{m_s}=\prod_{s\in S} I_s^{m_s}.
\end{equation}
For $s\ne t$ the ideal $\mathfrak a(s,t)=\theta_s(I_t)$ of $B$
is given by
\[
 \mathfrak a(s,t)=
 \begin{cases}
    pB & s/t=p^j,\quad j>0,\\
    \Phi_p(\zeta_{p^{j+1}})B & t/s=p^j,\quad j>0,\\
    B &\text{otherwise}.
 \end{cases}
\]
In the second case $\mathfrak a(s,t)^{p^j}=pB$.
\end{lemma}
\begin{proof}
At a stage $P_N=\Z[T^{1/N},T^{-1/N}]$ with $N$ divisible by
all the numerators in $S$, the kernel of evaluation at $s$ is
generated by $\Phi_{N/s}(T^{1/N})$. These generators are distinct
prime elements. For a member of the left side of \eqref{wt:power}
choose expressions as sums of products in each ideal power.
All the factors and coefficients occur at one sufficiently
divisible stage. There the product divides the element by unique
factorization. This proves \eqref{wt:power} even though we have
made no finiteness assumption on the ideals in $P$.

Write $s/t=u/v$ in lowest terms. If $v>1$, the equation
$T^{1/t}-1$ gives $e(u/v)-1$ under $\theta_s$. The primitive
$v$th root $e(u/v)$ therefore equals $1$ in the intersection
ring, so the geometric sum gives $v=0$ there. If also $u>1$,
interchanging the branches makes $u$ vanish, so the intersection
is empty. When $v=1$, every prime $p\mid u$ belongs to the ideal
by evaluation of $\Phi_p(T^{1/(pt)})$. Two distinct such primes
generate the unit ideal. The case $u=1$ with $v$ divisible by
two distinct primes follows by symmetry of emptiness.
If $s/t=p^j$ with $j>0$ we also have
$\theta_s(x)\equiv\theta_t(x)^{p^j}\bmod p$ for every $x\in P$.
This gives equality with $pB$.

Suppose now that $t/s=p^j$. By the preceding case,
$\theta_t(I_s)=pB$. Hence $b\in B$ belongs to $\theta_s(I_t)$
exactly when $b^{p^j}\in pB$. Indeed any lift of $b$ through
$\theta_s$ then has value at $t$ in $pB$, which can be cancelled
using $I_s$. Put $\delta=\Phi_p(\zeta_{p^{j+1}})$.
The identity
$(1-\zeta_{p^r})^{p^{r-1}(p-1)}B=pB$ follows by factoring
$\Phi_{p^r}(1)$ and comparing conjugates by geometric sums.
Taking the ratio at $r=j,j+1$ gives $\delta^{p^j}B=pB$.
For instance one may check the equality of ideals in
$\Z[\zeta_{p^{j+1}}]$ at its prime above $p$.
Since $B$ is a filtered union of rings of integers and integrally
closed in its fraction field, $(b/\delta)^{p^j}\in B$ implies
$b/\delta\in B$.
\end{proof}

If $|S|\ge2$, a common intersection of all the branches is
nonempty precisely when they lie in one coset of $p^\Z$ for
a single prime $p$. Indeed, otherwise two members have a ratio
involving different primes. On one such orbit, projection to
the largest member identifies the ordinary intersection ring
with $B/pB$. The union remembers more.

\begin{proposition}\label{wt:conductor}
The normalization of $D_S$ is $C_S$. Its conductor in $C_S$ is
\begin{equation}\label{wt:condformula}
 \prod_{s\in S}\mathfrak f_{s,S},\qquad
 \mathfrak f_{s,S}=\prod_{\substack{t\in S\\t\ne s}}\mathfrak a(s,t).
\end{equation}
For $s\notin S$ and $\mathfrak f=\prod_{t\in S}\mathfrak a(s,t)$
there is a cartesian square of rings expressed by
\begin{equation}\label{wt:addbranch}
 D_{S\cup\{s\}}=D_S\times_{B/\mathfrak f}B.
\end{equation}
Both maps to $B/\mathfrak f$ are surjective.
\end{proposition}
\begin{proof}
The ideal of values at $s$ of a function vanishing on all other
branches is exactly $\mathfrak f_{s,S}$ by Lemma~\ref{wt:ideals}.
Testing multiplication by the coordinate idempotents gives
\eqref{wt:condformula}. The conductor contains an ordinary nonzero
integer. The coordinate idempotents generate $C_S$ over $D_S$,
since the individual projections are onto. Inverting the nonzero
integers yields the product of the cyclotomic fields
$\operatorname{Frac}(B)$ indexed by $S$. This is the total ring of
fractions, since a tuple vanishing in any coordinate annihilates
a nonzero element of the conductor. Now use normality of $B$.
Finally $\theta_s$ modulo $\mathfrak f$ factors through $D_S$.
A lift in $P$ may be corrected by $K_S$ at $s$ by exactly
the ideal $\mathfrak f$, proving \eqref{wt:addbranch}.
\end{proof}

\subsection{The eñe product on the union}

In the convention $\langle b\rangle=1-bz$ the ghost of
$\prod_{d\in S}(1-b_d z^d)$ at $n$ is
$\sum_{d\mid n}d b_d^{\,n/d}$ for a divisor-closed truncation
set $S\subset\Z_{>0}$ and $n\in S$.

\begin{theorem}\label{wt:ghost}
For every finite nonempty divisor-closed $S\subset\Z_{>0}$, $D_S$
is the ghost image of $\mathbb W_S(B)$. The map from the group
ring is
\[
                  T^a\longmapsto\langle e(a)\rangle .
\]
\end{theorem}
\begin{proof}
This is a ring map because eñe multiplication of the indicated
series adds the exponents $a$. The $s$th ghost is $\theta_s$.
To see integral surjectivity use the identity
\begin{equation}\label{wt:sum}
 \sum_{j=0}^{d-1} T^{(a+j)/d}\longmapsto
     \prod_{j=0}^{d-1}\big(1-e((a+j)/d)z\big)=1-e(a)z^d .
\end{equation}
These terms have zero ghosts below $d$ and $d$th ghost $de(a)$.
Process the members of $S$ in increasing order. If a residual
Witt vector is zero on all previous ghosts, all its previous
coordinates vanish by induction, since $S$ is divisor-closed
and $B$ has no integer torsion. The triangular formula now
makes its $d$th ghost $db$ for $b\in B$. Every $b$ is
an integral linear combination of roots of unity. Subtract the
corresponding combination in \eqref{wt:sum} and continue.
\end{proof}

\subsection{Arbitrary finite sets of returns}

\begin{theorem}\label{wt:sparse}
Let $S$ be any nonempty finite set of positive rational numbers.
For each prime $p$ and each orbit $cp^\Z$ meeting $S$, list its
members in $S$ as $s_j=cp^{a_j}$ with $a_0<\cdots<a_h$. A tuple
$x\in C_S$ belongs to $D_S$ if and only if on each such list
there exist $z_0,\ldots,z_h\in B$ with
\begin{equation}\label{wt:sparseformula}
 x_{s_j}=\sum_{i=0}^j p^i z_i^{\,p^{a_j-a_i}} .
\end{equation}
These coordinates are unique for the given list. In particular
the coefficient is $p^i$ even when some exponents are skipped.

For $B_N=\Z[\zeta_N]$ one has
\begin{equation}\label{wt:index}
 \frac{\log[B_N^S:D_S\cap B_N^S]}{[\Q(\zeta_N):\Q]}
     =\sum_{\substack{s,t\in S,\ s>t\\s/t=p^k,\ k\ge1}}\log p .
\end{equation}
\end{theorem}
\begin{proof}
First work on one list. For a prescribed $z_i\in B$ the
Teichm\"uller vector with first coordinate $z_i$ on the
consecutive powers $1,p,\ldots,p^{a_h-a_i}$ lifts to $P$ by
Theorem~\ref{wt:ghost}. Rescale to start the list at $s_i$
and multiply the lift by
\[
               \prod_{k<i}\Phi_p(T^{1/(ps_k)}) .
\]
This vanishes at the earlier members and has multiplier
$p^i$ at every $s_j$ with $j\ge i$. Hence every sum in
\eqref{wt:sparseformula} occurs. Conversely, after subtracting
the first $i$ summands the residual value at $s_i$ belongs
to $p^iB$ by \eqref{wt:addbranch}. Division determines the
next coordinate uniquely.

The construction lifts the entire list to $P$ before
localization. Thus for each fixed $p$ the restrictions of
a tuple satisfying \eqref{wt:sparseformula} already belong
to the integral orders on the respective lists. Localization
at $p$ splits $D_S$ as the
product of the localized orders on these lists. Indeed the
branch ideals from different lists are pairwise comaximal
after localization by Lemma~\ref{wt:ideals}. Apply the Chinese
remainder theorem to their finite intersections. Membership
at every prime implies membership in $D_S$, by testing the
class in the additive quotient $C_S/D_S$. This argument uses
no Frobenius lift on $B$.

For the index use increasing order on $S$. If all the earlier
values lie in $B_N$, the previously determined $z_i$ for each
list lie there also, since the recursion puts them in
$B\cap\Q(\zeta_N)=B_N$. At a new member $s$ the conditions
on its value are one residue class modulo $p^{h_p(s)}B_N$
for each $p$, where $h_p(s)$ counts the preceding members
on $sp^\Z$. These conditions are jointly soluble by the
Chinese remainder theorem. The logarithm of the index gained
at this step is $[\Q(\zeta_N):\Q]\sum_p h_p(s)\log p$.
Summing gives \eqref{wt:index}.
\end{proof}

For example, on $1,p,p^2$ the values $(0,0,p)$ agree on all
pairwise intersections. The last entry would have to belong to
$p^2B$ to extend to the union. Thus descent by pairwise equality
alone loses an integral condition already on the third branch.
On $S=\{1,\ldots,n\}$ the normalized index in \eqref{wt:index}
is $\log(n!)$.

\begin{addedcor}[Restriction and projection of the integer order]\label{wt:integerprojection}
Let $\varnothing\ne T\subset\{1,\ldots,m\}$. Compare the two subrings
of $\Z^T$
\[
 L_T=D_T\cap\Z^T,\qquad
 O_T=\operatorname{pr}_T\bigl(w(\W_{\{1,\ldots,m\}}(\Z))\bigr),
\]
where $w$ is the ghost map. Then $O_T\subset L_T$.
For each prime $p$ group the indices of $T$ by their prime-to-$p$
part $u$. In each group write $up^{a_0},\ldots,up^{a_h}$ in
increasing order. As additive groups,
\[
  (L_T/O_T)[p^\infty]\simeq
   \bigoplus_u\bigoplus_{j=1}^{h}\Z/p^{a_{j-1}+1-j}\Z .
\]
Thus $O_T=L_T$ precisely when in every group for every prime
the heights preceding the last are $0,\ldots,h-1$ (no condition
on a singleton).
\end{addedcor}
\begin{proof}
The inclusion follows from Theorem~\ref{wt:ghost}. The projected
order is independent of the bound $m\ge\max T$, since the Witt
coordinates can be extended by zero. On an integer tuple the
recursion \eqref{wt:sparseformula} gives rational $z_i$, so that
integrality in $B$ amounts to integrality in $\Z$. On one
$p$-list write $\Delta_j=x_{up^{a_j}}-x_{up^{a_{j-1}}}$.
For $i<j$ the change in the contribution of $z_i$ is
\[
 p^i\bigl(z_i^{p^{a_j-a_i}}-z_i^{p^{a_{j-1}-a_i}}\bigr).
\]
For integral $z_i$ this is divisible by $p^j$. Indeed
$z^{p^{b+1}}-z^{p^b}\in p^{b+1}\Z$ by induction from Fermat's
congruence, and $a_{j-1}-a_i\ge j-1-i$. Conversely, if
$p^j\mid\Delta_j$, this calculation permits the next division by
$p^j$. These tests over all primes characterize $L_T$.

Localizing at $p$ leaves exactly $\Delta_j\in p^j\Z_{(p)}$ for
$L_T$, whereas $O_T$ requires $\Delta_j\in p^{a_{j-1}+1}\Z_{(p)}$
by \cite[Corollary~44.1b]{AD}. The first value in each group and
its successive differences are independent coordinates, giving
the asserted quotient.
\end{proof}

On $T=\{1,p^3,p^5\}$ the tuple $(0,0,p^2)$ belongs to $L_T$
and has order $p^2$ modulo $O_T$. Together with $(0,0,p)$
on $\{1,p,p^2\}$ this distinguishes pairwise compatibility,
extension on the selected branches and projection of the
integer Witt order.

\subsection{The full system of branches}

Give $B$ the discrete topology and put
\[
 D=\varprojlim_S D_S\ \subset\ C=\prod_{s\in\Gamma}B .
\]
We call the subspace topology the branch topology. The map
$P\to D$ is dense and injective. For injectivity, a Laurent
polynomial in $T^{1/N}$ vanishing at every $s=1/m$ vanishes on
infinitely many distinct roots of unity. The conductor of $D$
in $C$ is zero. Indeed a function in $D$ supported at $s$ has
value divisible by $p^k$ for every $k$, by adding $s/p,\ldots,
s/p^k$ to the set of branches.

\begin{theorem}\label{wt:global}
There is a canonical topological ring isomorphism
\begin{equation}\label{wt:full}
 D\simeq\varprojlim_{m\mid m'}\bigl(\mathbb W(B),F_{m'/m}\bigr),
 \qquad w_n(x^{(m)})=x_{n/m}.
\end{equation}
In particular $D=D(B)$ for \eqref{base:window}.
Here $F_k$ is Witt Frobenius, $w_nF_k=w_{kn}$, and the topology
on $\mathbb W(B)$ is the product topology on its coordinates.
All $\psi_r$, $r\in\Gamma$, extend to automorphisms of $D$ with
$(\psi_r x)_s=x_{rs}$. The cyclotomic Galois group
$G=\widehat\Z^\times$ acts continuously by
$(\sigma x)_s=\sigma(x_s)$ and commutes with the powers.
\end{theorem}
\begin{proof}
At denominator $m$, Theorem~\ref{wt:ghost} and rescaling give
the assertion on every finite divisor-closed set of numerators.
Pass to the limit over those sets. Increasing $m$ to $km$
amounts to reading the ghosts at multiples of $k$ at the new
level. Every finite set of rational indices occurs this way.
The ghost map and its inverse on its image are continuous by
the finite triangular formulas. The actions follow from
rescaling and functoriality. Continuity for $G$ follows since
each cyclotomic integer has open stabilizer.
\end{proof}

\subsection{Rational Witt vectors inside the inverse limit}\label{wd:sec}

There are two independent uses of rationality. The indices
$n/m$ in \eqref{wt:full} come from inverting Frobenius. In
Deninger's construction the starting ring is already restricted
by a condition on its series. In the common convention
$[b]=\langle b\rangle=1-bz$, it is
\[
 W_{\rm rat}(R)=
 \{U(z)/V(z): U,V\in R[z],\ U(0)=V(0)=1\}\subset\W(R).
\]
It is stable under every $F_k$ \cite[\S1]{Den}. Deninger
sheafifies on the original scheme and takes a direct limit
of points along Frobenius \cite[\S2, Definition~2.5]{Den}.
On rings the comparison we need goes in the opposite direction.
Before sheafification put
\[
 D_{\rm rat}(R)=\varprojlim_{m,F} W_{\rm rat}(R)
                       \lhook\joinrel\longrightarrow D(R).
\]
This is a ring of compatible functions. We make no assertion
that its spectrum represents the direct limit of points.

\begin{theorem}\label{wd:rigid}
On cyclotomic integers the Teichm\"uller map induces an
isomorphism
\[
 \varprojlim_{m\mid m'}\bigl(\Z[\mu_\infty]_{\rm gp},
                [\zeta]\mapsto[\zeta^{m'/m}]\bigr)
                   \ \xrightarrow{\ \sim\ }\ D_{\rm rat}(B),
 \qquad [\zeta]\longmapsto 1-\zeta z .
\]
On the left $\Z[\mu_\infty]_{\rm gp}$ means the \emph{abstract group
ring}, with independent basis symbols $[\zeta]$. On the right
$B$ is the subring of $\C$ generated by the roots of unity.
The isomorphism respects both the powers and the cyclotomic
Galois action.
\end{theorem}
\begin{proof}
Set $K=\Q(\mu_\infty)$. Factoring the numerator and denominator
over $\overline\Q$ writes every $x^{(m)}$ uniquely as
\[
          \prod_{\alpha}(1-\alpha z)^{c_\alpha},
               \qquad c_\alpha\in\Z ,
\]
with finite support on nonzero algebraic integers. Indeed the
reciprocal polynomials are monic over $B$. Uniqueness gives
invariance of the multiplicities under $\Gal(\overline\Q/K)$.
Witt multiplication multiplies the labels of linear factors,
and $F_k$ pushes multiplicities forward under $\alpha\mapsto
\alpha^k$. This is the group ring calculation of
\cite[Proposition~1.1]{Den} on the nonzero factors.

Fix $c_\alpha\ne0$, let $L=\Q(\alpha)$ and $M=L(\mu_\infty)$.
For every prime $\ell\nmid c_\alpha$ consider the stage
$m\ell$. The multiplicities of the $\ell$th roots of $\alpha$
there sum to $c_\alpha$. If $\beta^\ell=\alpha$, the extension
$M(\beta)/M$ is Galois with group a subgroup of $\mu_\ell$.
If nontrivial, it acts transitively on the roots and all
their multiplicities are equal, an impossibility. Thus
$\beta\in M$.

For all sufficiently large such $\ell$, $\mu_\ell$ is not
contained in $L$. Choose $\tau\in\Gal(M/L)$ acting on
$\mu_\ell$ by an exponent $b\ne1\bmod\ell$. By multiplying
$\beta$ by an $\ell$th root of unity we can arrange
$\tau\beta=\beta$, since the power $b-1$ permutes $\mu_\ell$.
The group $\Gal(M/L)$ is abelian. For each of its elements
$\sigma$, the quotient $\sigma\beta/\beta\in\mu_\ell$ is
therefore fixed by $\tau$, hence is $1$. Thus $\beta\in L$.
These algebraic integers of $L$ have all conjugates bounded
independently of $\ell$ by the bounds for $\alpha$ and $1$.
There are only finitely many of them, by bounding the
coefficients of their minimal polynomials. Some $\beta$
works for two different primes, so $\alpha$ is a root of
unity. This proves surjectivity at the level of compatible
systems. The converse, injectivity and equivariance follow
from the same factorization and power rules.
\end{proof}

\begin{corollary}\label{wd:dense}
There are strict inclusions of $\Gamma$-rings
\[
                 P\subsetneq D_{\rm rat}(B)\subsetneq D .
\]
Both subrings have image $D_S$ on every finite set of
branches $S$. The completion of either in the induced branch
topology is $D$.
\end{corollary}
\begin{proof}
The element $T^q$ has stage $m$ equal to $[e(q/m)]$.
This proves the inclusions and the finite image assertion,
since $P$ already maps onto $D_S$. Completeness follows
from the closed inverse limit description of $D$.

Take $u\in\widehat\Z\setminus\Z$ and put
$x^{(m)}=[e(u_m/m)]$, using any integer representative
$u_m$ of $u$ modulo $m$. These form a compatible system.
For a fixed finite sum of distinct monomials $T^q$, the
labels $e(q/m)$ are distinct for all large $m$. Hence a
preimage in $P$ would be a single monomial with coefficient
one. Its first stage forces $q\in\Z$, and the remaining
stages force $q=u$, a contradiction.

For the other inclusion consider the series in the branch topology
\[
               y=\sum_{k\ge1}\ \sum_{j=0}^{(k!)^2-1} T^{j/k!}.
\]
At a fixed $s\in\Gamma$, for all large $k$ one has
$k!s\in\Z$ and $0<s/k!<1$, so the inner geometric sum
evaluates to zero. At an integer $n\ge1$ it evaluates to
$(k!)^2$ if $k!\mid n$ and to zero otherwise. Thus
$\theta_n(y)$ is unbounded as $n$ varies. For any element
of $D_{\rm rat}(B)$ the same values are the ghosts of its
first stage, a fixed finite integral combination of powers
of roots of unity. They are bounded.
\end{proof}

\subsection{Which complex evaluations extend?}\label{wd:evsec}

Consider Deninger's complex points over $\Sp B$, before
suspension, with the indexing monoid of all positive integers. Write a point of the Frobenius direct limit
as a character $\chi$ at stage $m$, with the residue field
taken on the normalization in $\overline\Q$, as in
\cite[Corollary~3.2 and \S4]{Den}. Reduction of the roots of
unity followed by $\chi$ gives a homomorphism
$\tau:\mu_\infty\to\mu_\infty$ independent of the representative
on the normalization. For $x\in D_{\rm rat}(B)$ put
\[
   E_{m,\tau}(x)=\sum_\zeta c_\zeta\tau(\zeta)
   \quad\text{if}\quad x^{(m)}=\sum_\zeta c_\zeta[\zeta].
\]
This is a ring homomorphism. The equation
$E_{km,\tau^k}=E_{m,\tau}$ makes it well defined on the
direct limit of points. Indeed the restriction to torsion
is independent of the Galois lift because the group of the
normalization over $\Sp B$ fixes the cyclotomic integers.
On each linear factor the evaluation is the value of the
character on its reduction, so the formula is the
restriction of the rational Witt evaluation. Moreover
$E_{m,\tau}(\psi_k x)=E_{m,\tau^k}(x)$ for positive integers
$k$, and the action extends by inversion. These evaluations
depend only on the restriction to torsion. For example the
injective characters $u\mapsto u|u|^r$ on
$\overline\Q^\times\subset\C^\times$, $r\ge0$, agree on
torsion. They give distinct points at stage one even after
passage to the direct limit, by their values on $2$ under
every common positive power.

\begin{proposition}\label{wd:evaluation}
For the branch topology, $E_{m,\tau}$ extends continuously
to $D$ with values in $\C$ precisely when
$\tau(\zeta)=\sigma(\zeta^n)$ for some $n\ge1$ and
$\sigma\in G$. Its unique extension is then
$\sigma\theta_{n/m}$. For Deninger's admissible characters
this occurs exactly over characteristic zero.
\end{proposition}
\begin{proof}
A continuous evaluation on $D_{\rm rat}(B)$ sends the kernel
of some finite restriction into the open unit disc. An additive
subgroup contained there is zero, so the evaluation factors
through $D_S$. Since $D_S\otimes\Q=\prod_{s\in S}K$
by Proposition~\ref{wt:conductor}, every such map to $\C$
uses a single coordinate $s$ and an embedding $\sigma$ of
$K$. On $T^q$ this gives
\[
                  \tau(e(q/m))=\sigma(e(sq)),\qquad q\in\Q .
\]
Taking $q=m$ gives $sm=n\in\Z_{>0}$, and varying $q$ yields
the required formula. Conversely the ghost formula at stage
$m$ gives the stated extension directly. Uniqueness follows
from density.

In characteristic zero the admissibility condition on the
torsion kernel \cite[Definition~4.1]{Den} says here that
$\ker\tau$ is finite. A finite subgroup of $\mu_\infty$
is $\mu_n$ for some $n$, so $\tau$ factors through the
$n$th power by an injection of $\mu_\infty$ into itself.
Such an injection permutes each $\mu_d$ and hence belongs to
$G$. In characteristic $p$, reduction alone kills every
$p$-power root of unity.
\end{proof}

The continuity condition concerns the ring of functions at
a fixed point. It gives an obstruction to extending complex
evaluations along the completion. It places no restriction
on comparing periodic orbits as real dynamical systems.

\section{Period rings and the completion at a branch}\label{wt:period}

Put
\[
 A_p=\varprojlim_r P/(p,I)^r,\quad
 d_p=\Phi_p(T^{1/p}),\quad
 \widehat B_p=\varprojlim_r B/p^rB,\quad
 \vartheta_p:A_p\longrightarrow\widehat B_p .
\]
The last map extends $\theta$. We use the period chart of
\cite[Theorem~20.1]{AG}, with
$A_p=W_\infty(\widehat B_p^\flat)$, $IA_p=(d_p)$ and
$\ker\vartheta_p=(d_p)$, where $d_p$ is regular. On the
tilt the Frobenius is the $p$th power map. On $A_p$ its
Witt lift is $\phi=\psi_p$. The following computation of the
completion in terms of $(p,I)$ uses only the integral orders
of Section~\ref{wt:order}. Proposition~\ref{wt:fontaine}
below gives the identification with the period chart directly.

\subsection{The factors at a prime}

\begin{theorem}\label{wt:complete}
Let $\Gamma_p=\{c\in\Gamma:v_p(c)=0\}$. There is an
isomorphism of rings
\begin{equation}\label{wt:piso}
 D^\wedge_p=\varprojlim_r D/p^rD
       \ \simeq\ \prod_{c\in\Gamma_p} A_p .
\end{equation}
On the dense branch subring $P\subset D$ the component at $c$
is the completion map after $\psi_c$. For $x=(x_c)_c$ on the
right and $s=p^j u$ with $u\in\Gamma_p$, the formulas for the
power and the completed evaluation are
\begin{equation}\label{wt:actions}
 (\psi_s x)_c=\phi^j x_{cu},\qquad
 \widehat\theta_{cp^i}(x)=\vartheta_p(\phi^i x_c)
                  \quad(i\in\Z).
\end{equation}
The $\widehat\theta_{cp^i}$ together separate the elements
of the product.
\end{theorem}
\begin{proof}
A countable exhaustion of $\Gamma$ suffices for the inverse
limit. All the transition maps of the $D_S$ are surjective,
and multiplication by $p^r$ is injective. Consequently
\[
 D/p^rD=\varprojlim_S D_S/p^rD_S .
\]
Indeed compatible divisible elements can be divided uniquely,
and a lift modulo $p^r$ at the next stage can be corrected
by $p^r$ times a lift of the discrepancy divided by $p^r$.
Taking the limit in $r$ in either order gives
$D^\wedge_p=\varprojlim_S (D_S)^\wedge_p$. The Chinese
remainder decomposition in Theorem~\ref{wt:sparse} separates
the orbits $cp^\Z$ at each finite stage. In the limit this gives
an unrestricted product over the orbits. It suffices to treat
the orbit of $1$.

Write $S_N=\{p^i:-N\le i\le N\}$ and $K_N=K_{S_N}$ within
this proof. The two systems of ideals
\[
     (p^r)+K_N\quad (r,N\to\infty),
                  \qquad (p,I)^h\quad (h\to\infty)
\]
are cofinal. Indeed $I_{p^{-i}}\subset(p,I)$ for $i\ge0$,
by evaluation at $1$ and Lemma~\ref{wt:ideals}. By
\eqref{wt:power}, $K_N\subset(p,I)^{N+1}$. In the other
direction fix $r,N$. The image of $I$ in the $s$th coordinate
is zero for $s=1$, and otherwise is $\mathfrak a(s,1)$, a
positive fractional power of $pB$ in the sense of
Lemma~\ref{wt:ideals}. Some $p^b C_{S_N}$ is contained
in $D_{S_N}$ by \eqref{wt:condformula}. Choose $l$ large enough
that $I^l$ maps into $p^{r+b}C_{S_N}$. Then
$I^l\subset (p^r)+K_N$, hence $(p,I)^{l+r}\subset (p^r)+K_N$.
This proves the claim.

Rescaling to the orbit of $c$ gives the map indicated in the
theorem. The formulas \eqref{wt:actions} follow on $P$ by
composition and pass to the limits just taken. Both $\psi_p$
and its inverse act continuously on the mixed completion, as
is also seen by shifting the intervals of exponents. At finite
level $(D_S)^\wedge_p$ injects into $(C_S)^\wedge_p$. Indeed on
each orbit the conductor contains a power of $p$ and thus the
induced and intrinsic $p$-adic topologies are equivalent.
This proves joint injectivity of the completed evaluations.
\end{proof}

There are two topologies on \eqref{wt:piso} worth distinguishing.
The $p$-adic topology uses the same power of $p$ on every factor.
The inverse limit over finite branch sets with their $p$-adic
topologies gives the product of the mixed $(p,d_p)$-adic
topologies. The latter is the topology in which the image of
$P$ is dense. By \eqref{wt:actions} the $G$-action on each
factor is the lift of the cyclotomic action on $\widehat B_p$.
Indeed this lift on $W_\infty(\widehat B_p^\flat)$ commutes with
Frobenius and gives the prescribed action on every evaluation.
Continuity of the action here uses the product of the mixed
topologies. We assert no such continuity in the uniform
$p$-adic topology.

The Frobenius limit on a single $p$-tower is related to
\cite[\S3]{DK}. To see the indexing, one may in the preceding
proof keep just the exponents $-N,\ldots,0$. The same cofinality
holds. In particular any tail of sufficiently negative
evaluations on one orbit separates points of that factor,
by shifting the endpoint with $\phi$. In increasing order
these ghosts give the length $N+1$
$p$-typical Witt vectors of $\widehat B_p$ by
\eqref{wt:sparseformula}. Here completion commutes with the finite
ghost presentation by the conductor bound and the triangular
recursion. Enlarging the interval to the left drops the first
ghost under restriction, hence the transition is Frobenius.
Thus $A_p=\varprojlim_F W_{N+1}(\widehat B_p)$. The labelled
product in \eqref{wt:piso} records how these towers occur
simultaneously in one integral ring.

\subsection{Identification of the Fontaine factor}

For clarity we derive the period chart used above directly
from the Witt windows. This also fixes the normalization
of the untilt in all the later comparisons.

\begin{proposition}\label{wt:fontaine}
There is a canonical identification
\[
  A_p=W_\infty(H_p),\qquad H_p=\lim_{x\mapsto x^p}B/p
                                          =\widehat B_p^\flat.
\]
It takes $T$ to the Teichm\"uller lift of
$(1,\zeta_p,\zeta_{p^2},\ldots)\bmod p$ and $\psi_p$ to
Witt Frobenius. The map $\vartheta_p$ is the usual untilt
map and $\ker\vartheta_p=IA_p=(d_p)$, with $d_p$
regular even modulo $p$.
\end{proposition}
\begin{proof}
Use first all the finite intervals $-a,\ldots,b$ with
$a,b\ge0$. Taking $b$ to infinity for each $a$ gives
$W_\infty(\widehat B_p)$, and increasing $a$ uses
Frobenius. The reduction of this tower to $W_\infty(B/p)$
induces an isomorphism on inverse limits. Indeed on the
subgroup of vectors having every coordinate in
$p^i\widehat B_p$, $i\ge1$, Frobenius increases $i$ by at
least one, by its polynomial formulas modulo $p$. Compatible
vectors reducing to zero must vanish. Given a compatible
family modulo $p$ in Witt coordinates, lift the vectors
arbitrarily. At stage $a$ take the limit of the $m$th
Frobenius of the lift at $a+m$. Successive differences
have coordinates in $p^{m+1}\widehat B_p$, so this gives
the unique compatible lift. Since Frobenius in characteristic
$p$ acts coordinatewise, we obtain the indicated ring.
The vector of $T$ at stage $a$ is the Teichm\"uller lift
of $\zeta_{p^a}$ by the ghost formula. Evaluation at stage
zero on a Teichm\"uller vector of $H_p$ takes compatible
roots to the limit of the $p^m$th powers of their lifts.
By $p$-adic continuity and digit expansion this is precisely
the untilt map.

Put $k_p=(B/p)_{\rm red}$ and $S=k_p[z^{1/p^\infty}]$.
The prime-to-$p$ roots of unity give $k_p$ inside $B/p$.
The cyclotomic polynomial at $p^n$ modulo $p$ is
$(X-1)^{p^{n-1}(p-1)}$. Thus, using the tensor product of
cyclotomic rings at coprime conductors, the correspondence
$z^{1/p^n}\mapsto\zeta_{p^n}-1$ identifies
\[
             S/(z^{(p-1)/p})=B/p .
\]
Under this formula the inverse limit by Frobenius is the
$z$-adic completion of $S$. Indeed $S$ is perfect and
the tower is identified by the $p^m$th powers with the
quotients by $z^{p^m(p-1)/p}$ and ordinary restrictions.
Its projection to $B/p$ has kernel generated by the regular
element $z^{(p-1)/p}=\bar d_p$. The ring $\widehat B_p$ is
$p$-torsion-free. Successively reducing, subtracting a
multiple of $d_p$ and dividing by $p$ therefore shows that
the kernel of $\vartheta_p$ is generated by $d_p$.
Regularity follows also integrally by $p$-adic separatedness.
Finally $d_p\in I$ and $I$ maps to zero under the untilt.
\end{proof}

\subsection{A rigidity property of Galois descent}

With the discrete topology on each branch, the $G$-action is
continuous on $D$. Its smooth vectors, in the sense of elements
with open stabilizer, are particularly scarce.

\begin{theorem}\label{wt:rigidity}
If all coordinates of $x\in D$ lie in a fixed number field, then
$x$ is a constant integer. In particular
\[
                \bigcup_{H\subset G\ {\rm open}}D^H=\Z .
\]
\end{theorem}
\begin{proof}
The intersection of the fixed field of coefficients with
$\Q(\mu_\infty)$ lies in a single $\Q(\zeta_M)$, by finite
generation as a field. We may therefore take every coordinate
in $B_M=\Z[\zeta_M]$. Fix $s$ and $p$. On the interval
$s/p^r,\ldots,s/p,s$ we have for every $r\ge1$
\[
         x_s=\sum_{i=0}^r p^i z_i^{p^{r-i}},
                     \qquad z_i\in B_M
\]
by Theorem~\ref{wt:sparse} and its index proof. The $z_i$ can
vary with $r$. At a place above $p$ normalize the valuation by
$v(p)=1$ and let $e_p$ be its ramification index. Each element
$\sigma$ of the $p$-component of the cyclotomic Galois group
fixes the prime-to-$p$ roots of unity and preserves the
reductions of all the $p$-power roots. Thus
$v(\sigma z-z)\ge 1/e_p$ for every $z\in B_M$. For integral
$u,v'$ with $v(u-v')\ge 1/e_p$, the binomial expansion gives
\[
 v(u^p-(v')^p)\ge
 \min\{1+v(u-v'),\,p v(u-v')\}
 \ge v(u-v')+1/e_p .
\]
Consequently $v(\sigma x_s-x_s)\ge(r+1)/e_p$ for every $r$.
The components at the primes dividing $M$ generate the
Galois group on $B_M$, so $x_s\in\Z$.

Apply the same ghost formula now with $M=1$ and its penultimate
row for $x_{s/p}$. The congruence
$z^{p^k}\equiv z^{p^{k-1}}\bmod p^k$ for integers $z$ and
$k\ge1$ follows by Fermat and successive powering. Hence
$x_s\equiv x_{s/p}\bmod p^r$ for every $r$, giving equality.
The powers of all primes generate $\Gamma$. Constant integers
come from $P$, and any open stabilizer fixes only a finite
extension of $\Q$ in the cyclotomic field.
\end{proof}

Thus taking smooth elements in the coefficient ring before
retaining its topology would discard even the nonconstant
functions coming from $P$.

\subsection{The ordinary powers of the ideal of a branch}

Let $J=\ker(D\xrightarrow{\theta_1}B)$. There are two ways to
compute a neighbourhood of the branch. We may complete along
$J$ in $D$, or we may first take the period rings of the central
orbits at all primes. Equality requires some care, since $J$
is far from finitely generated.

\begin{theorem}\label{wt:jets}
There exist $u,v\in J$ such that
\begin{equation}\label{wt:reduction}
        J^{r+1}=uJ^r+vJ^r\qquad(r\ge1).
\end{equation}
All $J^r$ are closed in the branch topology. The central
components of \eqref{wt:piso} and the value at $1$ induce
$G$-equivariant isomorphisms
\begin{align}
 D/J^r &\ \simeq\
 B\times_{\prod_p\widehat B_p}\prod_p A_p/(d_p^r),\label{wt:jetformula}\\
 D^\wedge_J &\ \simeq\
 B\times_{\prod_p\widehat B_p}\prod_p A_p
       =\mathcal C .\label{wt:central}
\end{align}
Thus the ordinary completion is the adelic thickening
of \cite[(21.2) and Theorem~21.2]{AG}. In particular $J/J^2$ is the product
of the completed conormal lines.
\end{theorem}

\begin{proof}
\emph{Choosing two elements at all the other branches.}
For each $s\ne 1$ choose a generator $\delta_s$ of
$\mathfrak a(s,1)$. Take $\delta_s=1$ when this ideal is the
unit ideal. If $s\in p^\Z$ take $\delta_s=\theta_s(d_p)$,
using $d_p=\Phi_p(T^{1/p})\in P$. These are the generators
in Lemma~\ref{wt:ideals}. We will choose $u,v$ so that
\begin{equation}\label{wt:primitivepair}
              u_s B+v_s B=\delta_s B\qquad(s\ne 1).
\end{equation}

Enumerate the indices starting at $1$, with both values there
zero. Suppose we have chosen the pair on a finite initial set
$S$, satisfying \eqref{wt:primitivepair} at its noncentral
members. Use lifts $g,h\in I$ of the two functions there.
At the next index $s$ the possible values divided by $\delta_s$
are independent cosets modulo the principal ideal
\[
           L=\prod_{t\in S\setminus\{1\}}\mathfrak a(s,t).
\]
This follows from \eqref{wt:addbranch}. We claim that the
normalized pair generates the unit ideal modulo $L$.

Fix a maximal ideal $\mathfrak p$ of $B$ containing $L$, of
residue characteristic $p$. There is an earlier $t\ne1$ on
$sp^\Z$. At $\mathfrak p$ the reductions of $\theta_t$ and
$\theta_s$ on $P$ differ by a power of Frobenius in one
direction. If $s\notin p^\Z$, both $\delta_s$ and $\delta_t$
are units at $\mathfrak p$. Thus the primitive pair at $t$
gives a primitive pair at $s$ at this prime.

If $s\in p^\Z$, division by $\delta_s$ is important. At a
sufficiently divisible common stage $N=p^a m$ with $a\ge1$,
$p\nmid m$, write
\[
 f_N=\Phi_N(T^{1/N}),\qquad d_p=f_N k,\qquad
                  g=f_N g',\quad h=f_N h'.
\]
Here $k$ is a unit at the common reduced point. Indeed
$d_p=\Phi_{p^a}((T^{1/N})^m)$ factors into the cyclotomic
polynomials of indices $p^a l$ for $l\mid m$, and only the
factor at $l=m$ vanishes at $\theta_1$ modulo $\mathfrak p$.
This uses that $\zeta_N$ has order $m$ after reduction.
All $p$-power translates have the same reduced kernel.
The normalized pair is therefore obtained by evaluation of
$(g'/k,h'/k)$ at either branch. Again its nonvanishing at
$t$ implies nonvanishing at $s$.

A pair primitive modulo $L$ can be lifted to a primitive pair
over $B$. To see this, put the two entries, a generator of $L$
and a relation expressing $1$ in the ideal of these three
elements in a single $B_N$. Make the first entry nonzero by
adding a multiple of the generator if necessary. At the finitely
many prime divisors of this entry not dividing the generator,
adjust the second entry by a multiple of the generator to avoid
zero by the Chinese remainder theorem. At the remaining prime
divisors it is already a unit. This proves the assertion and
completes the induction. Passing to the limit gives $u,v$.

\emph{Closedness.}
Let $H_r$ be the closure of $J^r$ in $D$. On a finite set
containing $1$ its image is the image of $I^r$, since the
projection of $J$ there is exactly that of $I$.
For $x\in H_{r+1}$ we solve $x=uy+vz$ with $y,z\in H_r$
by the same enumeration. Suppose this has been done on $S$
with $y,z$ represented there by elements of $I^r$.
Extend these representatives provisionally to the next
branch $s$. The discrepancy belongs at $s$ to
\[
 \theta_s\left(I^{r+1}\cap
              \bigcap_{t\in S\setminus\{1\}} I_t\right)
                    =\delta_s^{r+1}L .
\]
Indeed on $S\cup\{s\}$ the discrepancy lifts to $I^{r+1}$
and vanishes on all previous branches. Each provisional value
can be changed independently by $\delta_s^r L$, by the same
product formula \eqref{wt:power}. Equation
\eqref{wt:primitivepair} therefore allows us to kill the
discrepancy. This proves $H_{r+1}=uH_r+vH_r$. Since $H_1=J$,
induction proves closedness and \eqref{wt:reduction}.

\emph{The jet rings.}
The images of $I^r$ at finite stages restrict surjectively.
Using a countable exhaustion as before gives
\[
     D/J^r=\varprojlim_{1\in S}P/(I^r+K_S).
\]
For fixed $r$ the ideals on the right are cofinal with the
ideals $I^r+MI$, $M$ running through the positive integers
ordered by divisibility. For $r=1$ this is immediate. Otherwise
choose $b\in\prod_{t\in S\setminus\{1\}} I_t$ whose value at
$1$ is a nonzero integer $M$, possible by
Lemma~\ref{wt:ideals}. Then $M^{r-1}I\subset K_S+I^r$ by
expanding $M=b+(M-b)$. Conversely for a given $M$, take
$r-1$ disjoint finite blocks of indices $p^{-i}$, $i>0$,
each containing at least $v_p(M)$ indices for each $p\mid M$.
The product of the ideals in each block is contained in
$I+MP$. With $S$ their union together with $1$ we get
$K_S\subset I(I+MP)^{r-1}\subset I^r+MI$.

Since $P/I$ has no integer torsion,
\[
 P/(I^r+MI)=
 B\times_{B/MB} P/(I^r+MP).
\]
It remains to identify $\varprojlim_b P/(I^r+p^bP)$ with
$A_p/(d_p^r)$. Here is a justification of this passage for
our non-Noetherian ring. Invert all the factors $k=d_p/f_N$
above for $p\mid N$. Each is a unit modulo $(p,I)$, hence
also modulo $(p^b,I^r)$, and in the localized ring $I$ is
generated by $d_p$. The reduction of $d_p$ modulo $p$ is
regular since $\F_p[\Q]$ is a domain and the inverted factors
are nonzero there. Thus $d_p$ remains regular modulo $p^b$
for every $b$ by induction. Complete modulo $p^b$ in the
$d_p$ direction. The quotient by $d_p^r$ is unchanged and
$d_p$ stays regular, by cancelling powers in successive
representatives. The completed rings for increasing $b$ map
surjectively to one another, since one can lift successive
$d_p$-adic digits. Hence their limit commutes with the quotient
by $d_p^r$ by the divisibility argument of
Theorem~\ref{wt:complete}. This limit before quotienting is
the mixed completion $A_p$. The Chinese remainder theorem
and passage to the limit in $M$ give \eqref{wt:jetformula}.

The maps used here are the branch and period evaluations,
so equivariance follows from \eqref{wt:actions} and the
description of the $G$-action there. Passing to the limit in
$r$ gives \eqref{wt:central}, since $A_p$ is $d_p$-adically
complete by the same two-variable limit.
\end{proof}

The module $J/J^2=\prod_p(d_p)/(d_p^2)$ is uncountable,
whereas $B$ is countable. Thus \eqref{wt:reduction} is
compatible with the failure of finite generation of $J$.
Also the new $G$-action cannot in general be restricted to $P$.
An automorphism preserving $P$ would induce a lift on
$P/I^2$. By the first neighbourhood obstruction of
\cite[Theorem~19.3]{AG} only the signs can do so. The two signs are
indeed given on $P$ by the powers $1,-1$.

\section{Vector bundles on the integral order}\label{wt:descent}

At every finite set of returns a bundle can be described on
the normalization with a comparison over the conductor. In
passing to all translates, one must show that the numbers of
generators stay bounded and that splittings can be chosen
consistently. We give a proof for the order above. Put
\[
 \widehat D=\prod_p D^\wedge_p,\qquad
 \widehat C=\prod_p\prod_{s\in\Gamma}\widehat B_p ,
\]
using \eqref{wt:actions} for the map $\widehat D\to\widehat C$.

\begin{proposition}\label{wt:square}
The diagram with sides $C$ and $\widehat D$ over $\widehat C$
is cartesian with initial vertex $D$. More precisely
\begin{equation}\label{wt:patch}
   0\longrightarrow D\longrightarrow C\oplus\widehat D
     \xrightarrow{\ \mathrm{difference}\ }\widehat C
     \longrightarrow0
\end{equation}
is an exact sequence of $D$-modules, equivariant for the
commuting actions of $\Gamma$ and $G$.
\end{proposition}
\begin{proof}
At a finite $S$ take an integer $M>0$ with $M C_S\subset D_S$.
The additive cokernel $C_S/D_S$ is killed by $M$. Its completion
over all primes is itself, with only the primes of $M$ contributing.
In detail, for each $p$ the induced topology on $D_S$ is its
$p$-adic topology by the conductor bound after localization.
Thus the completed inclusion has cokernel the $p$-primary
part of $C_S/D_S$, computed modulo a sufficiently high power of
$p$. Consequently, writing hats for products of completions,
\[
 C_S/D_S=\widehat C_S/\widehat D_S .
\]
This is the desired sequence at $S$. Passing to a countable
exhaustion preserves surjectivity on the right, since the kernels
$D_S$ restrict surjectively. Theorem~\ref{wt:complete} identifies
the limits. Equivariance follows from the evaluations.
\end{proof}

For a ring $R$ write $\operatorname{Vect}_r(R)$ for the
category of finite projective modules of constant rank $r$.
Fibre products of categories below include a specified
isomorphism over the common target. Inverse limits of
categories use transition isomorphisms satisfying the cocycle
condition.

\begin{theorem}\label{wt:bundle}
Base change gives equivalences
\begin{align}
 \operatorname{Vect}_r(D)
   &\simeq \varprojlim_S\operatorname{Vect}_r(D_S),\label{wt:limbundle}\\
 \operatorname{Vect}_r(D)
   &\simeq \operatorname{Vect}_r(C)
       \times_{\operatorname{Vect}_r(\widehat C)}
                   \operatorname{Vect}_r(\widehat D).\label{wt:bundleformula}
\end{align}
Every bundle on the left admits $r+1$ generators. In
\eqref{wt:bundleformula} the data can equivalently be given by
one rank $r$ projective $B$-module $M_s$ per branch, one rank
$r$ projective $A_p$-module $E_{p,c}$ per $p$ and $c\in\Gamma_p$,
and isomorphisms
\begin{equation}\label{wt:bundledata}
 E_{p,c}\otimes_{A_p,\,\vartheta_p\phi^j}\widehat B_p
           \simeq M_{cp^j}\otimes_B\widehat B_p
           \qquad(j\in\Z).
\end{equation}
\end{theorem}

\begin{proof}
\emph{Patching at one square.}
Recall the elementary patching argument for $R_1\times_Q R_2$
with $R_1\to Q$ surjective. A morphism between free modules
descends by taking the fibre product entry by entry. Passing to
direct summands gives full faithfulness for projectives. Given
projectives on the two sides with isomorphic restrictions,
choose complements to free modules of ranks $a,b$. Add to
the first complement a free module of rank $b$ and to the
second one a free module of rank $a$. The enlarged complements
are isomorphic over $Q$ by the original identification and
permutation of the summands. Thus the original datum is a
summand of free modules of equal rank glued by a matrix $g$.
Adding the inverse gluing, the block matrix
$\operatorname{diag}(g,g^{-1})$ lifts to an invertible matrix
on the first side. Indeed it is the product
\[
 \begin{pmatrix}1&g\\0&1\end{pmatrix}
 \begin{pmatrix}1&0\\-g^{-1}&1\end{pmatrix}
 \begin{pmatrix}1&g\\0&1\end{pmatrix}
 \begin{pmatrix}0&-1\\1&0\end{pmatrix} .
\]
The enlarged gluing is therefore free. Descending the
projector gives the desired projective. Rank can be checked
on the two sides since the kernels of the projections have
product zero and the projection to $R_2$ is onto, while away
from its kernel the square restricts to the first side.

\emph{A uniform bound and compatible generators.}
We take $r\ge1$, the case $r=0$ being immediate.
A rank $r$ projective over $B$ is generated by $r+1$ elements.
Indeed it descends by an idempotent matrix to a finite
cyclotomic ring of integers. Over this Dedekind domain it is
a sum of $r-1$ free lines and an ideal generated by at most
two elements, by the structure theorem for projectives over
a Dedekind domain.

For a nonzero principal ideal $\mathfrak f\subset B$ the ring
$B/\mathfrak f$ is a filtered colimit of finite products of
Artinian local rings, by putting its generator in a cyclotomic
stage and then enlarging the stage. Projectives of constant rank
over this quotient are free. To verify this using idempotents,
descend the matrix, the vanishing of the minors above the rank,
and a relation expressing $1$ in the ideal of minors of the
given rank. One then uses freeness on each local factor.
Furthermore any two generating $(r+1)$-tuples of such a free
module differ by an element of $\operatorname{SL}_{r+1}$
on the source. Split the two surjections. Their kernels are
free lines, on which the determinant can be adjusted. Any such
matrix lifts to $\operatorname{GL}_{r+1}(B)$ since it descends
to a finite stage where the special linear group is generated
by elementary matrices. This last assertion follows by elimination
using a unit entry in each unimodular column over a local ring,
and the displayed block identity for inverse diagonal pairs.
We conclude that an arbitrary prescribed generating tuple over
$B/\mathfrak f$ lifts to generators of the projective over $B$.
For the zero quotient there is no condition.

Let a compatible family of rank $r$ projectives on the $D_S$ be
given, and enumerate $\Gamma$. Begin on one branch with a split
surjection from the free module of rank $r+1$. Suppose one has
been chosen over $D_S$. In \eqref{wt:addbranch}, use the
preceding paragraph on the added branch to lift the generators
prescribed over $B/\mathfrak f$. A splitting on the new branch
can also be prescribed there. Indeed its difference from any
chosen splitting modulo $\mathfrak f$ is a map to the kernel
of the surjection, and lifts to such a map over $B$ by
projectivity of the source. The two maps and their splittings
now patch, by full faithfulness in the square. Induction gives
compatible idempotents of size $r+1$ over all the initial sets.
Their limit defines the required projective over $D$.
The $(r+1)$st exterior power of the limiting idempotent is
zero and the sum of its principal minors of order $r$ is $1$,
since both identities hold at each stage. Over every residue
field the first gives the upper bound on rank and the second
gives the lower bound. Full faithfulness
follows by applying the limit to matrices between the ambient
free modules with the given idempotents. This proves
\eqref{wt:limbundle}.

\emph{The normalization and the local charts.}
For finite $S$ let $L=M C_S$ as in Proposition~\ref{wt:square}.
The isomorphism of additive cokernels there is induced by
completion, so $M\widehat C_S\subset\widehat D_S$. Under
$\widehat C_S/M\widehat C_S=C_S/L$ by Chinese remaindering,
the image of $\widehat D_S$ identifies with $D_S/L$. Hence
\[
 D_S=C_S\times_{C_S/L}(D_S/L),\qquad
 \widehat D_S=\widehat C_S\times_{C_S/L}(D_S/L).
\]
Both $C_S\to C_S/L$ and $\widehat C_S\to C_S/L$ are surjective.
Patching at the second square describes a projective over
$\widehat D_S$ by a projective on $\widehat C_S$ and a
projective on $D_S/L$ identified over $C_S/L$. Prescribing
also its identification over $\widehat C_S$ with the base
change of a projective on $C_S$ leaves exactly the data for
the first square. This proves \eqref{wt:bundleformula} at $S$.
The equivalence is by base change and therefore
respects restriction. Global data in \eqref{wt:bundleformula}
produce a compatible family at finite $S$, hence a projective
over $D$ by \eqref{wt:limbundle}. The isomorphisms recovering the
original data on $C,\widehat D$ also pass to the limit. For
finite projectives over an inverse limit, compatible maps
between their reductions lift uniquely, by the same matrix
argument. Full faithfulness follows in the same way, or from
\eqref{wt:patch} on free modules and passage to summands.

Finally every rank $r$ projective over $\widehat B_p$ or $A_p$
is free. Reduce modulo $p$ or $(p,d_p)$ respectively. The
quotient is $B/pB$ and the reduction is free by the Artinian
argument above. Lift a basis and apply Nakayama to the cokernel
and to the split kernel, since the indicated ideals lie in
the Jacobson radical by completeness. A family of projectives
over a product of rings with a uniform generator bound can
be represented by one idempotent matrix over the product.
The rank condition passes to the product by the minors
criterion used above. This applies to the $B$-modules as
well by the uniform bound $r+1$. Matrices between the
summands are determined factor by factor. The formulas
\eqref{wt:actions} now give \eqref{wt:bundledata}.
\end{proof}

\begin{addedprop}[Classification by the determinant]\label{wt:detclassification}
Every rank $r\ge1$ projective $E$ on $D$ admits an isomorphism
\[
                    E\simeq D^{r-1}\oplus\det E .
\]
Consequently rank and determinant identify the additive group
$K_0(D)$ with $\Z\oplus\operatorname{Pic}(D)$.
\end{addedprop}
\begin{proof}
Enumerate the branches as in Theorem~\ref{wt:bundle}. On each
new branch the classification over a Dedekind domain, applied
at a finite cyclotomic stage, gives the required isomorphism.
Adjust it on the line so that its determinant is the canonical
identification. Suppose a determinant-preserving isomorphism
has already been fixed on the preceding union. Trivialize the
line over the common quotient $Q=B/\mathfrak f$ in
\eqref{wt:addbranch}, omitting this step if $Q=0$. The two
isomorphisms differ there by a matrix of determinant one.
For $r=1$ it is the identity. Otherwise it is a product of
elementary matrices by the Artinian stage argument in the proof
of Theorem~\ref{wt:bundle}. Each transvection lifts on the new
branch, also between a free summand and the line, since maps
from a projective module lift through a surjection. Correct
the new isomorphism by these lifts and patch. The resulting
compatible isomorphisms pass to $D$ by \eqref{wt:limbundle}.
Since $D$ is a domain by Theorem~\ref{amb:flat} below, ranks
are constant. The decomposition gives the assertion about the
Grothendieck group, with $(n,L)$ represented by $[L]+(n-1)[D]$.
\end{proof}

The splitting involves choices. Even when a line is free on
every branch and every completed chart, the comparison maps can
carry a nonzero class. Here is an example of order two. In
\eqref{wt:bundledata} take all lines free, with gluing units
equal to one except at $p=11$, $cp^j=11$. There take
$r=(-1,1,1,1)$ on the four factors of
$\Z_{11}\otimes_\Z\Z[\zeta_5]\simeq\Z_{11}^4$ inside $\widehat B_{11}$,
since $11\equiv1\bmod5$. The square is trivial.

If the line were free, compare a global basis with the two
branch bases at $1,11$ and the chart basis at $(p,c)=(11,1)$.
A chart unit has values $v_1,v_{11}$ satisfying
$v_{11}\equiv v_1^{11}\bmod11$ by \eqref{wt:actions}.
Eliminating them shows that the reduction of $r$ must be the
reduction of a $B$-unit (the ratio of the two branch units,
with the first raised to the eleventh power, or its inverse).
For such a unit $u$, $u/\bar u$ is a root of unity. Indeed
it is an algebraic integer all of whose conjugates have
modulus one, so the polynomials of its powers have bounded
degrees and coefficients. Complex conjugation exchanges the
four factors in pairs, so $r/\bar r$ reduces to $1$ at some
places and $-1$ at others. A root of unity reducing to $1$
at one place above $11$ has $11$-power order and reduces
to $1$ at all such places. This is a contradiction.

\subsection{Equivariant bundles with invertible returns}

\begin{corollary}\label{wt:eqbundle}
Rank $r$ projectives on $D$ with a semilinear action of the
discrete group $\Gamma$ are equivalent to the following data.
\begin{enumerate}
\item a rank $r$ projective $M$ over $B$,
\item for every $p$, a rank $r$ projective $E_p$ over $A_p$
with a bijective $\phi$-semilinear map $U_p$,
\item for every $p$, an isomorphism
$\alpha_p:E_p\otimes_{A_p,\vartheta_p}\widehat B_p
             \simeq M\otimes_B\widehat B_p$.
\end{enumerate}
Morphisms respect the displayed data. As $r$ varies these
equivalences are compatible with tensor products. They also
respect an additional commuting semilinear $G$-action.
\end{corollary}
\begin{proof}
Over $C$ the action on the branches is simply transitive.
Thus evaluation at $1$ determines the equivariant bundle.
Over $D^\wedge_p$ it is transitive on the factors with
stabilizer $p^\Z$ at $1$ acting by powers of $\phi$.
Evaluation there gives $(E_p,U_p)$. Finally on the completed
branches at $p$ the index set is again simply transitive.

Explicitly put $M_s=M$ and $E_{p,c}=E_p$ everywhere.
Over $C$ the operator at $s$ reads the coordinate $sb$ in
position $b$. Over $D^\wedge_p$ write $s=p^i u$,
$u\in\Gamma_p$. The same operator reads the coordinate $cu$
in position $c$ and applies $U_p^i$. In
\eqref{wt:bundledata} the isomorphism at $cp^j$ sends
$e\otimes b$ to $\alpha_p(U_p^j e\otimes b)$. Semilinearity
and \eqref{wt:actions} prove compatibility. Conversely one
obtains these identifications from any equivariant datum
by using the representatives $s$ and $c$ to identify the
respective modules with those at the central index.
Theorem~\ref{wt:bundle} descends the modules and all maps,
including the cocycle identities by full faithfulness.
The construction is natural under $G$ and tensor products.
\end{proof}

Here $G$-equivariance is an assertion about actions. If the
branch modules use the discrete topology and their $G$-actions
are continuous, the induced action on the projective over $D$
is continuous in its branch topology. Indeed the projective
embeds into the product of its branch modules with the
subspace topology, by applying an idempotent to $D^{r+1}$.
The commutation with $G$ requires the $\alpha_p$ to be
equivariant. This assertion imposes no continuity for a
uniform $p$-adic topology on an infinite product.

The invertibility of $U_p$ explains the scope of this
corollary. A comparison with a nonunit determinant on a leg
cannot itself act as a group element on the integral bundle.
To treat such a comparison one must retain the change of
lattice at the marked divisor.

\subsection{Which formal sections are integral?}

For $\Lambda\subset\Gamma$ let $D_\Lambda$ be the inverse
limit over its nonempty finite subsets, always with the
branch topology. We will use the union of central orbits
\[
           \Lambda_1=\bigcup_p p^\Z .
\]
Write $\rho_{p,c}:D\to A_p$ for the component of
\eqref{wt:piso} at $c$ and $\rho_p=\rho_{p,1}$.
For $a\in A_p$ the condition $\vartheta_p\phi^j(a)\in B$
means membership in the image of $B\hookrightarrow\widehat B_p$.
Define the subring
\[
 A_p^{\mathrm{int}}=
 \{a\in A_p:\vartheta_p\phi^j(a)\in B\text{ for every }j\in\Z\}.
\]

\begin{theorem}\label{wt:star}
The map $D\to\mathcal C$ of Theorem~\ref{wt:jets} has image
\[
 D_{\Lambda_1}= B\times_{\prod_p B}\prod_p A_p^{\mathrm{int}},
\]
where the map from $B$ is diagonal. Its kernel is
\[
 H=\bigcap_{k\ge1}J^k=\{x\in D:x_s=0\text{ for }s\in\Lambda_1\}.
\]
It contains a regular element, satisfies $H=uH+vH$ for the
pair in \eqref{wt:primitivepair}, and is not finitely generated.
None of $D\to\mathcal C$, $D\to D^\wedge_p$ and
$D\to\widehat D$ is flat.
\end{theorem}
\begin{proof}
On one orbit $p^\Z$ the branch ring is $A_p^{\mathrm{int}}$.
Indeed a tuple of values in $B$ extends over a finite part
of the orbit precisely when it extends after $p$-completion,
by the bound on the conductor. The completed evaluations are
jointly injective. No two noncentral members of different
central orbits have prime power ratio. Thus
Theorem~\ref{wt:sparse} gives the displayed formula for
$D_{\Lambda_1}$.

We need to show that restriction to $\Lambda_1$ is onto. For
this purpose call two distinct indices neighbours if their
ratio is an integral power of some prime. Every
$s\notin\Lambda_1$ has at most two neighbours in $\Lambda_1$.
Indeed one exponent of $s$ must be erased to obtain such a
neighbour, which is possible only if $s$ has exactly two
nonzero prime exponents. Enumerate the complement and add
one member $s$ at a time. Let $L$ be the finite set of
neighbours of $s$ among all the indices on which the values
have already been chosen. By Theorem~\ref{wt:sparse} it
suffices to satisfy the conditions at $L\cup\{s\}$, since
every list containing $s$ has all its other members in $L$.
For $L\ne\varnothing$, \eqref{wt:addbranch} shows that the
allowable values fill one coset modulo the nonzero principal ideal
\begin{equation}\label{wt:extend}
                \mathfrak f_s=\prod_{t\in L}\mathfrak a(s,t).
\end{equation}
For $L$ empty the product is $B$ and all values are allowed.
This proves surjectivity, and we may require all the newly
assigned values to be nonzero.

The kernel description follows by Theorem~\ref{wt:jets}.
Extend the zero tuple on $\Lambda_1$ with nonzero values
off $\Lambda_1$. Its annihilator is supported on $\Lambda_1$,
and any function with this support is zero. Indeed at
$s=p^i$, $i\ne0$, choose $q\ne p$ and use the vanishing at
$s/q,\ldots,s/q^k$ to deduce divisibility of the value at
$s$ by $q^k$ for every $k$. The remaining singleton cannot
support a nonzero function either.

For $x\in H$ solve $x=uy+vz$ beginning with $y=z=0$ on
$\Lambda_1$. At each new $s$, after arbitrary provisional
extensions of $y,z$, the discrepancy belongs to
$\mathfrak f_s$ by \eqref{wt:extend}. Since
$u_sB+v_sB=B$ off $\Lambda_1$, changing the provisional
extensions by members of $\mathfrak f_s$ suffices. This gives
$H=uH+vH$. If $H$ were finitely generated, writing its
generators as combinations of themselves with coefficients
in $J$ and taking the determinant would give an annihilator
of $H$ congruent to $1$ modulo $J$. The existence of a
regular element in $H$ rules this out.

Finally multiplication by this regular element becomes zero
on $\mathcal C$ and kills the nonzero central factor of
each $D^\wedge_p$, hence also a nonzero summand of $\widehat D$.
This proves all the failures of flatness.
\end{proof}

The image in $\mathcal C$ is proper. At a single $p$ take
the entry $z d_p$ with $z\in\Z_p$ such that $pz\notin B$
inside $\widehat B_p$, possible by countability of $B$.
Set the other entries and the common value to zero. The
evaluation at $p$ gives $pz$, which excludes membership
in the image by Theorem~\ref{wt:star}.

There is a corresponding lifting statement for matrices.
An $r$ by $r$ matrix over $D_{\Lambda_1}$ lifts to one over
$D$ with nonzero determinant at every newly added branch.
Indeed at each step of the preceding proof one may add
$z\,\mathrm{Id}_r$, $z\in\mathfrak f_s$, to the provisional
matrix at $s$. Its determinant is a monic polynomial in $z$
over a domain. A matrix of determinant one on $\Lambda_1$ can
instead be lifted with determinant one everywhere. For $r=1$
this is immediate. For an empty neighbour set take the
identity matrix at $s$. Otherwise the condition on the
new matrix modulo $\mathfrak f_s$ has
determinant one by the ring map in \eqref{wt:addbranch}.
Use the special linear lifting argument in the proof of
Theorem~\ref{wt:bundle}.

\subsection{Effective modifications and independent orders}

We can make the distinction between an action and a modification
explicit. The central
divisors at all the primes have a common branch. Consequently
a change of rank on that branch is subject to a simultaneous
condition. Its order of vanishing has more freedom.

\begin{theorem}\label{wt:orders}
Let $f$ be a map between two projectives of the same constant
rank over $D$.
\begin{enumerate}
\item The vanishing of the $i$th exterior power of $f$ after
base change by $\vartheta_p\rho_p$ is independent of $p$.
The same assertion holds on any fixed translated branch with
the corresponding completed evaluations.
\item For every family of positive integers $(n_p)_p$, without
a boundedness assumption, there is a regular element $x\in D$
with
\[
  \theta_1(x)=0,\qquad \theta_s(x)\ne0\quad(s\ne1),\qquad
  \rho_p(x)=d_p^{n_p}\quad\text{for all }p .
\]
Each $\rho_{p,c}(x)$ is regular as well.
\end{enumerate}
\end{theorem}
\begin{proof}
The first assertion follows by taking the exterior power
over $B$ on the branch. A map between projectives there
vanishes if and only if its scalar extension to $\widehat B_p$
vanishes, by embedding in matrices and using the injection
$B\hookrightarrow\widehat B_p$.

For the second assertion take $d_p^{n_p}$ on each central
chart. Each of these elements belongs to $A_p^{\mathrm{int}}$,
since $d_p$ comes from $P$. The common value at $1$ is zero.
Their other values on $\Lambda_1$ are nonzero, by the
formulas for $\theta_{p^j}(d_p)$ in the proof of
Theorem~\ref{wt:jets}. Use Theorem~\ref{wt:star} to extend
to $x$ with all new values nonzero.
The annihilator of $x$ is supported at the single branch $1$,
hence zero by the conductor argument preceding
Theorem~\ref{wt:global}. On each central factor regularity
follows from that of $d_p$. On the other factors use joint
injectivity of the evaluations in Theorem~\ref{wt:complete}.
Each evaluation of $x$ there is a nonzero cyclotomic integer,
regular in $\widehat B_p$ because it divides a nonzero rational
integer and $\widehat B_p$ is torsion-free.
\end{proof}

Multiplication by $x$ thus gives an effective Cartier divisor
whose restriction to every central chart is exactly
$n_p V(d_p)$. The theorem makes no assertion excluding other
zeros on the noncentral charts. In particular a nonzero value
in $B$ need not be a unit. The first assertion rules out a
comparison which drops rank on the central divisor at one
prime and is invertible on a central divisor at another.
The freedom of the positive orders in the second assertion is
consistent with this restriction.

For a concrete meromorphic action, invert the translates
$\psi_s(x)$ for $s\in\Gamma$. The multipliers
\[
 a_s=\frac{\psi_s(x)}{x},\qquad
 a_s\psi_s(a_t)=a_{st}
\]
give a semilinear action on the resulting free line. On the
central $p$-chart the comparison at $p$ has multiplier
\[
       \left(\frac{\phi(d_p)}{d_p}\right)^{n_p} .
\]
All fractions are defined in the total quotient rings by
regularity on the charts. This cocycle becomes trivial by
change of frame after localization. Its content is the position
of the integral lattice and its translates. The construction
does not impose a Galois descent datum on the chosen equation.

\subsection{Faithfulness at a single branch}

The next result concerns finite projectives over the full
integral order, with actions semilinear for the cyclotomic
action of $G$ on $D$ in Theorem~\ref{wt:global}. No continuity
hypothesis on the actions on the modules is needed.

\begin{theorem}[Equivariant evaluation]\label{wt:faith}
For every $s\in\Gamma$, base change along $\theta_s:D\to B$
is faithful on the category of $G$-equivariant finite
projectives. For an equivariant morphism $f$, the rank of
$\theta_s^*f$ over $\operatorname{Frac}(B)$ is independent
of $s$.
\end{theorem}
\begin{proof}
Fix $p$. Let $H_m\subset G$ consist of
the automorphisms trivial away from $p$ and congruent to
$1$ modulo $p^m$ at $p$, for $m\ge1$. Write $\chi_p$ for
the $p$-component of the cyclotomic character. Under the
basis $d_p$ of the conormal line $(d_p)/(d_p^2)$ the
semilinear action of $H_1$ has multiplier $\chi_p$. Indeed
take positive integers $a$ tending $p$-adically to
$\chi_p(\sigma)$ with $a\equiv1\bmod p$. The elements
$\Phi_p(T^{a/p})$ tend to $\sigma(d_p)$ for the mixed
topology, since on every finite set of branches $p^j$
their evaluations eventually agree. For $[a]_X=1+\cdots+X^{a-1}$
we have
\[
  [a]_{T^{1/p}}\,\Phi_p(T^{a/p})=[a]_T\,d_p .
\]
The two brackets have values $1$ and $a$ respectively at
$\vartheta_p$. Hence the formula on the conormal line follows
by passage to the limit. The quotient $A_p/(d_p^2)$ is
separated for the induced topology by the calculation in
Theorem~\ref{wt:jets}.

We record the elementary vanishing
\begin{equation}\label{wt:weight}
 \bigl(\widehat B_p\,\overline{d_p^n}\bigr)^{H_m}=0
      \qquad(m\ge1,\ n>0)
\end{equation}
in $(d_p^n)/(d_p^{n+1})$. For $l\ge m$ average over $H_l$
on each finite cyclotomic stage, using the normalized sum
over its finite image. This gives a compatible operator $R_l$
on $B$. It is integral, since on a product of a prime-to-$p$
root and a $p$-power root it is the identity if the latter
has order dividing $p^l$, and zero otherwise by a geometric
sum. Thus $R_l$ extends continuously to $\widehat B_p$,
commutes with $H_m$, takes values fixed by $H_l$, and
converges pointwise to the identity by density and preservation
of every $p^k\widehat B_p$. If a coefficient $z$ transforms
by $\chi_p^{-n}$ on $H_m$, then $R_l z$ transforms in the
same way and is fixed by $H_l$. Using the element with
$p$-component $1+p^l$ shows $R_l z=0$ by torsion-freeness.
Taking the limit proves \eqref{wt:weight}.

Let $f:M\to N$ be an equivariant map, and suppose first that
$\theta_1^*f=0$. Pairing with the dual of $N$ gives an
equivariant map
\[
  h:E=M\otimes_D N^\vee\longrightarrow D,\qquad
  h(x\otimes y)=y(f(x)).
\]
For each prime $p$, $\rho_p h(E)$ lies in $(d_p)$ by
$\vartheta_p\rho_p=\theta_1$ after extension to $\widehat B_p$.
If this image is nonzero, separatedness for the $d_p$-adic
topology gives $n\ge1$ such that it is contained in $(d_p^n)$
and not in $(d_p^{n+1})$. Since $\rho_p(J)\subset(d_p)$,
reduction induces a nonzero equivariant map
\[
      E\otimes_{D,\theta_1} B\longrightarrow
                   (d_p^n)/(d_p^{n+1}).
\]
The source is countable. Each element of the image therefore
has a countable $H_1$-orbit. Its stabilizer is closed by
continuity of the action on the target, which follows from
the character formula and the continuous action on
$\widehat B_p$. A closed subgroup of countable index in the
compact group $H_1$ is open by the Baire category theorem.
It contains some $H_m$, so \eqref{wt:weight} forces the
element to vanish. This contradiction proves $\rho_p h=0$
for every prime $p$.

By \eqref{wt:actions} and $B\hookrightarrow\widehat B_p$,
we obtain $\theta_{p^j}h=0$ for every $j\in\Z$ and every $p$.
The same reasoning applies starting at any branch $s$ with
$\theta_s h=0$. Indeed base change along $\psi_s$ commutes
with the $G$-action and $\theta_b\psi_s=\theta_{bs}$. It
follows that $\theta_{sp^j}h=0$ for all $p,j$. Each positive
rational can be reached from any other in finitely many
such steps. Hence vanishing at a single branch implies
vanishing at every branch. The inclusion $D\subset\prod_s B$
then gives $h=0$, so $f=0$ by projectivity of $N$.

Apply faithfulness to $\bigwedge^i f$ for each $i$. A morphism
between projectives over $B$ vanishes if and only if it vanishes
over $\operatorname{Frac}(B)$, since the target is torsion-free.
This proves the assertion on ranks.
\end{proof}

The assertion compares generic ranks on the branches. It
does not identify the ranks at arbitrary closed residue points.

\subsection{Cartier divisors and the obstruction to Galois descent}

Allowing the source line to vary removes the possible extra
zeros on the other charts. It also brings out an obstruction
to equivariance which cannot be detected by the orders of
vanishing.

\begin{theorem}\label{wt:cartier}
Let $n_p\ge1$ be arbitrary integers.
\begin{enumerate}
\item There is an invertible ideal $\mathcal L\subset D$ whose
map to $D$ becomes on the $(p,c)$ chart the inclusion
\[
  \begin{cases}
     d_p^{n_p}A_p\subset A_p & c=1,\\
     A_p\subset A_p & c\ne1 .
  \end{cases}
\]
The locus of the divisor at the level of branch maps is
specified in the proof.
\item No $G$-equivariant map of two rank $r$ projectives
over $D$ has determinant generating $d_p^n A_p$ on the
central chart at even one prime $p$ with $n>0$. Here the
actions on the projectives are semilinear for the natural
$G$-action on $D$. In particular
the ideal in the first assertion cannot be $G$-stable.
\end{enumerate}
\end{theorem}
\begin{proof}
Use Theorem~\ref{wt:bundle} with the inclusions on the charts
as prescribed. On $s=p^j$, $j\ne0$, take the inclusion
\[
                \theta_s(d_p)^{n_p}B\lhook\joinrel\longrightarrow B .
\]
On each $s\notin\Lambda_1$ take the identity, and on $s=1$
use the zero map $B\to B$. For $s\ne1$ the maps match over
the completed branches by identifying their images. Indeed
$\theta_s(d_p)$ above is a unit at all primes different from
$p$, and at $p$ the ideal of its power is the image of the
required base change. These nonzero cyclotomic integers
remain regular after completion. At $s=1$ the comparison
sends the basis $d_p^{n_p}$ of the source on the chart to
the basis $1$ on the completed branch. Both maps to the
target are then zero.

This descends a map from a line to $D$. It is injective,
since $D\to\widehat D$ is injective by the evaluations and
$B\hookrightarrow\widehat B_p$, and the map of lines is
injective over $\widehat D$. This argument for injectivity
does not require flatness of completion.

For the second assertion, the determinant of such a map would
be zero after base change to the completed branch by
$\vartheta_p\rho_p$, since $n>0$. It would therefore be zero
on the branch over $B$ by $B\hookrightarrow\widehat B_p$ and
projectivity. Theorem~\ref{wt:faith} applied to this equivariant
map of lines would force it to be zero over $D$, contradicting
the prescribed nonzero ideal on $A_p$. In particular a
$G$-stable ideal in the first assertion would give an
impossible equivariant inclusion.
\end{proof}

These assertions transport to any branch by the power action.
The obstruction uses the countable integral branch together
with the completed cyclotomic character. Section~\ref{lf:sec}
retains a separate local twist on the completed chart. The
comparison there need not be a map of equivariant projectives
over $D$.

\section{The ambient scheme and the derived intersections}\label{amb:sec}

There are three geometric objects in the construction. They are
$\Sp P$, the ind-scheme of the finite unions $\Sp D_S$, and
$\Sp D$. The last is the affine scheme of functions on the
ind-scheme. It is important to distinguish a marked copy of
$\Sp B$ in it from the full inverse image of the corresponding
copy in $\Sp P$.

\subsection{Faithful flatness}

\begin{theorem}\label{amb:flat}
The ring $D$ is a domain and the injection $P\to D$ is
faithfully flat. For each $s$ put $J_s=\ker(\theta_s:D\to B)$.
Then
\[
           \sqrt{I_sD}\ \subsetneq\ J_s .
\]
Thus even on underlying closed sets the inverse image of $Y(s)$
is larger than the marked branch.
\end{theorem}
\begin{proof}
If $x_s\ne0$, for each prime $p$ only finitely many of the
values $x_{s/p^i}$ with $i>0$ can vanish, since $k$ such
zeros give $x_s\in p^k B$ by \eqref{wt:addbranch}, and
$\bigcap_k p^kB=0$. Given $x_s\ne0$ and $y_t\ne0$,
we are done if $s=t$. Otherwise take a prime with
$v_p(s/t)\ne0$. Decrease both $p$-valuations to the same
sufficiently negative value, keeping both coordinates nonzero.
Repeat on the current two indices for the finitely many other
primes in the ratio. This leaves the valuations already made
equal unchanged and gives one index at which $xy$ is nonzero.

We prove flatness over $P_N=\Z[T^{1/N},T^{-1/N}]$. On the
rational fibre it follows from the domain assertion, since
$P_N\otimes\Q$ is a principal ideal domain.
We next show that $D/p$ is torsion-free over $P_N/p$.
Use Theorem~\ref{wt:complete}, reduced modulo $p$.
Here $D^\wedge_p/p=D/p$ by torsion-freeness. On the factor
$c$ the image of $T^{1/N}$ is $T^{c/N}$ in $A_p/p$.
Every nonzero Laurent polynomial over $\F_p$ divides a power
of $X^m-1$ up to a unit, since the nonzero roots in an
algebraic closure have finite order. It suffices to check
regularity of $T^{cm/N}-1$. This element divides
$T^k-1$ for any positive integer $k$ with $kN/(cm)\in\Z$.
Writing $k=p^a u$ with $p\nmid u$, we have
\[
 T^k-1=(T-1)^{p^a}(1+T+\cdots+T^{u-1})^{p^a}
                       \quad \text{in } A_p/p .
\]
The second factor is a unit by completeness, since $T=1$ modulo
$d_p$. The first is regular since $T-1=(T^{1/p}-1)^p$ and
$d_p=(T^{1/p}-1)^{p-1}$ modulo $p$, with $d_p$ regular there
as in the proof of Theorem~\ref{wt:jets}. This proves the
claim, and hence flatness on each closed fibre.

For the passage to integral flatness let $H$ be a finitely
generated $P_N$-module. Since $P_N$ is Noetherian, the
integer torsion of $H$ is finitely generated and killed by
an integer. It has a finite filtration by modules killed by
primes. For a module killed by $p$,
all positive $\operatorname{Tor}^{P_N}$ with $D$ vanish by
base change to $P_N/p$, since $D$ is $p$-torsion-free and
$D/p$ is flat there. For the torsion-free quotient of $H$ the
same positive Tor groups are torsion by rational flatness.
Multiplication by every $p$ on them is an isomorphism by
the exact sequence of reduction modulo $p$. They too vanish.
This proves flatness over $P_N$. Every finite relation over
$P$ is defined at one such stage, proving flatness over $P$.

As $P_N$ is of finite type over the Jacobson ring $\Z$,
its maximal ideals have finite residue fields. They are
kernels of evaluation of $T^{1/N}$ at nonzero elements of
finite fields. All such evaluations factor
through $D$ by taking a suitable root of unity for
$e(s/N)$ and reducing $\theta_s$. In detail one can fix a
place of $B$ over $p$ and use the roots of order prime to $p$,
whose reductions give all of $\overline{\F}_p^\times$.
Any finitely generated proper ideal of $P$ is generated at
a finite stage by elements generating a proper ideal there.
It therefore extends to a proper ideal of $D$. This proves
faithfulness, since any expression for $1$ in an extended
ideal would use only finitely many of the original elements.

For strictness take $s=1$ by rescaling. Every element of $ID$
vanishes at all indices $1+jN$ for $j\ge0$ and some $N$, since
the finitely many multipliers in $I$ in one expression belong
to a single $P_N$. The same vanishing holds for an element in
the radical since $B$ is reduced. An element as in
Theorem~\ref{wt:orders} lies in $J$ and has no such vanishing.
\end{proof}

\subsection{The nilradical along a branch}

The inverse image has additional infinitesimal structure.
By rescaling it suffices to treat the central branch.

\begin{theorem}[The inverse image of the central branch]\label{amb:nil}
Set
\[
 f_N=\Phi_N(T^{1/N}),\qquad
 Z_N=\{m\in\Z_{>0}:(m,N)=1\},\qquad
 R_N=\bigcap_{m\in Z_N}J_m .
\]
Then, with closure in the branch topology,
\[
 \overline{f_ND}=R_N=\sqrt{f_ND},\qquad
 R_N^2\subset f_ND,\qquad
 \sqrt{ID}=\bigcup_{N\ge1}R_N .
\]
In particular the nilradical of $D/ID$ has square zero.
More precisely put $\widehat B=\prod_p\widehat B_p$ and
$E=\widehat B/B$. As $D$-modules, with the $m$th component
acted on through $\theta_m$, one has
\[
 R_N/f_ND\simeq\prod_{m\in Z_N}E,\qquad
 \sqrt{ID}/ID\simeq\varinjlim_{N\mid N'}\prod_{m\in Z_N}E ,
\]
where the transition maps in the latter presentation are
restrictions to $Z_{N'}$. In particular the nilradical has a
direct summand $E$ at $m=1$ and remains uncountable after
rationalization.
\end{theorem}

\begin{proof}
The zeros of $f_N$ among the branches are exactly $Z_N$,
since the order of $e(s/N)$ is $N$ precisely for these $s$.
For $s\notin Z_N$ we first show
\begin{equation}\label{amb:limitideal}
 \theta_s(f_N)B=
 \bigcap_{\substack{M\subset Z_N\\M\ {\rm finite}}}
                         \prod_{m\in M}\mathfrak a(s,m).
\end{equation}
One inclusion follows from \eqref{wt:power}. For the other,
fix a place of the cyclotomic field over $p$, with $v(p)=1$.
Write $s=cp^i$, $v_p(c)=0$, and $N=p^a N'$, $p\nmid N'$.
There is no contribution on the right unless $c$ is integral
and $(c,N')=1$. When either condition fails, $\theta_s(f_N)$
is a unit at the given place. Indeed for $c=u/b$ in lowest
terms the order of the reduction of $e(s/N)$ is
$bN'/\gcd(u,N')$. This equals $N'$ exactly under the
two stated conditions. The reduction of
$\Phi_N$ has as roots the primitive $N'$th roots.

Assume now that $c$ is integral and $(c,N')=1$.
For $a>0$ the only member of $Z_N$ on this orbit is $c$.
In the factorization
\[
        \Phi_{p^a}(X^{N'})=\prod_{d\mid N'}\Phi_{p^a d}(X)
\]
all factors except $\Phi_N$ are units at $X=e(s/N)$
at the chosen place. Thus the valuation on the left is
that of $\Phi_p(e(cp^{i-1}))$. This is $1$ for $i>0$
and $p^i$ for $i<0$, exactly the valuation of
$\mathfrak a(s,c)$. The case $i=0$ is excluded.
For $a=0$ the members on the orbit are $cp^j$ for $j\ge0$,
and $i<0$. Using $X^{N'}-1$ in the same manner gives
\[
  v(\theta_s(f_N))=v(e(cp^i)-1)
           =\frac{p^i}{1-p^{-1}}=\sum_{j\ge0}p^{i-j}.
\]
This is the supremum of the valuations of the finite
products in \eqref{amb:limitideal} by Lemma~\ref{wt:ideals}.
The place was arbitrary. An element in the intersection
divided by $\theta_s(f_N)$ is integral at every finite
place, hence belongs to $B$ by working in a number field
containing the two elements.

Let $x\in R_N$. On a finite list outside $Z_N$ solve
$x=f_Ng$ successively with $g\in P$ on the current list.
If $S$ denotes the preceding members, then $x-f_Ng$
vanishes on $S$ and on all of $Z_N$. Its value at the
next member $s$ therefore belongs to
\[
       \theta_s(f_N)\prod_{t\in S}\mathfrak a(s,t)
\]
by \eqref{wt:addbranch} and \eqref{amb:limitideal},
since the fixed finite product is nonzero and principal.
This permits the required correction to $g$ by an element
of $K_S$, using $K_\varnothing=P$. On $Z_N$ there is no
condition on $g$. This proves the closure assertion,
since the branch evaluations have discrete targets.

For $x,y\in R_N$ put $z_s=x_sy_s/\theta_s(f_N)$ outside
$Z_N$ and $z_s=0$ on $Z_N$. On any finite list this tuple
is $gy$ for a solution just obtained for $x$, so $z\in D$.
Hence $xy=f_Nz$. Each $R_N$ is radical, proving
$\sqrt{f_ND}=R_N$. Now $ID$ is the directed union of
the $f_ND$ by the cyclotomic stages. This proves the
formula for its radical and the square-zero assertion.

For a subset $\Omega\subset\Gamma$ let $D_\Omega$ denote the
ring of tuples satisfying the conditions of Theorem~\ref{wt:sparse}
on every finite subset of $\Omega$. With $\Omega_N=\Gamma\setminus Z_N$,
division outside $Z_N$ gives
\[
 R_N\simeq D_{\Omega_N},\qquad
 R_N/f_ND\simeq\operatorname{coker}(D\to D_{\Omega_N}).
\]
Indeed the induction on finite lists proves that the divided tuple
lies in this ring. Conversely, multiply by $f_N$ on $\Omega_N$
and put zero at the remaining indices. On any finite list this
agrees with $f_N$ times a lift of the available values to $P$.

Apply the proof of \eqref{wt:patch} on $\Omega_N$, using
the inverse limits of the completed finite orders. The finite
restrictions remain surjective. At a fixed prime $p$, every orbit
$cp^\Z$ retains a tail of all sufficiently negative exponents.
The cofinality proof of Theorem~\ref{wt:complete} therefore gives
the same factor $A_p$. Indeed any number of negative indices
gives the requisite powers of $(p,I)$ after rescaling, and any
finite list is contained in a finite interval on that orbit.
Thus the restriction on the completed orders is an isomorphism,
factor by factor in the mixed topology. Project the exact row
\eqref{wt:patch} to the resulting row on $\Omega_N$. On the right
the kernel is $\widehat B^{Z_N}$. In the middle it is $B^{Z_N}$.
The snake lemma gives the cokernel above as
$\prod_{m\in Z_N}E$.

Multiplication by any nonzero $d\in B$ is bijective on $E$.
Indeed $d$ divides a positive integer $l$, so is regular also
on $\widehat B$, and $B/lB\simeq\widehat B/l\widehat B$ by
Chinese remaindering. Reducing this equality modulo $d$ and
applying the snake lemma proves the assertion. Thus $E$ is a
vector space over $\Q(\mu_\infty)$, uncountable since $B$ is
countable and $\widehat B$ contains a copy of $\Z_p$.

For $N\mid N'$ the inclusion $R_N\subset R_{N'}$ acts in
the divided coordinates by multiplication by $f_N/f_{N'}\in P$
and restriction to the surviving indices in the cokernel.
Indeed the multiplier vanishes at points of $Z_N\setminus Z_{N'}$.
On $\Omega_{N'}$ the new divided tuple is the old tuple multiplied
by this ratio on $\Omega_N$, extended by zero at the added indices.
This operation preserves the finite order conditions, as one sees
by lifting a finite list on $\Omega_N$ to $P$ before multiplying.
It gives the corresponding map of exact rows. On a surviving index $m$ its value is
$\theta_m(f_N/f_{N'})$. Normalize the coordinate at level $N$
by dividing by $\theta_m((T-1)/f_N)$, nonzero by simplicity
of the roots of $X^N-1$. The normalized transitions are now
ordinary restrictions. Passing to the filtered colimit proves
the formula, and extension by zero splits the projection at $1$.
\end{proof}

\subsection{Intersections of distinct marked branches}

Let $B_s$ denote $B$ with structure map $\theta_s$ on either
ring. We now compare the actual derived intersections, without
replacing the marked branches by their larger inverse images.

\begin{theorem}\label{amb:multi}
Let $s_0,\ldots,s_k$ be distinct with $k\ge1$. The natural map
\[
 B_{s_0}\otimes_P^{\mathbf L}\cdots\otimes_P^{\mathbf L}B_{s_k}
 \longrightarrow
 B_{s_0}\otimes_D^{\mathbf L}\cdots\otimes_D^{\mathbf L}B_{s_k}
\]
is an equivalence. Both sides vanish unless all the indices
are on one $cp^\Z$. In that case put the largest index $s$
first, and use its copy of $B$ for scalars. Both complexes
are represented by the Koszul complex over $B$ on $k$ copies
of $p$. In degree $-j$ their cohomology is
\[
 \bigwedge\nolimits^j_{B/p}
     \ker\big((B/p)^k\xrightarrow{\ \sum\ }B/p\big).
\]
In degree zero the map from the member $s/p^a$ is reduction
modulo $p$ followed by $\mathrm{Fr}^a$.
\end{theorem}
\begin{proof}
If neither ratio of a pair is a positive integral power of
a prime, its two ideals are comaximal by Lemma~\ref{wt:ideals},
so its derived tensor vanishes. Pairwise prime-power ratios force a single
prime by comparing the ratios to the largest member.

For a smaller index $t$ set
$h_t=\psi_{1/t}(d_p)$. Then $h_t\in I_t$ and
$\theta_s(h_t)=p$. First compute over $P$. The ideal $I_t$
is a filtered union of principal free ideals at the cyclotomic
stages, extended to $P$. It is flat, and the natural map
$I_t\otimes_P B_s\to B$ is injective with image $pB$.
Indeed each cofinal generator has nonzero value at $s$,
so this follows by passage to the limit and
Lemma~\ref{wt:ideals}. Consequently the two-term complex
$[P\xrightarrow{h_t}P]$ mapping by augmentation to $B_t$
becomes quasi-isomorphic to $B_s\otimes_P^{\mathbf L}B_t$
after derived tensor with $B_s$.

Over $D$ compare the analogous complex with $B_t$ after
derived tensor with $B_s$. It suffices to check the comparison
after derived reduction over $\Z$ modulo $p$. Indeed $p$ acts by zero on the cohomology of both
sides, for the right side because $h_t$ acts as zero through
$B_t$ and as $p$ through $B_s$. The cone has cohomology killed
by $p^2$, hence vanishes if reduction is acyclic.
The rings $D$ and $B$ are $\Z$-flat, so this base change
gives ordinary rings $D/p$ and $B/p$ in the derived tensor
product. Both branches factor through the same factor $A_p/p$ of
$D/p$, which is a direct summand as a module. Write
$t=cp^i$ with $c\in\Gamma_p$. In this factor the image of
$h_t$ is $\phi^{-i}(d_p)$, regular by Theorem~\ref{wt:jets}.
The quotient $A_p/(d_p)=\widehat B_p$ is $p$-torsion-free,
so the kernel after reduction is generated by $d_p\bmod p$.
Applying $\phi^{-i}$ shows that the image of $h_t$ generates
the kernel of $\vartheta_p\phi^i$ modulo $p$. The Koszul
resolution in this factor proves the desired comparison.

Tensor the resulting comparisons over $B_s$ for all smaller
$t$. They are compatible with the map of the two ambient
rings because they use the same $h_t$. This gives the asserted
Koszul complex. Splitting the sum map $B^k\to B$ reduces its
differential to one regular element and $k-1$ zeros. The maps
on degree zero follow from the Frobenius congruence, on $D$
by the two-index formula \eqref{wt:sparseformula}.
\end{proof}

In particular the double intersection is underived. A triple
of distinct indices on one $cp^\Z$ already has a nonzero
class in degree $-1$. This class and the
index in \eqref{wt:index} measure different phenomena. For the
index one imposes extension to a finite union. For the class
one tensors in a fixed ambient ring.

\begin{addedprop}[A repeated branch]\label{amb:self}
Let $B$ be the central branch and $K=\Q(\mu_\infty)$.
For every $i\ge2$,
\[
 \operatorname{Tor}_i^P(B,B)=0,\qquad
 \dim_K\operatorname{Tor}_i^D(B,B)=2^{\aleph_0}.
\]
\end{addedprop}
\begin{proof}
Over $P$ the ideal $I$ is a filtered union of free principal
ideals and hence flat, as in \cite[Theorem~19.2]{AG}. Over $D$
reduce the derived tensor product modulo any prime $p$.
By integral flatness this gives the tensor product of the
reductions in the derived category over $D/p$. As in
Theorem~\ref{amb:multi} the relevant factor is $A_p/p$ and
the branch is cut out by the regular element $\bar d_p$.
Thus the reduced complex has homology only in degrees zero and
one. The coefficient sequence makes multiplication by $p$
bijective on all the higher groups. Since $B\otimes_\Z\Q=K$,
the $B$-action on these groups extends to $K$.

Set $A=D\otimes_\Z K$, $S=B\otimes_\Z K$. The multiplication
map $S\to K$ is flat since $S$ is a filtered union of finite
products of fields, so every finitely generated ideal is
generated by an idempotent. Flat base change to $K$ over $\Z$,
then tensoring both outer $S$-modules with $K$ over $S$, gives
\[
 \operatorname{Tor}_i^A(K,K)
      \simeq\operatorname{Tor}_i^D(B,B)\otimes_B K .
\]
Indeed the two actions of the quotient $S$ on
$\operatorname{Tor}_i^A(S,S)$ agree, so applying the projection
twice has the same effect as applying it once.

For $L=\ker(A\to K)$, the case $i=1$ gives
$L/L^2=(J/J^2)\otimes_B K$. By Theorem~\ref{wt:jets} this
has dimension $2^{\aleph_0}$. The product of completed conormal
lines is torsion-free over $B$ and has that cardinality, while
$K$ is countable. In the reduced bar complex of the augmented
$K$-algebra $A$, projection from $L^{\otimes_K i}$ to
$(L/L^2)^{\otimes_K i}$ kills boundaries. Alternating sums
of tensors of lifts of distinct basis vectors are cycles by
commutativity. Their projections, one for each $i$-element
subset, are linearly independent. This gives the lower bound.
The upper bound follows from $D\subset B^\Gamma$ and the
same bar complex.
\end{proof}

\subsection{Recovering the union by descent}

There is also a derived description using just the branches
and the union as ambient ring. It explains why one should not
truncate descent at pairs. For $S$ finite, set
$C_S=\prod_{s\in S} B_s$ as above. For any complex $H$ over
$D_S$, one has
\begin{equation}\label{amb:amitsur}
 H\simeq\operatorname{Tot}_{[j]\in\Delta}\left(
   H\otimes_{D_S}^{\mathbf L}
       C_S^{\otimes_{D_S}^{\mathbf L}(j+1)}\right).
\end{equation}
Indeed when $H$ is a $C_S$-module the augmentation has a
contracting extra codegeneracy from the module action.
In particular this works for each $B_s$-module. Filter $D_S$
by successively requiring vanishing on the first $i$ branches
in an enumeration. Its graded modules are ideals in the
successive $B_s$, on which the action factors through $B_s$.
After tensoring this finite filtration with $H$ in the derived
sense, each graded object still has the corresponding $B_s$
action. Exactness of totalization proves \eqref{amb:amitsur}.
Taking $H=D_S$ and then taking the homotopy limit over $S$
recovers $D$, by the cofinal countable exhaustion with
surjective restriction maps.
The tensor products here are over $D_S$. Replacing them by
the ambient intersections of Theorem~\ref{amb:multi} would
change the descent diagram.

\section{Suspension, periods and geometric fixed schemes}\label{fl:sec}

\subsection{The time variable}

Write $X=\Sp D$ and denote by $Y$ the branch at $1$.
Let $a_s$ be the automorphism of $X$ with pullback $\psi_s$.
It sends the branch at $b$ to that at $bs$. We define the
suspension by the action groupoid
\begin{equation}\label{fl:groupoid}
  \mathfrak X=[(X\times\R)/\Gamma],\qquad
  s(x,t)=(a_s x,t-\log s).
\end{equation}
In degree $n$ use a copy of $X\times\R$ for each element of
$\Gamma^n$, with the usual nerve maps. On $X\times\R$ use the
inverse image of the sheaf on $X$ under the first projection.
We work with equivariant data on these charts and keep the
nerve. No representability by a scheme or separation of the
orbit space is asserted.
Translation $r_u[x,t]=[x,t+u]$ commutes with all face maps,
and $r_{\log s}[x,0]=[a_s x,0]$. For coefficients constant in
the real direction take singular cochains on the real factor
with values in the sections on $X$ and totalize over the nerve.
The inclusion of the constant cochains is an equivariant
quasi-isomorphism by contractibility. For functions this gives
$D^{h\Gamma}$, the cyclotomic case of Section~\ref{drv:sec}.
By length of a periodic orbit we mean its least positive
period for $r_u$.

\begin{theorem}\label{fl:period}
On underlying prime ideals, every point of the characteristic
$p$ fibre of $X$ has stabilizer $p^\Z$ under $\Gamma$.
On the union of the marked branches every characteristic-zero
point has trivial stabilizer. On this union the periodic real
orbits for the prime $p$ have length $\log p$ and are indexed
by the primes of $B$ above $p$. Modulo the $G$-action there
is just one such orbit for $p$.
\end{theorem}
\begin{proof}
The operator $\psi_p$ modulo $p$ is Frobenius. It fixes all
prime ideals there. If $s=p^ju$ with $u\in\Gamma_p$, $u\ne1$,
the permutation $c\mapsto cu$ on the factors of $D/p$ has
only infinite orbits. Colour each such orbit alternately by
two colours. The idempotent for one colour is exchanged with
its complement. No prime ideal is fixed. This argument also
covers primes of the infinite product which do not factor
through one coordinate.

Two distinct branches are disjoint in characteristic zero
by Lemma~\ref{wt:ideals}. Every marked orbit has a representative
on $Y$ at some real time. In characteristic $p$ two such
representatives can differ only by a power of $p$ on the
branches, and this fixes the underlying point. The Galois
group acts transitively on the primes above $p$, first at
each finite cyclotomic stage and then in the limit by
compactness. The assertions now follow from \eqref{fl:groupoid}.
\end{proof}

There is an intersection interpretation of the length. At
positive time $\log s$ with $s>1$, the marked double
intersection is empty unless $s=p^j$. In that case it has
ring $B/p$ using the final coordinate of the return. Its
normalized logarithmic size at every cyclotomic level is
\[
  \frac{\log \#(B_N/pB_N)}{[\Q(\zeta_N):\Q]}=\log p .
\]
This is the primitive length, including for the $j$th iterate.
Theorem~\ref{amb:multi} proves the assertion about the
intersection. In particular the resulting distribution on
positive time is $\sum_{p,j\ge1}\log p\,\delta_{j\log p}$.

For the local charts one can use the disjoint union labelled by
$c\in\Gamma_p$ of the copies of $\Sp A_p$, mapping to $X$ by
\eqref{wt:piso}. The action is transitive on the labels and
restriction to the label $1$ gives the equivalent groupoid
\begin{equation}\label{fl:local}
 [(\Sp A_p\times\R)/p^\Z],\qquad
 p(x,t)=(\phi x,t-\log p).
\end{equation}
Indeed every orbit meets the central label, and arrows between
central labels are exactly the indicated arrows. The same
holds with the appropriate formal charts. This uses the
labelled union, without identifying it with the spectrum of
an infinite product. Section~\ref{lf:sec} constructs the
modifications on these suspensions.

\subsection{The character suspension and the norm convention}
\label{dp:conventions}

It is useful at this point to put three time conventions next
to one another. The quotient \eqref{fl:local} is the additive
time version of the suspension by $(\phi_p,p^{-1})$ in
Scholze's formulation of the problem of shtukas over
$\Sp\Z$ \cite[Lecture~IX, pp.~85--86]{SchG}. His formulation
credits Deninger for the dynamical point of view. There are two
distinct operations here. One can adjoin a time coordinate and
divide by the powers, or find a time coordinate already present
as the scale of a norm. We use both, and must specify the sign
of the return in each case.

We recall the character construction that will be compared
with \eqref{fl:groupoid}. Throughout the comparison take a
normal integral separated scheme $X_0$ of finite type over
$\Z$, complex valued characters, and the full monoid
$N_0=\Z_{\ge1}$ of \cite[\S\S3--7]{Den}. For a smaller
monoid some of the topological conclusions below can change.
Let $\widetilde X$ be the normalization of $X_0$ in an
algebraic closure of its function field, with Galois group
$\mathcal G$ over the function field. A point at the first
stage is the $\mathcal G$-class of
\[
  (\tilde x,\chi),\qquad \tilde x\in\widetilde X,\qquad
  \chi:\kappa(\tilde x)^\times\longrightarrow\C^\times
\]
where $\chi$ is multiplicative. Extend by zero. On an affine
of $\widetilde X$ the topology before the group quotient
is pointwise convergence of the resulting multiplicative
functions on its ring. We use the following classes of
\cite[Definition~4.1 and the examples after Corollary~4.4]{Den}.
\begin{itemize}
\item $E_{\rm tors}$ requires a finite kernel on roots of unity.
\item $E_{\max}$ requires in addition that in positive characteristic
a torsion image is possible only for a torsion source.
\item $E_f$ requires the entire kernel to be finite.
\end{itemize}
Each class includes the injective characters. The distinction
will matter at points of positive transcendence degree.
On first-stage classes $F_n$ raises the values to the $n$th
power. Use the direct limit along these injections with
its inductive limit topology, writing $\check X_{0,E}$
for the resulting space. Now every $F_s$, $s\in\Gamma$,
acts by a homeomorphism. In logarithmic coordinates
Deninger's suspension is
\begin{equation}\label{dp:susp}
 \mathcal D_E(X_0)=
  (\check X_{0,E}\times\R)/\big((P_0,t)\sim
                           (F_s P_0,t-\log s)\big).
\end{equation}
It carries the quotient topology and the translation action.
Here and below $\mathcal D$ denotes a space of characters,
whereas $D$ denotes the integral ring. In \eqref{dp:susp}
the support $x\in X_0$ is unchanged by both the powers and time.

For a closed point $x$ with $\#\kappa(x)=p^d$ the fibre is
a \emph{packet}, a family of orbits of least period $d\log p$.
For $E_{\max}$ and $E_f$ the closed points account for all
periodic orbits \cite[Theorems~5.2 and 6.1]{Den}.
We shall use the parametrization by injective characters in
\cite[eqs.~(32)--(40) and Theorem~7.10]{Den}. In particular
one must distinguish a continuous bijection from an
identification of topologies. The distinction already arises
over a single prime of $\Z$.

In the suspension \eqref{dp:susp} the positive return at
$\log p$ is $F_p$. In the norm construction, passing from a
radius $\rho$ to $\rho^p$ \emph{adds} $\log p$ to
$\log(-\log\rho)$. When the coefficient point is simultaneously
moved by Frobenius, division by this operation gives the
\emph{inverse} permutation for the positive return.
Section~\ref{ci:sec} will keep this distinction for residue
degree greater than one. Nothing in this convention inverts
the crystalline endomorphism in the point count.

\subsection{The Galois correction}

The topological period does not imply a fixed geometric point.
In fact the untwisted fixed scheme for a return $p^j$, $j>0$,
on the central chart in characteristic $p$ is empty. We determine
which Galois twists correct this and compute the derived
intersection of the graph with the diagonal.

For a flat $\Z_p$-algebra $A$ and a $\Z_p$-algebra endomorphism
$u$ put
\[
 \operatorname{Fix}_p(A,u)=
 \left(A\otimes^{\mathbf L}_{A\otimes_{\Z_p} A}A_u\right)^\wedge_p .
\]
The two algebra structures are given by multiplication and by
$x\otimes y\mapsto x\,u(y)$, respectively. The hat denotes
derived $p$-completion. This computes the completed intersection
of the graph with the diagonal. Group cochains, used in
Section~\ref{drv:sec}, have a different variance and meaning.
Write
\[
 H_p=A_p/p,\qquad k_p=(B/p)_{\rm red}.
\]
Both are perfect $\F_p$-algebras. The second is the union of
the reductions of the prime-to-$p$ cyclotomic rings, which
are finite étale over $\F_p$. Write
$\sigma=(\sigma_l)_l\in G=\prod_l\Z_l^\times$.

\begin{theorem}[Twisted fixed schemes]\label{fl:fixed}
Let $j>0$. On the central chart one has
\[
 \operatorname{Fix}_p(A_p,\sigma^{-1}\phi^j)\simeq
 \begin{cases}
 W_\infty(k_p)&\text{if }\sigma_l=p^j\quad(l\ne p),\\
 0&\text{otherwise}.
 \end{cases}
\]
The equivalence in the first case is induced by the residue
map $H_p\to k_p$ and is independent of $\sigma_p$. For the
full ring $D^\wedge_p$ and $\sigma^{-1}\psi_s$, $s>1$,
the answer is zero unless $s=p^j$ with the same Galois
condition. In this case it is
$\prod_{c\in\Gamma_p} W_\infty(k_p)$ in degree zero.
\end{theorem}
\begin{proof}
By flatness, reduction modulo $p$ gives the graph calculation
for $A/p$ over $\F_p$. Derived completion leaves this reduction
unchanged. If $A/p$ is perfect the result is concentrated in
degree zero. Indeed compute the derived tensor product by
the two-sided simplicial bar construction over $\F_p$.
Every term is a tensor product over the field of perfect
algebras, so Frobenius is degreewise invertible. It also
kills all positive homotopy groups in any simplicial
$\F_p$-algebra. For a Moore cycle $z$ of degree $n>0$ with
all faces zero, the element
\[
           (s_0z)^{p-1}(s_0z-s_1z)
\]
has zeroth face $z^p$ and all other faces zero by the
simplicial identities. Here $s_i$ are degeneracies. Thus the
reduction is the ordinary quotient by $u(x)-x$.

Compute this quotient for $H_p$. Its ideal of relations is
generated by $x^{p^j}-\sigma(x)$. If the condition on
$\sigma$ fails, choose an integer $m$ prime to $p$ on which
the exponents differ modulo $m$. Take a lift of $\zeta_m$
under $H_p\to B/p$. The relation maps to a unit there, since
distinct powers of a primitive root of order prime to $p$
remain distinct in every residue field. It is already a unit
in $H_p$ by $d_p$-adic completeness.

Assume the condition holds. The relations vanish in $k_p$.
The kernel of $H_p\to k_p$ is generated by
$z_n=T^{1/p^n}-1$ for $n\ge1$. Indeed the first quotient
by $\overline d_p=z_1^{p-1}$ gives $B/p$, whose nilradical is generated
by the differences of $p$-power roots from $1$. For each $n$,
$\sigma(z_n)=(1+z_n)^{\sigma_p}-1$. Indeed the identification
$H_p=\widehat B_p^\flat=\lim_{\mathrm{Fr}}B/p$ gives
\[
        1+z_n=(\zeta_{p^{n+r}}\bmod p)_{r\ge0}.
\]
At coordinate $r$ the exponent depends only on its class
modulo $p^{n+r}$. Approximating $\sigma_p$ by positive integers
proves the identity coordinatewise. The binomial series also
converges in $H_p$ since $z_n^{p^{n-1}(p-1)}=\overline d_p$.
Consequently
$z_n^{p^j}-\sigma(z_n)$ is $z_n$ times a unit, the constant
coefficient of the multiplier being $-\bar\sigma_p\ne0$.
This proves the equality of ideals.

In the product case, when $s$ moves the labels the idempotent
of Theorem~\ref{fl:period} gives a unit difference. For
$s=p^j$ the central calculation applies simultaneously. To
justify the unrestricted product of kernels, any tuple in it
has each entry divisible by some $z_{n(c)}$, since these
principal ideals increase. The relation for the single tuple
$(z_{n(c)})_c$ generates exactly its principal ideal.
Finally $A_p=W_\infty(H_p)$ and $W_\infty$ commutes with
products. In each nonzero case the map obtained by applying
$W_\infty$ to the residue quotient equalizes the two maps by
functoriality on perfect rings. The resulting comparison from
the completed graph intersection is an equivalence modulo $p$
by the calculation and hence an equivalence by derived
$p$-completeness.
\end{proof}

\begin{corollary}\label{fl:inertia}
For negative $j$ the formula on the central chart in
Theorem~\ref{fl:fixed} holds with $p^j$ interpreted in
$\Z_l^\times$ for $l\ne p$. At $j=0$ the completed fixed ring
is $A_p$ for the identity and zero if some $\sigma_l\ne1$
away from $p$. For every nonidentity element of the inertia
subgroup $\{\sigma\in G:\sigma_l=1\text{ for }l\ne p\}$ the
fixed ring is $W_\infty(k_p)$, with the same quotient map
as for a positive corrected return.
\end{corollary}
\begin{proof}
For negative $j$ pass to the inverse automorphism by exchanging
the two graph factors. At $j=0$ the identity case follows by
the perfect algebra calculation, and a nontrivial component
away from $p$ gives a unit relation as before. In the remaining
case write $\sigma_p-1=p^a b$ with $b\in\Z_p^\times$. Then
\[
 \sigma(z_n)-z_n=(1+z_n)\big((1+z_n)^{p^a b}-1\big)
\]
is $z_n^{p^a}$ times a unit. Taking $n=m+a$ kills every $z_m$
in the quotient. Inertia fixes $k_p$, so this is exactly the
kernel of the residue map. Lift as in Theorem~\ref{fl:fixed}.
\end{proof}

\subsection{One action for all the corrected returns}

The freedom in the component at $p$ allows a simultaneous
choice for all primes and their iterates. Define
\begin{equation}\label{fl:correction}
 \eta:\Gamma\longrightarrow G,\qquad
 \eta(s)_l=s l^{-v_l(s)},\qquad U_s=\eta(s)^{-1}\psi_s .
\end{equation}
Here the $l$th component is the unit part of the positive
rational number $s$ at $l$.

\begin{proposition}\label{fl:corrected}
The operators $U_s$ form an action on $D$. Among homomorphisms
$\Gamma\to G$ with $\eta(p)_p=1$ for every $p$, the one in
\eqref{fl:correction} is characterized by nonempty completed
fixed schemes on the central chart for all prime returns.
Without that normalization there is one free choice in
$\Z_p^\times$ for each prime. Under the corrected action
every marked geometric point in characteristic $p$ has
stabilizer $p^\Z$ and hence least positive period $\log p$
on its suspension.
\end{proposition}
\begin{proof}
The unit parts multiply, and $G$ commutes with the powers.
By Theorem~\ref{fl:fixed} the image of the generator $p$ must
have component $p$ at each $l\ne p$. Its $p$-component is
arbitrary. The generators are free in the abelian group
$\Gamma$, proving both assertions about choice. On every
marked branch, modulo $p$ and after reduction of nilpotents,
$\psi_p$ induces the $p$th power map. On $k_p$ this is also
the action of $\eta(p)$, as one sees on the prime-to-$p$
roots of unity. Thus $U_p$ fixes every marked geometric
point in this fibre. The alternating idempotent of
Theorem~\ref{fl:period} excludes all further stabilizers,
since $G$ preserves every label.
\end{proof}

If one includes the action of $G$ on both suspensions, the
two action groupoids are isomorphic. The identity on objects
and the change of arrows
$(s,\sigma)\mapsto(s,\sigma\eta(s)^{-1})$ take the corrected
groupoid to the original one with the same translation of
time. On coefficients $U_p$ reduces to a Galois twist of
Frobenius. The absolute Frobenius congruence used in
Section~\ref{drv:sec} concerns the original $\psi_p$.

\subsection{Point counts with integral coefficients}

The calculation extends to schemes over the finite field,
including singular ones. We use the following elementary
transversality fact.
\begin{lemma}\label{fl:transverse}
For any $\F_p$-algebra $R$ and $q=p^j$, $j\ge1$,
\[
 R\otimes^{\mathbf L}_{R\otimes_{\F_p}R} R_{\mathrm{Fr}^j}
               \simeq R_q=R/(x^q-x:x\in R).
\]
\end{lemma}
\begin{proof}
For a polynomial algebra, resolve the diagonal by the Koszul
complex on differences of variables. After restriction to the
graph this gives $X_i^q-X_i$, a regular sequence by monicity
in the successive variables. Infinite lists follow by filtered
colimits. In general take a simplicial polynomial resolution
$P_\bullet\to R$ over $\F_p$ and compute by the two-sided bar
complex in each degree. Realizing first in the resolution
direction gives the bar construction for $R$, since each bar
term is a tensor power over the field and the diagonal of a
simplicial tensor computes the derived tensor product. In
the other order the polynomial calculation gives the
simplicial ring $(P_\bullet)_q$. Its $q$th power map is the
identity, so it has no higher homotopy by the Moore cycle
calculation above. Its degree-zero homotopy is $R_q$ since
imposing $x^q=x$ commutes with coequalizers. This proves
the lemma.
\end{proof}

For a finite type affine $V=\Sp R$ over $\F_p$, put
$R^{\rm perf}=\operatorname{colim}_{\mathrm{Fr}}R$.
There is a canonical chart with invertible Frobenius
\[
 A_p(V)= W_\infty(H_p\otimes_{\F_p}R^{\rm perf}).
\]
The action of $G$ is on $H_p$. Take $\sigma_l=q$ for $l\ne p$.
Let $u$ be the Witt lift of $\sigma^{-1}\mathrm{Fr}^j$
on the tensor product, with $\mathrm{Fr}$ acting on both
factors.

\begin{theorem}\label{fl:count}
For the chart just defined,
\[
 \operatorname{Fix}_p(A_p(V),u)
      \simeq W_\infty(k_p\otimes_{\F_p}R_q).
\]
The same result holds for any flat $\Z_p$-algebra lifting
$H_p\otimes_{\F_p}R$ and equipped with a $\Z_p$-algebra
endomorphism lifting
$(\sigma^{-1}\mathrm{Fr}^j)\otimes\mathrm{Fr}^j$.
For the canonical chart the ordinary $G$-invariants of the
completed fixed ring are $W_\infty(R_q)$, finite étale over
$\Z_p$ of rank $\#V(\F_q)$.
\end{theorem}
\begin{proof}
Reduction of the graph calculation modulo $p$ splits as the
tensor product over the field of the two graph calculations,
by tensoring the resolutions. Theorem~\ref{fl:fixed} and
Lemma~\ref{fl:transverse} give $k_p\otimes R_q$.
Passing to perfection on $R$ makes no difference, since every
map to a ring satisfying $x^q=x$ factors uniquely through
the perfection. For finite type $R$, $R_q$ is finite étale,
being a quotient of a finite tensor product of copies of
$\F_p[X]/(X^q-X)$. With $\F_q\subset\overline{\F}_p$,
the $\overline{\F}_p$-points of $\Sp R_q$ are precisely the
$\F_q$-points of $V$.

Write $C$ for the completed graph complex of either lift.
Since $C/p$ is concentrated in degree zero, the triangles
$C/p\to C/p^{a+1}\to C/p^a$ give discrete reductions at
every level with surjective transitions. Thus $C$ is discrete
by derived completeness. It is $p$-torsion-free since
$C[p]=H^{-1}(C/p)=0$, and now complete in the ordinary
$p$-adic sense. The residue algebra is perfect. The equivalence
for strict $p$-rings therefore identifies $C$ uniquely with
its Witt lift over the given residue identification
\cite[Lemma~3.3.5 and Proposition~3.3.6]{FlKed}.
In the canonical case the map is explicitly induced by the
quotient to $k_p\otimes R_q$. Finally $k_p^G=\F_p$ since
each finite prime-to-$p$ cyclotomic stage is a Galois algebra
over $\F_p$ with group the corresponding unit group. Invariants
commute here with tensor by the finite vector space $R_q$,
and Witt coordinates commute with invariants. Each finite
field factor of degree $d$ lifts to the integers of the
unramified extension of degree $d$. This proves the rank formula.
\end{proof}

\begin{corollary}\label{fl:iterates}
On the canonical chart take $v$ to be the Witt lift of
$(\eta(p)^{-1}\mathrm{Fr})\otimes\mathrm{Fr}$. The comparison
in Theorem~\ref{fl:count} for $v^j$ holds simultaneously for
all $j\ge1$. On the $j$th completed fixed ring the operator
$v$ induces $W_\infty(1\otimes\mathrm{Fr})$. For $j\mid k$
the restriction from the $k$th to the $j$th fixed ring
corresponds to the quotient $R_{p^k}\to R_{p^j}$. These
conclusions hold as well for a single flat lift of
$H_p\otimes R$ equipped with a lift $v$ of the indicated
endomorphism.
\end{corollary}
\begin{proof}
The powers $v^j$ have exactly the reductions required by
\eqref{fl:correction}. On $k_p$ the corrected operator acts
as the identity. Its action on the other residue factor is
Frobenius, which proves the assertion about $v$ by uniqueness
of strict lifts.

To see the restrictions, write $A$ for the chosen chart and
$I_j=(v^j(x)-x:x\in A)$. The graph complex before completion
has cohomology in nonpositive degrees and degree zero $A/I_j$.
Its reduction modulo $p^m$ thus has degree zero
$A/(I_j+p^m A)$. By the proof of Theorem~\ref{fl:count} this
is the entire reduction, so the fixed ring is the ordinary
completion of $A/I_j$. For $j\mid k$, telescoping gives
$I_k\subset I_j$. The resulting maps of completions are
determined by their residue maps, which are the stated
quotients after tensoring with $k_p$.
\end{proof}

Even when the chosen lift has no specified $G$-action,
the action on the residue of each fixed ring lifts uniquely
to that fixed ring. This statement concerns the fixed rings
alone. On the canonical chart it agrees with the action
inherited from $A_p(V)$.

\subsection{Periodic loci and integral traces}

Let $V$ be separated of finite type over $\F_p$. The fixed
schemes of $\mathrm{Fr}^j$ glue from the affine opens, since
the quotient by $x^{p^j}-x$ commutes with localization.
Each is finite étale over $\F_p$. Indeed on the members of
a finite affine cover these schemes are finite disjoint
unions of spectra of finite fields, and restrictions to
overlaps select open and closed components. Lifting these
components by Witt vectors gives a finite étale $\Z_p$-algebra
$T_{p,j}(V)$ which agrees on affines with the invariants in
Theorem~\ref{fl:count}. Denote by $F$ the induced Frobenius
of Corollary~\ref{fl:iterates}.

In the $d$th fixed scheme remove the fixed loci for all
proper divisors of $d$. Let $P_{p,d}(V)$ be the algebra of
the lifted open and closed complement, and put
\[
        M_N(V)=\bigoplus_{d\le N}P_{p,d}(V).
\]
This is a finite free $\Z_p$-module.

\begin{theorem}\label{fl:trace}
For $N\ge j\ge1$ one has
\[
 \operatorname{Tr}(F^j\mid M_N(V))
     =\operatorname{rk}_{\Z_p}T_{p,j}(V)=\#V(\F_{p^j}).
\]
With $u$ a formal variable the local zeta function satisfies
\[
 Z(V,u)=\exp\left(\sum_{j\ge1}\#V(\F_{p^j})\frac{u^j}{j}\right)
       =\lim_{N\to\infty}\det(1-uF\mid M_N(V))^{-1}.
\]
The limit stabilizes coefficientwise in $\Z_p[[u]]$.
\end{theorem}
\begin{proof}
Writing $\deg x=[\kappa(x):\F_p]$ for a closed point, we have
\[
 P_{p,d}(V)=\prod_{\deg x=d} W_\infty(\kappa(x)),\qquad
 T_{p,j}(V)=\prod_{d\mid j}P_{p,d}(V).
\]
A finite unramified extension splitting the finitely many
factors of $M_N(V)$ gives a faithfully flat extension of
coefficient rings. On the $d$ copies belonging to a point
of degree $d$, Frobenius acts by a single cycle. Hence
the trace of $F^j$ there is $d$ for $d\mid j$ and zero
otherwise. The determinant of $1-uF$ on this summand is
$1-u^d$. Thus the inverse determinants stabilize through
degree $N$ once all closed points of degree at most $N$ have
been included. The coefficient of $u^j$ in the formal logarithm
of the limit over $\Q_p$ is the sum of $d/j$ over points
of degree $d$ dividing $j$. By the trace calculation this is
$\#V(\F_{p^j})/j$, proving the formula.
\end{proof}

In particular for $V$ separated of finite type over $\Z$ the
formula on its fibre at $p$ reads
\begin{equation}\label{fl:zeta}
 Z(V_p,u)=
 \exp\left(\sum_{j\ge1}
       \operatorname{rk}_{\Z_p}T_{p,j}(V_p)\frac{u^j}{j}\right)
 =\prod_{x\in |V_p|_{\rm cl}}(1-u^{\deg x})^{-1}.
\end{equation}
In the half-plane of absolute convergence, substitute $u=p^{-s}$
and take the negative logarithmic derivative in $s$. Each
iterate of a closed point of degree $d$ then carries the
primitive length $d\log p$. The modules in
Theorem~\ref{fl:trace} are built from the periodic loci.

\begin{corollary}[Products of exact periods]\label{fl:products}
For $V,W$ separated of finite type over $\F_p$, write $T_j=T_{p,j}$
and $P_d=P_{p,d}$. There are Frobenius-equivariant isomorphisms
of finite étale $\Z_p$-algebras
\[
 \begin{aligned}
 T_j(V\times W)&\simeq T_j(V)\otimes_{\Z_p}T_j(W),\\
 P_r(V\times W)&\simeq
 \prod_{\operatorname{lcm}(d,e)=r}
       \bigl(P_d(V)\otimes_{\Z_p}P_e(W)\bigr).
 \end{aligned}
\]
In the eñe convention of \cite[(2.2)]{AG} this gives
\[
 Z(V\times W,u)^{-1}=Z(V,u)^{-1}\star Z(W,u)^{-1}.
\]
\end{corollary}
\begin{proof}
The fixed scheme of a product is the product of the fixed
schemes. A pair of geometric points with least periods $d,e$
has least period $\operatorname{lcm}(d,e)$. These statements
identify the finite étale algebras on reduction, and the
identifications lift uniquely with their Frobenius maps.
A $d$-cycle paired with an $e$-cycle gives $\gcd(d,e)$ cycles.
Thus each pair of Euler factors gives exactly
\[
 (1-u^d)\star(1-u^e)
      =(1-u^{\operatorname{lcm}(d,e)})^{\gcd(d,e)} .
\]
Pass to the coefficientwise limit using \eqref{fl:zeta}.
\end{proof}

To obtain $M_N(V\times W)$ from $M_N(V)\otimes_{\Z_p}M_N(W)$,
retain just the summands with $\operatorname{lcm}(d,e)\le N$.
For example two closed points of degrees $2$ and $3$ contribute
to the separate modules at level $3$ but to their product
only from level $6$ onwards.

\section{Fixed schemes before completion}\label{nf:sec}

We compute the equalizer on the integral scheme itself.
For $s\in\Gamma$ and $\sigma\in G$ put
\[
 u=\sigma^{-1}\psi_s,\qquad
 I(u)=(u(x)-x:x\in D),\qquad R(u)=D/I(u).
\]
Thus $\Sp R(u)$ is the ordinary fixed scheme of the twisted
return. We will also distinguish the derived graph intersection
from its completion.

\begin{theorem}\label{nf:empty}
For every $s\ne 1$ the fixed scheme of $a_s$ on $\Sp D$ is
empty. Two differences $\psi_s(x)-x,\psi_s(y)-y$ already
generate the unit ideal. On $\Sp P$ the corresponding fixed
scheme is the augmentation $\Sp\Z$.
\end{theorem}

On $P$ this follows from $T^{sa}-T^a=T^a(T^{(s-1)a}-1)$
since $(s-1)\Q=\Q$. Finding an integral certificate for
emptiness on $D$ requires separating all the branch values
simultaneously. It would be insufficient merely to establish
emptiness on the closed fibres.

\subsection{Separation on the branches}

We use the following lifting observation throughout the proof.
All references to congruences at a rational prime $l$ in the
separation argument mean congruences at \emph{each} maximal
ideal of $B$ above $l$. The residue fields are algebraic
closures of $\F_l$, since they contain the reductions of the
roots of unity of all orders prime to $l$. Write $\mathrm{Fr}_l$
for their Frobenius.

\begin{lemma}\label{nf:avoid}
Let $s\ne1$, and let $\mathcal P$ be a set of primes. Suppose
that for each $l\in\mathcal P$ with $s=l^j$, $j\in\Z$, the
action of $\sigma$ on the roots of unity of order prime to $l$
differs from raising them to $l^j$. There exist $x,y\in D$
such that for every $a\in\Gamma$,
\begin{equation}\label{nf:avoidance}
       (x_{sa},y_{sa})\ne(\sigma x_a,\sigma y_a)
                     \pmod{\mathfrak l}
       \qquad(\mathfrak l\mid l,\ l\in\mathcal P).
\end{equation}
At each step of the construction by successive branches one may
also prescribe a class of the two new entries in
$(B/l^{N_l}B)^2$ for each of finitely many $l\notin\mathcal P$,
with $N_l$ finite, provided these prescriptions are compatible
at $l$ with extension of the previous values.
\end{lemma}
\begin{proof}
Enumerate $\Gamma$. On a finite initial set $S$, write
$v_a=(x_a,y_a)$ for two functions in $D_S$. Maintain the
stronger condition
\begin{equation}\label{nf:invariant}
        v_b\ne\mathrm{Fr}_l^k(\sigma v_a)
                          \pmod{\mathfrak l}
 \qquad \left(\frac ba=s l^k,\ k\in\Z,\
                \mathfrak l\mid l,\ l\in\mathcal P\right)
\end{equation}
for all ordered pairs in $S$, including equal indices.
Here one applies $\sigma$ in $B$ before reduction. In particular
the formula does not presuppose that $\sigma$ fixes a place.
At a fixed $l$ this is equivalently a condition in every field
of the reduced ring $(B/l)_{\rm red}$. Its Frobenius is bijective
and commutes with the action of $\sigma$.

At the next index $b$, the two admissible entries fill
independent cosets modulo
$\mathfrak f=\prod_{t\in S}\mathfrak a(b,t)$
by \eqref{wt:addbranch}. For each $l$ in the support of
$\mathfrak f$, some previous $t$ satisfies $b=t l^i$.
The new value reduces to $\mathrm{Fr}_l^i(v_t)$ by
\eqref{wt:sparseformula}. Thus all conditions at this $l$
are automatic. Replacing $b$ by $t$ in either position of
\eqref{nf:invariant} just changes the indicated exponent,
since both operations are automorphisms on the reduced ring.
For a pair $(b,b)$ this uses the condition at $(t,t)$.

It remains to consider the primes outside this finite support.
Among the new conditions with $k\ne0$ only finitely many
rational primes occur. At each such $l\in\mathcal P$ choose
the first coordinate modulo $l$ to be a primitive root of
unity of sufficiently large order prime to $l$. Indeed the
previous coordinates at $l$, together with their transforms
under $\sigma$ and Frobenius, have bounded multiplicative
orders when nonzero, by passage to a single finite cyclotomic
stage. The new root retains its full order at every place.
For a self-pair with $s=l^j$ require also that its order be
divisible by an order prime to $l$ on which the two actions
in the hypothesis differ. Then the self-pair condition holds
at every place as well.

Use the Chinese remainder theorem with the coset modulo
$\mathfrak f$ and the optional compatible congruences.
Choose the first coordinate in the resulting coset to avoid
exact equality with the finitely many first coordinates
forbidden by the pairs with $k=0$. These are $\sigma x_a$
or $\sigma^{-1}x_a$ for previous $a$. There is no self-pair
with $k=0$. We can add arbitrary multiples of a nonzero
integer without affecting the congruences. Each nonzero
difference is divisible only at primes over finitely many
rational primes, by taking a norm at a finite stage.
At those new primes in $\mathcal P$ outside the support of
$\mathfrak f$, choose the second coordinate to be a root of
sufficiently large order as before. This avoids all the
remaining collisions. The Chinese remainder theorem again
gives the required lift. Passing to the limit proves
\eqref{nf:avoidance}.
\end{proof}

A pair $f,g\in D$ generating the unit ideal on every branch
generates the unit ideal in $D$. Indeed solve $fh+gk=1$ by
adding one branch at a time. At each step provisional extensions
of $h,k$ give an error in $\mathfrak f$ at the new branch.
Changing the two values by elements of $\mathfrak f$ suffices
to correct it because the new pair generates $B$.

\begin{proof}[Proof of Theorem~\ref{nf:empty}]
For $\sigma=1$ the hypothesis of Lemma~\ref{nf:avoid} holds
at every prime. Indeed a nonzero power of Frobenius cannot
act trivially on all the roots of order prime to that prime.
Apply the observation just proved to the two differences.
\end{proof}

\subsection{The ordinary twisted fixed scheme}

\begin{theorem}\label{nf:twist}
Let $s\ne 1$. The ordinary fixed ring over $\Z$ is
\begin{equation}\label{nf:fixedring}
 R(u)=
 \begin{cases}
  \displaystyle\prod_{c\in\Gamma_p} W_\infty(k_p)
     &s=p^j,\ j\in\Z\setminus\{0\},\
                  \sigma_l=p^j\text{ for every }l\ne p,\\
  0&\text{otherwise}.
 \end{cases}
\end{equation}
The map in the first case is induced by the residue maps
of Theorem~\ref{fl:fixed}. In that case the kernel $K$ of
the map from $D$ satisfies
\begin{equation}\label{nf:kernel}
                   K=(u(z)-z:z\in K).
\end{equation}
The right side denotes the ideal generated in $D$.
\end{theorem}

Two facts about lifting will be useful. Recall the four
rings in \eqref{wt:patch}. For a fixed prime write
$\rho:D\to D^\wedge_p=\prod_{c\in\Gamma_p}A_p$
for the completion map and
\[
           \tau=[\bar d_p]\in A_p,\qquad
           \bar d_p=d_p\bmod p\in H_p.
\]
We use $\tau$ also for the constant tuple in the product.
The choice of this Teichm\"uller element matters. Its residue
in $W_\infty(k_p)$ is zero, but all its branch evaluations
are regular.

\begin{lemma}\label{nf:approx}
For every $h\ge1$ there is a surjection
\[
                D\longrightarrow D^\wedge_p/\tau^hD^\wedge_p .
\]
In Lemma~\ref{nf:avoid} with $p\notin\mathcal P$ one can
prescribe the images of both functions in this quotient.
\end{lemma}
\begin{proof}
Write $d_p=\tau+p w$. The image $y$ of $T^{1/p}$ in
$W_\infty(k_p)$ satisfies $y\equiv1\bmod p$ and $\phi(y)=y^p$.
Thus $y=(\phi^{-r}y)^{p^r}\equiv1\bmod p^{r+1}$ for every
$r\ge0$, so $y=1$. Consequently $d_p$ maps to $p$, and $w$
maps to $1$ by $p$-torsion-freeness. Thus $w$ is a unit.
Indeed the kernel of
$H_p\to k_p$ is nil modulo $\bar d_p$, and $A_p$ is complete
for $(p,d_p)$. It follows that $\vartheta_p(\tau)$ generates
$p\widehat B_p$. Since $\phi(\tau)=\tau^p$, the ideal of
$\vartheta_p\phi^i(\tau)$ contains a power of $p$ for every
$i\in\Z$. For $i<0$ its generator raised to $p^{-i}$ is
$\vartheta_p(\tau)$.

Given representatives $r_c\in A_p$, we seek functions with
components $r_c+\tau^h w_c$ for some $w_c\in A_p$. Enumerate
the branches and start with $w_c=0$. At the next branch
$b=cp^i$ we may change $w_c$ by an arbitrary multiple of
\[
               \prod_{\{j:cp^j\ {\rm already\ chosen}\}}
                              \phi^{-j}(d_p).
\]
This change preserves the previous values. The changes it
allows in $\vartheta_p\phi^i(r_c+\tau^h w_c)$ contain
$p^N\widehat B_p$ for some $N$. Indeed the evaluation is
surjective, the factor from $\tau^h$ has this property, and
so does each factor $\vartheta_p\phi^{i-j}(d_p)$ for $i\ne j$
by Lemma~\ref{wt:ideals}.

We can consequently choose the new value in $B$ by a single
congruence modulo $p^N$, using $B/p^N=\widehat B_p/p^N$.
This realizes the $p$-part of the required finite interpolation
since the values on the orbit come from $A_p$.
At every other prime we impose the finite extension conditions
of \eqref{wt:addbranch}, and we may make the additional
avoidance choices of Lemma~\ref{nf:avoid}. The simultaneous
choices exist by the Chinese remainder theorem. The criterion
of Theorem~\ref{wt:sparse} shows at each step that these values
are in the finite order. Now make the indicated adjustment of
$w_c$ to realize the chosen value exactly in $\widehat B_p$.

For each $c$, the successive $w_c$ converge in the mixed
topology. On every finite interval of exponents their values
eventually agree, so their images in the corresponding completed
finite order agree by injectivity of its evaluations.
These orders have limit $A_p$ by Theorem~\ref{wt:complete}.
The limiting functions in $D$ therefore have the claimed
components, again by joint injectivity of the evaluations.
\end{proof}

\begin{lemma}\label{nf:ideal}
Let $L=(f_1,\ldots,f_m)$ be an ideal of $D$ with nonzero
image in $B$ at every branch. Then $D\cap L\widehat D=L$.
\end{lemma}
\begin{proof}
Suppose $x\in D$ has an expression
$x=\sum f_i\widehat y_i$ in $\widehat D$. We construct
solutions in $C$ which may be matched with this one.
Work first at a single branch, suppressing the branch index
and writing $\widehat B=\prod_l\widehat B_l$.
Take $v_i\in B$ with $\sum f_i v_i=M$ a nonzero integer,
possible by taking the norm of a nonzero entry at a finite
level. Lift the images of $\widehat y_i$ modulo $M^2\widehat B$
to $B$. The resulting error belongs to $M^2B$ by Chinese
remaindering. Correct it by a multiple of the vector $Mv$.
This gives a solution $y$ over $B$ with
$\widehat y-y=M z$ in $\widehat B^m$. Since integers act
without torsion, $\sum f_i z_i=0$. Thus the discrepancy
is a combination of the elementary relations
\[
           Mz=\sum_{i,j}z_i v_j(f_j e_i-f_i e_j).
\]

The integers $M$ may vary with the branch. Taking all branches
gives a solution in $C$ and a combination of the same finitely
many relations with coefficients in $\widehat C$.
Write each coefficient as the difference of coefficients
from $\widehat D$ and $C$ by \eqref{wt:patch}. Subtracting the
respective relations from the two solutions makes them agree.
The kernel assertion of \eqref{wt:patch} gives a solution in
$D$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{nf:twist}]
Outside the first case of \eqref{nf:fixedring} use
Lemma~\ref{nf:avoid} at every prime and the same lifting of
B\'ezout coefficients as for Theorem~\ref{nf:empty}.
Here $\psi_s x-\sigma x=\sigma(u(x)-x)$ and $\sigma$ acts
by automorphisms on the branch rings.

In the first case we may take $j>0$, replacing $u$ by $u^{-1}$
if necessary. Put $q=p^j$. The map
\[
              D\longrightarrow D^\wedge_p
                 \longrightarrow \prod_c W_\infty(k_p)
\]
is onto by Lemma~\ref{nf:approx}, since the last arrow is onto
on Witt coordinates and kills $\tau$. The action of $u$ on
the target is trivial. Denote the kernel on $D$ by $K$, and
the kernel of the last arrow by $K_p'$.

On every factor $u=\sigma^{-1}\phi^j$ sends $\tau$ to a unit
times $\tau^q$, since $\sigma$ preserves $(d_p)$. Moreover
$u^n z$ tends to zero in the product of the mixed topologies
for each $z\in K_p'$. In a single factor write $z$ in
Teichm\"uller digits. Every digit belongs to the kernel
of $H_p\to k_p$ and thus has a power divisible by $\bar d_p$.
Its $q^n$th powers become divisible by arbitrarily high
powers of $\bar d_p$, also after applying $\sigma^{-n}$.
Only finitely many digits matter at any prescribed precision.
The kernel $K_p'$ is closed for the product of the mixed
topologies since each residue map sends $(p,d_p)$ into $(p)$.
It follows that $u-1$ is surjective on $K_p'$ by the
convergent sum $-\sum_{n\ge0}u^n z$.

Fix $x\in K$. Choose $z\in K_p'$ with $(u-1)z=\rho(x)$.
Lift $z$ modulo $\tau$ and $\tau$ modulo $\tau^2$ to
$f,g\in D$ by Lemma~\ref{nf:approx}. Both belong to $K$.
Over $D^\wedge_p$ the difference $u(g)-g$ generates $(\tau)$,
since it is $-\tau$ modulo $\tau^2$ and $\tau$ belongs to the
Jacobson radical on each factor. Also $x-(u(f)-f)$ belongs
to $(\tau)$ there. Thus these two differences suffice for
$x$ at $p$.

Use Lemmas~\ref{nf:avoid} and \ref{nf:approx} together to
choose two further functions in $K$, with components zero
modulo $\tau$, separating at all primes other than $p$.
Their differences under $u$ generate the unit ideal over
each $D^\wedge_l$, $l\ne p$. Indeed on each factor $A_l$ their residues
under $\vartheta_l$ generate $\widehat B_l$, since they
already generate modulo $l$ by \eqref{nf:avoidance} and
$\sigma$ permutes the primes over $l$. The ideal $(l,d_l)$
is in the Jacobson radical of $A_l$. Thus they generate on
each factor, and hence on the product.

The ideal of the four differences therefore contains $x$
over $\widehat D$ and has nonzero image on every branch.
Lemma~\ref{nf:ideal} proves \eqref{nf:kernel}. Since all
differences from $D$ vanish on the indicated quotient,
this also proves \eqref{nf:fixedring}.
\end{proof}

\subsection{The union of primitive fixed schemes}

Take the corrected action $U_s$ of \eqref{fl:correction}.
For each prime put
\[
   R_p=\prod_{c\in\Gamma_p} W_\infty(k_p),\qquad
   \pi_p:D\to R_p,\qquad Z_p=\Sp R_p\subset X
\]
using Theorem~\ref{nf:twist}.

\begin{corollary}\label{nf:dense}
The schemes $Z_p$ are pairwise disjoint and their union is
schematically dense in $X$. The map
\[
                   D\longrightarrow\prod_p R_p
\]
is injective and surjective on every finite subproduct, and
its image is proper. Under the corrected action a geometric
point of $X$ has stabilizer either trivial or $p^\Z$ for just
one prime $p$. The second case occurs precisely on $Z_p$,
including on its nonempty characteristic-zero fibre.
\end{corollary}
\begin{proof}
Every nonidentity power $U_{p^j}$ has the same fixed scheme
$Z_p$. No other nonidentity operator has a fixed point unless
its index is a power of another prime. The fixed schemes for
$p$ and $l\ne p$ are disjoint since their intersection is
fixed by $U_{pl}$. Their defining ideals are therefore
pairwise comaximal. This gives the stabilizers and the
surjectivity on finite subproducts.

If $\pi_p(x)=0$, then every $x_s$ vanishes modulo every
maximal ideal above $p$. Indeed for $s=cp^i$ its image in
$k_p$ is the $i$th Frobenius transform of the reduction of
the $c$th component of $\pi_p(x)$ by \eqref{wt:actions}.
A nonzero cyclotomic integer can have such vanishing at
only finitely many rational primes. Thus even vanishing
on the $Z_p$ for infinitely many $p$ implies $x=0$.
This excludes a tuple supported at just one prime from the
image unless it is zero. Each $R_p$ is reduced, since a
nonzero Witt vector over a perfect ring is a power of $p$
times a vector with nonzero reduction, and the latter has
no zero power. On a principal open, if $a/f^n$ restricts to
zero on every $Z_p$, some power of $\pi_p(f)$ kills $\pi_p(a)$
for each $p$. Reducedness gives $\pi_p(fa)=0$ for all $p$.
Hence $fa=0$ and $a/f^n=0$, proving schematic density.

Each $Z_p$ has points in characteristic zero by mapping
one factor to $W_\infty(\overline{\F}_p)[1/p]$. None of
these points lies on a marked branch, since the corrected
operator still moves that branch to a distinct one, disjoint
in characteristic zero. In positive characteristic the only
possibility on $Z_p$ is characteristic $p$, since every other
prime is a unit in $R_p$.

On $Z_p$ even the underlying prime ideals have stabilizer
$p^\Z$. Indeed if $s=p^i v$ with $v\in\Gamma_p$, $v\ne1$,
then $U_s$ permutes the factors of $R_p$ by the shift by $v$.
Alternately colouring each infinite orbit gives an idempotent
exchanged with its complement, excluding any fixed prime.
\end{proof}

Thus there are geometric periods of length $\log p$ in
characteristic zero on the full affine scheme with its
corrected action. Counting just the marked returns uses
a specified family of branches.

\subsection{Higher intersection groups in characteristic zero}

The ordinary fixed ring in Theorem~\ref{nf:twist} is already
complete in the nonempty case. The derived intersection behaves
differently. Form the algebraic complex
\[
             \mathcal H_u=D\otimes^{\mathbf L}_{D\otimes_\Z D}D_u
\]
without completing, with the two arrows of the graph
calculation in Section~\ref{fl:sec}.

\begin{theorem}\label{nf:derived}
For $s\ne1$, the complex $\mathcal H_u$ vanishes if
$R(u)=0$. Otherwise $H^0(\mathcal H_u)=R(u)$ and for every
$n\ge1$ the group $H^{-n}(\mathcal H_u)$ is a
$\Q$-vector space of dimension $2^{\aleph_0}$. There is a natural surjection
\[
           H^{-n}(\mathcal H_u)\longrightarrow
                        \Omega^n_{R(u)/\Z}
\]
to the exterior powers of the ordinary module of K\"ahler
differentials. In particular completion at the prime of the
return removes all the higher groups.
\end{theorem}
\begin{proof}
The degree-zero ring is the ordinary quotient by the
differences. It acts on every homology group, so the empty
case is immediate. For every prime $l$, reduction of the
complex modulo $l$ is the graph intersection over $\F_l$
by $\Z$-flatness. The ring $D/l$ is perfect by
Theorem~\ref{wt:complete}. Thus the reduction has no higher
groups by the perfect ring calculation of
Theorem~\ref{fl:fixed}. The coefficient sequence makes
multiplication by $l$ bijective in each negative degree.
For $n>0$ the target $\Omega^n_{R(u)/\Z}$ is divisible
by every $l$, since modulo $l$ the differentials are those
of the perfect algebra $R(u)/l$ over $\F_l$.

Write $R=R(u)$ and denote the quotient map by a bar.
The bar resolution computes the complex by the chains
$D^{\otimes_\Z(n+1)}$ with differential multiplying adjacent
entries with alternating signs, the last term multiplying
the first entry by $u$ of the last one with sign $(-1)^n$.
This uses flatness over $\Z$. The maps
\[
   b\otimes x_1\otimes\cdots\otimes x_n\longmapsto
           \bar b\,d\bar x_1\wedge\cdots\wedge d\bar x_n
\]
kill boundaries by the product rule, since $u$ acts trivially
on the quotient. For $\bar x\in R$, use \eqref{nf:kernel}
to write
\[
       u(x)-x=\sum_i b_i(u(z_i)-z_i),\qquad z_i\in K.
\]
Then $1\otimes x-\sum_i b_i\otimes z_i$ is a cycle mapping
to $d\bar x$.

Given $n$ such cycles, shuffle them to obtain a cycle of
degree $n$. Explicitly, on simple terms $b_i\otimes x_i$
take the alternating sum over the permutations of the $x_i$
with first entry $\prod b_i$, and extend multilinearly.
The interior boundary terms cancel in adjacent pairs by
commutativity. The two end terms for each distinguished
factor cancel by its cycle equation after summation.
The image is $n!$ times the wedge of the degree-one images.
One may multiply the first entry by any lift of a coefficient
in $R$. By divisibility in the target this proves surjectivity.

Finally $R$ maps onto $W_\infty(\overline{\F}_p)$ by taking
one factor and a residue place on $k_p$. The fraction field of this Witt ring
contains $\Q_p$. A transcendence basis of $\Q_p/\Q$ has
cardinality $2^{\aleph_0}$ by counting rational functions and
algebraic elements. Scale its members individually by powers
of $p$ into $\Z_p$ and lift them to $R$. The wedges indexed
by $n$-element subsets of these elements are linearly independent
after mapping to that fraction field, by extending to a
transcendence basis in characteristic zero. The shuffle cycles
above provide the lower bound. The upper bound follows from
$D\subset B^\Gamma$ and the bar resolution.
Derived completion
retains just the ordinary ring by the coefficient sequences
and its $p$-adic completeness.
\end{proof}

\subsection{The zero-time twist}\label{nf:zero}

One may ask for the integral analogue of
Corollary~\ref{fl:inertia} at time zero. We give it separately,
since the convergence of $u^n z$ used for a positive return
no longer holds. In particular reduction at every finite
precision alone would not prove the assertion about the
algebraic ideal.

\begin{theorem}\label{nf:inertia}
Let $s=1$ and $\sigma\ne1$. If at least two components of
$\sigma$ are nontrivial, $R(u)=0$. If only the component
at $p$ is nontrivial, $R(u)=R_p$ by the same quotient map
$\pi_p$, and \eqref{nf:kernel} holds. The conclusions of
Theorem~\ref{nf:derived} hold in both cases.
\end{theorem}

First, the separation argument of Lemma~\ref{nf:avoid} at
$s=1$ works at any set of primes $l$ for which $\sigma$ acts
nontrivially on the roots of order prime to $l$. At a new
branch all the conditions at primes having an earlier neighbour
are forced as before. At the other primes there are only
self-pairs. Choose the first coordinate in its prescribed
coset with $x_b\ne\sigma x_b$ in $B$. Indeed one can add
integer multiples of a fixed noninvariant root of unity
times a nonzero integer preserving the congruences. Among the
required primes outside the conductor at this step, only
finitely many lie below a prime dividing this difference.
For each such $l$ choose the second entry modulo $l$ equal to
a root of order prime to $l$ on which the action is nontrivial.
Thus the
two differences generate on all the required reductions.
This also works with the prescribed congruences of
Lemma~\ref{nf:approx} at an omitted prime. It proves the
empty case of the theorem.

Assume now that only the component at $p$ is nontrivial.
Work first in $A=A_p$. Put
$\delta=\sigma^{-1}-1$, $\mu=T-1$, $\lambda_i=\vartheta_p\phi^i$
and $J'=\ker(A\to W_\infty(k_p))$. Each $\lambda_i$ is
$G$-equivariant by \eqref{wt:actions}. For $b\ge0$ in
$\Z[1/p]$ use the powers $\tau^b$ defined by inverse
Frobenius and integer powers.

\begin{lemma}\label{nf:block}
There are three elements of $\tau A$ whose differences
under $\sigma^{-1}$ generate an ideal containing $\tau^{12}$.
\end{lemma}
\begin{proof}
We first show that arbitrary values
$y_i\in p^{5p^i}\widehat B_p$ for $i\ge0$ can be interpolated
by the $\lambda_i$ of a single element of $A$.
Set $b_{-1}=5$ and $b_i=b_{i-1}-2i/p^i$.
Since $\sum_{i\ge0}2i/p^i=2p/(p-1)^2\le4$,
all $b_i$ are at least $1$, and $b_i p^i$ is integral for $i\ge0$.
At step $i$ correct the partial sum by a multiple of
\[
           p^i\tau^{b_i}\prod_{0\le h<i}\phi^{-h}(d_p).
\]
Its earlier values vanish. Since $\lambda_i(\tau^{b_i})$
is $\vartheta_p(\tau)^{b_i p^i}$ and each of the $i$ factors
in the product evaluates to $p$, its value at $i$ generates
$(p^{2i+b_i p^i})=(p^{b_{i-1}p^i})$. This suffices since
every previous term at $i$ is divisible by that power, by
the decreasing exponents $b_h$. Surjectivity of $\lambda_i$
gives the correction and $p$-adic completeness gives the sum.

We also have
\[
                  \bigcap_{i\ge0}\ker\lambda_i=\mu A .
\]
Indeed $\ker\lambda_i=\phi^{-i}(d_p)A$, so an element on the
left is divisible by
$\prod_{i=0}^{m-1}\phi^{-i}(d_p)$ for every $m$, since the
earlier factors have nonzero regular values at any later
index. Modulo $p$ these products are $\bar\mu^{1-p^{-m}}$.
Divisibility by all of them implies divisibility by $\bar\mu$
in $H_p$. In the presentation of Proposition~\ref{wt:fontaine},
$H_p$ is the $z$-adic completion of $k_p[z^{1/p^\infty}]$
with $z=\bar\mu$. Divisibility by $z^{1-p^{-m}}$ for every
$m$ kills the coefficient at each exponent strictly below one.
The remaining series can be divided by $z$, since shifting
its exponents down by one preserves finiteness of the support
below any fixed bound.
Lifting this divisibility modulo $p$, subtract a multiple of
$\mu$ and divide by $p$. The result still belongs to all
the kernels since $\lambda_i(\mu)=0$ for $i\ge0$ and their
targets are torsion-free. Iteration proves the equality.

Choose a $p$-power root $\zeta$ moved by $\sigma$.
The nonzero difference $\delta\zeta$ divides $p$ in $B$.
Use the interpolation just proved to choose $a,b\in A$ with
\[
       \lambda_i(a)=p^{5p^i}\zeta,\qquad
       \lambda_i(b)=
          \frac{\lambda_i(\tau^{11})}{p^{5p^i}\delta\zeta}
                       \quad(i\ge0).
\]
Indeed the second expression belongs to
$p^{6p^i-1}\widehat B_p\subseteq p^{5p^i}\widehat B_p$.
By equivariance $\tau^{11}-b\delta a\in\mu A$.
Write $\sigma_p^{-1}-1=p^r v$ with $v\in\Z_p^\times$.
For $z=T^{1/p^r}$ we have
$\delta z=z(T^v-1)$, a unit times $\mu$. Indeed
$\mu=(T^{1/p}-1)d_p$, so the binomial series
$T^v=(1+\mu)^v$ converges in the mixed topology and its
linear coefficient $v$ is a unit. The identity follows by
applying every $\lambda_i$, $i\in\Z$, since at a $p$-power
root the exponent is read modulo its order. These evaluations
are jointly injective by Theorem~\ref{wt:complete}.
Consequently $\tau^{11}\in(\delta a,\delta z)$.
Use
$\tau\delta a=\delta(\tau a)-(\delta\tau)\sigma^{-1}(a)$
and the same formula for $z$. The three required elements
are $\tau,\tau a,\tau z$.
\end{proof}

\begin{lemma}\label{nf:alternate}
Every element of $J'$ belongs to an ideal generated by at most
six differences $\delta z$ with $z\in J'$.
\end{lemma}
\begin{proof}
Put $m=12$. For $t=\tau^{1/p^a}$ with $a\ge0$, apply
$\phi^{-a}$ to Lemma~\ref{nf:block}. We obtain a row $F(t)$
of three differences of elements of $tA$, with
\[
           F(t)\in(tA)^3,\qquad F(t)v(t)=t^m
\]
for a column $v(t)$ over $A$. Here $\sigma$ preserves $(t)$.
The union of the $t^{3m}A$ is $p$-adically dense in $J'$.
Indeed each digit $z$ of an element of $J'$ in its
Teichm\"uller expansion has some power divisible by $\bar d_p$.
For any finite list of digits and all sufficiently large $a$
we have $z^{p^a}\in\bar d_p^{3m}H_p$ throughout the list.
Applying inverse Frobenius and taking Teichm\"uller lifts
gives $[z]\in t^{3m}A$. Thus one can approximate to any
fixed $p$-adic precision while taking $a$ arbitrarily large.

We combine the rows into two alternating sums, controlling
the denominators in solving the resulting linear equations.
Set $r_0=0$, $r_i=4^i$ for $i>0$, $R_i=\sum_{h=0}^i r_h$
and $N_i=2R_{i+1}$. Choose successively $t_i$ of the above
form with $t_{i-1}\in t_i^{2m} A$ for $i>0$. We will impose
further conditions on $t_i$ below. Form the row of length six
\[
 G_i=\left(
     \sum_{\substack{h\le i\\h\ {\rm even}}}p^{r_h}F(t_h),
     \sum_{\substack{h\le i\\h\ {\rm odd}}}p^{r_h}F(t_h)
     \right).
\]
Call the block of parity $i$ the current block. We claim
\begin{equation}\label{nf:pivot}
       G_i V_i=p^{R_i}t_i^m
\end{equation}
for a column $V_i$ whose other block is divisible by $t_i^m$.
At $i=0$ use $v(t_0)$ and zero. Given this claim at $i-1$,
the change in $G_i V_{i-1}$ from the previous value belongs
to $p^{r_i} t_{i-1}^m A$ since the block now changed was
the other block. As $r_i>R_{i-1}$, scaling $V_{i-1}$ by a
unit gives a column $V'$ with
\[
              G_i V'=p^{R_{i-1}} t_{i-1}^m .
\]
Apply the current block to $p^{R_{i-1}}v(t_i)$. This gives
the desired value in \eqref{nf:pivot} plus an error divisible
by $p^{R_{i-1}}t_{i-1}^{2m}$, since the older terms in this
block, if present, are divisible by $t_{i-2}$. Subtract
a multiple of $V'$ with coefficient in $t_{i-1}^m A$ to
remove the error. The other block is then divisible by $t_i^m$
as asserted.

For $x\in J'$ choose $t_0$ with
$x\in t_0^{3m}A+p^{N_0}A$. Use \eqref{nf:pivot} to get a
column $Y_0$ divisible by $t_0^{2m}$ with
$x-G_0Y_0\in p^{N_0}A$. Inductively suppose
\[
       Y_{i-1}\in(t_{i-1}^{2m}A)^6,\qquad
       x-G_{i-1}Y_{i-1}=p^{N_{i-1}} e,\qquad e\in J'.
\]
Here $e\in J'$ follows from torsion-freeness of the quotient.
Choose $t_i$ so that in addition to the earlier condition
\[
               e\in t_i^{3m}A+p^{N_i-N_{i-1}}A .
\]
The change from $G_{i-1}Y_{i-1}$ to $G_iY_{i-1}$ belongs
to $p^{r_i} t_{i-1}^{2m} A$. Cancel it by adding a multiple
of $V'$ with coefficient in
$p^{r_i-R_{i-1}} t_{i-1}^m A$. To represent
$p^{N_{i-1}}e$ modulo $p^{N_i}$, add a multiple of $V_i$
with coefficient in $p^{N_{i-1}-R_i}t_i^{2m} A$ by
\eqref{nf:pivot}. Since $t_{i-1}^m A\subset t_i^{2m}A$,
this gives $Y_i$ divisible by $t_i^{2m}$
with $x-G_iY_i\in p^{N_i}A$.

Both exponents $r_i-R_{i-1}$ and $N_{i-1}-R_i$ tend to
infinity. Thus the columns converge $p$-adically, and so
do the two sums of rows. The limiting entries of the rows
are still differences of elements in $J'$ by continuity,
using the same sums on their preimages. Taking limits proves
the lemma.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{nf:inertia}]
Take $x\in K=\ker\pi_p$. Apply Lemma~\ref{nf:alternate}
in each factor of $D^\wedge_p$ to $\rho(x)$. The uniform
bound of six permits us to use six differences in the
product. Lift their arguments to $D$ modulo $\tau^{12}$
by Lemma~\ref{nf:approx}. These lifts belong to $K$ and
their differences suffice up to a multiple of $\tau^{12}$
since $\sigma$ preserves $(\tau)$. Also lift the three
arguments of Lemma~\ref{nf:block} modulo $\tau^{13}$.
Their differences still generate an ideal containing
$\tau^{12}$ over the product, since a combination giving
$\tau^{12}$ modulo $\tau^{13}$ gives a unit times $\tau^{12}$.

Use the separation at the beginning of this subsection with
the two functions prescribed zero modulo $\tau$ at $p$.
Their differences generate over all the other completions.
As in Theorem~\ref{nf:twist}, Lemma~\ref{nf:ideal} now applies
and gives \eqref{nf:kernel}. The surjection to $R_p$ is the
one already constructed, on which the inertia action is
trivial. The proof of Theorem~\ref{nf:derived} uses only
the quotient and \eqref{nf:kernel}, so applies unchanged.
\end{proof}

\begin{corollary}\label{nf:idempotent}
The ideal $K=\ker\pi_p$ satisfies $K^2=K$ as an algebraic
ideal. The closed immersion $Z_p\to X$ is formally \'etale.
It is nonflat, and its ideal is not finitely generated.
\end{corollary}
\begin{proof}
Choose any nonidentity inertia element at $p$.
In Lemma~\ref{nf:alternate} the limiting column has entries
in $J'$ since each approximating column has this property
and $J'$ is $p$-adically closed. Thus every element of $J'$
is a sum of six products of pairs of elements of $J'$.
The same is true in the product of the kernels over the
labels of $D^\wedge_p$.

Given $x\in K$, take such an expression for $\rho(x)$ and
lift both entries of each product to $D$ modulo $\tau^2$ by
Lemma~\ref{nf:approx}. They belong to $K$. Adjoin the square
of a lift $g$ of $\tau$ modulo $\tau^2$. Its image is a
unit times $\tau$ on the completed product, so $g^2$ generates
$(\tau^2)$ there. In particular $g\ne0$, since
$\vartheta_p(\tau)$ generates $(p)$.
Thus the resulting ideal contains $x$ over $D^\wedge_p$.
Adjoin also the squares of the two differences in $K$
generating at all the other primes as in the proof of
Theorem~\ref{nf:twist}. Lemma~\ref{nf:ideal} puts $x$ in
the resulting ideal over $D$, which is contained in $K^2$.

For a map from $D$ to a ring with a nilpotent ideal, if the
map modulo that ideal kills $K$, the map itself kills $K$
since $K=K^n$ for every $n\ge1$. This gives the unique lifting
property. Finally $K$ is proper and contains the nonzero
element $g$. Since $D$ is a domain by Theorem~\ref{amb:flat},
its quotient by $K$ is nonflat and $K$ cannot be finitely
generated. Indeed finite generation and $K=K^2$ would give
an annihilator of $K$ congruent to $1$ modulo $K$ by the
determinant argument.
\end{proof}

\section{Norm rescaling and the periodic locus}\label{nr:sec}

The periodic orbits on the marked branches admit a description
without adjoining a time coordinate. We recover time from
real-valued seminorms on the reduction of the integral order
and construct these seminorms by a limit from characteristic
zero. The comparison concerns spaces with an action. It makes
no assertion about categories of sheaves on a Gestalt.

Let $\mathcal N(D)$ consist of continuous multiplicative
seminorms on $D$ with values in $\R_{\ge0}$, normalized by
$|0|=0$, $|1|=1$ and satisfying the ordinary triangle inequality.
Continuity refers to the branch topology. Give the set the
topology of pointwise convergence. On nonarchimedean seminorms
we have a real flow
\[
              r_t|\cdot|=|\cdot|^{\exp t}.
\]
It commutes with the actions by precomposition with $\psi_s$
and with $\sigma\in G$. In this convention the action of
$\sigma$ on a prime ideal $\lambda$ is $\lambda\mapsto
\sigma^{-1}\lambda$, also on the marked suspension. On all
seminorms the contractions $t\le0$ are defined. A nonconstant
periodic orbit below means one with a least positive period.
We keep the place of $B$ as a label.

\subsection{The tilted coordinate}

Put $\mathcal P_p=\Sp k_p$ with its profinite topology. Its
points are primes of $B$ above $p$, and its open and closed
sets come from the finite prime-to-$p$ cyclotomic stages.
For $\lambda\in\mathcal P_p$ use its residue field
$\kappa(\lambda)$. All its nonzero elements have absolute
value one.

\begin{lemma}\label{nr:chart}
With $z=T-1$ there is a topological isomorphism
\[
  H_p=A_p/p\ \simeq\
      \left(k_p[z^{1/p^\infty}]\right)^\wedge_{(z)} .
\]
The coefficient inclusion is the unique lift of $k_p$
through the residue map, and $z^{1/p^n}=T^{1/p^n}-1$.
\end{lemma}
\begin{proof}
The computation with the quotients by the successive powers
of $z^{(p-1)/p}$ in Proposition~\ref{wt:fontaine} proves the
formula with its topology. On $k_p$ the coefficient inclusion
is $b\mapsto(\mathrm{Fr}^{-n}b)_{n\ge0}$ in the inverse limit.
It is unique over the residue map since roots of unity of order
prime to $p$ lift uniquely across a nil ideal and then across
a complete adic ideal by the simple-root criterion.
\end{proof}

Each series has only finitely many nonzero terms below any
fixed exponent bound. Write $\nu_\lambda(f)$ for the least
exponent with nonzero coefficient at $\lambda$, or $+\infty$
if there is none. For $0<\rho<1$ put
$|f|_{\lambda,\rho}=\rho^{\nu_\lambda(f)}$, with
$\rho^{+\infty}=0$. At $\rho=0$ take the trivial norm on
the constant term at $\lambda$, with zero sent to zero.

\begin{theorem}\label{nr:class}
The subspace $\mathcal N_p(D)$ where $|p|=0$ is
homeomorphic to
\[
             \Gamma_p\times\mathcal P_p\times[0,1).
\]
Here the first factor is discrete. A triple $(c,\lambda,\rho)$
acts by taking the component $c$ of $D/p$ and then
$|\cdot|_{\lambda,\rho}$. The actions for $s=p^j u$,
$u\in\Gamma_p$, are
\[
 a_s(c,\lambda,\rho)=(cu,\lambda,\rho^{p^j}),\qquad
 r_t(c,\lambda,\rho)=(c,\lambda,\rho^{\exp t}).
\]
On the locus $0<\rho<1$ the quotient by $\Gamma$ is therefore
\begin{equation}\label{nr:circle}
          \mathcal P_p\times(\R/(\log p)\Z).
\end{equation}
The coordinate on the circle is $\log(-\log\rho)$ modulo
$\log p$. The action of $G$ is on $\mathcal P_p$ alone.
As $p$ varies these are all the nonconstant periodic orbits
in the nonarchimedean part of $\mathcal N(D)/\Gamma$.
\end{theorem}
\begin{proof}
A seminorm trivial or bounded by one on the integers satisfies
the ultrametric inequality, by the binomial formula applied
to large powers. If a continuous seminorm on $D$ is unbounded,
its kernel contains the ideal of vanishing on some finite list
of branches. Indeed this ideal can be made to have all norms
less than one by continuity. Multiplication by arbitrary
elements then forces its norm to be zero. The seminorm factors
through $D_S$ for such a list, hence through one $B_s$, since
the product of the branch ideals vanishes in $D_S$ and a
multiplicative kernel is prime. If the integers have norm
at most one, integrality gives the same bound on cyclotomic
integers. This excludes unbounded nonarchimedean seminorms.
A bounded multiplicative seminorm takes values at most one,
by taking powers.

In the branch quotient topology,
$D/p=\prod_{c\in\Gamma_p}H_p$ with the product topology.
Indeed the images of the finite vanishing ideals are exactly
the kernels of $D/p\to D_S/p$, by lifting corrections in
$pD_S$ through $D\to D_S$. On each orbit rescale to the
central one and take $S_N=\{p^i:-N\le i\le N\}$. The ideals
$(p)+K_{S_N}$ and $(p)+I^h$ form cofinal systems by the two
inclusions in the proof of Theorem~\ref{wt:complete} after
reduction modulo $p$. This gives the stated product of
$z$-adic topologies. A continuous seminorm on this product
selects a single factor. The complementary idempotent of
some finite subproduct has norm less than one, hence zero,
and exactly one idempotent of the remaining factors has norm
one. On this factor the coefficients determine $\lambda$ and
$|z|=\rho<1$, since $z$ is topologically nilpotent. For
positive $\rho$ the nonzero terms after residue evaluation
have different norms, giving exactly the formula in the
theorem. For $\rho=0$ the formula holds first on polynomials
and then by continuity. Conversely the leading exponents
add under multiplication and give the claimed continuous
seminorms.

The selected factor and the coefficient point are detected
by idempotents. The radius is detected by $z$ in the selected
factor. Conversely each evaluation is continuous in these
parameters since it is locally a uniform limit of polynomial
evaluations on radii bounded away from $1$. This proves the
homeomorphism. The action formulas follow from
\eqref{wt:actions} and perfectness. Under $G$, $z$ goes to
$(1+z)^{\sigma_p}-1$, which has the same radius by its unit
linear coefficient. This gives \eqref{nr:circle}.

At a periodic orbit with nonzero return time the restriction
to $\Z$ is unchanged by raising to a power different from
one. Its values are therefore zero or one. If it has zero
kernel on $\Z$, it is trivial there. Choose a finite list
$S$ such that the ideal of vanishing on $S$ has norms below
$1/2$. For $x$ in this ideal and $\varepsilon>0$ enlarge
to $S'$ on which vanishing forces norm below $\varepsilon$.
By the conductor bound at $S'$ there is $y\in D$ with value
zero on $S$ and a common nonzero integer $m$ on the other
members of $S'$. Hence $|mx-xy|<\varepsilon$ and
$|m-y|=1$, so $|x|<\varepsilon$. Thus the seminorm factors
through a branch. Every nonzero cyclotomic integer divides
a nonzero integer by the field norm at a finite stage.
Boundedness forces its norm to be one. This orbit is constant.
In the remaining case the kernel on $\Z$ is $(p)$, already
treated. The radius $\rho=0$ again gives constant orbits.
\end{proof}

The criterion concerns periods of norm rescaling. For example
the geometric points of characteristic zero in
Corollary~\ref{nf:dense} are periodic under the corrected
powers. Such a period alone imposes no rescaling of the norm
on the integers.

\subsection{The open set at a finite prime}

Write $\mathcal N_{\rm cont}(A_p)$ for the space of
multiplicative seminorms continuous for the $(p,d_p)$-adic
topology, with the topology of pointwise convergence. Write
$x_c^{\rm loc}$ for the component of $x\in D$ in $A_p$ with
label $c$, to distinguish it from the branch value.

\begin{proposition}\label{nr:open}
Restriction along $x\mapsto x_c^{\rm loc}$ gives a homeomorphism
\[
 \Gamma_p\times\mathcal N_{\rm cont}(A_p)
 \ \longrightarrow\ \{v\in\mathcal N(D):v(p)<1\}.
\]
The quotient of this open set by $\Gamma$ is
$\mathcal N_{\rm cont}(A_p)/\phi^\Z$, where $\phi$ acts by
precomposition. The homeomorphism respects norm rescaling.
\end{proposition}
\begin{proof}
For $v(p)<1$ expansion in base $p$ bounds $v$ on the integers
by $\max_{0\le i<p}v(i)/(1-v(p))$. By taking powers we get
the bound one, hence the ultrametric inequality. As in
Theorem~\ref{nr:class}, $v$ is bounded by one on $D$. It
extends uniquely to the uniform $p$-adic completion, since
$v(x)\le v(p)^m$ for $x\in p^mD$.

The extension is continuous for the product of the mixed
topologies as well. Given $\varepsilon>0$ choose a finite
set $S$ on whose vanishing ideal $v<\varepsilon$, and choose
$m$ with $v(p)^m<\varepsilon$. If a completed element dies
in $D_S/p^mD_S$, represent it modulo $p^m$ by an element of
$D$. Correct this representative by a member of $p^mD$ to
make it vanish on $S$. The norm of the new representative
and that of the error are both below $\varepsilon$. These
kernels are open for the product topology by
Theorem~\ref{wt:complete}. The idempotent argument of
Theorem~\ref{nr:class} now selects a single factor.

Conversely a continuous seminorm on a chart has $w(p)<1$
since $p^m\to0$, and restricts continuously to $D$ by
\eqref{wt:piso}. The two procedures are inverse by density
of $D$ in the completed product. To see continuity of the
inverse, restrict first to $v(p)\le b<1$. Evaluation at
any completed element is then a uniform limit of evaluations
from $D$.
Indeed approximation modulo $p^m$ gives an error at most
$b^m$. As before the factor idempotents detect the discrete
label. This proves the homeomorphism. The action formula
\eqref{wt:actions} gives a transitive permutation of the
labels with stabilizer $p^\Z$ acting on the central factor
by powers of $\phi$. This proves the quotient assertion.
\end{proof}

\subsection{The limit from characteristic zero}

The origin of time in \eqref{nr:circle} can be fixed using
the normalization $|p|_\lambda=p^{-1}$ at the place of
$B$ indexed by $\lambda$. Use the valuation $v_\lambda$
normalized by $v_\lambda(p)=1$. On $\widehat B_p$ we evaluate
it via the map to the completion of $\operatorname{Frac}(B)$
at $\lambda$, allowing $+\infty$ on the kernel.

\begin{theorem}\label{nr:limit}
For every $x\in D$, $\lambda\in\mathcal P_p$, $c\in\Gamma_p$
and $t\in\R$,
\begin{equation}\label{nr:formula}
 \lim_{n\to\infty}
      |\theta_{cp^{-n}}(x)|_\lambda^{\,p^n\exp t}
 = \big|x_c^{\rm loc}\bmod p\big|_{\lambda,\rho(t)},\qquad
           \rho(t)=p^{-p\exp(t)/(p-1)} .
\end{equation}
For each $n\ge1$ the absolute error is at most
$p^{-p^n\exp t}$, with equality for $x=p$. Thus convergence
is locally uniform in $t$, uniformly in $x,c,\lambda$.
The positive radii all occur.
With this choice of origin the periodic marked orbits in
Theorem~\ref{fl:period} and the orbits of
\eqref{nr:circle} at $p$ are homeomorphic, equivariantly for
real translation and for $G$.
\end{theorem}
\begin{proof}
For $Z=T-1\in A_p$ one has
\[
  \vartheta_p\phi^{-n}(Z)=\zeta_{p^n}-1,\qquad
  v_\lambda(\zeta_{p^n}-1)=\frac{p}{p-1}\,p^{-n}
                         \quad(n\ge1)
\]
with the above normalization. Lift the monomial $z^{m/p^j}$ by
$(T^{1/p^j}-1)^m$. Its valuation after evaluation, multiplied
by $p^n$, is exactly $mp^{-j}p/(p-1)$. Coefficients in $k_p$
may be lifted through $W_\infty(k_p)\to A_p$ induced by the
coefficient inclusion in Lemma~\ref{nr:chart}. A Teichm\"uller
coefficient with nonzero residue at $\lambda$ has norm one
after every evaluation, and one with zero residue there
evaluates to zero. Indeed use the idempotent of its support
at a finite étale stage, which is preserved by Frobenius,
and invert the coefficient on that support. Distinct surviving
exponents give distinct valuations.

Take any $a\in A_p$ and set $M=(p-1)p^{n-1}$. Lift the finite
sum of terms of $a\bmod p$ of exponent $<M$ as above. The
error belongs to $pA_p+Z^M A_p$. Its valuation after
evaluation and multiplication by $p^n$ is at least
$\min(p^n,Mp/(p-1))=p^n$. If a term of the finite sum
survives at $\lambda$, its least scaled valuation is strictly
less than $p^n$. The two norms then agree exactly. If no term
survives, both norms lie in $[0,p^{-p^n\exp t}]$. This gives
the bound for every $a$, hence for $a=x_c^{\rm loc}$ by
\eqref{wt:actions}. Taking $x=p$ gives the asserted equality.

On the central label send the marked point $(\lambda,t)$
to $(1,\lambda,\rho(t))$ modulo $\Gamma$. The marked subset
of $\Sp(D/p)$ is the disjoint union of copies of
$\mathcal P_p$, one inside each open and closed labelled
factor. Within a label all powers of $p$ give the same
underlying marked subset by Theorem~\ref{fl:period}.
Consequently one can take the representative with label $1$
and divide by the residual $p^\Z$-action. On this label
$t\mapsto\rho(t)$ is a homeomorphism onto $(0,1)$ and
$\rho(t+\log p)=\rho(t)^p$. Thus the map descends to an
equivariant homeomorphism, since quotient maps by group
actions are open and give the quotient topology also on
invariant subspaces.
\end{proof}

In the norm quotient the class of the branch seminorm
$|\theta_c(\cdot)|_\lambda$ at times $n\log p+t$ therefore
converges to the indicated periodic point, since $cp^{-n}$
and $c$ differ by the action of $\Gamma$. The circle
coordinate $\log(-\log\rho(t))$ differs from $t$ by the
constant $\log(p\log p/(p-1))$. After subtracting this constant we have
the time coordinate of
Theorem~\ref{ci:open} for $V=\Sp\F_p$. Indeed $\eta(p)$
acts on the coefficients by Frobenius, fixing every
underlying prime $\lambda$, and preserves the radius.
Thus the corrected return also sends $\rho$ to $\rho^p$.
At radius zero rescaling fixes the point. In the whole
quotient this point is in
the closure of the class of every positive radius at the
same place, by iteration of $\rho\mapsto\rho^p$.

\subsection{The packet of a rational prime}\label{dp:packetsec}

Set $M_p=\mu_{p'}(\C)$, the roots of unity of order prime
to $p$, and
\[
 U^{(p)}=\prod_{\ell\ne p}\Z_\ell^\times,\qquad
 C_d=\overline{\langle p^d\rangle}\ \subset U^{(p)},
 \qquad L=\log p .
\]
In this subsection and the next $C_d$ is a closed subgroup.
The superscript in $U^{(p)}$ distinguishes this group from a
return operator. Write $k_\lambda=\kappa(\lambda)$ for
$\lambda\in\mathcal P_p$. Reduction induces isomorphisms
\[
  r_\lambda:M_p\xrightarrow{\sim}k_\lambda^\times,\qquad
  \chi_\lambda=r_\lambda^{-1}.
\]
Indeed, at every order $n$ prime to $p$, the $n$ roots remain
distinct by separability, and every nonzero element of the
algebraic closure of $\F_p$ has such an order. The roots of
$p$-power order reduce to $1$.

\begin{lemma}\label{dp:torsor}
The set of places $\mathcal P_p$ is naturally identified with
the isomorphism classes of pairs $(k,\chi)$, where $k$ is an
algebraic closure of $\F_p$ and $\chi:k^\times\to M_p$ is
a group isomorphism. Isomorphisms of pairs are field isomorphisms
respecting the characters. For a fixed $k$ take the quotient
of the pointwise topology by $\Aut(k)$. This gives the profinite
topology of $\mathcal P_p$. In particular after choosing one
pair,
\[
                 \mathcal P_p\simeq U^{(p)}/C_1 .
\]
\end{lemma}
\begin{proof}
The map sends $\lambda$ to $(k_\lambda,\chi_\lambda)$.
Conversely send a root of unity to the inverse image under
$\chi$ of its prime-to-$p$ part. This defines a ring map
$B\to k$. In fact a primitive root of order $p^a n$,
$p\nmid n$, maps to a primitive $n$th root, which is a zero
of the reduction of $\Phi_{p^a n}$. For $a>0$ the reduction
is $\Phi_n^{p^{a-1}(p-1)}\bmod p$ by the cyclotomic identity.
The maps at the finite stages agree on overlaps. The map is
onto, and its kernel recovers the place. These operations
are mutually inverse.

For fixed $k$ the character isomorphisms form a torsor
under $\Aut(M_p)=U^{(p)}$ with its profinite topology.
Prescribing any finite list of roots is an open and closed
condition. In particular taking the kernel on a finite
cyclotomic stage is continuous. The image of $\Aut(k)$
is $C_1$, by Frobenius on the finite subfields. A continuous
bijection from the resulting compact quotient to the Hausdorff
space of places is a homeomorphism.
\end{proof}

After lifting the points to $\Sp B$, the restrictions of
these particular characters to the original roots of unity
are all the same projection $\mu_\infty\to M_p$.
The evaluations of Proposition~\ref{wd:evaluation} at stage
one therefore agree for all the lifts. To recover the place
one must retain the residue field and the inverse reduction
together.

Write $\Delta_x$ for the packet of a closed point $x$ in
\eqref{dp:susp}. We distinguish its \emph{parameter topology},
obtained by suspending the injective characters with just the
$p$-power identifications, from its subspace topology in the
full quotient. More precisely, for $q=\#\kappa(x)=p^d$ let
$\Omega$ be an algebraic closure of $\kappa(x)$ and put
\[
  I_x=\operatorname{Isom}_{\rm gp}(\Omega^\times,M_p)
                     /\Gal(\Omega/\kappa(x)),\qquad
  \Delta_x^{\rm par}
    =(I_x\times\R)/\big((\chi,b)\sim(\chi^p,b-L)\big).
\]
Here and below $\chi^p$ means raising character values to
the $p$th power. In coordinates $I_x$ is a torsor for
$U^{(p)}/C_d$, and $\chi\mapsto\chi^p$ has order $d$ on
every orbit. The latter follows since $\Aut(\Omega)$ is
procyclic, acts faithfully on $\Omega^\times$, and its
subgroup fixing $\kappa(x)$ has index $d$. The parameter
space is compact Hausdorff, as is also seen by taking the
quotient of $I_x\times(\R/dL\Z)$ by this finite cyclic action.

\begin{theorem}[Two topologies on the periodic packet]\label{dp:coarse}
For the full monoid, and for each of the three character
classes of Section~\ref{dp:conventions}, the natural map
\[
                 \Delta_x^{\rm par}\longrightarrow\Delta_x
\]
is a continuous equivariant bijection. The subspace topology
on $\Delta_x$ is indiscrete. In particular for $X_0=\Sp\Z$
one obtains
\begin{equation}\label{dp:base}
  \mathcal P_p\times(\R/L\Z)
      \xrightarrow{\ \sim\ }\Delta_p^{\rm par}
      \longrightarrow\Delta_p,\qquad
        (\lambda,t)\longmapsto[\chi_\lambda,t].
\end{equation}
The first arrow is an equivariant homeomorphism in the
time coordinate of \eqref{nr:formula}. The second has no
continuous inverse.
\end{theorem}
\begin{proof}
Choose a lift $\tilde x$ to the normalization. Its residue
field is an algebraic closure of $\kappa(x)$ and the stabilizer
induces the full residue Galois group. Deninger's description
\cite[eqs.~(32)--(39)]{Den} therefore gives precisely $I_x$
on the injective locus. To see the bijection, any character
over $x$ has finite cyclic kernel, say of order $n$, with
$p\nmid n$. It factors uniquely as an injective character
after the $n$th power. In the suspension one absorbs that
power, and any stage denominator, in the time variable.
Two injective representatives related by $F_{m/n}$ have
equal kernels after applying $F_m$ to one and $F_n$ to the
other, up to residue conjugation. Thus the prime-to-$p$
parts of $m,n$ are equal. Cancel this common factor by
injectivity of the power operators on character classes,
as in \cite[\S3]{Den}. The only remaining identifications
are the indicated powers of $p$. Pointwise evaluation on
the fixed lift shows continuity before passage to both
quotients. This also proves the first assertion without
any choice of a splitting of $I_x\to I_x/\langle p\rangle$.

For the topology take any two representatives $(\chi,b)$,
$(\chi',b')$ on the same lift. Write $\chi'=\chi^a$ with
$a\in U^{(p)}$. Choose a sequence $M_i$ of integers prime
to $p$, cofinal among integers prime to $p$ under divisibility,
each dividing the next.
Choose $n_i$ with $p^{n_i}/M_i\to\infty$ and a positive
integer $m_i$ such that
\[
    m_i\equiv a p^{n_i}\pmod{M_i},\qquad
    s_i=m_i/p^{n_i}\longrightarrow e^{b-b'}.
\]
Rounding to the indicated progression suffices. On the residue
field the $p$th power is invertible. Hence $F_{s_i}\chi$
is a first-stage character, obtained by first taking the
unique $p^{n_i}$th roots and then raising to $m_i$.
It has finite kernel. On every fixed finite subgroup its
values eventually agree with $\chi'$. Consequently
\[
              (F_{s_i}\chi,b-\log s_i)\longrightarrow
                                  (\chi',b')
\]
in the character and time space before suspension.
All the terms project to the same point of $\Delta_x$.
The closure of each singleton is therefore the whole packet,
as claimed. The use of noninjective characters in the
approximating sequence allows shifts beyond the discrete
subgroup $L\Z$ available to injective representatives.
For $x=(p)$ the
permutation on $I_x$ is trivial, so Lemma~\ref{dp:torsor}
gives \eqref{dp:base}.
\end{proof}

In particular the circle measure used for orbital traces
will be taken in the time parametrization. The ambient
subspace topology alone cannot recover the continuous
functions on an individual parameter circle. This example
also explains the importance of the direction of the
continuous bijections in \cite[Theorem~7.10]{Den}.

\subsection{An extension to mixed characteristic for the base}
\label{dp:mixedsec}

The comparison \eqref{dp:base} concerns the part where $p$
vanishes. One can ask for a map on the open neighbourhood
of Proposition~\ref{nr:open}. To formulate the answer let
$\mathcal N^\circ$ be the complement of the fixed points
of real time in the nonarchimedean norm quotient
$\mathcal N(D)_{\rm na}/\Gamma$. Its part over $p$ consists
of the positive radii of \eqref{nr:circle} and all points
with $0<v(p)<1$, where $v$ denotes a seminorm. As $p$ varies, the sets
$\{v(p)<1\}\cap\mathcal N^\circ$ are pairwise disjoint
and open in $\mathcal N^\circ$. Indeed the
condition $v(p)<1$ excludes $v(l)<1$ for every other prime
$l$ by B\'ezout, and the proof of Theorem~\ref{nr:class}
shows that a norm trivial on $\Z$ is fixed after rescaling.

\begin{theorem}\label{dp:extension}
There exists a continuous time-equivariant map
\[
           \mathcal N^\circ\longrightarrow
                         \mathcal D_{E_f}(\Sp\Z)
\]
which restricts to \eqref{dp:base} on each characteristic-$p$
stratum and is injective on
the union of these packets with the classes of all the
branch norms $|\theta_1(\cdot)|_\lambda^u$, $u>0$.
On $0<v(p)<1$ the construction uses only the place and
$v(p)$. It depends on auxiliary choices. No time-equivariant
map to this target can be defined at a fixed point. In the
reverse direction every continuous equivariant map to the
nonarchimedean norm quotient sends each packet to a fixed point.
\end{theorem}
\begin{proof}
We first describe the place of a mixed characteristic point.
In Proposition~\ref{nr:open} evaluate the lifted idempotents of
$k_p$ in $A_p$. The values $0,1$ select a point
$\lambda(v)\in\mathcal P_p$. The lifts exist compatibly by
the coefficient map of Lemma~\ref{nr:chart} and Teichm\"uller
lifting. The lifted idempotents are fixed by $\phi$, since Frobenius
fixes idempotents of the residue ring and idempotent lifts
are unique on the complete chart.
Thus the label is continuous on the quotient and is unchanged
by time. On a branch it is its original place, by the
evaluation in Theorem~\ref{nr:limit}. On the mixed characteristic
part set
\[
                   u=-\log v(p)/\log p .
\]
This coordinate has $u>0$ and time $t$ multiplies it by $e^t$.

Fix a prolongation of the $p$-adic absolute value to
$\overline\Q$, with residue field $k$, and let $\mathcal U$
be its group of units. Choose an isomorphism
$\iota:k^\times\to M_p$. Choose compatible roots of $p$ to
split $\overline\Q^\times=p^\Q\times\mathcal U$. Also split
$\mathcal U=\mu_\infty\times W$ as abstract groups.
Indeed $\mathcal U$ is divisible, its torsion is divisible
and hence a direct summand, and $W$ is a countable rational
vector space. Embed $W$ into the circle by choosing real
angles for a rational basis which together with $1$ are
linearly independent over $\Q$, using $e(a)$ for angle $a$.
This embedding has no nontrivial torsion in its image.

Choose a continuous family $a_\lambda\in U^{(p)}$
representing the classes $(k,\iota^{a_\lambda})$ of
Lemma~\ref{dp:torsor}. Such a section exists. On a cofinal
tower of finite quotients choose representatives of the
cosets of the image of $C_1$ successively. Every representative
at the next stage can be adjusted to the earlier choice
by an element of $C_1$, since its images map onto one another.
The compatible finite choices give the required continuous
section. Define an injective homomorphism
$\chi_{\lambda,0}:\overline\Q^\times\to\C^\times$ by the following formulas.
\[
 \begin{array}{c|c}
  p^r & p^{-r}\\
  \zeta\in\mu_{p'} & \iota(\bar\zeta)^{a_\lambda}\\
  \zeta\in\mu_{p^\infty} & \zeta\\
  w\in W & \text{the chosen circle embedding of }w .
 \end{array}
\]
Its modulus is the fixed $p$-adic value. Here the algebraic
closure in characteristic zero is realized in $\C$.
The characters depend continuously on $\lambda$, with
only finitely many possible values on each fixed argument.

Send a mixed characteristic point to
$[\chi_{\lambda(v),0},\log u]$ in \eqref{dp:susp}.
This prescription is continuous there and respects time.
To prove injectivity on the indicated branches, suppose two
such character representatives become equal after a rational
power and Galois conjugation, with the respective time shifts.
The kernels on torsion after clearing the denominator show
that the power must be $1$, now using all roots of unity.
The times agree. Their moduli imply that the conjugation
must preserve the chosen place, so on its residue field
it acts by an element of the procyclic Frobenius group.
The prime-to-$p$ torsion values therefore give the same
class modulo $C_1$. This recovers $\lambda$. Moduli on
rational integers distinguish distinct primes, and the
support distinguishes characteristic zero from the packets.

It remains to check continuity across $v(p)=0$. We give the
argument since a limit of character values is more restrictive
than convergence of their moduli. Take any open set in
$\mathcal D_{E_f}(\Sp\Z)$ meeting $\Delta_p$. By
Theorem~\ref{dp:coarse} it contains the whole packet.
Above it there is a neighbourhood of $(\iota,0)$ on the
chosen residue field lift, where $\iota$ is extended by
zero. At the first stage it suffices to approximate values
on finitely many algebraic integers and keep time close to
zero. For the elements of positive valuation,
$\chi_{\lambda,0}^m$ tends to zero uniformly in $\lambda$
as $m\to\infty$.

For the remaining units $b_1,\ldots,b_h$ put
\[
  z=(\chi_{\lambda,0}(b_i))_i,\qquad
  z_*=(\iota(\bar b_i))_i\in(S^1)^h .
\]
Then $z_*$ belongs to the closed group generated by $z$.
Indeed each integral multiplicative relation on $z$ holds
on the $b_i$ by injectivity, and hence on $z_*$. This
characterizes the closed subgroup by separation by torus
characters. To recall the argument, if a point is outside
that subgroup, separate its coset from the subgroup by a
continuous function, approximate by trigonometric polynomials
and average over the subgroup. Only characters trivial on
the subgroup survive and at least one must separate the cosets.

For any prescribed neighbourhood of $z_*$, the integers
$m$ taking $z^m$ into it have bounded gaps. Translates of
its intersection with the closed group by powers of $z$
cover that group, so finitely many suffice. Only finitely
many tuples $z$ occur as $\lambda$ varies. We may thus take
$m=u+O(1)$ uniformly, for $u$ sufficiently large. The
representative
\[
             [\chi_{\lambda,0}^{m},\log(u/m)]
                  =[\chi_{\lambda,0},\log u]
\]
then belongs to the prescribed open set. This proves
continuity at every positive radius in characteristic $p$.
It also exhibits the nonuniqueness of limits in the target.

There are no fixed points in \eqref{dp:susp} for $E_f$
by \cite[Theorem~6.1]{Den}. Conversely the image of a
packet point under an equivariant map must have period
$\log p$ or be fixed. In the first case its whole orbit
would lie in the Hausdorff parameter space \eqref{nr:circle}.
A continuous map from the indiscrete orbit to that space
is constant, a contradiction.
\end{proof}

This extension compares flows. Many mixed characteristic
seminorms can have the same two labels. The construction
does not associate a residue character functorially to
every untilt or transport sheaves on the ambient spaces.

\subsection{The archimedean seminorms on the same ring}

For comparison the continuous archimedean seminorms on $D$
are exactly
\begin{equation}\label{nr:real}
       x\longmapsto|\iota\theta_s(x)|^\alpha ,
       \quad s\in\Gamma,\quad
       \iota:B\hookrightarrow\C,\quad 0<\alpha\le1,
\end{equation}
with $\iota$ taken modulo complex conjugation. In fact they
are unbounded on the integers, hence factor through a finite
list and then a branch as in Theorem~\ref{nr:class}. The
branch is unique since the kernel has characteristic zero.
The archimedean case of Ostrowski's theorem on number fields
gives the displayed expression at each finite stage,
with a common $\alpha$ determined by the restriction to $\Z$.
Compatible embeddings exist by compactness, and two choices
differ by at most complex conjugation, as is seen on a cofinal
tower containing $i$. Conversely all these seminorms are
continuous. After dividing by $\Gamma$ and $G$ the quotient
is homeomorphic to $(0,1]$. The coordinate
$\alpha=\log|2|/\log 2$ is continuous, and a continuous
inverse is obtained by fixing one branch and embedding in
\eqref{nr:real}. The contraction semigroup multiplies $\alpha$
by $\exp t$ for $t\le0$, so no further prime circle occurs.

This last description concerns real norms on the ring of
branches. Section~\ref{ar:sec} will use real jets at the
augmentation of the ambient group ring. The latter is a
different construction, as is already forced by
Theorem~\ref{nf:empty}.

\section{Open orbits and the trace on the circles}\label{ci:sec}

There is an intrinsic way to select the closed points in the
norm description. It uses openness of real orbits. This is
useful because the larger space also has periodic orbits
associated with generic points, which must not enter the
Euler product.

Fix a prime $p$, $\lambda\in\mathcal P_p$ and a separated
scheme $V$ of finite type over $\F_p$. Write
$k=\kappa(\lambda)$, an algebraic closure of $\F_p$. For an
affine open $\Sp R$ take the $z$-adic completion of
\[
  H_p\otimes_{\F_p}R^{\rm perf} .
\]
This is the completion in the radial coordinate of the
reduction of the canonical chart in Theorem~\ref{fl:count}.
Consider the continuous multiplicative seminorms with the
following three properties:
\begin{enumerate}
\item the coefficient point on $k_p$ is $\lambda$,
\item $0<|z|<1$,
\item every element of $k_p\otimes_{\F_p}R^{\rm perf}$
has norm zero or one.
\end{enumerate}
The third condition keeps precisely the directions having
trivial norm on their coefficient domain. It does not impose
a finiteness condition on that domain. Give this subspace
the evaluation topology and use restriction to glue on open
charts. Write $\mathcal Y_\lambda(V)$ for the result.
Precomposition with the corrected one-step operator
$\eta(p)^{-1}\mathrm{Fr}$ from \eqref{fl:correction} is a
homeomorphism $U$. Form the quotient
$\mathcal C_\lambda(V)=\mathcal Y_\lambda(V)/U^\Z$ with
its norm rescaling action.

\begin{theorem}\label{ci:open}
The space $\mathcal C_\lambda(V)$ is the mapping torus of
the endomorphism of $V_k$ induced by Frobenius of $V$, on
underlying points with the constructible topology, with
return time $\log p$ up to the orientation of the circle.
Its open real orbits are in canonical bijection with the
closed points $x$ of $V$. They are circles, of least positive
period
\[
                         \log\#\kappa(x).
\]
Their union is dense. These assertions are compatible with
change of $\lambda$ by $G$.
\end{theorem}
\begin{proof}
On the affine the coefficient seminorm specifies a prime
of $k\otimes_{\F_p}R^{\rm perf}$, equivalently a prime of
$k\otimes_{\F_p}R$ by perfection. Conversely such a prime
with the trivial norm on the residue field and a radius
$0<\rho<1$ gives the unique extension by the least-exponent
formula of Lemma~\ref{nr:chart}. Modulo $z^m$ the ring of the chart is the direct sum,
over exponents in $\Z[1/p]_{\ge0}$ below $m$, of copies of
$k_p\otimes_{\F_p}R^{\rm perf}$. This follows by tensoring
the truncated description in Lemma~\ref{nr:chart} over the
field. Thus the completion has the same restricted support
condition. Modulo the coefficient prime its leading
coefficients lie in a domain, so leading exponents add.
The strict inequality $0<\rho<1$ and continuity then force
the stated formula for series.

For a coefficient, the
two conditions that its norm be zero or one are open and
closed in this subspace. They generate the constructible
topology on the coefficient primes. Conversely each series
evaluation is continuous in this topology and the radius by
local uniform convergence of truncations, as in
Theorem~\ref{nr:class}. Localization at $g$ simply selects
the open and closed condition $|g|=1$. Thus globally
\[
 \mathcal Y_\lambda(V)=
      |V_k|_{\rm cons}\times\R,\qquad
                  t=\log\left(\frac{(p-1)(-\log\rho)}{p\log p}\right).
\]
The two parts of the correction act on $k$ by inverse powers
which cancel. On $R^{\rm perf}$ only Frobenius acts. On the
radius the operator sends $\rho$ to $\rho^p$. Thus the
quotient identifies $(y,t)$ with $(\mathrm{Fr}_{V,k}y,
t+\log p)$ as asserted. In particular its positive return on
the transversal uses the inverse permutation.

The closed points of $V_k$ are isolated in this topology
by finite generation of their ideals locally. They are
dense since every nonempty constructible subset contains
a closed point, by the Nullstellensatz applied on a
nonempty locally closed subset. Frobenius preserves this
set. Every open orbit must therefore contain a closed point
on the transversal, and conversely each orbit of a closed
point is open. The points over a given closed point $x$ of
$V$ are the embeddings of its finite residue field in $k$.
They form one Frobenius cycle of length $\deg x$, giving
the asserted period. Every $k$-point lies over a closed
point of $V$ because its coordinates lie in a finite field.
Transport of the residue field by $G$ transports these
cycles. The time coordinate is preserved, proving the last
assertion.
\end{proof}

For the affine line the generic point of the geometric
fibre is fixed on the transversal. Its orbit has period
$\log p$ but is not open. In contrast $V(\F_p)$ gives
$p$ open circles of that period. The open-orbit condition
is needed even for a smooth affine curve.

\begin{corollary}\label{ci:all}
Every real orbit in $\mathcal C_\lambda(V)$ is a circle.
They are indexed by all scheme points $x$ of $V$. If
$k_x$ is the algebraic closure of $\F_p$ in $\kappa(x)$,
the period is $\log\#k_x$.
\end{corollary}
\begin{proof}
Put $K=\kappa(x)$. The field $k_x$ is finite, since $K$
is finitely generated over $\F_p$. Indeed its finite
constant extensions have degrees bounded by the degree
of $K$ over a purely transcendental subfield. The fibre
over $x$ has coordinate ring
\[
 K\otimes_{\F_p}k
   =\prod_{\tau:k_x\hookrightarrow k}K\otimes_{k_x,\tau}k .
\]
Each factor is a field. For every finite extension of
$k_x$ in $k$, linear disjointness follows from its Galois
property and the definition of $k_x$. Then take the union.
Frobenius permutes the factors in a single cycle of
length $[k_x:\F_p]$. The suspension gives the stated period.
\end{proof}

\begin{addedcor}[The orbit space and dimension]\label{ci:dimension}
The space of real orbits of $\mathcal C_\lambda(V)$, with its
quotient topology, is canonically homeomorphic to $|V|_{\rm cons}$.
Its $r$th Cantor--Bendixson derivative is
\[
           \{x\in V:\dim\overline{\{x\}}\ge r\},
\]
where the closure on the right is Zariski closure. In particular
the first stratum removed supplies the Euler factors in
\eqref{fl:zeta} for the fibre $V$.
\end{addedcor}
\begin{proof}
The mapping torus description gives the quotient of
$|V_k|_{\rm cons}$ by Frobenius orbits. Projection to
$|V|_{\rm cons}$ is a continuous surjection from a compact
space to a Hausdorff space, and Corollary~\ref{ci:all} identifies
its fibres with the individual cycles.

Start at $r=0$ and at each step delete the isolated points.
At stage $r$, the constructible set $\overline{\{x\}}$ isolates
$x$ when it has dimension $r$. If that dimension is $d>r$,
every constructible neighbourhood of $x$ contains a nonempty
Zariski open in this closure. Such an open contains a point
whose closure has dimension $d-1$. Indeed apply Noether
normalization to a nonempty affine open inside it and take
a point above the generic point of a hyperplane. This point
survives to stage $r$ and differs from $x$, proving the
induction.
\end{proof}

\subsection{The whole transversal as a space of components}
\label{dp:transversal}

We now compare the two constructions also over the nonclosed
points of the special fibre. Retain the hypotheses on $X_0$ in
Section~\ref{dp:conventions} and put $V=X_0\otimes\F_p$.
The comparison takes place before division by rational powers.
It explains why periodic orbits can appear in the norm space
even where the character action is free.

Allow the place to vary and put
\[
  T_p(V)=|V\times_{\F_p}\Sp k_p|_{\rm cons},\qquad
  \mathcal C_p(V)=
      (T_p(V)\times\R)/\big((y,t)\sim(Fy,t+L)\big),
\]
where $F$ is induced by the absolute Frobenius of $V$ acting
on the first factor and $L=\log p$. The proof of
Theorem~\ref{ci:open}, with the evaluation topology on all
coefficient points, gives this transversal. Indeed the
conditions of zero or unit value for each coefficient now
give the constructible topology on the tensor product itself.
The space $T_p(V)$ is profinite. On affine charts it is the
closed space of prime ideals in the product of two-point
spaces recording membership of each ring element. The
quasi-compact affine opens are clopen for the constructible
topology and a finite cover suffices. Over $x\in V$ the
points of this transversal are
\begin{equation}\label{dp:pair}
  (\lambda,j),\qquad
   \lambda\in\mathcal P_p,\quad j:k_x\hookrightarrow k_\lambda,
 \qquad F(\lambda,j)=(\lambda,j^p),
\end{equation}
by the calculation preceding this subsection. In this formula
$j^p(a)=j(a)^p$. The space $T_p(V)$ is a space of prime ideals.
The two-index notation $T_{p,j}(V)$ continues to denote
the ring in the point count.

Let $\mathcal I_p(X_0)$ be the following subspace of
Deninger's first-stage character space. Restrict to characteristic
$p$, require unitary values on the multiplicative group and
require injectivity on its torsion. For the moment take
$E_{\rm tors}$, thus imposing no condition on the nontorsion
part. This is the unitary part of the transversal denoted
by the subscript $p,\mathrm{in}$ in \cite[Theorem~7.10]{Den}.
The map $F_p$ on it raises values to the $p$th power and
is a continuous bijection by perfectness of the residue fields
on the normalization. It is a homeomorphism by the compact
Hausdorff description below.

\begin{theorem}[Comparison before suspension]\label{dp:components}
There is a canonical continuous surjection
\[
       \pi:\mathcal I_p(X_0)\longrightarrow T_p(V),
                \qquad \pi F_p=F\pi .
\]
Its fibres are precisely the connected components of
$\mathcal I_p(X_0)$. Hence it induces a homeomorphism
$\pi_0(\mathcal I_p(X_0))\simeq T_p(V)$ for the quotient
topology on components. Over a closed point of $V$ the
map is a homeomorphism on the entire transversal over that
point. Even the restriction to characters injective on the
whole multiplicative group surjects onto $T_p(V)$.
\end{theorem}
\begin{proof}
Represent a point by $(\tilde x,\chi)$ and let
$\Omega=\kappa(\tilde x)$. It is an algebraic closure of
$\kappa(x)$, since the normalization was taken in an algebraic
closure. Locally this follows by lifting monic polynomials
over the residue ring to the normalizing ring, where they
split, and clearing denominators over the residue field.
Let $k'\subset\Omega$ be the algebraic closure of $\F_p$
in $\Omega$. The torsion subgroup of $\Omega^\times$ is
$(k')^\times$. The restriction of $\chi$ identifies it with
$M_p$, since it is an injection on each finite group of
roots of unity. Lemma~\ref{dp:torsor} gives a place
$\lambda$ and a field isomorphism
\[
   \alpha_\chi:k_\lambda\xrightarrow{\sim}k',
             \qquad \alpha_\chi(r_\lambda(\zeta))=\chi^{-1}_{\rm tor}(\zeta)
             \quad(\zeta\in M_p).
\]
Here $\chi_{\rm tor}$ is the restriction to torsion.
Use the pair $(\lambda,\alpha_\chi^{-1}|_{k_x})$ of
\eqref{dp:pair}. The pair is unchanged by changing the lift
by $\mathcal G$. Replacing $\chi$ by $\chi^p$ replaces
$\alpha_\chi$ by the composite with inverse Frobenius on
$k'$, giving precisely $F$ on the pair.

For continuity take an affine $\Sp R_0\subset X_0$ with
normalizing ring $\widetilde R$. The prequotient consists
of multiplicative maps $\widetilde R\to S^1\cup\{0\}$
preserving $0,1$, whose zero set is prime over $p$, and
which are injective on the prime-to-$p$ roots of unity.
The last condition refers to the distinct roots of each
fixed order prime to $p$ in the algebraic closure of the
function field. They lie in $\widetilde R$ and stay distinct
upon reduction. One must also require that the value of the map
depend only on the residue class. All these conditions
are closed in a compact product. For primality one imposes that sums of two zeros
are zero, a clopen implication for each pair, in addition
to multiplicativity. Finite root values range over finite
sets. The congruence condition is, for each $a,b$,
\[
           P_0(a-b)=0\ \Longrightarrow\ P_0(a)=P_0(b).
\]
This too is closed. With these conditions the map on the
nonzero residue classes extends uniquely to the fraction
field, giving exactly the indicated characters.
Here $P_0$ denotes the multiplicative map on the chosen lift.
The compact Galois group acts continuously since each
element of $\widetilde R$ has finite orbit with open
stabilizer. The quotient is compact Hausdorff. The topology
is the first-stage subspace topology, since the quotient
map of a group action is open and remains a quotient map
on invariant subspaces \cite[\S7]{Den}. The same holds globally. Indeed, take a finite affine cover
of $X_0$. Each overlap is a finite union of principal opens
in either chart. Its inverse image is therefore clopen
by the zero tests. The resulting clopen cover by compact
Hausdorff spaces gives the assertion.

To test membership of an element of
$k_p\otimes_{\F_p}R_0/pR_0$ in the prime specified by
\eqref{dp:pair}, write its coefficients using finitely
many prime-to-$p$ roots. For each such complex root $\zeta$
choose a root $\xi$ in $\widetilde R$ of the same order
with $P_0(\xi)=\zeta$. These choices persist on a clopen
neighbourhood. On it the test reduces to the vanishing
of $P_0$ on a single element of $\widetilde R$, obtained
by using the $\xi$ and lifts from $R_0$. This detects the
kernel of the map to $\Omega$ induced by $\alpha_\chi$
and the residue map. Thus the test is clopen, proving
continuity. Unitarity is useful here since zero is isolated
among the allowed values.

For surjectivity fix $(x,\lambda,j)$, a lift $\tilde x$,
and an isomorphism $k_\lambda\to k'$ extending $j^{-1}$
on $j(k_x)$. This prescribes the torsion character. It
extends to an injective unitary character of $\Omega^\times$
by splitting off the divisible torsion subgroup and choosing
independent real angles for a basis of the remaining countable
rational vector space, as in Theorem~\ref{dp:extension}.

We check how much of this choice survives in a fibre.
The group $\mathcal G$ acts transitively on the lifts, and
the stabilizer of a lift induces all automorphisms of
$\Omega$ over $\kappa(x)$. Here is a verification for
arbitrary $x$. Two residue maps $\widetilde R\to\Omega$
extending the given map on $R_0$ are conjugate. On a
finite Galois subextension with group $J$, take a finite
tuple $b_1,\ldots,b_n$ of integral elements. The coefficients
of
\[
   \prod_{\sigma\in J}
          \left(Y-\sum_i X_i\sigma b_i\right)
\]
lie in $R_0$ by normality, as coefficients in all the
indeterminates. Applying the two maps and comparing linear
factors gives one conjugation matching the tuple. In
positive characteristic take a common Frobenius power
first to put the tuple in a separable extension, and then
use injectivity of Frobenius. Compactness of $\mathcal G$
gives a conjugation for all tuples. This proves both
assertions. Moreover every automorphism of $k'$ over $k_x$
extends over $\kappa(x)$ by the linear disjointness used
in Corollary~\ref{ci:all}, then to $\Omega$.

We may therefore fix both $\tilde x$ and the torsion
character when mapping onto a given fibre. All extensions
of this character form, after choosing one of them, a copy of
\[
    \Hom\big(\Omega^\times/(k')^\times,S^1\big)
\]
with its pointwise topology. This compact group is connected.
It is the inverse limit of the character groups of finitely
generated subgroups of a torsion-free abelian group. Those
subgroups are free, their character groups are tori and the
restriction maps are onto by divisibility of $S^1$. Thus
the fibre, as a continuous image of this group, is connected.
It is a singleton over a closed point because $\Omega=k'$
there. The target is totally disconnected, proving the
component assertion. Compactness and the Hausdorff property
of the target give both stated homeomorphisms.
\end{proof}

\begin{proposition}[Dependence on the character class]\label{dp:classes}
On the subspace cut out by $E_{\max}$ the fibres of the
restricted map $\pi$ are still connected and are dense in
the original fibres. They are the connected components of
this subspace. By contrast the subspace cut out by $E_f$
has a basis of clopen sets. Above any nonclosed point each
fibre of $\pi$ contains infinitely many points of the latter
subspace.
\end{proposition}
\begin{proof}
Over a closed point there is nothing to prove about the
fibres. Otherwise fix the lift and the torsion restriction
as in the preceding proof. Split the multiplicative group
and choose a basis $(b_i)_{i\in I}$ of the complementary
rational vector space. There are at least two basis vectors,
since $u$ and $u-1$ for $u$ transcendental over $\F_p$
are multiplicatively independent modulo torsion.
The space of extensions is a product indexed by $I$ of
copies of the connected group $\Hom(\Q,S^1)$.
A character is in $E_{\max}$ precisely when for some $i$
its value on $b_i$ is nontorsion. Indeed rational powers
of torsion values have finite order. For any one index,
fix the \emph{whole} character on its rational line with
a nontorsion value at the basis vector. The resulting slice
is connected. Slices for different indices intersect, and
two disjoint slices for one index are both met by a slice
for a second index. Their union is connected. It is dense,
since a character on one line may be perturbed by
$r\mapsto e(cr)$ for arbitrarily small real $c$ so as to
give nontorsion value at $1$. Passing to the image proves
the assertions on fibres. The component statement follows
from total disconnectedness of $T_p(V)$. Here we make
only a statement about the sets of components for $E_{\max}$.

On our transversal $E_f$ amounts to injectivity, since any
finite kernel lies in the torsion subgroup. The nonzero
values of an injective character omit all the nonidentity
$p$-power roots in the circle. An element mapping to one
of these roots would have the same order, impossible in
a field of characteristic $p$. As the omitted set is dense,
arcs with endpoints in that set give a clopen basis in
the remaining space. Zero is isolated. Pointwise evaluation
therefore gives a clopen basis before the Galois quotient.
Saturations of these clopens are open and are closed by
compactness of the acting group. They give a clopen basis
on the quotient. Finally take $u$ transcendental in
$\kappa(x)$ itself. The vector it gives modulo torsion can
be included in the chosen basis. Varying an irrational
angle on it and completing to independent angles gives
infinitely many injective characters with the same torsion
restriction. Their values at $u$ distinguish them even
after the residue Galois quotient.
\end{proof}

Thus one must specify the character class before passing
to connected components. The same coefficient point can
be the image of one component in the larger space and of
infinitely many components in the smaller one.

\begin{addedprop}[The quotient topology can change]\label{dp:nonquotient}
For $X_0=V=\mathbb A^1_{\F_p}$ the restriction of $\pi$
to $E_{\max}$ is not a quotient map.
\end{addedprop}
\begin{proof}
Put $k=\overline{\F}_p$ and let $\Omega$ be an algebraic closure
of $\F_p(t)$ containing $k$. Fix a group isomorphism
$\iota:k^\times\to M_p$. At the generic point choose a
character $\chi_0$ equal to $\iota$ on $k^\times$
and trivial on a complementary rational vector space
in $\Omega^\times$. It has torsion image, so is excluded from
$E_{\max}$. We approximate it in the ambient first-stage space
by injective characters over distinct closed points.

Fix finitely many nonzero elements $b_1,\ldots,b_s$ of the integral
closure of $\F_p[t]$ in $\Omega$. Choose an extension of $\F_p(t)$
of finite degree $h$ in $\Omega$ containing them. The integral
closure of $\F_p[t]$ in that extension is finite free of rank $h$ by
finiteness of normalization for curves and torsion-freeness.
Set $d=h!$. Specialize over a closed point of large prime degree
$m$ and take a point $y$ of the full normalization over it by
lying over. Its residue field identifies with $k$ via the constants
of the full normalization. The specialized values $b_i(y)$ are
nonzero for large $m$ and belong to $\F_{p^{dm}}$ because the
relative residue degree at the finite stage is at most $h$.

Write $M=p^d-1$, $N=p^{dm}-1$. Choose $a\bmod N$ uniformly
subject to $a\equiv1\bmod M$. At $u\in\Z^s$ the Fourier
coefficient of the law of $(\iota(b_i(y))^a)_i$ is the mean
of $\iota(b(y)^u)^a$, with $b^u=\prod_i b_i^{u_i}$. It is
zero unless $b(y)^{uM}=1$. For a nonconstant $b^u$ this last
equation fails for large $m$, since the nonzero rational
function $(b^u)^M-1$ has only finitely many zeros. A constant
$b^u$ belongs to $\F_{p^d}^\times$, since the constant field
degree divides $h$. The mean is then $\iota(b^u)$. The limiting coefficients are precisely those
of Haar probability on the translate through
$(\chi_0(b_i))_i$ of the closed subgroup of $(S^1)^s$
annihilated by all $u$ with $b^u$ constant. Indeed its
annihilator is that lattice by the elementary divisor theorem.
Density of trigonometric polynomials gives weak convergence.

Restrict now to unit exponents. For a prime $\ell\mid N$
with $\ell\nmid M$, the order of $p^d$ modulo $\ell$ is $m$,
so $\ell\ge m+1$. The excluded proportion is at most
$\sum_{\ell\mid N,\ \ell\nmid M}1/\ell
\le\log N/((m+1)\log(m+1))=o(1)$.
The limiting law is unchanged. Every neighbourhood of the
specified tuple therefore occurs, since it meets the support
at its centre. A unit exponent modulo $N$ lifts to an
automorphism of $k^\times$ by lifting at each prime, and gives
the required injective character by composition with $\iota$.

The integral closure is countable. Enumerate its nonzero
elements and at step $n$ approximate the first $n$ character
values within $1/n$, choosing strictly increasing prime degrees.
The resulting sequence converges to the class of $\chi_0$. The sequence as a set is closed in
the restricted space, since its only possible additional limit
in the ambient Hausdorff space is excluded. It is saturated
there because each fibre over a closed point of $V$ at a fixed
transversal label is a singleton. Its image misses the generic
limit $\pi(\chi_0)$ and is therefore not closed.
\end{proof}

For the time action the map
\[
  [P_0,b]\longmapsto[\pi(P_0),-b]
\]
on the suspension by $F_p$ alone is continuous and reverses
time. It takes the relation $(P_0,b)\sim(F_pP_0,b-L)$
to the norm relation. In particular this is a comparison
over the generic points as well as over closed points.

\subsection{Which return preserves time?}\label{dp:orientation}

Let $x$ be closed in $V$, of degree $d$ over $\F_p$, and
write $\mathcal C_{p,x}$ for the part of $\mathcal C_p(V)$
over $x$. Put
\[
    J_x=\{(\lambda,j):j:\kappa(x)\hookrightarrow k_\lambda\}.
\]
It is the inverse image of $x$ in $T_p(V)$. The group $G$
acts by transport along $\sigma^{-1}:k_\lambda\to
k_{\sigma^{-1}\lambda}$, in the convention of
Section~\ref{nr:sec}. On $I_x$ use postcomposition on
character values by $\sigma^{-1}$ restricted to $M_p$.

\begin{theorem}[Comparison with a closed-point packet]\label{dp:sign}
Inverse reduction identifies $J_x$ with $I_x$, compatibly
with $G$ and the $p$th power. In particular there is a
canonical $G$-equivariant homeomorphism
\[
 \mathcal C_{p,x}\xrightarrow{\sim}\Delta_x^{\rm par},
 \qquad [(\lambda,j),t]\longmapsto
          [\chi_\lambda\circ\tilde j,-t],
 \qquad \tilde j:\Omega\xrightarrow{\sim}k_\lambda
                 \ \text{extending }j .
\]
It reverses time. There is also a time-preserving equivariant
homeomorphism for the real actions, preserving the projection
to $\mathcal P_p$. It can be taken $G$-equivariant as well
if and only if $d\le2$.
\end{theorem}
\begin{proof}
The formula on $J_x$ is the inverse in
Theorem~\ref{dp:components}. The ambiguity of $\tilde j$ is
exactly precomposition by $\Gal(\Omega/\kappa(x))$.
Reduction commutes with transport of roots of unity, proving
the $G$ assertion. Write $F$ for the common permutation
under this identification. The two relations are
\[
     (y,t)\sim(Fy,t+L),\qquad (y,b)\sim(Fy,b-L),
\]
so the returns in positive time are $F^{-1}$ for norms and $F$
for characters. This proves the first assertion about time.

The cyclic covering $J_x\to\mathcal P_p$ admits a continuous
section. In the description by $U^{(p)}/C_d\to U^{(p)}/C_1$
one can project the continuous choice of representatives
used in Theorem~\ref{dp:extension}. Write $s$ for such a
section, and send $F^i s(\lambda)$ to $F^{-i}s(\lambda)$.
The $d$ translates of the section are disjoint closed sets
covering the compact space and are therefore clopen. This
continuous reflection interchanges $F$ with $F^{-1}$, so
keeping $t$ unchanged gives the time-preserving homeomorphism.

If $d\le2$ the permutation equals its inverse and one uses
the identity on $J_x$. In any degree take
$\eta(p)\in G$ as in \eqref{fl:correction}. It acts by
$F^{-1}$ on both transversals, hence by translation by $L$
on the norm suspension and by $-L$ on the character suspension.
An intertwiner of both actions would identify these two
translations. Their difference is a period exactly when
$d$ divides $2$.
\end{proof}

For example, at a point of degree three the same place
carries three equally spaced marked returns. Interchanging
the last two after choosing the first preserves increasing
time in the comparison. Frobenius does not preserve that
choice. At a rational prime there is only one mark, and
\eqref{dp:base} uses increasing time on both sides.

\begin{corollary}\label{dp:nosection}
If $V$ has positive dimension, the map $\pi$ has no continuous
section. There is also no Frobenius-equivariant section with
image in $E_{\max}$, even as a map of sets.
\end{corollary}
\begin{proof}
Fix $\lambda$ and a positive-dimensional irreducible
component $Z$ in the geometric special fibre of an affine
chart, with the reduced structure. Some coordinate $a$
defined on the original affine is nonconstant on $Z$.
Choose a lift to the arithmetic coordinate ring.
Evaluation there is a continuous complex function on the
character transversal and is invariant under $\mathcal G$.
At a geometric closed point $y$ of $Z$ where $a(y)\ne0$,
its value on the unique lift is $\chi_\lambda(a(y))$.

Every constructible neighbourhood of the generic point of
$Z$ contains a nonempty Zariski open of $Z$. Its image
by $a$ contains a nonempty open of the line by dominance
and constructibility of images. Thus it realizes every
value of $k_\lambda$ except possibly finitely many at
geometric closed points. The resulting character values
are dense on the unit circle, since $M_p$ remains dense
after any finite deletion. The evaluation after a section
could not be continuous at the generic point. For the second assertion, take a nonclosed
point of $V$. Its lifts on the norm transversal are periodic
by \eqref{dp:pair}. Theorem~5.2 of \cite{Den} rules out a
periodic lift to the character space for $E_{\max}$.
\end{proof}

This specifies the scope of the comparison. Taking connected
components on the unitary transversal retains the returns
over closed points. At nonclosed points it can turn
nonperiodic characters into periodic points. Passing instead
to the full rational suspension changes even the topology
of each closed-point packet. Neither operation can simply be
omitted in a comparison of the two trace constructions.

\subsection{The distribution obtained by integrating the flow}

For a separated scheme $V$ of finite type over $\Z$, take
one $\lambda$ at each prime and, on each nonempty special
fibre, the union of open orbits of Theorem~\ref{ci:open}.
Let $f\in C_c^\infty((0,\infty))$, extended by zero to $\R$.
For a circle $C$ of circumference $\ell_C$ write
\[
  U_C(f)\xi(b)=\int_\R f(t)\xi(b+t)\,dt
                       \quad \text{on }L^2(C,db).
\]
Here $db$ is the measure induced by the time parameter.
\begin{corollary}\label{ci:trace}
The following sum of ordinary traces is well defined and
independent of the chosen places:
\begin{align}
 \sum_C \operatorname{Tr}U_C(f)
    &=\sum_{x\in |V|_{\rm cl}}\log\#\kappa(x)
                  \sum_{m\ge1}f(m\log\#\kappa(x)) \notag\\
    &=\sum_{p,j\ge1}(\log p)
          \operatorname{rk}_{\Z_p}T_{p,j}(V_p)\, f(j\log p).
                                                  \label{ci:traceformula}
\end{align}
\end{corollary}
\begin{proof}
On a circle the Fourier eigenvalues are
$\int_\R f(t)\exp(2\pi i n t/\ell_C)\,dt$, $n\in\Z$.
They are absolutely summable by integration by parts.
The trace is $\ell_C\sum_{m\in\Z}f(m\ell_C)$ by the Fourier series
of the smooth periodization, evaluated at zero.
Only finitely many circles have $\ell_C$ below the upper end of
the support, by finite type. All closed points of $V$
have finite residue fields. This proves the first equality.
Grouping by $p$ and using Theorem~\ref{fl:trace} gives the
second.
\end{proof}

This is a trace over open orbits. The direct sum of the
integrated operators need not be trace class. For example
if $\int f\ne0$, its restriction to the constants on every
circle has that same nonzero eigenvalue. With infinitely
many circles even compactness fails. Thus the vanishing
of the traces on all sufficiently long circles is essential
to the meaning of \eqref{ci:traceformula}.

\subsection{The multiplicity of a packet}\label{dp:haar}

We can now dispense with the choice of a place in the last
calculation. There are two measures involved. On each circle
we use time measure. At a point of degree $d$ over $\F_p$
its total mass is $\ell_C=dL=d\log p$. On the parameter set $\mathcal P_p$ we use the invariant
probability measure $\nu_p$, obtained from Haar measure on
$U^{(p)}$. It is independent of the reference place. It is
also the unique $G$-invariant probability, since at every
finite level $G$ acts transitively.

For a closed point $x$ of $X_0$ over $p$, let $C_{x,\lambda}$
be the parameter circle over $\lambda$ in $\Delta_x^{\rm par}$.
For $f$ as in Corollary~\ref{ci:trace} put
\[
  \operatorname{Tr}_{\Delta_x}^{\rm av}(f)=
      \int_{\mathcal P_p}
          \operatorname{Tr}U_{C_{x,\lambda}}(f)\,d\nu_p(\lambda).
\]
This is an integral of individual traces. It requires no
ordinary Hilbert space trace in the transverse variable.

\begin{proposition}\label{dp:finite}
The averaged trace can be computed exactly at a finite
cyclotomic level. For $n$ prime to $p$, put
$U_n=(\Z/n)^\times$ and $B_n=U_n/\langle p\rangle$,
with the subgroup taken modulo $n$. Choose $n$ divisible
by $p^d-1$. In any torsor coordinates suspend
$U_n/\langle p^d\rangle$ by multiplication by $p$ with
step $L$. If $U_{x,n}(f)$ is the integrated translation
on the resulting finite union of circles, then
\[
 \frac{\operatorname{Tr}U_{x,n}(f)}{\#B_n}
       =\operatorname{Tr}_{\Delta_x}^{\rm av}(f)
       =dL\sum_{m\ge1} f(mdL).
\]
For $X_0$ as in Section~\ref{dp:conventions}, summing these
averaged traces gives the right hand side of
\eqref{ci:traceformula} for $X_0$. Either time convention
of Theorem~\ref{dp:sign} gives the same scalar trace.
\end{proposition}
\begin{proof}
The order of $p$ modulo $n$ is divisible by $d$.
Indeed its order modulo $p^d-1$ is $d$ for $d>1$,
by comparison of $p^r-1$ with $p^d-1$ for $0<r<d$.
There is no condition to check for $d=1$.
Thus every fibre of
$U_n/\langle p^d\rangle\to B_n$ is a single $d$-cycle.
The suspension has exactly $\#B_n$ circles, each of length
$dL$. Apply the circle calculation above, also to each
fibre of the infinite parameter space. Reflection of the
circle conjugates the two translation conventions. For a
compact time interval only finitely many $x$ contribute.
In the coefficient of $f(jL)$ a point of degree $d\mid j$
contributes $dL$, precisely $L$ times its number of geometric
points fixed by the $j$th Frobenius. This proves the sum
formula.
\end{proof}

Dividing by the number of transverse parameters removes the
multiplicity of the places. Dividing also by $d$ would remove
the degree of the closed point and would give the wrong
Euler factor. The calculation uses the parameter topology
of Theorem~\ref{dp:coarse} throughout.

\section{Simultaneous Cartier divisors and the local prisms}\label{pr:sec}

We now have enough information to solve a gluing problem.
At every prime retain the central divisor, with multiplicity
one. Require an effective Cartier divisor on $\Sp D$ with
these local equations and with no contribution on the other
labelled charts. There is an obstruction to making this
choice equivariant, but the whole set of choices and its
ambiguity in each infinitesimal order can be computed.

Write $\widehat B=\prod_p\widehat B_p$ and
\[
  \Xi=J/J^2=\prod_p (d_p)/(d_p^2),\qquad
  \Xi_r=\prod_p(d_p^r)/(d_p^{r+1}).
\]
The right sides are lines over $\widehat B$. We call a
$B$-submodule $M\subset\Xi$ a lattice here if it is finite
projective of rank one and the induced map
$M\otimes_B\widehat B\to\Xi$ is an isomorphism. Use $M^r$
for the image of its $r$th tensor power in $\Xi_r$.
A Cartier ideal will mean an invertible ideal defining an
effective Cartier divisor.

\begin{theorem}\label{pr:class}
The assignment $\mathcal L\mapsto \mathcal L/J^2$
is a bijection from Cartier ideals $\mathcal L\subset D$ with
\begin{equation}\label{pr:charts}
   \mathcal L A_p =
    \begin{cases}
       d_p A_p&\text{at label }1,\\
       A_p&\text{at every other label}
    \end{cases}
\end{equation}
to lattices in $\Xi$. The inverse is the inverse image under
$J\to\Xi$. For every such choice and $r\ge1$ one has
\begin{equation}\label{pr:interleave}
 J^{r+1}=J\mathcal L^r\subset\mathcal L^r\subset J^r,\qquad
 J^r/\mathcal L^r\simeq\Xi_r/M^r .
\end{equation}
This quotient is uniquely divisible, and the transition
from $r+1$ to $r$ on these quotients is zero. In particular
\[
 D^\wedge_{\mathcal L}=\mathcal C,\qquad
 D/\mathcal L\simeq B\ltimes(\Xi/M)
\]
where the second isomorphism uses the unique ring section
of the projection to $B$ and the kernel has square zero.
\end{theorem}
\begin{proof}
First suppose that $\mathcal L$ is given. By injectivity of
$B\to\widehat B_p$, the branch map of $\mathcal L$ to $B$ at
$1$ is zero, so $\mathcal L\subset J$. Its source there is
$M_0=\mathcal L\otimes_{D,\theta_1}B$. The map
$M_0\to J/J^2$ extends by $\widehat B$-linearity to an
isomorphism $M_0\otimes_B\widehat B\to\Xi$. Indeed at each
$p$ the base change of the inclusion maps the source line
onto $d_p A_p$. This is an isomorphism onto its image since
$d_p$ is regular and a surjection between lines is locally
an isomorphism. Now reduce modulo $d_p$. Formation of the
product commutes with tensor by a finite projective. Also
$M_0\to M_0\otimes_B\widehat B$ is injective by passage to
a summand of a finite free module. Thus $M_0$ embeds as a
lattice $M$. Applying the same argument to the tensor powers
shows that $\mathcal L^r\to\Xi_r$ has image $M^r$ and kernel
$J\mathcal L^r$.

On every noncentral branch $s\ne1$, the map of lines over
$B$ is injective with image
\[
  \mathfrak b_s=
       \begin{cases}
          \theta_s(d_p)B & s=p^j,\ j\ne0,\\
          B & \text{otherwise}.
       \end{cases}
\]
To see this, compare after every prime completion by
\eqref{wt:actions} and \eqref{pr:charts}. The map is nonzero
and some integer belongs to its image by taking a norm at
a finite cyclotomic stage. Ideals containing an integer are
detected by these completions, by reduction modulo the integer
and the Chinese remainder theorem. We also have
$\theta_s(J)=\theta_s(I)=\mathfrak b_s$ by lifting the two
values at $1,s$ to $P$ and applying Lemma~\ref{wt:ideals}.
The same descriptions with powers hold for $\mathcal L^r$
and $J^r$.

Take $z\in J^{r+1}$. On every completed chart it belongs to
the image of $\mathcal L^r$ and has a unique preimage there.
On the central chart that preimage specializes to zero at the
central branch, since $z$ is divisible by $d_p^{r+1}$.
On $s\ne1$ the value of $z$ lies in $\mathfrak b_s^r$ by the
ideal formula of Lemma~\ref{wt:ideals}, so again it has a
unique preimage. These preimages agree on the completed
noncentral branches by injectivity there. At $1$ take the
zero preimage. Applying \eqref{wt:patch} tensored with the
projective $\mathcal L^r$ gives $z\in\mathcal L^r$. By
Theorem~\ref{wt:jets}, the map $J^r\to\Xi_r$ has kernel
$J^{r+1}$. Its restriction to $\mathcal L^r$ therefore has
this same kernel, giving $J^{r+1}=J\mathcal L^r$ and
\eqref{pr:interleave}.

Conversely, given $M$, carry out the patching of
Theorem~\ref{wt:cartier} with the zero map $M\to B$ at
the central branch. Use the specified identification of its
completion with $\Xi$ there. All other data are the same,
with $n_p=1$. The resulting Cartier ideal has image $M$ in
$\Xi$, so by the case $r=1$ it is the full inverse image of
$M$. This proves the bijection.

The arrow $M^r/mM^r\to\Xi_r/m\Xi_r$ is an isomorphism for
each $m\ge1$ by the lattice condition and $B/m=\widehat B/m$.
Both modules before reduction are torsion-free. This proves
unique divisibility of the quotient. The containments in
\eqref{pr:interleave} give both the assertion on transitions
and the equality of completions. In the square-zero extension
$D/\mathcal L\to B$, every $N$th root of unity has a unique
lift as an $N$th root, since the derivative acts invertibly
on the kernel by unique divisibility. A primitive root
satisfies its cyclotomic polynomial after lifting. Indeed the
product of the other factors acts invertibly on the kernel,
since its value in $B$ is a nonzero algebraic integer and the
kernel is a vector space over $B\otimes\Q$. This gives
compatible unique ring sections on all the cyclotomic stages.
\end{proof}

For the lattice generated over $B$ by the tuple of conormal
classes $(\overline d_p)_p$, the square-zero ideal is
$\widehat B/B$. Its reduction modulo every positive integer
vanishes.

\begin{corollary}\label{pr:parameters}
Sending a lattice to its isomorphism class gives a surjection
onto $\operatorname{Pic}(B)$. Every fibre is a torsor under
$\widehat B^\times/B^\times$ acting by multiplication in
$\Xi$.
\end{corollary}
\begin{proof}
For any $B$-line $M_0$ the extension $M_0\otimes_B\widehat B$
is free by the local freeness and product arguments of
Theorem~\ref{wt:bundle}. An identification with $\Xi$ embeds
$M_0$ as a lattice. An isomorphism between two such lattices
extends to an automorphism of the $\widehat B$-line $\Xi$,
hence to multiplication by a unit. The stabilizer is precisely
$B^\times$, since these are the automorphisms of the original
$B$-line and the lattice spans its completion.
\end{proof}

\begin{corollary}\label{pr:closure}
For each $r\ge1$ the closure of $\mathcal L^r$ in the branch
topology is $J^r$. In particular the maximal Hausdorff quotient
of $D/\mathcal L^r$ in this topology is $D/J^r$.
\end{corollary}
\begin{proof}
Given a finite set $S$ containing $1$, choose $b\in P$ with
value a nonzero integer $m$ at $1$ and zero on the other
members of $S$, using the conductor in \eqref{wt:condformula}.
For $x\in J^r$ we have $(m-b)x\in J^{r+1}\subset\mathcal L^r$,
while $bx$ vanishes on $S$. Thus the quotient of the images
of $J^r$ and $\mathcal L^r$ in $D_S$ is killed by $m$.
It is divisible by Theorem~\ref{pr:class}, so is zero.
This proves density, and $J^r$ is closed by
Theorem~\ref{wt:jets}.
\end{proof}

\begin{corollary}\label{pr:orbit}
For any countable family of choices in Theorem~\ref{pr:class},
there is a dense countable intersection of open subsets of $G$
of full Haar measure such that, for every chosen ideal $\mathcal L$,
each $\sigma$ in this intersection satisfies
\[
  \mathcal L^r\cap\sigma(\mathcal L^r)
    =\bigcap_{\tau\in G}\tau(\mathcal L^r)=J^{r+1}
                       \qquad(r\ge1).
\]
\end{corollary}
\begin{proof}
For nonzero $a,b\in M^r$ the set of $\sigma$ with
$\sigma a=b$ is empty or a closed coset of the stabilizer
of $a$, by continuity on the completed lines. Choose a
prime where the component of $a$ is nonzero. An open
stabilizer would contain the subgroup $H_m$ of the proof of
Theorem~\ref{wt:faith} at that prime for some $m$, contrary
to \eqref{wt:weight}. Thus these cosets have empty interior.
Each such closed subgroup has infinite index, so its disjoint
cosets of equal Haar measure have measure zero. The $B$-lines
$M^r$ are countable, so there are countably many pairs over all
orders and all chosen lattices. The intersection of the open
complements has full measure, hence is dense since every
nonempty open subset has positive Haar measure.
For each $\sigma$ in this intersection $M^r\cap\sigma M^r=0$
at every order. Pulling back to $J^r$ gives the result since
all the translates contain the $G$-stable ideal $J^{r+1}$.
\end{proof}

\subsection{The prism relations before completion}

Fix $\mathcal L$ as above. Because $\psi_p$ is a Frobenius
lift and $D$ is torsion-free, it defines a $p$-derivation
$\delta_p(z)=(\psi_p(z)-z^p)/p$. We use the notation
$\mathcal L_s=\psi_{1/s}(\mathcal L)$ for the ideal of a
translated divisor. Both the ring and the chosen Cartier
ideal are common to all primes.

\begin{theorem}\label{pr:prism}
For every prime $p$ and $j\ge1$ the following identities
hold in the integral ring $D$.
\begin{align}
  \mathcal L+\psi_{p^j}(\mathcal L)&=(p,\mathcal L)=(p,J),
                                                     \label{pr:relation}\\
  D/(p,\mathcal L)&=B/p.\nonumber
\end{align}
If neither $s/t$ nor $t/s$ is a positive integral power of a
prime, and $s\ne t$, then $\mathcal L_s+\mathcal L_t=D$.
For every prime the completion of the pair at $(p,\mathcal L)$,
with its Frobenius, is the bounded perfect prism
$(A_p,(d_p),\phi)$. All these assertions hold for any lattice
in Theorem~\ref{pr:class}.
\end{theorem}
\begin{proof}
The ideals $\mathcal L+\psi_{p^j}(\mathcal L)$ and
$(p,\mathcal L)$ are finitely generated and have nonzero
image at every branch. For the sum this uses that its two
terms vanish as maps exactly on distinct branches.
Consequently Lemma~\ref{nf:ideal} detects the equality on
$\widehat D$. At a prime $l\ne p$ the two nonunit chart
ideals have different labels, so the sum is the unit ideal.
At $p$ only the central label matters and there
\[
             (d_p,\phi^j(d_p))=(d_p,p)
\]
because $\vartheta_p\phi^j(d_p)=p$. This proves the first
equality. The remaining equalities follow by unique divisibility
of $J/\mathcal L$. The same label argument applies when the
ratio is never a prime power.

To compute the completion, use the cofinal ideals
$(p^m,\mathcal L^m)$. Modulo $p^m$ the ring already equals
$D^\wedge_p/p^m$. Modulo the power of the Cartier ideal
only the central label remains, with quotient by $d_p^m$.
Here formation of the ideal on the product is componentwise
because its generators are finite in number. This gives
$A_p$ in the limit, compatibly with the continuous Frobenius
by \eqref{wt:actions}. In particular $A_p$ is classically
$(p,d_p)$-complete. Since $p,d_p$ form a regular sequence,
the Koszul complexes on $p^m,d_p^m$ resolve the corresponding
quotients. Their derived limit is the ordinary limit by
surjectivity, giving derived completeness. The ideal is
Cartier, $p\in(d_p,\phi(d_p))$, Frobenius is bijective and
$A_p/(d_p)=\widehat B_p$ is $p$-torsion-free. These check
the stated prism properties \cite{BS}.
\end{proof}

The original ring $D$ fails separatedness at every
$(p,\mathcal L)$. Indeed the nonzero ideal
$H=\bigcap_m J^m$ of Theorem~\ref{wt:star} lies in every
$\mathcal L^m$ by \eqref{pr:interleave}. Thus the completed
prisms are independent of the lattice even though completion
loses elements of the integral ring.

\subsection{Intersections at arbitrary orders}

Write $J_s=\ker\theta_s=\psi_{1/s}(J)$. In the following
comparison the Cartier ideals at different occurrences of
a label may come from different lattices.

\begin{theorem}\label{pr:multi}
Let $s_1,\ldots,s_h$ be a list with at least two distinct
labels, and let $r_i\ge1$. Choose a Cartier ideal
$E_i=\psi_{1/s_i}(\mathcal L^{(i)})$ for each entry, with
$\mathcal L^{(i)}$ as in Theorem~\ref{pr:class}. The quotient
maps induce an equivalence
\[
 D/E_1^{r_1}\otimes_D^{\mathbf L}\cdots\otimes_D^{\mathbf L}D/E_h^{r_h}
       \ \xrightarrow{\ \sim\ }\
 D/J_{s_1}^{r_1}\otimes_D^{\mathbf L}\cdots\otimes_D^{\mathbf L}D/J_{s_h}^{r_h}.
\]
In particular at order one the Cartier ideals give the same
intersections as the marked branches.
\end{theorem}
\begin{proof}
Replace the factors successively. At entry $i$ the kernel is
uniquely divisible by Theorem~\ref{pr:class}, and is killed
by $E_i^{r_i}$. Choose an entry $j$ with $s_i\ne s_j$.
At either stage of the replacement the $j$th factor is
killed by $E_j^{r_j}$. Now $J_{s_i}+J_{s_j}$ contains a
nonzero integer by Lemma~\ref{wt:ideals}, and
\[
 (J_{s_i}+J_{s_j})^{r_i+r_j+1}
     \ \subset\ J_{s_i}^{r_i+1}+J_{s_j}^{r_j+1}
     \ \subset\ E_i^{r_i}+E_j^{r_j}.
\]
Thus some nonzero integer acts both invertibly and by zero
on the derived tensor of the kernel with the $j$th factor.
That tensor vanishes, proving the comparison at each step.
\end{proof}

\begin{proposition}\label{pr:pair}
Take distinct labels $s,t$ and Cartier ideals $E,E'$
at these labels as in Theorem~\ref{pr:multi}. For $a,b\ge1$
the derived intersection is concentrated in degree zero, with
ring
\[
                    D/\big(E^a+(E')^b\big).
\]
If $s/t=p^j$ with $j\in\Z\setminus\{0\}$, this ring has a
filtration as a $D$-module with $ab$ successive quotients
free of rank one over the simple intersection ring $B/p$.
Otherwise the intersection is empty.
\end{proposition}
\begin{proof}
Choose $f\in E$ nonzero on the branch $t$, using the
branch image calculation in
Theorem~\ref{pr:class}. Multiplication by $f$ is injective
on $D/E'$. Indeed it is injective on the quotient $B_t$ and
on the square-zero kernel, where it acts by the same nonzero
scalar in $\operatorname{Frac}(B)$. It remains injective on
$Q_b=D/(E')^b$ by filtration, since each successive quotient
is a projective line over $D/E'$.

The derived tensor is computed by
\[
                  E^a\otimes_D Q_b\longrightarrow Q_b
\]
in degrees $-1,0$. Following this map by the map back sending
$1$ to $f^a\otimes1$ gives multiplication by $f^a$ on the
source. This is injective since the source is projective
over $Q_b$. The displayed map is therefore injective.

Filter each factor by the powers of its Cartier ideal. The
higher Tor groups still vanish when either simple factor is
replaced by a projective line over it, by passage to direct
summands. Thus the two filtrations give $ab$ successive line
quotients over $D/(E+E')$. By Theorems~\ref{pr:multi} and
\ref{amb:multi} this last ring is zero or $B/p$ with the
indicated criterion. Each line in the latter case is free by
the finite Artinian stage argument of Theorem~\ref{wt:bundle}.
\end{proof}

\clearpage
\part{Functions and differentials}

\section{Derived completion and Frobenius fixed points}\label{drv:sec}

We compute the derived invariants of the rational powers and
compare their reductions with étale cohomology of the special
fibres. In this section $S$ is a flat scheme over $\Z$. Set
\[
 S_p=S\times\Sp\F_p,\qquad
 C(S)=R\Gamma(S,\OO_S),\qquad C_p(S)=C(S)^{\wedge}_p,
\]
where the completion of a complex $L$ is
$\mathbf R\lim_n L/p^n$, with $L/p^n=\operatorname{cofib}
(p^n:L\to L)$. On the small Zariski site define
\[
 \mathbf D(S)=\mathbf R\!\lim_{a,b} R\Gamma\bigl(S,
               \W_{\operatorname{Div}(ab)}(\OO_S)\bigr).
\]
The additive sheaf for a finite window has a finite filtration
with successive quotients $\OO_S$, obtained by removing one
maximal index at a time. Thus on affines this agrees with
\eqref{base:window}, and comparison for quasi-coherent modules
gives the same complex on the small étale site
\cite[Tag 03P2]{Stacks}. Derived sections commute with these
homotopy limits. Throughout, products and inverse limits of
complexes mean derived products and homotopy limits. We write
$M^{hH}$ for the derived invariants of a discrete group $H$,
and $\operatorname{fib}(1-T)$ when $H$ is infinite cyclic
acting through $T$.

Define the complex of invariants
\[
                 \mathbf U(S)=\mathbf D(S)^{h\Gamma}.
\]
It is contravariant for morphisms of flat schemes. On the right
of the next theorem we use continuous cohomology in the sense
$R\Gamma_{\rm et}(-,\Z_p)=\mathbf R\lim_n R\Gamma_{\rm et}(-,\Z/p^n)$.

\begin{theorem}[Integral comparison]\label{drv:main}
There is a natural homotopy cartesian square of complexes of
abelian groups
\begin{equation}\label{drv:square}
\begin{matrix}
 \mathbf U(S)&\longrightarrow&C(S)\\
 \big\downarrow &&\big\downarrow\\
 \displaystyle\prod_p R\Gamma_{\rm et}(S_p,\Z_p)
   &\xrightarrow{\ \prod\beta_p\ }&
           \displaystyle\prod_p C_p(S).
\end{matrix}
\end{equation}
Modulo $p^n$ the map $\beta_p$ is induced by constants
$\Z/p^n\to\OO_{S\times\Sp(\Z/p^n)}$ on the étale site,
identified with that of $S_p$ by nilpotent invariance. In
particular, functorially for all $p$ and $n\ge1$,
\begin{equation}\label{drv:T}
 \mathbf U(S)/p^n\simeq R\Gamma_{\rm et}(S_p,\Z/p^n).
\end{equation}
\end{theorem}

The right arrow uses coherent cohomology before any Frobenius
invariants. Section~\ref{dr:global} will put the comparison for
$\mathbf V$ in the same orientation, replacing coherent cohomology
by de Rham cohomology and its crystalline realization while
keeping the bottom left term on the primes of the base. The
coherent term in \eqref{drv:square} matters even for an elliptic
curve. We give an example in Section~\ref{drv:ell}.

\subsection{Separation into prime orbits}

We work first on $\Sp R$. Define
\begin{equation}\label{drv:Ap}
 \mathbf A_p(R)=\mathbf R\!\lim_{F} W_\infty(\widehat R_p)
 \quad\text{for the tower }\quad
 \cdots\xrightarrow F W_\infty(\widehat R_p)
       \xrightarrow F W_\infty(\widehat R_p),
\end{equation}
using $p$-typical Frobenius. The same letter $F$ denotes the
induced automorphism on the limit. Write $\vartheta$ for the
first Witt coordinate at the final term. If $p$ is invertible
in $R$ this complex is zero.

\begin{lemma}\label{drv:orbits}
There is a natural equivariant identification
\[
 \mathbf D(R)^{\wedge}_p\simeq
     \prod_{c\in\Gamma_p}\mathbf A_p(R),\qquad
 (\psi_s x)_c=F^{v_p(s)} x_{cs p^{-v_p(s)}}.
\]
At index $cp^j$ the ghost after completion is $\vartheta F^j$
on the factor $c$. The corresponding square
\begin{equation}\label{drv:before}
\begin{matrix}
 \mathbf D(R)&\longrightarrow&\displaystyle\prod_{s\in\Gamma}R\\
 \big\downarrow&&\big\downarrow\\
 \displaystyle\prod_p\prod_{c\in\Gamma_p}\mathbf A_p(R)
    &\longrightarrow&
 \displaystyle\prod_p\prod_{s\in\Gamma}\widehat R_p
\end{matrix}
\end{equation}
is homotopy cartesian.
\end{lemma}
\begin{proof}
For a finite window the ghost map of $W_{a,b}(R)$ is injective
with cokernel killed by $\prod_{d\mid ab}d$. Indeed on the
successive additive quotient indexed by $d\mid ab$ the map
is multiplication by $d$. The completion $\widehat R_p$ is
torsion-free.
An element killed by $p$ reduces to zero modulo $p^m$ by
lifting to level $m+1$ and cancelling $p$ in $R$, and primes
different from $p$ are units. The same cancellation gives
$\widehat R_p/p^m=R/p^m$. Thus $\widehat R_p$ is derived
$p$-complete. For a finite truncation set $S'$, the additive
filtration gives derived completeness of $\W_{S'}(\widehat R_p)$.
The map from $\W_{S'}(R)$ induces completion on each successive
quotient, so it induces completion on the entire finite Witt ring.

The derived $p$-completion of a bounded torsion group is its
$p$-primary component in degree zero. On the other primary
components $p$ is invertible. On a group killed by $p^h$ the
cokernels of $p^m$ stabilize, while the kernels in degree $-1$
have transition multiplication by $p$, so every composite
of $h$ transitions vanishes. It follows that the product of
the completions recovers the ghost cokernel. This proves the
cartesian assertion for the finite window by comparison of
cofibres. Taking limits gives \eqref{drv:before}, with lower
left at first written as $\prod_p\mathbf D(R)^{\wedge}_p$.
Completion commutes with limits, since reduction is tensoring
with a perfect complex.

To compute a completed factor, take the limit over $b$ first
and split by \eqref{base:split}. At $a=p^i u$, $p\nmid u$,
the tower labelled $c=m/u$, $p\nmid m$, has ghosts
$cp^{j-i}$ for $j\ge0$. For $u\mid u'$ the factor numbered
$mu'/u$ upstairs maps to the factor numbered $m$ by the
identity. The limit over $u$ therefore gives all $c\in\Gamma_p$.
There is a cofinal sequence with surjective restrictions,
so no higher limits occur at this step. Increasing $i$ by
one uses $F$ on each infinite tower. This gives
\eqref{drv:Ap} and the action formula. These identifications
use restriction and Frobenius on the scaled windows of
Section~\ref{basics}, so the equivariance holds already on
the diagrams. Positive and negative $j$ in the ghost formula
follow by the shift on the limit.
\end{proof}

All these formulas extend to $S$ by taking a Zariski hypercover
by disjoint unions of flat affines, using products at each
level and totalizing. In particular we use $\mathbf A_p(S)$
for the resulting complex. The completed coherent complex is
\[
 C_p(S)=\mathbf R\!\lim_n
      R\Gamma(S\times\Sp(\Z/p^n),\OO)
\]
by flatness. A choice of cover plays no role, since the functions
used in each finite window satisfy descent.

\subsection{The derived form of the tilt calculation}

For a ring of characteristic $p$, $\mathrm{Fr}$ denotes absolute
Frobenius. The distinction between $F$ and $W(\mathrm{Fr})$
disappears on $p$-typical Witt vectors over such a ring.
The following argument is a derived variant of the inverse
Frobenius calculation of Davis and Kedlaya
\cite[Corollary~3.4 and Theorem~3.6]{DK}.
\begin{proposition}\label{drv:tilt}
Put $A=R/p$. There are natural equivalences commuting with $F$
\begin{align}
 \mathbf A_p(R)&\simeq \mathbf R\!\lim_{F} W_\infty(A),
      \label{drv:tiltinf}\\
 \mathbf A_p(R)/p^n&\simeq\mathbf R\!\lim_F W_n(A)
                  \qquad(n\ge1).\label{drv:tiltn}
\end{align}
In particular
$H^0(\mathbf A_p(R))=W_\infty(\lim_{\mathrm{Fr}} A)$.
If $A$ has surjective Frobenius there is no other cohomology.
\end{proposition}
\begin{proof}
In $W_\infty(\widehat R_p)$ let $J_i$ consist of the vectors with
all coordinates in $p^i\widehat R_p$. For $i\ge1$ we have
$F J_i\subset J_{i+1}$. Indeed the Frobenius polynomials have
no constant term and reduce to the $p$th power of the
corresponding coordinate modulo $p$. In the inverse system with
transition $F$, each $J_1/J_i$ has zero derived limit, since a
fixed iterate kills it. Now $J_1=\lim_i J_1/J_i$ with surjective
maps. Commuting the two limits proves \eqref{drv:tiltinf}.

On $W_\infty(A)$ the exact sequence with injection $V^n$ has
quotient $W_n(A)$. It is $F$-equivariant since $F$ acts
coordinatewise and commutes with $V$. On the derived limit
$F$ is invertible and $FV=VF=p$. Writing
$L=\mathbf R\lim_F W_\infty(A)$, compare the cofibres by
\[
 \begin{matrix}
 L&\xrightarrow{\ p^n\ }&L\\
 {\scriptstyle F^n}\big\downarrow&&\big\downarrow{\scriptstyle 1}\\
 L&\xrightarrow{\ V^n\ }&L .
 \end{matrix}
\]
From $n+1$ to $n$ the maps on the left terms are $p$ above
and $V$ below. They commute with the comparison since
$VF^{n+1}=pF^n$. The maps on the right are identities.
This proves \eqref{drv:tiltn} compatibly with $F$, with
reduction on the left and Witt restriction on the right,
and sends the image of the unit to the Witt unit.
The degree-zero formula follows since Witt coordinates commute
with limits. For semiperfect $A$ the tower on the right of
\eqref{drv:tiltinf} is surjective.
\end{proof}

For example, after passage to the cyclotomic integers
$B=\Z[\mu_\infty]$, the object at a prime becomes an ordinary
Fontaine ring. For a general flat affine scheme the single
higher degree in \eqref{drv:tiltinf} cannot be dropped.

\subsection{Taking invariants}

We first make explicit the reduction of continuous cohomology.
For any scheme $Y$ there is a natural equivalence
\begin{equation}\label{drv:coeff}
 \bigl(\mathbf R\!\lim_m R\Gamma_{\rm et}(Y,\Z/p^m)\bigr)/p^n
       \simeq R\Gamma_{\rm et}(Y,\Z/p^n).
\end{equation}
Indeed for $m\ge n$ the cofiber of $p^n$ on the constant
sheaf $\underline{\Z/p^m}$ has cohomology sheaves
$\underline{\Z/p^n}$ in degrees $0$ and $-1$. The transition
in degree zero is the identity. In degree $-1$ identify the
kernel by multiplication by $p^{m-n}$. The transition is
then multiplication by $p$ and a composite of $n$ such maps
is zero. Apply derived sections and the inverse limit to the
truncation triangle. The kernel term disappears, and reduction
commutes with both operations, proving \eqref{drv:coeff}.
The same calculation with $\Z/p^m$ and derived tensor by
any complex $L$ gives $L^{\wedge}_p/p^n\simeq L/p^n$.

\begin{lemma}\label{drv:asw}
On flat affine schemes one has
\[
  \operatorname{fib}\bigl(1-F:\mathbf A_p(R)\to\mathbf A_p(R)\bigr)
   \simeq R\Gamma_{\rm et}(\Sp(R/p),\Z_p).
\]
After evaluation at $\vartheta$ the map to $\widehat R_p$ is
the map from constants in Theorem~\ref{drv:main}.
\end{lemma}
\begin{proof}
For any complex $L$ with endomorphism $F$, projection from
$\mathbf R\lim_F L$ to the last copy of $L$ induces an
equivalence on the fibres of $1-F$. Indeed the limit of the
fibres is a limit of equivalences, since $F$ acts homotopically
as the identity on the fibre. Equivalently, on the two-term
presentation the homotopy is given by the identity between
the two copies of $L$, with the appropriate sign. Thus by
\eqref{drv:tiltn}, modulo $p^n$ the assertion reduces to the
fibre of $1-F$ on $W_n(A)$.

On the étale site of $\Sp A$ the sequence
\[
 0\longrightarrow\underline{\Z/p^n}
 \longrightarrow W_n(\OO)\xrightarrow{1-F}W_n(\OO)
 \longrightarrow0
\]
is exact. One solves for successive coordinates by separable
Artin--Schreier equations, and the kernel has coordinates in
$\F_p$ locally, giving $W_n(\F_p)=\Z/p^n$. The finite Witt
sheaves are acyclic on affines by the filtration with quotients
$\OO$ and étale descent for quasi-coherent modules
\cite[Tags 0A3J and 03P2]{Stacks}. This proves the equivalence
at finite precision, compatibly with $n$. The factor
$\mathbf A_p(R)$ is a summand of the derived completion in
Lemma~\ref{drv:orbits}. Hence its fixed-point fibre is derived
$p$-complete, and taking the limit proves the equivalence.

It remains to identify the map induced by the original
characteristic-zero coordinate $\vartheta$. Put $X=\Sp R$,
$X_n=X\times\Sp(\Z/p^n)$, and let $i_n:X_n\hookrightarrow X$
be the closed immersion. On each affine étale $T\to X$ the
calculation above identifies the reduced fibre functorially
with $R\Gamma_{\rm et}(T_1,\Z/p^n)$, where $T_a=T\times_X X_a$.
These complexes represent $Ri_{1,*}\underline{\Z/p^n}$ on the
small étale site of $X$. The targets of evaluation represent
$Ri_{n,*}\OO_{X_n}$, since $T_n$ is affine and its structure
sheaf is acyclic there.

For a closed immersion the direct image of étale abelian
sheaves is exact and fully faithful, as can be checked on
stalks \cite[Tags 04FX and 04CA]{Stacks}. Thus both direct
images are sheaves in degree zero, even though their derived
sections can have higher cohomology. Identify the étale topoi
of $X_1$ and $X_n$ by nilpotent invariance
\cite[Tag 03SI]{Stacks}. The map at issue is now a map of
ordinary sheaves $\underline{\Z/p^n}\to\OO_{X_n}$. The
compatible fixed Witt units project to $1$ in the
Artin--Schreier--Witt kernel and to $1$ under $\vartheta$.
This determines the map on locally constant sections as the
inclusion of constants. These identifications commute with
reduction in $n$. Taking derived sections and the inverse
limit gives the asserted map.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{drv:main}]
Apply homotopy fixed points to \eqref{drv:before}.
The action permuting all rational indices is coinduced from
the trivial subgroup. For a fixed $p$ the product in the lower
left is coinduced from the action of $p^\Z$ on $\mathbf A_p$.
The derived invariants of a coinduced complex are the invariants
for the subgroup. This follows by applying the restriction and
coinduction adjunction to the trivial module, since restriction
and the products in coinduction are exact. The two right
vertices thus give $C(S)$ and $\prod_p C_p(S)$.
More explicitly, a coinduced family $(x_c)_c$ at $p$ is the
function $f$ on $\Gamma$ with $f(p^j c)=F^j x_c$.
Right translation gives the action in Lemma~\ref{drv:orbits},
and the lower arrow sends $f$ to $\vartheta\circ f$.
Evaluation at the identity therefore identifies its map
on invariants with the forgetful map from the fixed-point
fibre to $\mathbf A_p(S)$ followed by $\vartheta$.
Lemma~\ref{drv:asw} identifies this map with $\beta_p$,
first on affines and then by descent.

Reduction modulo $p^n$ kills the product of the other prime
factors, since $p$ is invertible there, and identifies the
two right vertices. Exactness of reduction and
\eqref{drv:coeff} now give \eqref{drv:T}.
\end{proof}

\subsection{What the ordinary limit loses}

For the affine line over $\Z$, $D(\Z[x])=\Z$. To see this,
each ghost at $s$ reduces modulo $p$ to a $p^i$th power for every
$i$, by considering the preceding indices $s/p^i$. It is
therefore constant modulo every prime and hence constant as a
polynomial. For integer ghosts on a $p$-tower the last two
ghosts at length $i+1$ differ by a multiple of $p^i$. This
follows by applying $z^p\equiv z\bmod p$ repeatedly to the
integer Witt coordinates, obtained recursively from the ghosts.
Any two consecutive ghosts may be made the last two at
arbitrary length. Thus all ghosts agree. Integer multiples
of the Witt unit give every constant integer list.

By \eqref{drv:tiltn} one factor of $\mathbf D(\Z[x])/p$
is the derived inverse limit of
$\F_p[x]$ under $x\mapsto x^p$. It has nonzero first cohomology.
In the product model for the limit the constant sequence of
polynomials $x$ is not in the image of
\[
 (g_i)_{i\ge0}\longmapsto (g_i-g_{i+1}^p)_{i\ge0}.
\]
Indeed $g_0$ would have coefficient one at $x^{p^j}$ for
every $j$, by expanding through index $j+1$.

This class is the image of the Artin--Schreier class of $x$
in \eqref{drv:T}, with the convention $1-\mathrm{Fr}$.
Put $A=\F_p[x]$, $L=\prod_{i\ge0} A$,
let $d$ be the displayed map and let $h=1-\mathrm{Fr}$ act
termwise. A cochain model for the fixed-point fibre on this
orbit is
\[
 L\xrightarrow{(d,h)} L\oplus L
      \xrightarrow{(h,-d)}L.
\]
For $w=(x,x,\ldots)$ we have $dw=hw$. The cocycle $(w,w)$
maps to $[w]\in\operatorname{coker}d$ on forgetting the
fixed points. Projection to the last stage evaluates the
second summand at index zero and gives $[x]\in A/(1-\mathrm{Fr})A$.

There is also a useful supply of covers on which no higher
inverse limit occurs.
\begin{proposition}\label{drv:covers}
Let $R$ be a flat $\Z$-algebra equipped with a homomorphism
$B\to R$. If Frobenius on $R/p$ is onto for every $p$, then
$\mathbf D(R)$ is concentrated in degree zero. Every affine
flat over $\Z$ has a faithfully flat affine cover of this kind.
On all terms of its \v{C}ech nerve the same conclusion holds.
Their homotopy totalization recovers $\mathbf D$ of the base.
\end{proposition}
\begin{proof}
Completed cohomology alone would miss a uniquely divisible
group in degree one. We prove surjectivity of the finite
transitions integrally. Fix $p$ and a target length $m\ge1$.
For $0\le k<m$ choose $L_k\in W_{m+1}(B)$ with
$F(L_k)=V^k(1)$ in $W_m(B)$. Indeed by Theorem~\ref{wt:ghost}
the target is represented by an element of $P$ on the window
$1,p,\ldots,p^{m-1}$. Apply $\psi_{1/p}$ and read the longer
window through $p^m$. Its ghosts at $p,\ldots,p^m$ give exactly
the desired list.

Write $[z]$ for a $p$-typical Teichmüller lift and use the
images of $L_k$ over $R$. Suppose a residual target has zero
coordinates below $k$ and coordinate $b$ at $k$. By
surjectivity of Frobenius modulo $p$ write
$b=z^{p^{k+1}}+pc$. The product formula and $FV=p$ give
\[
 F\bigl(L_k[z]+V^{k+1}[c]\bigr)
       =V^k[z^{p^{k+1}}]+pV^k[c].
\]
The right hand side has the required first $k+1$ coordinates.
Subtract this vector and continue. Thus
$F:W_{m+1}(R)\to W_m(R)$ is onto.

For a finite truncation set $S'$, the natural map of additive
groups
\[
 \W_{S'}(R)_{(p)}\longrightarrow\W_{S'}(R_{(p)})
\]
exists since multiplication by any integer prime to $p$ is
invertible on the target, by the finite filtration. That
filtration also proves the map is an isomorphism. The preceding
surjectivity argument applies to $R_{(p)}$. For the transition
from $(a',b')$ to $(a,b)$ write $a'=ka$, $k=p^j l$ with
$p\nmid l$. Under \eqref{base:split} a target factor numbered
$c$ uses the source factor numbered $cl$, of length at least
$e(c)+j$ since $kab\mid a'b'$. The map is restriction to
that length followed by $F^j$. Distinct target factors use
distinct sources, so the transition is onto at every prime.
Its additive cokernel is zero. Hence the cofinal tower has
vanishing first derived limit.

For an arbitrary flat base ring $R_0$ over $\Z$, first tensor
with $B$ and then repeatedly adjoin roots of $X^p-a$ for all
primes and all elements of the current ring, taking a union.
Each finite adjunction is free with the unit in a basis.
Faithful flatness passes to this union, and $B$ is faithfully
flat over $\Z$. Every positive tensor power of the resulting
algebra over $R_0$ is flat over $\Z$ and carries a map from $B$.
Modulo $p$ its elements are finite sums of pure tensors.
Taking $p$th roots of the factors gives a $p$th root of each
such sum. Thus the first assertion applies throughout the
\v{C}ech nerve. Finally, for any faithfully flat affine cover,
Amitsur exactness on each successive additive quotient gives
descent for every finite window. Commuting the homotopy
totalization with the limit over windows proves the result.
\end{proof}

\section{The integral correction for an elliptic curve}\label{drv:ell}

Let $E$ be an elliptic scheme over $U=\Sp\Z[1/N]$ with zero
section $e$. A tilde denotes the fibre of restriction by $e$,
a direct summand because the structure map splits it. Put
\[
 L=H^1(E,\OO_E),\qquad L_p=L\otimes\Z_p,\qquad
 a_p=v_p(\#E_p(\F_p))\quad (p\nmid N).
\]
Here $L$ is a line over $\Z[1/N]$ and $E_p$ is the closed fibre.
We have $\widetilde C(E)=L[-1]$. The following describes the
actual comparison lattice, including the extension between the
coherent and the finite terms.

\begin{theorem}\label{def:lattice}
The complex $\widetilde{\mathbf U}(E)$ is concentrated in degree
two and there is a canonical identification
\[
 H^2\widetilde{\mathbf U}(E)
       =\left(\prod_{p\nmid N}p^{-a_p}L_p\right)\big/L .
\]
At every $p\nmid N$ the comparison gives a natural isomorphism
\begin{equation}\label{def:pair}
 p^{-a_p}L_p/L_p
       \simeq\operatorname{Hom}(E_p(\F_p),\Q_p/\Z_p).
\end{equation}
The right side only sees the $p$-primary subgroup. The product
in the theorem is unrestricted.
\end{theorem}

\begin{proof}
Fix $p\nmid N$, write $X=E_p$, and set
$K_n=\widetilde R\Gamma_{\rm et}(X,\Z/p^n)$,
$K=\mathbf R\lim_n K_n$. First,
\begin{equation}\label{def:lang}
 H^1 K_n=\operatorname{Hom}(X(\F_p),\Z/p^n).
\end{equation}
Here is an elementary verification. The left side classifies
constant-group torsors trivialized at zero, up to isomorphism.
For this description one uses the surjection on $H^0$ induced
by $e$. The isogeny $\mathrm{Fr}-1$ of $X$ is finite étale
with constant kernel $X(\F_p)$. It trivializes every such
torsor. Indeed the connected component through the chosen
rational point of a torsor is geometrically connected.
The Galois action on its geometric connected components
is transitive, and the rational point fixes one of them.
By Riemann--Hurwitz this étale cover has genus one. With the chosen
point as origin its map $f:X'\to X$ is an isogeny
\cite[Chapter~III]{ks:Silverman}. The fibre over zero is
split, so $\mathrm{Fr}_{X'}-1$ kills $\ker f$ and factors
through $f$ as $g f$. Then $f g=\mathrm{Fr}_X-1$.
This gives a section of the pulled back torsor. Descent along
the connected Lang cover is now exactly a homomorphism from
its deck group, giving \eqref{def:lang} with the action by
translations.

The Artin--Schreier sequence identifies $K_1$ with the
fibre of $1-\mathrm{Fr}$ on $H^1(X,\OO_X)[-1]$. Its two finite
cohomology groups, in degrees one and two, have the same order.
The coefficient sequences and multiplicativity of the finite
Euler characteristic give the same assertions inductively
for $K_n$. The first derived limits of these finite groups
vanish. By \eqref{def:lang} the first cohomology in the
limit is $\operatorname{Hom}(X(\F_p),\Z_p)=0$, so $K=A[-2]$.
For clarity, $K/p^n=K_n$. This follows by reducing the
coefficient tower in the derived sense. For $m\ge n$ the
degree-zero coefficient is $\Z/p^n$ and the degree $-1$
coefficient $\ker(p^n:\Z/p^m\to\Z/p^m)$ is pro-zero, as
the transition through $n$ steps kills it. Consequently
$A/p^n=H^2K_n$, whose order equals $\#H^1K_n$ and is
bounded by $\#X(\F_p)$ by \eqref{def:lang}. These
identifications respect reduction. The inverse system
$A/p^n$ stabilizes by surjectivity, and
$A=\lim_n H^2K_n$ by vanishing of the first derived
limit of the $H^1K_n$. Thus $A$ is finite.
Under the Bockstein isomorphisms $H^1K_n\cong A[p^n]$,
multiplication by $p$ from $\Z/p^n$ to $\Z/p^{n+1}$ on
coefficients induces the inclusion $A[p^n]\to A[p^{n+1}]$.
Taking the direct limit gives
\[
             A=\operatorname{Hom}(X(\F_p),\Q_p/\Z_p).
\]

Next take the cofiber of the reduced $\beta_p$ in
\eqref{drv:square}. It has the form $M_p[-1]$ with
\[
                  0\longrightarrow L_p\longrightarrow M_p
                       \longrightarrow A\longrightarrow0.
\]
Modulo $p$ the map $H^1K_1\to H^1(X,\OO_X)$ is injective, by
the very same Artin--Schreier sequence after reduction by $e$.
Thus $H^0(M_p[-1]/p)=0$, or $M_p[p]=0$. As a finitely
generated torsion-free $\Z_p$-module of rank one, $M_p$ is
free. Inverting $p$ identifies
$M_p[1/p]$ with $L_p[1/p]$ via the displayed injection.
In a one-dimensional space the unique over-lattice of index
$p^{a_p}$ is $p^{-a_p}L_p$. This proves \eqref{def:pair}.
Finally the reduced upper left vertex of \eqref{drv:square}
is the fibre of
$L[-1]\to\prod_{p\nmid N}M_p[-1]$, induced by the diagonal.
Its map in degree one is injective.
\end{proof}

For instance $y^2=x^3+3x+2$ over $\F_5$ has five points.
The quadratic characters at $x=0,1,2,3,4$ are respectively
$-1,1,1,-1,-1$. Its discriminant is nonzero modulo $5$.
For the integral equation with the primes of bad reduction
removed, the comparison at five therefore enlarges the coherent
lattice by one step. The mere list of abstract cohomology groups
would allow a split extension with torsion and would miss this
enlargement.

For an odd prime of good reduction the correction is
nonzero precisely when Frobenius acts as the identity
on $H^1(E_p,\OO)$. Indeed this is equivalent by
Artin--Schreier and \eqref{def:lang} to divisibility of
$\#E_p(\F_p)$ by $p$. In that case $a_p=1$, since a
Weierstrass equation has at most two points over each
finite abscissa and just one at infinity, giving
$\#E_p(\F_p)\le2p+1<p^2$.
For a Legendre fibre with parameter in $\F_p$, this tests
$H(t)=1$ by Lemma~\ref{ks:frame}. The test always fails
for such a fibre. Its four rational points of order
dividing two force $4\mid\#E_p(\F_p)$, whereas $4p>2p+1$.
We return to this test over extensions of the residue
field in Section~\ref{def:legendre}.

\subsection{The real line and the component group}

There is a compact group attached to this calculation. Write
$L_v=L\otimes_{\Z[1/N]}\Q_v$ for $v\mid N$ and $L_\infty=L\otimes\R$.
For finite $p\nmid N$ keep the integral notation $L_p$ above.
Set
\[
 V_N=L_\infty\times\prod_{v\mid N} L_v,\qquad
 T_E=\left(V_N\times\prod_{p\nmid N} M_p\right)/L,
\]
with diagonal action. No lattice at a deleted prime is chosen.
The topology here is the ordinary quotient topology.

\begin{proposition}\label{def:compact}
The group $T_E$ is compact Hausdorff. The image of $L_\infty$
is dense in its identity component, and
\[
 \pi_0(T_E)=\prod_{p\nmid N}
       \operatorname{Hom}(E_p(\F_p),\Q_p/\Z_p),\qquad
 T_E/V_N=H^2\widetilde{\mathbf U}(E)
\]
where the second equality concerns abstract groups. The
identity component is obtained by replacing $M_p$ by $L_p$
at every good prime in the definition of $T_E$.
\end{proposition}
\begin{proof}
Choose a basis of $L$ just for the proof. Then $\Z[1/N]$ is
discrete and cocompact in $\R\times\prod_{v\mid N}\Q_v$.
Indeed $(-1,1)\times\prod_{v\mid N}\Z_v$ meets it only
at zero, so the diagonal subgroup remains discrete and
closed after including the compact factors.
Subtract a rational with prescribed principal parts at the
deleted primes and then an integer to put the real coordinate
in $[0,1]$. The resulting compact set surjects onto the
Hausdorff quotient. Reduction modulo all $L_p$ has
the asserted totally disconnected target. In its kernel,
density of the real line follows from density of $\Z[1/N]$
in $\prod_{v\mid N}\Q_v\times\prod_{p\nmid N}\Z_p$, by clearing
denominators and using the Chinese remainder theorem. Thus the
kernel is connected. The last quotient is immediate from
Theorem~\ref{def:lattice}, since $V_N$ maps injectively to $T_E$.
\end{proof}

The real direction has a metric from the curve. Use Serre
duality and the dual of the Hodge norm
$\|\omega\|^2=(i/2)\int_{E(\C)}\omega\wedge\overline\omega$
on invariant differentials. This supplies a real translation
group with a length, independently of any coordinates on the
Witt vectors. It uses the given elliptic curve and its complex
realization. It does not derive that realization from the finite
places, nor does it identify translation in $L_\infty$ with
the time action of $\Gamma$.

\section{The counit on normal charts}\label{dr:charts}

The ordinary and the derived limits in \eqref{base:window} serve
different purposes. We first determine the ordinary ring on a
normal chart. The requirement of arbitrarily long Frobenius
antecedents forces all its ghosts into a number field.

\begin{theorem}\label{dr:normal}
Let $R$ be a normal domain, torsion-free and finitely generated
over $\Z$. Let $N$ be the product of the rational primes invertible
in $R$ and $K$ the relative algebraic closure of $\Q$ in
$\operatorname{Frac}R$. Let $K_0$ be the largest subfield of $K$
abelian over $\Q$ and unramified at every finite $p\nmid N$. Put
\[
 A=\OO_{K_0}[1/N],\qquad \Gamma(N)=\langle p:p\mid N\rangle
 \ \subset\ \Gamma .
\]
Then the ghosts induce an isomorphism
\[
 D(R)\ \xrightarrow{\ \sim\ }\ \prod_{v\in\Gamma(N)} A,\qquad
 x\longmapsto(\theta_v x)_v .
\]
If $w\in\Gamma$ has $v_p(w)=0$ for all $p\mid N$, then
$\theta_{vw}x=\sigma_w(\theta_v x)$, where $\sigma_w$ is the
product of the arithmetic Frobenii of $K_0$ with exponents
$v_p(w)$ for $p\nmid N$. In particular the counit is projection
at $1$ followed by $A\hookrightarrow R$.
\end{theorem}

\begin{proof}
The image of $\Sp R$ in $\Sp\Z$ contains a nonempty open by
constructibility, so $N$ is finite. The field $K$ is a number
field by finite generation, and normality gives $\OO_K\subset R$.
Composita preserve the two conditions defining $K_0$.

Write $x_s=\theta_s x$. For each $s\in\Gamma$, prime $p$ and
$i\ge0$, start a $p$-typical window at $s/p^i$. Its coordinates
$z_j\in R$, which can depend on $i$, give
\begin{equation}\label{dr:ghost}
 x_s=\sum_{j=0}^i p^j z_j^{p^{i-j}},\qquad
 x_{ps}=\sum_{j=0}^{i+1} p^j z_j^{p^{i+1-j}} .
\end{equation}
This is restriction to powers of $p$ after shifting the first
ghost to $s/p^i$. Differentiation gives
$dx_s\in p^i\Omega^1_{R/\Z}$ for all $i$. Fix $p\nmid N$ and a
prime of $R$ above $p$. Krull intersection in the corresponding
local ring, applied to the finite module of differentials, gives
$dx_s=0$ in the differentials of $\operatorname{Frac}R$ over $\Q$.
In characteristic zero this implies $x_s\in K$, by extending a
transcendental element to a separating transcendence basis.
Applying the result to all the preceding ghosts and solving
recursively in \eqref{dr:ghost} gives $z_j\in R\cap K$ as well.

Let $K'$ be a Galois closure of $K$. For $p\nmid N$ choose a
prime $\mathfrak q$ of $R$ over $p$ and a place $P$ of $K'$
over $\mathfrak q\cap\OO_K$. Every element of $R\cap K$ is
integral there, since $R_{\mathfrak q}$ dominates the discrete
valuation ring of $K$ at this prime. Indeed an element of
negative valuation would have inverse in the maximal ideal
of $R_{\mathfrak q}$. Normalize $v_P(p)=1$ and
write $e$ for the ramification index. For every lift $\sigma$
of residue Frobenius in the decomposition group at $P$ we have
$v_P(\sigma z_j-z_j^p)\ge 1/e$. Raising a congruence between
integral elements of positive precision $c\ge 1/e$ to the
$p$th power gives precision at least
$\min(c+1,pc)\ge c+1/e$. The $j$th terms for $0\le j\le i$
in the comparison of the two sums in \eqref{dr:ghost} thus
agree to precision $j+(i-j+1)/e$. The additional term has
valuation at least $i+1$. Hence
\[
 v_P(\sigma x_s-x_{ps})\ \ge\ (i+1)/e .
\]
Letting $i$ increase proves $\sigma x_s=x_{ps}$ for every $s$.

The image of $\Sp R$ contains all but finitely many closed points
of $\Sp\OO_K$, again by constructibility and dominance.
Exclude the rational primes below any of the omitted points.
For each element of $\operatorname{Gal}(K'/\Q)$, Chebotarev
\cite[Chapter~VII, Theorem~13.4]{dr:Neukirch} supplies a
remaining unramified prime and a choice of place of $K'$ with
that element as Frobenius. The place below it on $K$ is in the
image, so the preceding calculation applies. The field generated
by all $x_s$ is therefore Galois and abelian, since the shifts are
bijective and commute. For each $p\nmid N$ all lifts at the
chosen place act alike on this field, so inertia acts trivially,
and the same holds at all conjugate places. Moreover all conjugates
of every $x_s$ are integral at that place. This proves $x_s\in A$
and the claimed formula for the remaining ghosts.

Conversely, on the displayed product use the permutations
$(y_v)_v\mapsto(y_{pv})_v$ for $p\mid N$ and componentwise
$\sigma_p$ for $p\nmid N$. These are commuting invertible
Frobenius lifts. For $p\mid N$ the congruence is vacuous, and
otherwise abelianity gives the same Frobenius at every place
above $p$, with $pA$ radical by unramifiedness. Apply
Proposition~\ref{base:univ} to evaluation at $1$ into $R$.
The resulting map has exactly the prescribed ghosts. Ghost
injectivity proves the assertion.
\end{proof}

\begin{corollary}\label{dr:cotangent}
On such a chart the canonical maps
\[
 \mathbb L_{R/\Z}\longrightarrow\mathbb L_{R/D(R)},\qquad
 \widehat{\mathrm{dR}}_{R/\Z}\longrightarrow
 \widehat{\mathrm{dR}}_{R/D(R)}
\]
are equivalences, the second for the Hodge filtration on
Hodge-completed derived de Rham complexes. For smooth charts
the latter comparison is represented by ordinary de Rham
complexes.
\end{corollary}
\begin{proof}
In Theorem~\ref{dr:normal} projection onto $A$ is localization
at an idempotent and $A$ is étale over $\Z[1/N]$. Hence
$\mathbb L_{A/D(R)}=\mathbb L_{A/\Z}=0$. Transitivity
\cite{dr:Illusie} identifies both cotangent complexes with
$\mathbb L_{R/A}$. The Hodge graded pieces of derived de Rham
are the shifted derived exterior powers of the cotangent complex,
by polynomial resolution. Induct on the finite Hodge quotients
and pass to their inverse limit. In the smooth case $R$ is
smooth over $A$ as well, since $A$ is étale over the base
and the graph into the base change is an open immersion.
Localization at the idempotent is étale, so smoothness also
holds over $D(R)$.
\end{proof}

\begin{proposition}\label{dr:fpqc}
For every torsion-free $R$ the first comparison of
Corollary~\ref{dr:cotangent} is an equivalence after derived
reduction modulo any positive integer. On the fpqc site of
flat affines over $\Z$ the presheaf
$R\mapsto\Omega^1_{R/D(R)}$ has zero associated sheaf.
\end{proposition}
\begin{proof}
The ring $D(R)$ is torsion-free, and $D(R)/p$ is perfect since
$\psi_p$ is an automorphism lifting Frobenius. Flat base change
gives
\[
 \mathbb L_{D(R)/\Z}\otimes_{\Z}^{\mathbf L}\F_p
 \simeq\mathbb L_{(D(R)/p)/\F_p}=0.
\]
Indeed Frobenius induces zero on differentials of a simplicial
polynomial resolution and is invertible on the perfect algebra.
Use transitivity and then successive prime factors of the modulus.
For the second assertion take a faithfully flat affine cover
$\Sp R'\to\Sp R$ as in Proposition~\ref{drv:covers}.
Surjectivity of the finite-window transitions along the countable
cofinal tower gives surjectivity of $\theta:D(R')\to R'$,
so $\Omega^1_{R'/D(R')}=0$.
\end{proof}

The distinction is visible on $\Z[t]$. Its relative differential
module on the chart is free on $dt$, whereas on $\Q[t]$ all
ghost coordinates are independent, and the counit is an
idempotent localization. The comparison on finite type charts
will be used Zariski locally. It gives no fpqc descent assertion
for the presheaf of ordinary relative differentials.

\section{An integral de Rham comparison}\label{dr:global}

Let $B_0=\Z[1/N]$ and let $X$ be smooth and proper over $B_0$.
Write
\[
 H=R\Gamma(X,\Omega^\bullet_{X/B_0}),\qquad
 F^1 H=\operatorname{fib}(H\to C(X)),\qquad
 H_p=H^\wedge_p,\qquad P_N=\prod_{p\nmid N}\Z_p .
\]
The first complex can be computed by the relative de Rham
complexes of Corollary~\ref{dr:cotangent} on connected affine
opens. They are normal charts and the comparison from the
absolute complex over $\Z$ is natural under restriction.
Localization from $\Z$ to $B_0$ does not change it.
Let $\phi_p$ act on $H_p$ by crystalline Frobenius via the
smooth lift $X_{\Z_p}$. Define
\begin{equation}\label{dr:V}
 \mathbf V(X)=\operatorname{fib}\left(
 H\longrightarrow\prod_{p\nmid N}H_p,\quad
 x\longmapsto ((1-\phi_p)x_p)_p\right).
\end{equation}

\begin{theorem}\label{dr:comparison}
Put $K_p(X)=R\Gamma_{\rm et}(X_p,\Z_p)$, the derived inverse
limit of cohomology with coefficients $\Z/p^n$. There is a natural
homotopy cartesian square
\[
\begin{matrix}
 \mathbf V(X)&\longrightarrow&H\\
 \big\downarrow&&\big\downarrow\\
 \displaystyle\prod_{p\nmid N}K_p(X)&
 \xrightarrow{\ \prod\beta_p^{\rm dR}\ }&
 \displaystyle\prod_{p\nmid N}H_p ,
\end{matrix}
\]
where the right arrow is completion and the lower arrow is
induced by constants in the de Rham complexes modulo $p^n$.
Projection to degree zero gives a natural exact triangle
\begin{equation}\label{dr:triangle}
 \mathbf V(X)\longrightarrow\mathbf U(X)\longrightarrow
 F^1 H\otimes_{B_0}^{\mathbf L}(P_N/B_0)
 \longrightarrow\mathbf V(X)[1].
\end{equation}
In particular the first map becomes an equivalence modulo every
positive integer.
\end{theorem}

\begin{proof}
We check the local comparison including its map to the lift.
Fix $p\nmid N$, write $A_n=\Z/p^n$ and put
$X^{(n)}=X\times\Sp A_n$. On the small \'etale site of $X_p$
consider the presheaf of complexes of $A_n$-modules given on
\'etale $T\to X_p$ by
\[
 \mathcal H_n(T)=R\Gamma_{\rm cris}(T/A_n,\OO_{\rm cris}),
\]
using the canonical divided powers on $(p)$. The \'etale lift
$T_n\to X^{(n)}$ exists uniquely up to unique isomorphism.
Crystalline comparison identifies this complex with
$R\Gamma(T_n,\Omega^\bullet_{T_n/A_n})$, naturally in the
smooth lift and compatibly with reduction
\cite[Tags 03SI, 07MW and 03P2]{dr:Stacks}.
Indeed the comparison is obtained by inverting the
projection of the crystalline de Rham complex onto its
degree-zero term after derived global sections, and then
restricting the complex to the thickening $T_n$
\cite[Tag 07LL]{dr:CrisFun}. Both projection and restriction
commute with pullback of the lifted diagrams, including
$T_m\to T_n$ over $\Sp A_m\to\Sp A_n$.
Thus $\mathcal H_n$ is a derived sheaf. Indeed \'etale pullback gives the
forms on $T_n$, and quasi-coherent cohomology agrees in
the Zariski and \'etale topologies term by term. Under the
identification of the \'etale topoi of $X_p$ and $X^{(n)}$,
the sheaf is represented by $\Omega^\bullet_{X^{(n)}/A_n}$.
In particular its derived global sections recover the value
at $T=X_p$.

Absolute Frobenius of $T$ is natural in $T$ as an $\F_p$-scheme.
We use its crystalline pullback before restricting the
functor to the small \'etale site of $X_p$. This gives an
endomorphism $\phi$ of $\mathcal H_n$. The reduction maps of
the divided power bases likewise give natural maps of sheaves
\begin{equation}\label{dr:reduction}
 \mathcal H_n\otimes^{\mathbf L}_{\underline{A_n}}\underline{A_m}
       \longrightarrow\mathcal H_m\qquad (1\le m\le n)
\end{equation}
commuting with Frobenius and with constants
\cite[Tags 07IC and 07IK]{dr:CrisFun}. These are equivalences.
Indeed the de Rham model is a bounded complex of flat
$\underline{A_n}$-modules. On the basis of affine \'etale
lifts its terms are flat over $A_n$ by smoothness, and this
passes to stalks by filtered colimits. Thus the derived
tensor in \eqref{dr:reduction} is computed termwise. Under
the comparison for the compatible lifts its map is ordinary
reduction of forms, giving the de Rham model at level $m$.
This calculation precedes taking derived global sections.

The structure maps to $\Sp\F_p$ commute with Frobenius,
which is the identity on the base. They give compatible maps
\[
 \underline{A_n}\longrightarrow
          \operatorname{fib}(1-\phi:\mathcal H_n\to\mathcal H_n)
\]
whose composites into $\mathcal H_n$ are constants. Equivalently
one takes the fibre map from the constant complex with identity
endomorphism, using the canonical inclusion into the fibre of
zero. This construction needs no global lift of Frobenius.

By \eqref{dr:reduction} and exactness of derived tensor
product, reduction of this map to $\F_p$ gives the same
map at level one. There the absolute Frobenius lifts itself
and acts by ordinary pullback on the de Rham complex.
It is zero on positive forms. Thus $1-\phi$ is the identity
on the kernel of projection onto $\OO_{X_p}[0]$, so that
projection induces an equivalence on fibres of $1-\phi$.
The map from constants now identifies with the inclusion
of the kernel in the Artin--Schreier sequence on the
\'etale site. It is therefore an equivalence to the fibre.
At level $n$ its cone has zero derived tensor with
$\underline{\F_p}$ over $\underline{A_n}$. Tensoring with
the finite filtration of $\underline{A_n}$ by powers of $p$,
whose successive quotients are $\underline{\F_p}$, proves
that the cone itself vanishes.

Take derived global sections and the inverse limit in $n$.
A finite affine cover of $X$ has affine intersections since
$X$ is separated. The resulting bounded \v{C}ech complex of
forms has flat $B_0$-terms and its termwise reduction computes
$R\Gamma(X^{(n)},\Omega^\bullet_{X^{(n)}/A_n})$. Thus the
limit of the middle complexes is $H_p$. We obtain a fibre
sequence
\begin{equation}\label{dr:local}
 K_p(X)\xrightarrow{\ \beta_p^{\rm dR}\ }H_p
                 \xrightarrow{\ 1-\phi_p\ }H_p .
\end{equation}
Taking the product and pulling back the first map along
completion proves the square. Projection to degree zero takes
$\beta_p^{\rm dR}$ to the actual map $\beta_p$ of
\eqref{drv:square}, since at every finite level both maps
from constants send $1$ to $1$ in the structure sheaf.
This compares the two pullbacks over the same complexes
$K_p(X)$ without requiring a Frobenius on the coherent lift.
The fibre of the resulting map of pullbacks
is therefore the fibre of
\[
 F^1H\longrightarrow\prod_{p\nmid N}(F^1H)^\wedge_p.
\]
The Hodge complex $F^1H$ is perfect over $B_0$ by proper
coherent finiteness and regularity of $B_0$. Thus the last
arrow is its tensor product with $B_0\to P_N$, giving
\eqref{dr:triangle}. Finally $P_N/B_0$ is uniquely divisible,
since $B_0/m\to P_N/m$ is an isomorphism for each $m\ge1$
by the Chinese remainder theorem and both rings are torsion-free.
\end{proof}

\begin{example}
At $X=\Sp\Z$ both complexes in the first arrow of
\eqref{dr:triangle} are $\Z\oplus(\prod_p\Z_p)[-1]$, since
crystalline Frobenius is the identity. For $X=\mathbf P^1_\Z$
take the reduced complexes using the section at infinity.
The reduced de Rham complex is $\Z[-2]$ and crystalline
Frobenius acts by $p$ on its completion. Indeed the lift
raising both homogeneous coordinates to their $p$th powers
multiplies the \v{C}ech class $dz/z$ by $p$. Hence
$1-\phi_p$ is invertible there, and \eqref{dr:local} gives
zero reduced \'etale complex. The reduced coherent complex
also vanishes. It follows that
\[
   \widetilde{\mathbf U}(X)=0,\qquad
   \widetilde{\mathbf V}(X)\simeq
                     \left((\prod_p\Z_p)/\Z\right)[-3].
\]
\end{example}

\begin{remark}
For smooth separated schemes of finite type over $B_0$ the
same proof gives the cartesian square. In \eqref{dr:triangle}
one uses as third term
\[
 \operatorname{cofib}\left(F^1H\longrightarrow
                         \prod_{p\nmid N}(F^1H)^\wedge_p\right).
\]
This term still has zero reduction modulo every positive
integer. Indeed the bounded flat \v{C}ech model for $F^1H$
completes termwise by surjectivity of the reduction maps.
Its completion at $p$ has the original reduction modulo each
$p^n$, by cancellation in the flat terms, and $p$ is invertible
on the other factors. The tensor description used above
requires care without perfectness. For the affine line over
$\Z$ the completed forms at one prime contain
$\sum_{j\ge0}p^j t^j\,dt$, whereas the image of
$\Z[t]\,dt\otimes_\Z\prod_l\Z_l$ consists of forms of
uniformly bounded degree.
\end{remark}

\begin{corollary}\label{dr:elliptic}
For the elliptic scheme of Section~\ref{drv:ell} put
$G=H^1_{\rm dR}(E/B_0)$ and $\omega=H^0(E,\Omega^1_{E/B_0})$.
Use subscripts $p$ for extension of scalars to $\Z_p$.
The endomorphism $1-\phi_p$ of $G_p$ is invertible over $\Q_p$,
and the lattice $\mathcal M_p=(1-\phi_p)^{-1}G_p$ in $G_p[1/p]$
satisfies
\[
 0\longrightarrow\omega_p\longrightarrow\mathcal M_p
   \longrightarrow p^{-a_p}L_p\longrightarrow0
\]
under rational Hodge projection. Reduced cohomology of
$\mathbf V(E)$ is concentrated in degrees two and three, with
\[
 H^2\widetilde{\mathbf V}(E)=
       \left(\prod_{p\nmid N}\mathcal M_p\right)\big/G,\qquad
 H^3\widetilde{\mathbf V}(E)=P_N/B_0.
\]
\end{corollary}

\begin{proof}
By duality for curves and the Hodge sequence, reduced de Rham
cohomology is $G$ in degree one, an extension of $L$ by
$\omega$, and $B_0$ in degree two by trace. Indeed the Hodge
terms are free and the differentials vanish over $\Q$, hence
integrally. The resulting free cohomology commutes with
reduction modulo $p$. On degree two $\phi_p$ is zero modulo $p$, since
modulo $p$ the map of de Rham complexes factors through
$\OO_{E_p}$ and $H^2(E_p,\OO)=0$. Thus $1-\phi_p$ is invertible
in degree two.

Put $T_p=\operatorname{Hom}(E_p(\F_p),\Q_p/\Z_p)$. The proof
of Theorem~\ref{def:lattice} gives
$\widetilde K_p(E)=T_p[-2]$. Applying reduced cohomology to
\eqref{dr:local} gives
\[
 0\longrightarrow G_p\xrightarrow{1-\phi_p}G_p
     \longrightarrow T_p\longrightarrow0 ,
\]
since the next arrow has torsion source and free target.
Identifying the second copy by $(1-\phi_p)^{-1}$ gives the
inclusion $G_p\subset\mathcal M_p$. Projection from de Rham
to coherent cohomology gives a map of this extension to
$0\to L_p\to p^{-a_p}L_p\to T_p\to0$, by taking cofibres
of the two maps from $\widetilde K_p(E)$. It is Hodge projection
on the left and identity on the right. The middle arrow is
therefore rational Hodge projection restricted to the lattice,
since the left inclusions become isomorphisms after inverting
$p$. The kernel and surjectivity follow by the snake lemma.
Finally in \eqref{dr:V}
the maps on reduced cohomology become diagonal inclusions in
both degrees after applying the local inverses. Their cokernels
give the two formulas.
\end{proof}

\begin{corollary}[Adjoint pairing]\label{dr:adjoint}
Let $A=1-\phi_p$ on $G_p$ and let $A^\#$ be its adjoint
for the alternating cup pairing followed by the trace. There
is a perfect pairing
\[
  \mathcal M_p/G_p \ \times\ G_p/A^\#G_p
                      \longrightarrow \Q_p/\Z_p .
\]
Under the projection of Corollary~\ref{dr:elliptic} and the
inclusion of the Hodge line, this is the pairing of
$p^{-a_p}L_p/L_p$ with $\omega_p/p^{a_p}\omega_p$.
In particular $G_p/A^\#G_p$ is canonically identified with
$E_p(\F_p)[p^\infty]$.
\end{corollary}
\begin{proof}
Write $\langle x,y\rangle$ for the cup pairing, and use
$\langle Ax,y\rangle=\langle x,A^\# y\rangle$.
The Hodge line is isotropic and the induced pairing
$L_p\times\omega_p\to\Z_p$ is perfect by Serre duality.
Thus $G_p$ is self-dual. The dual lattice to $A^{-1}G_p$
in the second argument is consequently $A^\#G_p$.
Reducing cup product modulo $\Z_p$ gives the first assertion,
as is also seen in elementary divisors.

Pairing against $\omega_p$ factors through rational Hodge
projection in the first argument. The projection of
$\mathcal M_p$ is $p^{-a_p}L_p$, with kernel $\omega_p$,
so $\mathcal M_p/G_p\simeq p^{-a_p}L_p/L_p$. Its full dual is
already obtained by pairing with $\omega_p$, with kernel
$p^{a_p}\omega_p$. This proves that inclusion induces the
isomorphism $\omega_p/p^{a_p}\omega_p\simeq G_p/A^\#G_p$.
The last assertion follows by finite biduality from
\eqref{def:pair}.
\end{proof}

\section{Arithmetic differentials with a variable target}\label{ks:global}

A Frobenius lift on the base fixes a target for relative
Frobenius. The obstruction can change if this lift changes.
We form one extension before making the choice. There are two
ways to use it. Keeping the full extension records the variation
with the target. Taking ordinary relative differentials of a
square-zero thickening gives the obstruction when the target
itself is allowed to deform. The latter extension on the special
fibre depends only on the family in characteristic $p$.

SHTUKA~II \cite[\S31, Theorem~32.1 and \S34]{AD} gives the graph conormal,
its iteration, the change of a prescribed base lift and
the Witt extension for the first powers. We recall their
common formulas to fix conventions. The point here is
that a family has two coefficient modules before those
choices. The second module arises by taking ordinary
relative differentials and is the quotient of functions
in \eqref{ks:Q}. It gives a Cartier extension on the
successive twists of the family. This changes the
deformation problem, and so is compatible with the
obstruction to descent in \cite[\S35]{AD}.

For the first power at one prime we use the calculus of total
$p$-differentials and Frobenius--Witt differentials
\cite{ks:DKRZ,ks:Saito}. See also Shimada \cite{ks:Shimada}
for obstruction classes with a given base lift. For the relation
between a moving lift and the Cartier extension over a perfect
field see the Nori--Srinivas obstruction in
\cite[Proposition~3.3.1]{ks:AWZ}. We give the construction for
all iterates relative to a smooth base, including its
interpretation on the whole base before choosing lifts.

\subsection{The simultaneous extension}

Use smooth separated schemes over a localization of $\Z$.
Write $X_p$ for the fibre at $p$, $i_p$ for its inclusion,
and $F_X$ for absolute Frobenius on this fibre. Let $\Sigma$
be a finite set of pairs $(p,r)$ with $p$ prime and $r\ge1$.
Write $h=p^r$ on such a component, and put
\[
 J_X=\prod_{(p,r)\in\Sigma} (i_p F_X^r)_*\OO_{X_p}.
\]
Thus $x\in\OO_X$ acts on that component by $\bar x^h$.
Form the square-zero extension $P_X$ of $\OO_X$ by $J_X$ with
elements $\tau(x)+V(a)$, where $V$ is the kernel inclusion,
$\tau$ is multiplicative and
\begin{equation}\label{ks:ring}
 \tau(x)+\tau(y)=\tau(x+y)+V(C(x,y)),\qquad
 C(x,y)_{p,r}=\frac{x^h+y^h-(x+y)^h}{p}\bmod p .
\end{equation}
The quotient is an integral polynomial before reduction.
The two ways of associating three summands agree by telescoping,
and $C(zx,zy)_{p,r}=\bar z^h C(x,y)_{p,r}$ gives distributivity.
The unit is $\tau(1)$. The integer $m$ in this ring has second
coordinates $(m-m^h)/p\bmod p$. For $r=1$ the coordinate law
is that of the length two Witt vectors over the special fibre,
with the first coordinate also retained over $\Z$.

These rings define a functorial thickening $X\subset X_\Sigma$.
Indeed on an affine chart localization at $\tau(g)$ localizes
the kernel by $g^h$ on the corresponding factor, and gives
ordinary localization on the quotient. A section of $P_X\to\OO_X$
is a collection of lifts of $F_X^r$ modulo $p^2$, one for each
pair in $\Sigma$. Writing the section as $\tau(x)+V(\delta(x))$
gives the pullbacks $x\mapsto x^h+p\delta(x)_{p,r}$ modulo $p^2$.
The ring laws and flatness give the converse. There is no
compatibility requirement among these lifts.

\begin{proposition}[The image of the eñe operations]\label{ks:ghost}
Let $\Sigma_1$ retain the primes of $\Sigma$, each with
exponent one. Denote the ring and kernel for this set by
$P_X^{(1)}$ and $J_X^{(1)}$. There is a ring map from the
big Witt ring to $P_X$ with first coordinate $x_1$ and
second coordinates
\[
        \frac{w_{p^r}-x_1^{p^r}}p\bmod p
                      =\bar x_p^{\,p^{r-1}},
\]
where $x_j$ are the coordinates in the eñe factorization
and $w_j$ the ghosts. The extension $P_X$ is the
square-zero pushout of $P_X^{(1)}$ by
\[
 \beta:J_X^{(1)}\longrightarrow J_X,\qquad
 (a_p)_p\longmapsto(a_p^{p^{r-1}})_{p,r}.
\]
The image of the Witt ring is the subring obtained by
restricting the second coordinates to $\operatorname{im}\beta$.
\end{proposition}
\begin{proof}
In the ghost sum all terms with index $p^i$ for $i\ge2$
are multiples of $p^2$. The laws of the ghosts modulo
$p^2$ give exactly \eqref{ks:ring} and the product rule
because eñe multiplication multiplies the ghosts. The
coordinates $x_1,x_p$ are free locally. The map $\beta$
is linear for the indicated module structures and carries
the first addition law to \eqref{ks:ring} by the binomial
theorem modulo $p^2$. Thus the map of extensions sending
$\tau(x)$ to $\tau(x)$ and inducing $\beta$ on kernels
exhibits the pushout, as is checked on kernel and quotient.
\end{proof}

For example, retain the first two powers of one prime. The two
Witt corrections have the form $(a,a^p)$, so on a nonempty
special fibre they cannot equal $(0,1)$, a pair allowed in
the square-zero thickening.

When two exponents for one prime occur, the independent
second coordinates therefore contain more information
than the first-order values of the ghosts. For iterates
of a single lift the coordinates again lie in the stated
image. Indeed substituting the pullback of a lift into
$x^{p^s}+p\delta_s(x)$ kills the correction in the first
summand modulo $p^2$ and raises the coefficient of $p$ in
the second to the corresponding Frobenius power.

Set $A_X=\Omega^1_{X_\Sigma/\Z}|_X$. There is an exact sequence
\begin{equation}\label{ks:extension}
 0\longrightarrow J_X\xrightarrow{\epsilon} A_X
  \longrightarrow \Omega^1_{X/\Z}\longrightarrow0,\qquad
 \epsilon(a)=-dV(a).
\end{equation}
In fact the conormal sequence is exact on the left since the
ring has sections on smooth affine charts by formal smoothness.
The section just described gives the retraction
$w(x)=d\tau(x)\mapsto\delta(x)$. Conversely a retraction defines
a section by the same formula. To check this, differentiate
\eqref{ks:ring} and $\tau(xy)=\tau(x)\tau(y)$ to obtain
\[
 w(x+y)=w(x)+w(y)+\epsilon(C(x,y)),\qquad
 w(xy)=xw(y)+yw(x).
\]
Throughout these sections the obstruction of an extension
means the class of its retraction torsor, with differences
taken in the order second minus first. For an extension
with inclusion $\iota$ and projection $\pi$, write $r_U,r_V$
for two local retractions and $s_U,s_V$ for their associated
right splittings. On the overlap
\[
            (s_V-s_U)\pi=-\iota(r_V-r_U).
\]
Thus the convention for retractions reverses the sign of
the \v Cech cocycle of right splittings.

\begin{theorem}[Two sequences for a smooth family]\label{ks:trans}
Let $f:X\to S$ be smooth. Define
\[
 A_{S,X}= f^*A_S\amalg_{f^*J_S}J_X,\qquad
 Q_{X/S}=J_X/f^*J_S
\]
using the natural map $\alpha:f^*J_S\to J_X$ on the kernels.
This map is injective. There are natural exact sequences
\begin{align}
 0&\longrightarrow A_{S,X}\longrightarrow A_X
           \longrightarrow\Omega^1_{X/S}\longrightarrow0,
                    \label{ks:marked}\\
 0&\longrightarrow Q_{X/S}\longrightarrow
        \Omega^1_{X_\Sigma/S_\Sigma}|_X
           \longrightarrow\Omega^1_{X/S}\longrightarrow0 .
                    \label{ks:free}
\end{align}
The second is the pushout of the first by the quotient
$A_{S,X}\to Q_{X/S}$. For a smooth tower $X\to S\to T$ the
submodules $J_X\subset A_{T,X}\subset A_{S,X}\subset A_X$
have successive quotients
$(X\to T)^*\Omega^1_{T/\Z}$, $f^*\Omega^1_{S/T}$ and
$\Omega^1_{X/S}$.

A retraction $u:A_S\to J_S$ induces
$\lambda_u:A_{S,X}\to J_X$ by $\alpha f^*u$ and the identity.
The pushout of \eqref{ks:marked} by $\lambda_u$ classifies
through its retractions the lifts on $X$ over the prescribed
lifts on $S$. Its obstruction is affine in $u$. Its linear
part on a difference $v:\Omega^1_{S/\Z}\to J_S$ is the boundary
of $\alpha f^*v$ for the ordinary cotangent sequence of $f$.
\end{theorem}
\begin{proof}
For a pair $(p,r)$ put $B=S_p$, $X_0=X_p$, and factor $F_X^r$
as
\begin{equation}\label{ks:factor}
 X_0\xrightarrow{G_r}X_r=X_0\times_{B,F_B^r} B
       \xrightarrow{\pi_r}X_0 .
\end{equation}
Here $G_r$ is relative Frobenius. The component of $\alpha$ is
the direct image under $i_p\pi_r$ of
$\OO_{X_r}\to G_{r*}\OO_{X_0}$ by affine base change.
This is the inclusion of the constant monomial in a locally free
module. In relative \'etale coordinates a basis consists of the
monomials with exponents less than $h$, by the Cartesian
property of relative Frobenius for \'etale maps. Thus
\begin{equation}\label{ks:Q}
 Q_{X/S}=\bigoplus_{(p,r)\in\Sigma}(i_p\pi_r)_* B_r,\qquad
 B_r=G_{r*}\OO_{X_0}/\OO_{X_r}.
\end{equation}

The inverse image of $f^*\Omega^1_{S/\Z}$ in $A_X$ is
$A_{S,X}$ by comparing \eqref{ks:extension} on the two schemes.
This proves \eqref{ks:marked} and the assertion for a tower.
Quotient by $f^*A_S$ and apply transitivity for ordinary
differentials to get \eqref{ks:free}. A retraction of the
pushout by $\lambda_u$ is a retraction of \eqref{ks:extension}
restricting to $\alpha f^*u$ on $f^*A_S$. Evaluating on $w(x)$
gives exactly the compatibility of the lifts. Differences of
local retractions corresponding to $u+v$ and $u$ are local
extensions of $\alpha f^*v$ to $\Omega^1_{X/\Z}$. Their
differences on overlaps give the asserted boundary.
\end{proof}

All finite sets $\Sigma$ can be used at once. Forgetting components
gives projections of the extensions, induced by closed immersions
of thickenings. This defines inverse systems of quasi-coherent
modules with the indicated transitivity. On a smooth affine
chart one can choose local lifts for every pair and so split
\eqref{ks:extension} compatibly at all stages. Alternatively one
may use sheaf products for the kernels. The inverse system
avoids identifying an infinite sheaf product with a quasi-coherent
module. Nor is the coefficient in \eqref{ks:marked} just
$f^*A_S$. The discrepancy \eqref{ks:Q} is already nonzero in
relative dimension one.

\subsection{The marked class on a special fibre}

Fix $(p,r)$ and use \eqref{ks:factor}. Pull \eqref{ks:extension}
back by $i_p F_X^r$ and push its kernel out by evaluation at
the chosen component, using adjunction. The resulting extension
\[
 0\longrightarrow\OO_{X_0} e\longrightarrow E_r(X)
          \longrightarrow (F_X^r)^*\Omega^1_{X_0/\F_p}
          \longrightarrow0
\]
is the conormal of the graph of $F_X^r$ in $X\times_{\Z}X$.
In fact $e$ maps to $[p]$ and $w(x)$ to
$[1\otimes x-x^h\otimes1]$ in the graph ideal modulo its square.
Expansion verifies the relations above, with the factors $x,y$
in the product rule replaced by $\bar x^h,\bar y^h$.
The conormal modulo the image of $[p]$ is the conormal over
$\F_p$, and evaluation on any local lift of the graph shows
injectivity on the coefficient of $[p]$. This proves the
identification on both end terms and hence in the middle.

On the special fibre write $f_0:X_0\to B$. The corresponding
sequence from \eqref{ks:marked} becomes
\begin{equation}\label{ks:markedp}
 0\longrightarrow f_0^*E_r(S)\longrightarrow E_r(X)
           \longrightarrow (F_X^r)^*\Omega^1_{X_0/B}
           \longrightarrow0 .
\end{equation}
Its pushout by the projection of $E_r(S)$ onto its quotient is
the $r$-fold Frobenius pullback of the ordinary cotangent sequence
on $X_0$. Retractions of $E_r(S)$ onto the coefficient line
form an affine space bundle over $B$. Each vector in $E_r(S)$
defines an affine function there by evaluation, and locally
splitting the extension shows that this identifies $E_r(S)$
with all affine-linear functions in the retraction variable.
Thus \eqref{ks:markedp} has the coefficients required to keep
the constant term and the linear variation together, even
when there is no global choice of a lift on the base.

There are natural identifications
\begin{equation}\label{ks:iteration}
                E_r(X)\simeq (F_X^{r-1})^* E_1(X)
\end{equation}
compatible with \eqref{ks:markedp}, taking $e$ to $e$ and matching
the two symbols of $x$. Indeed
$C(x,y)_{p,r}=C(x,y)_{p,1}^{p^{r-1}}$ by the binomial theorem
modulo $p^2$. The integer coefficients agree since
$m^{p^r}\equiv m^p\bmod p^2$ for $r\ge1$. The symbols and
these relations present the extension, since the quotient
by $e$ presents Frobenius-pulled-back differentials and the
coefficient line injects. This proves \eqref{ks:iteration}
without choosing any lifts.

\subsection{The intrinsic quotient and its deformation problem}

For the rest of the section let $\Sigma=\{(p,r)\}$ and set
\[
 R_r=\Omega^1_{X_\Sigma/S_\Sigma}|_{X_0}.
\]
The right term of \eqref{ks:free} is locally free, so restriction
gives an extension of $\Omega^1_{X_0/B}$ by $\pi_{r*}B_r$.
Retractions onto the kernel before and after restriction agree,
since the kernel is killed by $p$.

Use $G_0=\operatorname{id}_{X_0}$.
Factor $G_r$ as $H G_{r-1}$, where
$H:X_{r-1}\to X_r$ is relative Frobenius. Write
$B(H)=H_*\OO_{X_{r-1}}/\OO_{X_r}$. By pullback of functions
under $G_{r-1}$ there is an inclusion $B(H)\subset B_r$.
The relative Cartier sequence is
\begin{equation}\label{ks:Cartier}
 0\longrightarrow B(H)\xrightarrow{-d}
 H_* Z^1_{X_{r-1}/B}\xrightarrow{\mathrm{Car}}
                   \Omega^1_{X_r/B}\longrightarrow0 ,
\end{equation}
where $Z^1$ denotes closed one-forms. Recall that in \'etale
coordinates the relative de Rham complex under $H_*$ is a
tensor product over the target of one-variable complexes.
Each has the surviving monomials $1$ in degree zero and
$z^{p-1}dz$ in degree one, the other pairs being joined by
unit integers. The inverse Cartier rule sends the differential
of the twisted coordinate to the class of $z^{p-1}dz$. It is
independent of coordinates since $x\mapsto x^{p-1}dx$ modulo
exact forms has the twisted derivation laws by
\eqref{ks:ring}. This proves the sequence and fixes its sign.

Let $K_r$ denote \eqref{ks:Cartier} pushed out by
$B(H)\subset B_r$, using the same letter for the middle
term. Denote by $X_{[2]}$ and $S_{[2]}$ the reductions modulo
$p^2$ of the original schemes.

\begin{theorem}[Freedom of the target]\label{ks:freedom}
There is a canonical isomorphism of extensions
\begin{equation}\label{ks:fibreproduct}
 R_r\simeq \Omega^1_{X_0/B}
 \times_{\pi_{r*}\Omega^1_{X_r/B}}\pi_{r*} K_r .
\end{equation}
The first map into the common target is adjoint to the
base-change identification. In particular this extension is
intrinsic to $X_0/B$, with no dependence on the lifts.

Its retractions classify pairs
\[
  \widetilde X_r\ \text{smooth over }S_{[2]},\qquad
  \widetilde G_r:X_{[2]}\longrightarrow\widetilde X_r
             \ \text{over }S_{[2]},
\]
with a specified identification of their reduction with
$(X_r,G_r)$, up to isomorphism of the target inducing the
identity on $X_r$ and intertwining the two lifted maps.
Such an isomorphism of pairs, if it exists, is unique.
The obstruction is the class of $K_r$ in
\[
 H^1(X_r,T_{X_r/B}\otimes B_r).
\]
When it vanishes the set of pairs is a torsor under the
corresponding $H^0$.
\end{theorem}
\begin{proof}
For a function $x$ on $X$ write $x_j$ for the image of
$\bar x$ on $X_j$ under the first projection. Send the symbol
$w(x)$ to
\[
   \left(d\bar x,\ x_{r-1}^{p-1}d x_{r-1}\right)
\]
with the second entry taken in the pushout defining $K_r$.
This lies in the fibre product by the inverse Cartier rule.
Send the kernel identically to the kernel. For addition the
difference between the value on $x+y$ and the sum of the values
in the second entry is
$-d C_p(x_{r-1},y_{r-1})$, writing $C_p$ for the component at
$(p,1)$. The function inside the differential maps to
$C(x,y)_{p,r}$ in $B_r$. The product rule follows from
$x_{r-1}^p=H^*x_r$. Symbols of base functions vanish, as do
their kernel coefficients in $B_r$. To see that the relations
suffice, quotient the presentation by its kernel generators.
There remain exactly the relations of relative differentials.
The kernel generators already inject by \eqref{ks:free}.
This proves \eqref{ks:fibreproduct}. The left injection in
\eqref{ks:Cartier} explains the use of the minus sign.

For the geometric interpretation use the homeomorphism on
spaces induced by $G_r$. The image of $\OO_{X_r}$ in
$\OO_{X_0}$ will be denoted by $D$. A lift as in the
theorem has injective pullback on rings. Indeed this holds
modulo $p$, and on the ideals generated by $p$ the map is
again $G_r^*$ by flatness over $\Z/p^2$. Its image $L$ in
$\OO_{X_{[2]}}$ satisfies
\[
   L\bmod p=D,\qquad
   L\cap p\OO_{X_{[2]}}=pL=pD ,
\]
where the last term uses the identification by multiplication
by $p$. Two pairs with the same image are uniquely isomorphic
as marked pairs, since injectivity of pullback forces the
isomorphism on their common image to be the identity.

Choose locally an element $x^h+p a$ of $L$ lifting $\bar x^h$.
Then $a\bmod D$ is unambiguous in $\OO_{X_0}/D$. Addition and
multiplication in $L$ give the relations for a retraction of
$R_r$ via $w(x)\mapsto a\bmod D$. Functions from $S$ have
value zero since $L$ contains their images. Conversely work
locally over an affine base and choose a lift $\phi$ of $F_B^r$
on $S_{[2]}$. Take the target $X_{[2]}\times_{S_{[2]},\phi}S_{[2]}$.
A local lift of $G_r$ into it exists by smoothness.
The difference from any given retraction is locally a map
$\Omega^1_{X_0/B}\to\pi_{r*}B_r$. Lift it locally to
$\pi_{r*}G_{r*}\OO_{X_0}$ using local freeness. By adjunction
this is a derivation on target functions along $G_r$.
Changing the local lift by $p$ times that derivation produces
the required retraction.

These local images glue. Indeed $D$ is generated over base
functions by the $\bar x^h$, and equality of retractions
makes their chosen lifts agree modulo the common ideal $pD$.
The corresponding $L$ therefore coincide. Gluing the image
rings gives a scheme, since locally they are precisely the
rings of the smooth targets used in the construction. This
also proves the assertion about isomorphisms. Finally
$\pi_r$ is an affine universal homeomorphism by base change
of $F_B^r$. It is finite here since $B$ is smooth over $\F_p$,
but the affine property suffices below. As
$\pi_r^*\Omega^1_{X_0/B}=\Omega^1_{X_r/B}$, adjunction in
\eqref{ks:fibreproduct} identifies local right splittings
of the two extensions, equivalently retractions via the
corresponding projections onto the kernel. The obstruction
and the space of choices follow by taking differences on
overlaps.
\end{proof}

Formation of $K_r$ commutes with arbitrary base change in
characteristic $p$. This follows from the coordinate description
of \eqref{ks:Cartier} and the local bases in \eqref{ks:Q}. In
particular, once lifts of the source and base modulo $p^2$
exist, the problem with variable target has the same answer
for every choice of such lifts. This statement concerns the
set of pairs up to the specified target isomorphisms. It does
not identify the different marked targets.

\begin{corollary}[Passage to the next iterate]\label{ks:return}
Write $e_r$ for the class of $K_r$. Let
$\rho:X_{r+1}\to X_r$ be the base change projection obtained
by applying $F_B$ to the base of $X_r$. Factor $G_{r+1}$ as
$H_rG_1$, with $H_r:X_1\to X_{r+1}$ the relative $r$-fold
Frobenius of $X_1/B$. Then
\begin{equation}\label{ks:iterationB}
 0\longrightarrow \rho^*B_r\xrightarrow{\iota}B_{r+1}
       \longrightarrow H_{r*} B_1\longrightarrow0,\qquad
 e_{r+1}=\iota_* \rho^* e_r .
\end{equation}
In particular the next obstruction vanishes precisely when
$\rho^* e_r$ comes from a section of
$T_{X_{r+1}/B}\otimes H_{r*}B_1$ by the boundary map.
\end{corollary}
\begin{proof}
Take successive quotients of
$\OO_{X_{r+1}}\subset H_{r*}\OO_{X_1}\subset G_{r+1,*}\OO_{X_0}$.
The first quotient is the base change of $B_r$. After this
base change the last single Frobenius in the construction of
$K_r$ is the last one for $K_{r+1}$. The inclusions of its
coefficient module into the two quotients differ precisely
by $\iota$. The result follows by composition of pushouts
and the cohomology exact sequence.
\end{proof}

When a lift of the target is specified, the class of the
obstruction for that lift maps to $e_r$ by the quotient
$G_{r*}\OO_{X_0}\to B_r$. Indeed the corresponding local
retractions in the proof differ by the reductions modulo $D$
of the differences of local lifts. Thus the loss of information
on forgetting the target is measured by an ordinary quotient
of functions. The passage from \eqref{ks:markedp} to
\eqref{ks:fibreproduct} changes the coefficient module. It
does not give a functorial antecedent of $E_1(X)$ under
ordinary Frobenius pullback.

\subsection{Which divided differentials occur?}

For a fixed model, \cite[Theorem~32.1 and (32.1)--(32.3)]{AD}
characterizes the lifts coming from a preceding iterate by the
vanishing of their divided differential. When the target can
vary there is a corresponding description of \emph{all} the
possible differentials. It involves a twist of the preceding
extension even when the new obstruction vanishes.

\begin{proposition}\label{ks:divfamily}
In \eqref{ks:iterationB} let $T=T_{X_{r+1}/B}$, $Q=H_{r*}B_1$,
and let $\partial$ be the connecting homomorphism after tensoring
the short exact sequence by $T$. The images of the retractions of
$K_{r+1}$ in $H^0(X_{r+1},T\otimes Q)$ form precisely the set
\[
 \bigl\{\eta:\partial\eta=-\rho^* e_r\bigr\}.
\]
Each nonempty fibre is a torsor under
$H^0(X_{r+1},T\otimes\rho^*B_r)$. The fibre over zero identifies
with the retractions of $\rho^*K_r$.
For lifts as in Theorem~\ref{ks:freedom}, the image $\eta$ is the
relative divided differential, via $[b]\mapsto db$ on $B_1$.
\end{proposition}
\begin{proof}
Choose local retractions $t_i$ of $\rho^*K_r$ and push them
out to retractions $t'_i$ of $K_{r+1}$. For a global retraction
$s$, the differences $s-t'_i$ are sections of $T\otimes B_{r+1}$.
Their images in $T\otimes Q$ agree independently of the choices.
Their differences on overlaps are $-(t'_j-t'_i)$, proving the
boundary formula with our convention. Conversely, if the
boundary has this value, choose local lifts of $\eta$. After
refinement their differences can be made equal to
$-(t'_j-t'_i)$ by adjusting the lifts in $T\otimes\rho^*B_r$.
Adding $t'_i$ glues them to a retraction. The same calculation
identifies the fibres, including the one over zero.

In local coordinates the lifted pullback takes a target
coordinate to $x^{p^{r+1}}+p b$. Since $r+1\ge2$, division of
its relative differential by $p$ followed by reduction gives
$db$. Changing the target lift adds a function from $X_{r+1}$
to $b$ modulo $p$, and the corrections for the local pushed
retractions come from $X_1$. Both disappear under $d$.
The kernel of the relative differential on functions is exactly
the pullback from $X_1$, by the same monomial calculation as in
\eqref{ks:Cartier}. This proves the claimed identification.
\end{proof}

\section{Frobenius returns of the Legendre family}\label{ks:legendre}

We compute both obstructions on one family over $\Z[1/2]$.
Their orders along the supersingular divisor are different.
In particular, for a higher iterate every geometric fibre
admits a lift with moving target although the family admits
none near this divisor. Over its complement we give the
compatible lifts to every precision and compute the induced
connection and horizontal Frobenius in rank two.
The curve in \cite[Example~32.4]{AD} corresponds
to $t=-1$ and $p\equiv3\bmod4$. Here we keep the parameter
and vary both the return and the precision. In this section
$t$ is the Legendre parameter.

Write
\[
 S=\Sp\Z[1/2,t,1/(t(t-1))],\qquad
 E_t:\ y^2=g_t(x)=x(x-1)(x-t)
\]
for the base and the smooth projective family, pointed at
infinity. Fix any odd prime $p$. Set
\[
 A=\F_p[t,1/(t(t-1))],\quad B=\Sp A,\quad
 m=(p-1)/2,\quad d_r=(p^r-1)/(p-1).
\]
The Hasse polynomial in our normalization is
\begin{equation}\label{ks:Hasse}
 H=[x^{p-1}]g_t(x)^m=(-1)^m\sum_{j=0}^m \binom mj^2 t^j .
\end{equation}
We use $H$ here for a function, and write $G_r$ for the
relative Frobenius of the special fibre $X_0$ of $E_t/S$.

\begin{lemma}\label{ks:frame}
Put $\omega=dx/y$, $\kappa=1/(t(1-t))$ and
$\xi=\kappa\omega^\vee$, where $\omega^\vee$ is the dual
vector field. Then $\omega$ trivializes the relative
cotangent bundle. A basis of $H^1(E_t,\OO)$ over the base
ring is $\alpha=[y/x]$. The Kodaira--Spencer boundary sends
$\partial_t$ to $\alpha\otimes\xi$. Over $B$, the map
on $H^1(\OO)$ induced by $G_r$ is multiplication by
$H^{d_r}$ in the corresponding bases. All these computations
commute with base change. The polynomial $H$ has only simple
zeros, all away from $0,1$.
\end{lemma}
\begin{proof}
Use the two affine charts $U$ with coordinates $x,y$ and
$V$ with $z=1/x,\ w=y/x^2$, so $w^2=z(1-z)(1-tz)$.
The form is $-dz/w$ on $V$ and is a basis also at the
branch points, by the simplicity of the roots. In the
Laurent ring on the overlap, the even part is a sum of
functions from the two charts. In the odd part the
monomials $yx^j$ with $j\ge0$ extend to $U$ and those with
$j\le-2$ to $V$. This proves the assertion about $\alpha$
and also gives $H^0(\OO)$ equal to the base ring.

Lift $\partial_t$ on the two charts by
\[
 D_U x=\frac{x(x-1)}{t(t-1)},\qquad
 D_V z=\frac{z(z-1)}{t-1}.
\]
Each derivation preserves the ideals of the three roots of
the corresponding cubic. It extends to the double cover by
logarithmic differentiation of the equation. Now
$D_V x=(x-1)/(t-1)$ and
$\omega(D_V-D_U)=\kappa y/x$, proving the boundary formula.
Over $B$ one has $(y/x)^p=y g_t(x)^m/x^p$, with the sole
surviving coefficient \eqref{ks:Hasse}. Iteration multiplies
this coefficient by successive Frobenius powers. The formulas
are identities of relative modules and cocycles, including
the pullback of the boundary on the parameter line.

Finally $H(0)\ne0$ and $H(1)=(-1)^m\binom{2m}{m}\ne0$.
The coefficient recursion gives
\[
 t(1-t)H''+(1-2t)H'-\tfrac14 H=0 .
\]
At a root of order $2\le l\le m<p$ the leading term of
the first summand has order $l-2$ and cannot cancel.
\end{proof}

We call $H\ne0$ the ordinary locus and $H=0$ the
supersingular divisor, using the action on $H^1(\OO)$.

\begin{theorem}[The scheme of lifting parameters]\label{ks:graph}
There exists $c\in A$ with $(c,H)=A$ such that the following
holds for every $r\ge1$. Let $L$ be a flat $\Z/p^2$-algebra,
$\bar L=L/pL$, $s,s-1\in L^\times$ and $v\in\bar L$.
The relative Frobenius of order $r$ lifts to a morphism
\[
                  E_s\longrightarrow E_{s^{p^r}+p v}
                  \quad\text{over }L
\]
if and only if, at $t=\bar s$, one has
\begin{equation}\label{ks:equation}
     H^{d_{r-1}}\big(c^{p^{r-1}}+H^{p^{r-1}}v\big)=0 .
\end{equation}
The lift can be required to preserve infinity and is then unique.
The zero scheme of \eqref{ks:equation} in $\mathbf A^1_B$
is the disjoint union of the graph of
$v=(-c/H)^{p^{r-1}}$ over the ordinary locus and the full
affine line over $V(H^{d_{r-1}})$. The graph parameter has
poles of order $p^{r-1}$ at each supersingular point.

For the variable target of Theorem~\ref{ks:freedom} one has
\begin{equation}\label{ks:annihilator}
 \begin{split}
 H^1(X_r,T_{X_r/B}\otimes B_r)&\simeq A/(H^{d_r}),\\
 e_r&=H^{d_{r-1}}c^{p^{r-1}}\bmod H^{d_r},\\
 \operatorname{Ann}_A(e_r)&=(H^{p^{r-1}}).
 \end{split}
\end{equation}
\end{theorem}

\begin{proof}
For the fixed target $t\mapsto t^{p^r}$ the obstruction to
lifting the morphism has coefficient module
$G_r^*T_{X_r/B}=(F_X^r)^*T_{X_0/B}$. Its $H^1$ has basis
$\alpha\otimes(F_X^r)^*\xi$. Let $c$ be the coefficient
for $r=1$ in this basis. The retraction on the base sends
the symbol of $t$ to zero for every $r$. Under
\eqref{ks:iteration} it is the pullback of the first
retraction. The obstruction for $r$ is therefore the
pullback of the first obstruction by $F_X^{r-1}$, with
coefficient $H^{d_{r-1}} c^{p^{r-1}}$ by
Lemma~\ref{ks:frame}.

Varying the base lift by $p v$ adds
$v H^{d_r}$ to this coefficient by the linear variation
of Theorem~\ref{ks:trans} and Lemma~\ref{ks:frame}.
Indeed the lifts of the infinitesimal parameter change
are $v$ times the two pulled-back vector fields $D_U,D_V$.
One may do this with a free parameter $v$ by extending
the base by a polynomial variable. The local lifts and their
differences pull back along $t\mapsto s$ and any lift of
$v$ to $L$. Multiplication by $p$ identifies the reduction
with the square-zero ideal throughout, and the Laurent
calculation still computes $H^1$ over $\bar L$. This proves
\eqref{ks:equation} without assuming an endomorphism of $L$.
A lift may be translated on the target by the negative of
the image of infinity. The difference of any two lifts is
infinitesimally a global section of $G_r^*T_{X_r/B}$ after
base change. It is constant in our frame and vanishes if
both lifts preserve infinity.

We prove $(c,H)=A$ by a calculation with differentials.
Take a geometric zero $a$ of $H$ over a perfect field $k$
and lift $a$ to $s\in W_2(k)$, the ring of length two
Witt vectors. If $c(a)=0$, there is a lift of $G_1$ to
the target $E_{s^p}$. Its pullback on relative forms is
zero modulo $p$, so division by $p$ and reduction give a
well-defined map on the special fibre. On the invariant
form of the target the value must be $\lambda\omega$ for
some $\lambda\in k$. At the generic point write the
pullback of the target coordinate as $x^p+p b$. Then
\begin{equation}\label{ks:divided}
              x^{p-1}dx+db=\lambda g_a(x)^m dx .
\end{equation}
The right hand side is exact since $H(a)=0$ and
$3m<2p-1$. But $x^{p-1}dx$ cannot be exact even in
$k(E_a)$. Taking the even part of a primitive under the
double cover involution would give a primitive in $k(x)$,
whose Laurent expansion at zero is impossible. This proves
coprimality. The same coefficient comparison in
\eqref{ks:divided} at an ordinary geometric point gives
$\lambda=1/H(a)$ whenever a lift exists, also for a
varying parameter of the target.

The two factors in \eqref{ks:equation} generate comaximal
ideals in $A[v]$ by coprimality. Modulo the second factor
$H$ is invertible, giving the asserted graph. The pole
orders follow from the simplicity of the zeros.

Finally use the exact sequence defining $B_r$ in
\eqref{ks:Q}, tensored with $T_{X_r/B}$. The first two
$H^1$ groups are free of rank one in our frames, with
map multiplication by $H^{d_r}$. The $H^2$ of the first
term vanishes by the affine cover. Thus $H^1$ of the
quotient is the stated cokernel, and the class is the
image of the fixed-target class. Coprimality now gives
the annihilator.
\end{proof}

\begin{remark}[An explicit coefficient]\label{ks:coefficient}
One can obtain $c$ with polynomial arithmetic alone. On $U$ put
\[
 P(x)=\frac{g_{t^p}(x^p)-g_t(x)^p}{p}\bmod p .
\]
Choose $a_U\in A[x]$ such that
$P+a_U(g_t')^p\equiv0\bmod g_t^{m+1}$, using the
invertibility of $g_t'$ modulo $g_t$. Then local pullbacks of
the target coordinates are
\[
 x^p+p a_U,\qquad
 y^p+p y\,\frac{P+a_U(g_t')^p}{2g_t^{m+1}} .
\]
Substitution verifies the equation modulo $p^2$. Make the
same construction on $V$ for $z(1-z)(1-tz)$, with correction
$a_V(z)$. In the $x$ coordinate the second correction is
$-x^{2p}a_V(1/x)$. Pairing the difference of the two lifts with
the pullback of $\omega$ and using Lemma~\ref{ks:frame} gives
\[
 c=\kappa^{-p}[x^{-1}]
             \frac{-x^{2p}a_V(1/x)-a_U(x)}{g_t(x)^{m+1}} .
\]
The quotient is Laurent polynomial, since multiplying it by
$y$ gives the odd regular function obtained by that pairing
on the overlap. Different choices give the same coefficient
because their differences are coboundaries.
\end{remark}

\begin{proposition}[A closed expression for the displacement]\label{ks:harmonic}
Put $h_0=0$ and $h_j=\sum_{s=1}^j1/s$ in $\F_p$ for $j<p$.
In the notation of Theorem~\ref{ks:graph} one has
\[
  c=t^p Q(t),\qquad
  Q(t)=2(-1)^m\sum_{j=0}^m
       \binom{m}{j}^2(h_j-h_{m-j})t^j .
\]
In particular $c$ is a polynomial and $t^m Q(1/t)=-Q(t)$.
\end{proposition}
\begin{proof}
Use Remark~\ref{ks:coefficient} over $\F_p(t)$, choosing the
two corrections of degree less than $3(m+1)$ by taking
remainders. Write $q(z)=z(1-z)(1-tz)$ on $V$. Both corrections
are divisible by the $(m+1)$st power of their respective
coordinate, since the corresponding numerators $P$ are
divisible by its $p$th power. Thus in the formula for $c$
the $U$ term contributes nothing. The lowest possible power
of $x$ in $x^{2p}a_V(1/x)$ is $m$. It follows that
\[
  -\kappa^p c
  =t^{-m-1}[z^{3m+2}]a_V
  =\sum_{a\in\{1,1/t\}}\operatorname{Res}_{z=a}
                         \frac{a_V(z)\,dz}{q(z)^{m+1}} .
\]
Indeed the middle expression is the coefficient of $z^{-1}$
in the Laurent expansion of the rational function at infinity,
and there is no pole at zero.

For $a=1,1/t$ introduce a new local variable $w$ on the
coordinate line by $z=a(1+w)$ and set
$\Lambda(w)=\sum_{i=1}^{m}(-1)^{i-1}w^i/i$. Then
\[
                  a_V(a(1+w))\equiv-a^p\Lambda(w)
                                       \pmod{w^{m+1}}.
\]
To see this before reduction, use
$(1+w)^p\equiv1+p\Lambda(w)$ modulo $(p^2,w^{m+1})$,
lifting the denominators as units. Expand the target cubic
at its root $a^p$. Its derivative modulo $p$ is $q'(a)^p$,
and $q(z)^p$ is zero modulo $w^{m+1}$. The congruence follows
from the definition of the correction.

Now $q(1+w)=-w(1+w)(1-t-tw)$ and
$q((1+w)/t)=w(1+w)(1-t+w)/t^2$. Substituting into the
residues and using $2m+1=p$ gives
\[
 \frac{c}{t^p}=[w^m]\Lambda(w)(1+w)^m
       \left((-1)^{m+1}(1-t-tw)^m+(1-t+w)^m\right).
\]
Here one can replace $(1+w)^{-m-1}$ by $(1+w)^m$
modulo $w^{m+1}$, and similarly for the other two factors
after multiplying by $(1-t)^p$. For $m\le d\le 2m$,
\[
 [w^m]\Lambda(w)(1+w)^d=\binom dm(h_d-h_{d-m}),
\]
by differentiating the polynomial $\binom Xm$ at $X=d$,
or first taking the formal binomial expansion in characteristic
zero and reducing. The coefficient of $t^j$ is consequently
\[
 (-1)^j\binom mj\left(
  (-1)^{m+1}\binom{m+j}m(h_{m+j}-h_j)
    +\binom{2m-j}m(h_{2m-j}-h_{m-j})\right).
\]
Use $h_{p-1-i}=h_i$ and
$\binom{m+i}m=(-1)^i\binom mi$ in $\F_p$ to obtain the
stated expression.
\end{proof}

\begin{corollary}[The Wronskian]\label{ks:wronskian}
The two polynomials satisfy
\[
 t(Q'H-QH')=H^2-(1-t)^{p-1}.
\]
\end{corollary}
\begin{proof}
Put $\mathcal L=t(1-t)\partial_t^2+(1-2t)\partial_t-1/4$.
One has $\mathcal LH=0$ by Lemma~\ref{ks:frame}, and
$\mathcal LQ=2(1-t)H'-H$. For the latter equality write
$H_j=[t^j]H$. The coefficient of $t^j$ for $0\le j<m$
on the left is
\[
  2(j+1/2)^2 H_j
  \left(\frac1{j+1}+\frac1{m-j}\right)
   =2(j+1)H_{j+1}-(2j+1)H_j ,
\]
using $m=-1/2$ in $\F_p$. Both coefficients at $j=m$
are zero. Consequently
$t(1-t)(Q'H-QH')-(1-t)H^2$ has derivative zero.
Its degree is at most $p$, its value at $0$ is $-1$ and
its value at $1$ is zero. It equals $t^p-1$.
\end{proof}

\begin{corollary}[Thickness at a supersingular point]\label{ks:thickness}
For $r\ge2$ the variable-target obstruction is zero on every
geometric fibre, but its germ is nonzero at every supersingular
point of $B$. In fact, for such a point $a$ over a perfect
field $k$, put
\[
 L=W_2(k)[u]/(u^l),\qquad s=\widetilde a+u,\quad l\ge1 ,
\]
where $\widetilde a$ is any lift. A lift of $G_r$ over $L$
exists for a smooth target lifting $X_r$ if and only if
$l\le d_{r-1}$. In this case every target parameter of
Theorem~\ref{ks:graph} works.
\end{corollary}
\begin{proof}
On the ordinary locus the cokernel in
\eqref{ks:annihilator} is zero. At a supersingular point
its class reduces to zero for $r\ge2$, while the annihilator
is still proper in the local ring. In $k[u]/(u^l)$ the value
of $H$ is a unit times $u$ and $c$ is invertible. The class
is thus a unit times $u^{d_{r-1}}$ modulo $u^{d_r}$.
This computation of the quotient applies to an arbitrary
smooth target lifting $X_r$. Such a target is locally
isomorphic to the chosen one by smoothness and the
square-zero criterion for an isomorphism between flat
lifts. On overlaps the infinitesimal changes of target
are vector fields on $X_r$, which map to zero in the
quotient by $\OO_{X_r}$. Hence the class just computed
must vanish. Conversely, when $l\le d_{r-1}$ the equation
\eqref{ks:equation} vanishes for every $v$.
\end{proof}

\subsection{The ordinary formal family to all orders}

We now work with one prime at a time. Canonical lifting of
ordinary elliptic curves in families is a general theory,
for which see Borger and Gurney \cite{ks:BG}. Here the
one-dimensional variation gives a direct construction and
relates its divided derivative to the obstructions just computed.

Let $\widetilde H$ denote any lift of $H$ and put
\[
 R=\Z_p[t,1/(t(t-1)\widetilde H)]^{\wedge}_p,\qquad
 \widehat E= E_t\ \text{over the formal base of }R .
\]
We use continuous differentials over $\Z_p$ and define
$\mathcal H=H^1_{\mathrm{dR}}(\widehat E/R)$ by inverse limit
over the reductions modulo $p^n$. The connection is denoted
by $\nabla$.

\begin{theorem}[The ordinary return and its derivative]\label{ks:ordinary}
For every $r\ge1$ there is exactly one pair of a continuous
$\Z_p$-endomorphism $\phi_r$ of $R$ lifting $t\mapsto t^{p^r}$
and a pointed map
\[
                  \Psi_r:\widehat E\longrightarrow\phi_r^*\widehat E
\]
lifting $G_r$. The pairs are the iterates of the first pair.
Put $\Phi_r=\Psi_r^*:\phi_r^*\mathcal H\to\mathcal H$.
The module $\mathcal H$ has rank two with exact sequence
\[
  0\longrightarrow R\omega\longrightarrow\mathcal H
                  \longrightarrow R\alpha\longrightarrow0 .
\]
The maps $\Phi_r$ are horizontal for $\nabla$. On the
Hodge line and on the quotient they act, in the indicated
bases, by $p^r b_r$ and $u_r$, respectively, with $b_r,u_r$
units. One has the integral identities
\begin{equation}\label{ks:exactderivative}
 b_r u_r=1,\qquad
 \frac{\phi_r'(t)}{p^r}=
   \frac{\kappa}{\phi_r(\kappa)\,u_r^2}.
\end{equation}
Their reductions and the normalized derivative are
\begin{equation}\label{ks:derivative}
 \bar b_r=H^{-d_r},\qquad \bar u_r=H^{d_r},\qquad
 \frac{\phi_r'(t)}{p^r}\bmod p=
                  \kappa^{1-p^r}H^{-2d_r}.
\end{equation}
There is a unique Frobenius-stable complementary line on
which $\Phi_1$ is invertible. This line $\mathcal L_0$ is
preserved by the connection, in the sense that
$\nabla\mathcal L_0\subset\mathcal L_0\otimes_R R\,dt$.
\end{theorem}

\begin{proof}
Suppose the pair given modulo $p^n$, beginning with $G_r$
and the prescribed base map for $n=1$. Choose any lift of
the parameter modulo $p^{n+1}$, which defines a base map
since the inverted functions remain units. Lift the preceding
morphism locally by smoothness. Differences of local lifts,
divided by $p^n$, are derivations along $G_r$ with values in
the special fibre. As before they give an obstruction in
the free rank one module of Lemma~\ref{ks:frame} with the
pulled-back tangent frame. If the chosen parameter changes
by $p^n v$, the change of local pullback on target functions
is $p^n v$ times the pullback of $D_U$ or $D_V$, respectively,
modulo $p^{n+1}$. The change of obstruction is therefore
$H^{d_r}v$. This is an isomorphism on the ordinary base.
Exactly one choice of parameter permits gluing, and
translation and evaluation at infinity give a unique pointed
lift as in Theorem~\ref{ks:graph}. Passage to the limit proves
existence and uniqueness. Composition with base change
produces the prescribed iterates by uniqueness.

For the de Rham calculation work first at each finite level.
In the relative complex the differential on the generator of
$H^1(\OO)$ is represented by
\[
                  d(y/x)=\tfrac12(x-t/x)\omega ,
\]
a difference of forms regular on the two charts. Since
global functions are constant along the fibres, the
two-term complex gives the asserted short exact sequence,
also in the limit. The calculation supplies compatible
lifts of $\alpha$ and commutes with the base maps.

Recall the construction of the Gauss--Manin connection by
differentiation of representatives \cite{ks:KO}. Here the
absolute complex over $\Z/p^n$ surjects onto the relative
one with kernel $dt\wedge\Omega^{\bullet-1}_{E_t/R}$ at
that level. The boundary in cohomology gives the connection,
with Leibniz rule from the absolute differential. Pullback
of forms respects this exact sequence, acting on $dt$ by
$d\phi_r(t)$. This proves horizontality at every level.
The image of $\nabla\omega$ in the quotient line is
$\pm\kappa\,\alpha\,dt$ with a fixed sign, as is seen by
lifting $\omega$ to absolute forms annihilating $D_U,D_V$.
Their difference on the overlap is
$-\omega(D_V-D_U)\,dt$. The same sign occurs after pullback.

Pullback preserves the Hodge line. Its coefficient for the
first return is divisible by $p$ and its quotient by $p$
reduces to $H^{-1}$ by \eqref{ks:divided} at every ordinary
geometric point, hence on the reduced ordinary base.
On $H^1(\OO)$ Lemma~\ref{ks:frame} gives $\bar u_1=H$.
Iteration yields $b_r,u_r$ and their stated reductions.

For the product, the class of $d\log z=-(y/x)\omega$ on
the overlap generates $H^1(\Omega^1)$ in the relative
complex. In these coordinates its pullback by $\Psi_r$
has coefficient $p^r b_r u_r$, by the separate actions
on $\omega$ and $H^1(\OO)$. On the other hand the pullback
of the target function $z$ is $z^{p^r}(1+p g)$ on the
completed overlap, since this holds modulo $p$ with
correction factor one. Hence its logarithmic differential
equals
\[
           p^r d\log z+d\bigl(\log(1+p g)\bigr).
\]
The logarithm converges in the completed ring. The last
term has zero class since $d:H^1(\OO)\to H^1(\Omega^1)$
vanishes at each finite level by the preceding calculation
of $d(y/x)$. Therefore $p^r b_r u_r=p^r$, proving the
first identity over the $p$-torsion-free base.

Projecting horizontality on $\phi_r^*\omega$ to the quotient
line gives an identity over $R$,
\begin{equation}\label{ks:chain}
             p^r b_r\,\kappa=u_r\,\phi_r(\kappa)\,\phi_r'(t).
\end{equation}
This proves the second identity of \eqref{ks:exactderivative}
and yields \eqref{ks:derivative} by reduction.

Finally choose a lift $e$ of $\alpha$ in $\mathcal H$ and
write $\Phi_1(\phi_1^* e)=a\omega+u_1 e$. A complementary
line is generated by $e+C\omega$. Stability is the equation
\[
                      u_1 C=a+p b_1\phi_1(C).
\]
Its right side divided by $u_1$ is a strict $p$-adic
contraction on $R$, giving a unique solution. Let $\theta$
be the coefficient one-form of the connection on this
generator modulo its own line, using $\omega$ as basis
of the quotient. Horizontality of $\Phi_1$ gives
$u_1\theta=p b_1\phi_1^*\theta$. Pullback of $dt$ is
divisible by $p$, so iteration places $\theta$ in every
power of $p$. Hence the second fundamental form $\theta$
vanishes, proving preservation of the line. This argument
does not require a global horizontal generator.
\end{proof}

\begin{corollary}\label{ks:residue}
The class coefficient satisfies the rational identity
\[
             t^{p-1}-(c/H)'=\kappa^{1-p}H^{-2}
             \qquad\text{in }\F_p(t).
\]
At a supersingular point $a$ its principal coefficient is
\[
       \operatorname{Res}_{a}\frac{c\,dt}{H}
                       =\frac{\kappa(a)^{1-p}}{H'(a)^2}.
\]
\end{corollary}
\begin{proof}
By Theorem~\ref{ks:graph}, $\phi_1(t)$ is congruent to
$t^p-p c/H$ modulo $p^2$, with any lift of the quotient
on the ordinary base. Differentiate and apply
\eqref{ks:derivative}. The same rational identity follows
from the Wronskian in Corollary~\ref{ks:wronskian} using
$c=t^p Q$. Comparing the coefficients of
$(t-a)^{-2}$ proves the second assertion.
\end{proof}

Thus three orders can be read on the same divisor.
The moving parameter modulo $p^2$ has pole order $p^{r-1}$.
The normalized action on invariant forms has order of pole
$d_r$ and the normalized base differential has order of
pole $2d_r$. These last orders refer to the rational
functions obtained after reduction in \eqref{ks:derivative}.
The formal construction takes place on the ordinary open
for the chosen prime. No common lift over all primes or
extension of the formal maps across the supersingular
divisor is assumed.

\subsection{Two orders of thickening at a supersingular point}

We next vary both the $p$-adic precision and the thickness
in the parameter. The resulting bound is exact on the
truncated discs below. For comparison with the effect of
multiplication by $p$ on lifts of isogenies over discrete
valuation rings, see \cite[Theorem~6.1]{ks:Conrad}.
Here the residue algebra itself may have nilpotents.

\begin{lemma}[Change of precision]\label{ks:precision}
Let $L$ be a flat $\Z/p^n$-algebra for $p$ odd, $C$ and $D$
elliptic curves over $L$, and $g$ a pointed morphism of
their reductions modulo $p$. For $0\le q<n$,
$[p^q]\circ g$ lifts modulo $p^n$ if and only if $g$ lifts
modulo $p^{n-q}$. A pointed lift, when it exists, is unique.
\end{lemma}
\begin{proof}
At every step, two lifts of the same map differ by a section
of the Lie algebra of the target over the source modulo $p$,
using translation. All such sections are constant along the
fibres since an elliptic curve has universally only base
functions. Hence the pointed lifts are unique by induction.

For a section reducing to zero modulo $p^i$, $i\ge1$, use a
local parameter $T$ at the origin of $D$. One has
\[
 [p](p^i z)=p^{i+1}z\bmod p^{i+2}.
\]
Indeed the linear coefficient of $[p]$ is $p$ and its
quadratic coefficient is divisible by $p$. The latter is
$\binom p2$ times the coefficient of $T_1T_2$ in the formal
group law by repeated addition. Terms of order at least
three contribute nothing since $3i\ge i+2$. For $i+q<n$,
iteration shows that $[p^q]$ induces the identity on the
common Lie algebra of the congruence quotients in degrees
$i$ and $i+q$, identified by division by $p^i$ and
$p^{i+q}$, respectively. A change of local parameter acts
on the two leading coefficients by the same derivative.
Flatness of the base and of the source gives these
identifications even in the presence of nilpotents modulo
$p$. We use only differences in the target group, so the
temporary local lifts need not be homomorphisms.

Suppose $g$ lifts pointedly to precision $i$. Choose local
lifts of this map to precision $n$ by smoothness. Their
differences in the group law belong to $p^i$ in the formal
parameter. Multiplying by $[p^q]$ makes them agree modulo
$p^{i+q}$, up to the available precision. The resulting
global map is pointed to this precision since the images
of the origin satisfy the same estimate. This proves
sufficiency.

If $i<n-q$ is the greatest precision of a lift of $g$,
the differences of the local lifts divided by $p^i$
give a nonzero obstruction class in
$H^1(C\bmod p,\OO)\otimes_{L/p}\operatorname{Lie}(D\bmod p)$.
A zero class would permit gluing followed by translation at
the origin. The formula just proved identifies this class
with the differences after multiplication by $[p^q]$
divided by $p^{i+q}$. Flatness identifies the successive
graded pieces with the reduction modulo $p$. Hence the
unique pointed lift of $[p^q]\circ g$ to precision $i+q$
cannot be lifted one step further.
\end{proof}

Fix a perfect field $k$, a supersingular Legendre parameter
$a\in k$, and integers $n\ge2$ and $l\ge1$. Write
\[
 L_{n,l}=W_n(k)[u]/(u^l),\qquad \bar s=a+u .
\]
Choose any $s\in L_{n,l}$ lifting $\bar s$ and let $z$ be
any lift of $\bar s^{p^r}$. In the theorem the entire
morphism $G_r$ over $k[u]/(u^l)$ is prescribed on reduction.

\begin{theorem}[Exact bound on truncated discs]\label{ks:disc}
For $r\ge1$ a lift of $G_r:E_{\bar s}\to E_{\bar s^{p^r}}$
to $E_s\to E_z$ exists exactly when one of the conditions
\eqref{ks:range1} and \eqref{ks:range2} holds.
\begin{align}
 r\ge 2n-2, &\qquad l\le d_{r-2n+3}
               \quad\text{with arbitrary }z, \label{ks:range1}\\
 r=2q<2n-2, &\qquad l=1,\quad z\equiv s\bmod p^{\,n-q}.
                                                    \label{ks:range2}
\end{align}
In particular no odd $r<2n-2$ permits a lift. The criterion
with free target is obtained by dropping the congruence on
$z$, even if arbitrary smooth targets with marked reduction
are admitted.
\end{theorem}

\begin{proof}
We first record that
\begin{equation}\label{ks:scalar}
        a^{p^2}=a,\qquad G_2:E_a\to E_a\ \text{is }\ \pm[p].
\end{equation}
Indeed, for the first Frobenius the dual isogeny on
$\operatorname{Pic}^0$ acts on tangent spaces by pullback
on $H^1(\OO)$, as follows by pulling back transition
functions $1+\varepsilon b_{ij}$. This action vanishes.
By translation the differential of the dual vanishes
everywhere. Its pullback of functions lies in the image
of relative Frobenius by the degree-zero Cartier calculation.
It therefore factors through the next Frobenius. The dual
has degree $p$, so the remaining map is an isomorphism
$\eta:E_{a^{p^2}}\to E_a$. Thus $\eta G_2=[p]$ by
elliptic duality, cf.~\cite[Chapters~III and V]{ks:Silverman}.
On the three nonzero points of order two, $\eta$ preserves
the labels $0,1,a$ with their corresponding twists, since
$p$ is odd. On the quotient by sign it fixes $0,1,\infty$,
so is the identity on the coordinate line. This proves
\eqref{ks:scalar}, including the sign ambiguity. It applies
also to all twists of $a$.

Suppose $r\ge2n-2$, and write $j=r-2(n-2)\ge2$. Whenever
$l\le p^j$, the parameter after $j$ returns is
$\bar s^{p^j}=a^{p^j}$. Applying \eqref{ks:scalar} to the
remaining pairs of returns gives over $k[u]/(u^l)$
\[
                        G_r=\pm[p^{n-2}]\circ G_j .
\]
Since $u^{p^j}=0$ and $a^{p^2}=a$, the target reductions
agree on the entire truncated base, so the same lift
$E_z$ serves for either map. Lemma~\ref{ks:precision}
identifies the lifting criterion with that for $G_j$ modulo
$p^2$ by comparison of the obstruction classes. Corollary~\ref{ks:thickness} gives the bound
$l\le d_{j-1}$, independently of $z$. Its calculation
only uses the reduction of $s$ by Theorem~\ref{ks:graph}.
Since $d_{j-1}<p^j$, all larger $l>p^j$ are excluded by
restriction to $L_{n,p^j}$.

If $r=2q+1<2n-2$, restrict to $u=0$. Now
$G_r=\pm[p^q]\circ G_1$ and $n-q\ge2$, contradicting
the first-order obstruction for $G_1$. If $r=2q<2n-2$,
first reduce the precision to $q+1$. The first case gives
$l\le d_1=1$. At $l=1$ the map is $\pm[p^q]$, so that
the remaining question by Lemma~\ref{ks:precision} is
whether the identity of the special fibre lifts to precision
$n-q$. This is equivalent to the congruence in
\eqref{ks:range2}. Indeed, if the parameters first differ
by $p^i v$ at precision $i+1$, the unique pointed identity
at precision $i$ has obstruction $v$ times the
Kodaira--Spencer generator of Lemma~\ref{ks:frame}, by the
same two local derivations with the identity in place of
$G_r$. The converse follows by taking the identity.

Finally every smooth marked target lifting
$E_{\bar s^{p^r}}$ over $L_{n,l}$ is isomorphic, respecting
the reduction, to some $E_z$. Induct on the precision.
Given the isomorphism at precision $i$, choose any next
lift of $z$ and lift the isomorphism locally by smoothness.
These local maps are isomorphisms by flatness and the
square-zero filtration. Their obstruction to gluing lies
in $H^1(T)$ of the target reduction, free of rank one
over $k[u]/(u^l)$. Changing $z$ by $p^i v$ changes the
obstruction by $v$ times the Kodaira--Spencer generator
up to sign, an isomorphism in $v$. Thus one can glue by
changing the parameter. This proves the assertion for
free targets.
\end{proof}

For instance the third return admits a lift modulo $p^2$
through thickness $p+1$, and has no lift modulo $p^3$ even
at thickness one. The fourth return admits every target
through thickness $1+p+p^2$ modulo $p^2$, only thickness
one modulo $p^3$, and then requires ever closer agreement
of the two lifted parameters. In general two more returns
increase the attainable precision by one at every fixed
thickness greater than one, as soon as the bound
\eqref{ks:range1} first applies.

\subsection{The obstruction over the integers}

The restrictions of the formal ordinary construction to
different primes cannot be replaced by a single open over
$\Z$ on which the relative Frobenius maps lift. This holds
even if we allow a different positive iterate and an arbitrary
smooth target at each prime.

\begin{theorem}[Nonconstant elliptic families]\label{ks:globalfamily}
Let $Y$ be smooth, integral and of finite type over $\Z[1/N]$
for some positive integer $N$.
Let $E\to Y$ be an elliptic curve with $j$-invariant
nonconstant on the generic fibre, in the sense that it is
transcendental over $\Q$. For all sufficiently large $p$,
for every $r\ge1$, the class $e_r$ of the relative
Frobenius of $E_p/Y_p$ is nonzero. The same conclusion
holds for each fixed nonempty open of $Y$, with the
exceptional primes allowed to depend on the open.

For $r\ge2$ all these classes restrict to zero on every
geometric fibre of $E_p\to Y_p$.
\end{theorem}
\begin{proof}
First suppose the family is pulled back from the Legendre
family by a smooth dominant map $Y\to S$. Its image
contains a principal open given by a nonzero polynomial
$P\in\Z[t]$. For every sufficiently large prime the
polynomial remains nonzero and $m=(p-1)/2>\deg P$.
At least $m-\deg P$ distinct geometric supersingular
parameters therefore belong to the image. At a point over
any such parameter, the local map of base rings in
characteristic $p$ is faithfully flat. By the base change
of $K_r$ and the two affine charts in
Lemma~\ref{ks:frame}, the obstruction over this local ring
is the base change of \eqref{ks:annihilator}. It remains
nonzero for every $r$. This rules out a global splitting.

For a general family, on an affine neighbourhood of the
generic point use a Weierstrass equation with $2$ invertible.
After an \'etale extension splitting the separable cubic,
translate and rescale two of the roots to $0,1$, adjoining
a square root of the unit needed to rescale $y$. This
exhibits the family as $E_t$ after passing to a dominant
chart, with $t$ the third normalized root. Since $j$ is a
rational function of $t$, the map of this chart to $S$
is dominant. It is smooth near its generic point by
separability in characteristic zero. Shrink the chart to
that open and apply the first case. A splitting on $Y_p$
would pull back to one on the chart. The argument applies
unchanged after first restricting to a nonempty open of $Y$.

Finally every elliptic curve over an algebraically closed
field of odd characteristic has a Legendre presentation by
the same change of variables. Apply the base change of
$K_r$ and Corollary~\ref{ks:thickness} on this fibre.
\end{proof}

Thus even the freedom of the target does not allow passage
from separately liftable fibres to one lift on a family.
The obstruction is already present in the first
infinitesimal arithmetic neighbourhood and survives every
finite number of Frobenius returns. The nonconstant
hypothesis is essential, as the scalar returns in
\eqref{ks:scalar} illustrate.

\subsection{The annihilator after base change}

Two ideals occur in the lifting problem on a thickening. One
annihilates a given cohomology class. The other specifies when
the class vanishes after specialization. We record both, together
with the differential of a lift at the next step.

\begin{proposition}\label{ks:socle}
Let $D$ be any $A$-algebra on the Legendre chart. Put $h=H(t)$
in $D$, $b=d_{r-1}$ and $a=p^{r-1}$. Then
\[
 \operatorname{Ann}_D(e_r)=((h^{b+a}):h^b)
             =(h^a)+\operatorname{Ann}_D(h^b).
\]
On affine schemes over $\Sp D$, vanishing of the specialized
class is represented by $D(h)\amalg V(h^b)$, where $D(h)$ is
the open on which $h$ is invertible.

If $h^{d_r}=0$, the class $e_{r+1}$ vanishes. The section
$\eta$ of Proposition~\ref{ks:divfamily} is then unique and has
coefficient
\[
           -h^{d_r-1}c^{p^r}\ \in\ \operatorname{Ann}_D(h)
\]
in the frames of Lemma~\ref{ks:frame}. At a simple supersingular
point with local parameter $h$, this section vanishes over
$k[h]/(h^\ell)$ for $\ell<d_r$ and generates the socle for
$\ell=d_r$.
\end{proposition}
\begin{proof}
The two-chart computation of the cokernel and representative in
\eqref{ks:annihilator} commutes with arbitrary base change.
Since $c$ is invertible modulo $h^{b+a}$, an element $x$ kills the
class precisely when $xh^b=yh^{b+a}$ for some $y$. This is
equivalent to $(x-yh^a)h^b=0$. On a test ring the class therefore
vanishes exactly when $h^b(1-yh^a)=0$ for some $y$. Near any
prime containing $h$, the second factor is a unit. Thus $h^b$
vanishes on a neighbourhood of the complement of $D(h)$, giving
the asserted disjoint decomposition. The converse holds on each
of its two pieces.

The map $H^0(T\otimes Q)\to H^1(T\otimes\rho^*B_r)$ of
Proposition~\ref{ks:divfamily} has the form
\[
          \operatorname{Ann}_D(h)\longrightarrow D/(h^{p d_r}),
          \qquad x\longmapsto [x].
\]
Indeed, push the sequence of functions for $G_1$ along $H_r$,
then divide its first two terms by the common subsheaf of
functions from $X_{r+1}$. Before this quotient the boundary
identifies $H^0(B_1)$ with the kernel of multiplication by $h$
on $H^1(X_1,\OO_{X_1})$ in our frames. The quotient induces
reduction by $h^{p d_r}$ on this line. The tangent factor is
trivialized throughout by the target frame. The map is injective
when $h^{d_r}=0$, and \eqref{ks:annihilator} gives $e_{r+1}=0$.
The displayed coefficient now follows from
$\partial\eta=-\rho^*e_r$ and $p d_{r-1}=d_r-1$. The last
assertion uses that $c$ is a unit at the chosen point.
\end{proof}

\section{The obstruction after perfection of the base}\label{ks:perfection}

The preceding obstruction classes have a common target on
one family. Here it matters which scheme is perfected.
Perfecting the base permits all backward twists while
retaining the cotangent directions of the fibres.

Let $X_0\to B$ be smooth and separated in characteristic
$p$, with $X_0$ and $B$ quasi-compact and separated over
$\F_p$. Write
\[
 P=B^{\mathrm{perf}}=\varprojlim_{F_B}B,\qquad
 Y=X_0\times_B P,\qquad \nu:Y^{\mathrm{perf}}\longrightarrow Y,
 \qquad
 B_\infty=\nu_*\OO_{Y^{\mathrm{perf}}}/\OO_Y .
\]
In $Y$ the projection of $P$ to $B$ is the zeroth projection.
Use $X_r,G_r,B_r,K_r$ of Section~\ref{ks:global}, defined
entirely in characteristic $p$ by \eqref{ks:factor},
\eqref{ks:Q} and \eqref{ks:Cartier}. Write $\lambda_r:P\to B$
for the $r$th projection and
$\gamma_r:Y\to X_r$ for the map induced by $\lambda_r$ and
$F_B^r\lambda_r=\lambda_0$.

\begin{theorem}[A single class for eventual lifting]\label{ks:limit}
There is a canonical extension
\[
  0\longrightarrow B_\infty\longrightarrow K_\infty
      \longrightarrow\Omega^1_{Y/P}\longrightarrow0
\]
whose retraction class $e_\infty$ is the common image of
the $e_r$ in the isomorphism
\begin{equation}\label{ks:colimit}
 \varinjlim_r H^1(X_r,T_{X_r/B}\otimes B_r)
       \simeq H^1(Y,T_{Y/P}\otimes B_\infty).
\end{equation}
The transition is pullback followed by the coefficient map
in \eqref{ks:iterationB}. The class $e_\infty$ vanishes if
and only if $e_r$ vanishes for some finite $r\ge1$.
In the lifting situation of Theorem~\ref{ks:freedom},
this is equivalent to liftability with a free target of
some positive relative Frobenius power.
\end{theorem}
\begin{proof}
Base change $G_r$ to $P$ along $\lambda_r$. The target
is $Y$, and the source is $Y_{-r}=X_0\times_{B,\lambda_r}P$.
The transition $Y_{-r-1}\to Y_{-r}$ is relative Frobenius.
The inverse limit of this tower is $Y^{\mathrm{perf}}$ over
$Y$. In fact as schemes the projections $Y_{-r}\to X_0$
and $F_P^{-r}$ on the $P$ coordinate identify each
$Y_{-r}$ with $Y$ since $\lambda_0 F_P^{-r}=\lambda_r$.
Under these identifications the transition is absolute
Frobenius on $Y$. As $Y$ is smooth over a perfect base,
it is reduced, so functions inject under these maps.

Consequently $B_\infty=\varinjlim_r\gamma_r^* B_r$.
The coefficient inclusions are exactly the maps in
\eqref{ks:iterationB} after passage to $Y$. The proof of
Corollary~\ref{ks:return} identifies the extension at
each step with the pushout of the preceding one after
base change. Taking the filtered colimit of the middle
terms $\gamma_r^*K_r$ now gives the asserted sequence,
as $\gamma_r^*\Omega^1_{X_r/B}=\Omega^1_{Y/P}$.

For \eqref{ks:colimit} use a finite affine cover of $X_0$.
Its pullbacks to the twists and to $Y$ have affine
intersections since the projections are affine and $X_0$
is separated. On each intersection the colimit of the
rings is the ring on $Y$ by construction of $P$. The
colimit of the modules of sections is the module of
sections of the displayed limit coefficient, by scalar
extension and the formula for $B_\infty$. The finite
\v Cech complexes therefore give \eqref{ks:colimit} by
exactness of filtered colimits. Local retractions push
forward to retractions of the pushouts, so the classes
match. Vanishing of an element represented at a finite
stage of a filtered colimit is witnessed at a finite
stage. This proves the equivalence.
\end{proof}

\begin{corollary}[The perfected Legendre base]\label{ks:limitH}
Let $A,H,c$ be as in Theorem~\ref{ks:graph}, and write
$A_\infty=A^{\mathrm{perf}}$. With
$\delta_r=\sum_{i=1}^{r}p^{-i}$, there is an identification
\[
 H^1(Y,T_{Y/P}\otimes B_\infty)
  \simeq
  \left(\bigcup_{r\ge1} H^{-\delta_r} A_\infty\right)
                                      \big/ A_\infty
       \quad\text{inside } A_\infty[1/H]/A_\infty .
\]
In this description
\[
 e_\infty=\left[(c/H)^{1/p}\right],\qquad
       \operatorname{Ann}_{A_\infty}(e_\infty)=(H^{1/p}).
\]
In particular the class is nonzero and restricts to zero
on every geometric fibre.
\end{corollary}
\begin{proof}
The source of the $r$th map to $Y$ has parameter $t^{1/p^r}$.
The class $\alpha$ on $Y$ therefore pulls back to
$H^{d_r/p^r}\alpha_{-r}$, with $\alpha_{-r}$ the Laurent
generator on $Y_{-r}$. The tangent frame throughout is
$\xi$ on $Y$. Identify the copy of $A_\infty$ generated
by $\alpha_{-r}$ with $H^{-\delta_r}A_\infty$ by sending
that generator to $H^{-\delta_r}$, since $\delta_r=d_r/p^r$.
These identifications respect the transitions, whose
multipliers are $H^{1/p^{r+1}}$. The image from $Y$ is
$A_\infty$ and there is no $H^2$ term. Formula
\eqref{ks:annihilator} now gives the representative
\[
 H^{-\delta_r}H^{d_{r-1}/p^r}c^{1/p}=(c/H)^{1/p}.
\]
The annihilator follows from coprimality. On each geometric
fibre the image of the second finite class already vanishes
by Corollary~\ref{ks:thickness} and base change. Hence its
image in the limit on that fibre vanishes as well.
\end{proof}

The middle term $K_\infty$ retains relative differentials
on $Y$, while functions on its perfection enter only in
the coefficient. The example detects a family obstruction
even over a perfect ring. In particular testing it only at
perfect fields would lose information.

\begin{theorem}[The ordinary locus as a criterion]\label{ks:clopen}
For any prime $p$ put $d_i=(p^i-1)/(p-1)$ for $i\ge0$.
Let $X_0$ be an elliptic curve over an affine
$\F_p$-scheme $B$, and let $\mathcal I$ be its
Hasse ideal, locally generated by the coefficient of
relative Frobenius on $H^1(\OO)$ in local bases. Let $U$
be the ordinary locus, where $\mathcal I$ is the unit ideal.
Then
\[
           e_\infty=0
        \quad\Longleftrightarrow\quad
           U\ \text{is open and closed in } B .
\]
More precisely $e_r=0$ if and only if $U$ is open and closed
and, on the complementary open and closed subscheme,
\[
                     \mathcal I^{\,d_{r-1}}=0.
\]
We use the convention $\mathcal I^0=\OO_B$, including
when $\mathcal I=0$. On a reduced affine base the vanishing
of $e_\infty$ is equivalent to that of $e_2$.
\end{theorem}
\begin{proof}
We deduce this from Theorem~\ref{ks:abelian} and
Corollary~\ref{ks:minors} below. In rank one the $i$th
Frobenius image is locally $(h^{d_i})$ for a local Hasse
coefficient $h$. The stable rank on fibres is the indicator
of $U$. On its complement the condition on minors at index
$r-1$ is exactly $\mathcal I^{d_{r-1}}=0$. On $U$ all the
images are the entire line. This gives both assertions,
including characteristic two.
\end{proof}

On a nonempty complementary piece let $\nu$ be the least
positive integer killing the Hasse ideal by taking its
$\nu$th power. The first exponent for which $e_r=0$ there
is $1+\lceil\log_p(1+(p-1)\nu)\rceil$.

For example, consider the perfect valuation ring
\[
            V=\bigcup_{j\ge0}k[[u^{1/p^j}]]
\]
over a perfect field containing a supersingular parameter
$a$. For $t=a+u$ the image of $H$ is a unit times $u$.
The generic point is ordinary and the closed point is
supersingular. Theorem~\ref{ks:clopen} gives $e_\infty\ne0$
over $V$ although the class vanishes at both points.
This identifies the change of reduction type along a
specialization as an obstruction to eventual lifting.

\subsection{Successive Hasse--Witt images in arbitrary dimension}

Let $f:A\to B$ be an abelian scheme of relative dimension $g\ge1$
in characteristic $p$. Write $f_i:A_i\to B$ for its twists and
$\omega_i$ for their bundles of invariant differentials on $B$.
For $G_i:A\to A_i$ as in \eqref{ks:factor} put
\[
 V=R^1 f_*\OO_A,\qquad V_i=F_B^{i*}V,\qquad
 W_i=G_i^*:V_i\longrightarrow V,\qquad M_i=\im W_i .
\]
Thus $W_0=1$, and the Hasse--Witt map $W_1$ satisfies
\[
     W_{i+1}=W_1 F_B^* W_i=W_i F_B^{i*}W_1 .
\]
In particular $M_{i+1}\subset M_i$. We use the intrinsic class
of the Cartier pushout in \eqref{ks:Cartier}. Its interpretation
as a lifting criterion presupposes lifts of the source and the
base as in Theorem~\ref{ks:freedom}.

\begin{theorem}[The obstruction for an abelian scheme]\label{ks:abelian}
The boundary $\omega_r\to R^1 f_{r*}B_r$ of $K_r$ has image
$M_{r-1}/M_r$ under the natural inclusion
$V/M_r\hookrightarrow R^1 f_{r*}B_r$. If $B$ is affine, then
\[
 \operatorname{Ann}(e_r)=\operatorname{Ann}(M_{r-1}/M_r),
 \qquad e_r=0\ \Longleftrightarrow\ M_{r-1}=M_r .
\]
The assertions apply after arbitrary base change, with the
images formed anew over the new base and with affineness for
the assertion on $e_r$.
\end{theorem}
\begin{proof}
The argument for a fixed lift in
\cite[Theorem~32.1a and Corollary~32.1b]{AD}
uses two Cartier sequences. Here we must identify the image
of the boundary over the entire base. We use that invariant
forms trivialize the relative cotangent bundle after pullback
and that the coherent cohomology of the structure sheaf is the
exterior algebra on $V$, locally free and compatible with base
change \cite[Lemma~2.1.5.11 and Proposition~2.1.5.14]{ks:Lan}.
For the latter compatibility one can also work over an affine
open with a finite affine \v Cech cover. Its complex is bounded
and flat with locally free cohomology, so tensoring computes
the same cohomology after base change.

\smallhead{The first step}
The sequences \eqref{ks:Cartier} and
$0\to\OO_{A_1}\to G_{1*}\OO_A\to B_1\to0$ give maps
\[
 \omega_1\xrightarrow{\delta}R^1 f_{1*}B_1
 \xrightarrow{\partial}R^2 f_{1*}\OO_{A_1},
 \qquad \ker\partial=V/M_1 .
\]
For every local invariant form $\omega$, $\partial\delta(\omega)$
is primitive. Indeed addition pulls $\omega$ back to the sum of
its two pullbacks by the projections, and both boundaries are
natural for these maps. The mixed component of pullback by
addition in degree two is
\[
  \bigwedge\nolimits^2 V_1\longrightarrow V_1\otimes V_1,
        \qquad x\wedge y\longmapsto x\otimes y-y\otimes x ,
\]
since in degree one restriction to the two axes gives the
diagonal. This component is injective in a local basis, even in
characteristic two. Hence $\delta$ factors through $V/M_1$.

On a geometric fibre all global one-forms are invariant and
closed, as follows by evaluating their differentials on commuting
invariant vector fields. The kernel of Cartier on these forms
has dimension $\dim\ker W_1$ by the sequence of functions.
Its source and target both have dimension $g$, so the boundary
$\delta$ has rank $\dim\ker W_1=\dim\operatorname{coker}W_1$.
It is therefore onto the indicated quotient on that fibre.

The cokernel of $W_1$ commutes with arbitrary scalar extension.
Naturality of the two sequences compares the factored map with
the one on the fibre, since the new cokernel injects into the
new $H^1(B_1)$. No base change assertion for $R^1 f_{1*}B_1$
is needed. Nakayama gives the surjection over $B$. In particular
we have the exact sequence
\[
 0\longrightarrow\ker W_1\longrightarrow\omega_0
    \xrightarrow{\mathrm{Car}}\omega_1
    \longrightarrow V/M_1\longrightarrow0 .
\]

\smallhead{The last step}
Apply this to $A_{r-1}\to A_r$. Pushing its coefficient
$B(H)$ into $B_r$ induces the map
\[
 V_{r-1}/\im(F_B^{(r-1)*}W_1)
       \xrightarrow{W_{r-1}} V/M_r
\]
on the cokernels, by pullback of functions under $G_{r-1}$.
Its image is $M_{r-1}/M_r$. Since
$T_{A_r/B}=f_r^*\omega_r^\vee$, on an affine base the Leray
sequence and the projection formula identify $e_r$ with the
negative of the boundary, by the retraction convention of
Section~\ref{ks:global}. A scalar kills a map precisely when it
kills its image. This proves the theorem.
\end{proof}

For $0\le a\le g+1$ let $I_a(i)$ be the ideal of $a$-minors
of $W_i$, with $I_0(i)=\OO_B$ and $I_{g+1}(i)=0$.
On a geometric fibre the nested images stabilize by index $g$,
since equality propagates by the first factorization of $W_{i+1}$.
Let $\nu_b$ be the first stable index, starting at zero, and
$s(b)=\rk W_g(\bar b)$ the stable rank. We take images of
the specialized matrices throughout.

\begin{corollary}[The first exponent and its locus]\label{ks:minors}
Over an affine base one has
\[
              e_\infty=0
       \quad\Longleftrightarrow\quad
            s\ \text{is locally constant}.
\]
When $s$ is locally constant, consider each nonempty open
and closed stratum of stable rank $s$. On this stratum
$e_{i+1}=0$ exactly when $I_{s+1}(i)=0$. Write
$n=\max_b\nu_b$ there. The ideal $J=I_{s+1}(n)$ is nilpotent.
If $J^L=0$, the least $r$ with $e_r=0$ on this stratum satisfies
\[
         1+n\le r\le 1+n+\lceil\log_p L\rceil .
\]
Take the maximum over the strata. On a nonempty reduced affine
base with locally constant stable rank the least exponent is
$1+\max_b\nu_b\le g+1$.

Over an arbitrary base, vanishing of the specialized $e_{i+1}$
on affine tests is represented by the finite disjoint union
\[
         \coprod_{s=0}^g\bigl(D(I_s(g))\cap V(I_{s+1}(i))\bigr),
\]
where $D(I)$ denotes the open complement of $V(I)$.
\end{corollary}
\begin{proof}
If $M_i=M_{i+1}$, the columns of the two matrices locally span
each other. Cauchy--Binet and $W_{i+1}=W_1F_B^*W_i$ give
\[
 I_a(i)=I_a(i+1)\subset I_a(i)^{[p]}\subset I_a(i)^p ,
\]
where $[p]$ denotes the ideal generated by $p$th powers.
In each local ring such a finitely generated ideal is either
the unit ideal or zero by Nakayama. Inverting a pivot minor and
using the vanishing of the next minors exhibits $M_i$ as a
subbundle of locally constant rank. The column relations persist
on fibres, so the rank is $s$.

Conversely, on a stratum of stable rank $s$ the ideal $I_s(i)$
is the unit ideal for all $i$. If $I_{s+1}(i)=0$ the same holds
at $i+1$ by the second factorization of $W_{i+1}$. The nested
images are subbundles of equal rank and agree on every fibre,
so they are equal by Nakayama. At $i=n$ the higher minors vanish
on every fibre and generate a finitely generated nil ideal.
Its $L$th power vanishes for some $L$, and
$I_{s+1}(n+j)\subset J^{[p^j]}=0$ when $p^j\ge L$.
Earlier equality than index $n$ fails on some fibre. This proves
the bounds and the equivalence by Theorem~\ref{ks:limit}.

The minors commute with arbitrary base change. On an affine
test the necessity just proved gives the decomposition by stable
rank and the indicated factorizations. Conversely, factorization
through the displayed disjoint union imposes rank at least $s$
at index $g$ and rank at most $s$ at index $i$ on the respective
pieces. Hence their stable ranks equal $s$ and sufficiency applies.
The decomposition by rank is unique.
\end{proof}

\subsection{Descent of the splittings}

If $e_r$ vanishes locally on $B$, the low-degree Leray sequence
places the remaining obstruction in
\[
        H^1(B,\omega_r^\vee\otimes\ker W_r).
\]
Indeed $f_{r*}B_r=\ker W_r$ by the sequence of functions.
For elliptic schemes one can decide whether this additional
obstruction matters uniformly in the base.

\begin{proposition}[Descent in characteristic at least five]\label{ks:tamedescent}
For elliptic schemes in characteristic $p\ge5$ the finite
criterion of Theorem~\ref{ks:clopen} holds over any base.
The criterion for $e_\infty$ holds for quasi-compact separated
bases as in Theorem~\ref{ks:limit}.
\end{proposition}
\begin{proof}
Necessity follows on affine opens. For sufficiency, the
splitting over the ordinary locus is unique locally because
$\ker W_r=0$, so it glues. Over the complementary open and
closed part we have $\mathcal I^{d_{r-1}}=0$. Ordering the
three nonzero points of order two gives a finite étale cover
of degree six. Locally choose a Weierstrass equation and
complete the square \cite[Tag~072S]{Stacks}. The ordered roots
$x_1,x_2,x_3$ have invertible differences. Their ratio
$(x_3-x_1)/(x_2-x_1)$ is independent of the affine change of
$x$ and defines a global Legendre parameter on this cover.
The isomorphisms to the corresponding Legendre curve preserving
the order and origin form a $\mu_2$-torsor, since the remaining
choice is the square root in the scaling of $y$.

On the resulting cover of degree twelve we can therefore pull
back a splitting from the affine Legendre base modulo
$H^{d_{r-1}}$, by \eqref{ks:annihilator}. Take the trace divided
by twelve along the cover pulled back to $X_r$, on sections of
$\mathcal{H}om(\Omega^1_{X_r/B},K_r)$. Composition with the
quotient is still the identity by the projection formula and
\cite[Tag~0BVH]{Stacks}. This gives a splitting downstairs.
For $e_\infty$ the Hasse ideal on the nonordinary open and
closed piece is nilpotent by finite generation and
quasi-compactness. Apply the finite criterion and
Theorem~\ref{ks:limit}.
\end{proof}

\begin{proposition}[Failure of descent in characteristics two and three]\label{ks:wild}
For each $p\in\{2,3\}$ there is an elliptic scheme over a smooth
projective curve in characteristic $p$ with zero Hasse ideal
and $e_r\ne0$ for every $r\ge1$. For $r\ge2$ its class vanishes
on every affine open of the base.
\end{proposition}
\begin{proof}
We first work over a field with a supersingular elliptic curve
$E$ and an automorphism $\sigma$ fixing the origin. In the two
examples the equation is defined over $\F_p$, and we use its
coordinates on all twists. A section of $K_2$ is locally a pair
$(\eta,b)$ with a form on $E_1$ and a function on $E$ taken
modulo pullbacks from $E_2$. The relation from
\eqref{ks:Cartier} is $(dg,G_1^*g)=0$. For the functions $g$
over the prime field used below $G_1^*g=g^p$. A global section
above a generator of $\omega_2$ determines a splitting.

\smallhead{Characteristic three}
Over $\F_3$ take
\[
 E:\ y^2=x^3-x,\qquad \sigma(x,y)=(x+1,y).
\]
Here $dy=dx/y$ is invariant and $\sigma$ has order three.
On the affine chart take $(y^2dy,(xy)^3+y)$. Near infinity
subtract $(dg,g^3)$ with $g=xy+x^2/y$. This leaves
\[
       \left(\frac{x^2}{y^2}dy,\frac{y^4-x^6}{y^3}\right).
\]
Both entries are regular there since $x,y$ have pole orders
two and three and $y^4-x^6=-2x^4+x^2$. Cartier sends the form
to $dy_2$. Pullback by $\sigma$ preserves this generator and
changes the section by $(0,y^3)$, nonzero since $y$ is not a
cube in the function field.

\smallhead{Characteristic two}
Over $\F_4$ take
\[
 E:\ y^2+y=x^3,\qquad
 \sigma(x,y)=(x+1,y+x+\alpha),\qquad \alpha^2+\alpha=1.
\]
The automorphism squares to $(x,y+1)$ and has order four.
The invariant form is $dx$. Use $(x\,dx,x)$ and subtract
$(dg,g^2)$ with $g=y/x$ near infinity. Since $dy=x^2dx$, the
result is $((y/x^2)dx,y/x^2)$, again regular. Cartier gives
$dx_2$. All twists of $\sigma$ send $x$ to $x+1$, so the
displacement is $(dx,1)=(0,1+x^2)$. This is nonzero modulo
fourth powers since $dx\ne0$.

\smallhead{Persistence}
Both curves are supersingular since their invariant forms are
exact in the function field and Cartier kills exact forms.
There is no splitting at $r=1$ by Theorem~\ref{ks:clopen}.
For $r\ge2$ the splittings form an affine line, since their
differences lie in $\omega_r^\vee\otimes\ker W_r$.
The linear action of $\sigma$ on that line is trivial because
its order is a power of $p$. Thus the computed displacement
excludes any fixed splitting at the second step. The transition
in \eqref{ks:iterationB}, after the indicated base twist,
induces an isomorphism on the lines of differences. Indeed
both kernels are the entire $H^1(\OO)$ of the common target,
and the inclusion of coefficients induces the identity there
by naturality of the sequence of functions. The transition is
equivariant from the twisted action to the new action by
functoriality of relative Frobenius. The field is perfect, so a
nonzero displacement stays nonzero at every step.

\smallhead{An elliptic scheme over a proper curve}
For $p=3$ take $C:y^2=x^3+x^2+1$ over $\F_3$. Its six rational
points include a point $P$ of order three. For $p=2$ take
$C:y^2+xy=x^3+1$ over $\F_2$ and extend scalars to $\F_4$.
There are four points over $\F_2$, and $P=(1,0)$ has order
four since its negative is $(1,1)$. In each case $C$ denotes
the smooth projective curve. Translation by $P$ gives a finite
étale cyclic torsor $C\to B=C/\langle P\rangle$. Descend
$E\times C$ by the diagonal action of $\sigma$ and translation
by $P$. The origin and its ample triple are preserved, so this
gives an elliptic scheme. The Hasse ideal is zero by faithful
flatness.

A splitting downstairs would pull back to an equivariant
splitting over $C$. Every such splitting upstairs is constant,
since for the constant family the sheaf of differences on $C$
is the constant line bundle and $\Gamma(C,\OO_C)$ is the
ground field. It would therefore be fixed by $\sigma$, which
we have excluded. On affine opens apply
Theorem~\ref{ks:clopen}.
\end{proof}

\section{The ordinary return and the integral comparison}\label{def:legendre}

The derivative of the returning parameter determines the
index in Theorem~\ref{def:lattice} after doubling the residue
degree. We compute both the coherent and the de Rham lattices
for the ordinary formal model. Throughout this section $H(t)$
is the Hasse polynomial of \eqref{ks:Hasse}.

\begin{lemma}[Constants on a lift]\label{def:liftAS}
Let $X^{(n)}$ be flat over $\Z/p^n$, with an endomorphism
$\tau$ lifting absolute Frobenius on the special fibre. On
the small \'etale site of $X^{(n)}$ one has an exact sequence
\[
 0\longrightarrow\underline{\Z/p^n}\longrightarrow
 \OO_{X^{(n)}}\xrightarrow{1-\tau^*}\OO_{X^{(n)}}
                 \longrightarrow0 .
\]
For compatible lifts at all levels the comparison $\beta_p$
from constants is the inclusion of the fibre of $1-\tau^*$
on the completed coherent complex. This remains true after
taking the fibre of restriction to a compatible section.
\end{lemma}
\begin{proof}
For each \'etale $V\to X^{(n)}$ the absolute Frobenius of
$V\bmod p$ lifts uniquely over $\tau$ by formal
\'etaleness. These lifts commute with maps of \'etale
objects by uniqueness, so give the indicated endomorphism
of the structure sheaf. The assertion modulo $p$ is the
Artin--Schreier sequence. Induct by reducing to level $n-1$.
Multiplication by $p^{n-1}$ identifies the special-fibre
structure sheaf with the kernel of reduction by flatness.
The endomorphism there is Frobenius. Thus surjectivity
follows by lifting a solution and correcting it in this
kernel. Likewise a fixed section is locally constant modulo
$p^{n-1}$, and after subtraction of a lifted constant the
correction is again locally constant. On the underlying
topological space $\tau$ acts as the identity. Restriction
to Zariski opens gives its ordinary pullback on functions,
hence on coherent cohomology by \'etale comparison.
Taking derived sections and inverse limits proves the lemma.
\end{proof}

In particular, when a scheme $X$ in \eqref{drv:square}
has such lifts $\tau_p$ at all its nonempty closed fibres,
$\mathbf U(X)$ is the fibre of
$C(X)\to\prod_p C_p(X)$ given by $x\mapsto((1-\tau_p^*)x_p)_p$.
This follows by taking cofibers of the bottom maps in that
square. Formula \eqref{dr:V} for the de Rham complex uses
crystalline Frobenius and needs no such lifts.

Fix $q=p^f$ with $p$ odd and $a\in\F_q$ such that
$a(a-1)H(a)\ne0$. Let
\[
 k_n=\F_{q^n},\qquad \mathcal W_n=W_\infty(k_n),\qquad
 \sigma=\text{Witt Frobenius on }\mathcal W_n.
\]
There is a unique $s\in\mathcal W_1$ reducing to $a$ with
$\phi_1(t)(s)=\sigma(s)$. Indeed composition of substitution
of $\phi_1(t)$ with $\sigma^{-1}$ preserves the residue disc
and is a strict contraction there. Differences divisible by
$p^i$, $i\ge1$, gain a power of $p$ under $t^p$ by the
binomial theorem and under the correction term since it lies
in $pR$. With $[a]$ the Teichm\"uller lift this gives
\[
       s\equiv [a]-p\,\sigma^{-1}\bigl(c(a)/H(a)\bigr)
                                                \pmod{p^2},
\]
using any lift in the coefficient of $p$. The coefficient
$c$ is given by Proposition~\ref{ks:harmonic}. Put
\[
 u=u_1(s),\qquad U=u_f(s)=
   \prod_{j=0}^{f-1}\sigma^j(u)\in\Z_p^\times .
\]
The product follows by composition, since evaluation of
$\phi_1$ at $s$ induces $\sigma$ on the specialized
coefficients. In particular $\phi_f(t)(s)=s$.

Use the notation of Corollary~\ref{dr:elliptic} over
$\mathcal W_n$. Write $L_{p,n}=\mathcal W_n\alpha$ for the
coherent line of $E_s$ and $G_{p,n}$ for its first de Rham
cohomology. Denote by $M_{p,n}$ the first cohomology of
the cofiber of the reduced $\beta_p$ for this formal model.
Let $\varphi$ denote absolute crystalline Frobenius on
$G_{p,n}$, semilinear over $\sigma$, and put
$\mathcal M_{p,n}=(1-\varphi)^{-1}G_{p,n}$ in $G_{p,n}[1/p]$.

\begin{theorem}[The lattice and the return derivative]\label{def:return}
Using the complementary line of Theorem~\ref{ks:ordinary}
to split Hodge projection, one has
\begin{align*}
 M_{p,n}&=\{x\alpha\in L_{p,n}[1/p]:(1-u\sigma)x\in\mathcal W_n\},\\
 \mathcal M_{p,n}&=\mathcal W_n\omega\oplus M_{p,n},\\
 M_{p,n}/L_{p,n}&\simeq
   \operatorname{Hom}(E_a(k_n),\Q_p/\Z_p).
\end{align*}
These are statements about $\Z_p$-lattices. Put
$A_n=v_p(\#E_a(k_n))$. Then
\begin{equation}\label{def:difference}
 A_n=v_p(1-U^n),\qquad
 A_{2n}=v_p\left(1-\frac{\phi_{fn}'(t)(s)}{p^{fn}}\right).
\end{equation}
If $h$ is the multiplicative order of
$\bar U=H(a)^{d_f}\in\F_p^\times$, then $A_n=0$ for
$h\nmid n$ and $A_n=A_h+v_p(n/h)$ for $h\mid n$.
\end{theorem}
\begin{proof}
The pointed return at $s$, together with $\sigma$ on the
coefficient ring, lifts absolute Frobenius. On $L_{p,n}$
it acts by $u\sigma$. The reduced coherent complex is
$L_{p,n}[-1]$, so Lemma~\ref{def:liftAS} identifies the
map to the cofiber on first cohomology with $1-u\sigma$.
The proof of \eqref{def:lang} works over $k_n$ using the
Lang isogeny for $q^n$-power Frobenius. The inverse limit
of the first reduced cohomology groups is zero since the
group of rational points is finite. Thus $1-u\sigma$ is
injective. Its cokernel is the second cohomology of the
reduced continuous \'etale complex, identified by the same
Bocksteins with the indicated character group. Inverting
$p$ gives the asserted coherent lattice.

On de Rham cohomology crystalline comparison as in
\eqref{dr:local} computes $\varphi$ by this same lift.
In the given splitting it acts by $p b_1(s)\sigma$ on
the Hodge line and $u\sigma$ on the complement. The first
operator is a strict contraction, so one minus this operator
is invertible integrally. This gives the de Rham lattice.

Over an algebraic closure of $\Q_p$ the $fn$ embeddings of
$\mathcal W_n[1/p]$ are permuted cyclically by $\sigma$.
Taking the determinant of one minus this weighted cycle gives
$\det(1-u\sigma)=1-U^n$. Its valuation is the index exponent
$A_n$. The exact identity \eqref{ks:exactderivative}, at this
fixed parameter for $\phi_{fn}$, gives
\[
                p^{-fn}\phi_{fn}'(t)(s)=U^{-2n}.
\]
Since $U$ is a unit, this proves \eqref{def:difference}.
Finally \eqref{ks:derivative} gives the stated reduction of
$U$. For $w\in1+p\Z_p$, $w\ne1$, the binomial theorem gives
$v_p(w^p-1)=v_p(w-1)+1$ for odd $p$, and taking a power
prime to $p$ leaves the valuation unchanged. Apply this to
$w=U^h$, which differs from one by injectivity at $n=h$.
\end{proof}

\begin{corollary}[The point count]\label{def:pointcount}
In the notation of Theorem~\ref{def:return} one has
\[
           \#E_a(k_n)=(1-U^n)(1-q^n U^{-n}).
\]
Thus $p^{-fn}\phi_{fn}'(t)(s)$ is the inverse square of
the unit eigenvalue of the $q^n$-power return.
\end{corollary}
\begin{proof}
At every precision over $\mathcal W_n$ consider the pointed
map $g=1-\Psi_{fn,s}$, with difference taken by the group
law of the target. Its reduction is the étale Lang map up
to sign. Thus its inverse image of the origin consists of
disjoint sections indexed by $E_a(k_n)$. Indeed the map is
étale by the differential criterion on the two smooth curves
and each point of this split fibre lifts uniquely over the
nilpotent thickening.

Pullback by the group law adds the two pullbacks on
invariant forms and on $H^1(\OO)$. For the latter this follows
by restriction to the two axes, which detects $H^1(\OO)$ of
the product by the Künneth formula, or by tensoring the two
affine-cover complexes with free cohomology. In particular
translations act trivially on both lines. By
\eqref{ks:exactderivative}, $g$ therefore acts on these lines
by $1-q^n U^{-n}$ and $1-U^n$, respectively. Their product
is its action on $H^1(\Omega^1)$.

For a line bundle use the class in $H^1(\Omega^1)$ obtained
by logarithmic differentiation of its transition functions.
The divisor twice the origin has this class equal up to sign
to $[d\log z]=-\alpha\omega$, a generator, since the local
equation at infinity is $z=1/x$ for that doubled divisor.
Its pullback under $g$ is the sum of the translates by the
sections just computed. Additivity and translation invariance
give the point count as the same scalar at every precision.
Pass to the limit.
\end{proof}

\begin{corollary}[Fixing the sign of the return]\label{def:signed}
Put $D_n=p^{-fn}\phi'_{fn}(t)(s)$. There is a unique
$z_n\in\Z_p^\times$ satisfying
\[
 D_n z_n^2=1,\qquad \bar z_n=H(a)^{d_{fn}}.
\]
Then $z_n=z_1^n$ and
\[
 \#E_a(k_n)=(1-z_n)(1-q^n/z_n),\qquad
 A_n=\begin{cases}
     v_p(1-D_n)&\text{if }\bar z_n=1,\\
     0&\text{otherwise}.
     \end{cases}
\]
In the eñe convention of Section~\ref{basics} one has
\[
 Z(E_a,T)^{-1}
   =\frac{1-T}{1-z_1T}\star\frac{1-T}{1-qz_1^{-1}T}.
\]
\end{corollary}
\begin{proof}
By Theorem~\ref{def:return}, $D_n=U^{-2n}$ and $\bar U=H(a)^{d_f}$.
Since $d_{fn}=d_f(1+q+\cdots+q^{n-1})$ and $H(a)\in\F_q^\times$,
$U^n$ has the required residue. The two roots have distinct
reductions for odd $p$. Apply Corollary~\ref{def:pointcount},
using that $1+z_n$ is a unit if $\bar z_n=1$. The $n$th ghost
on the right of the last formula is
$(1-z_1^n)(1-q^n z_1^{-n})$, the point count. This proves the
series identity by injectivity of ghosts over $\Z_p$.
\end{proof}

Thus the return derivative together with the Hasse coefficient
recovers every index and, by Möbius inversion of the point
counts, every exact period. The description of the embedded
lattice in Theorem~\ref{def:return} uses the semilinear action
$u\sigma$ in the chosen frame. Passing to the norm $U$ loses
that frame information.

\clearpage
\part{Modifications and cohomology}

\section{Integral modifications along the real flow}\label{lf:sec}

There are two ways to ask for a real parameter. On a fixed
formal disc one can try to interpolate all the integer operators
on every jet. In the effective setting of \cite[Theorem~18.1]{AG} this
forces a direct sum of powers of the uniform Tate line. Here we
let time move the point of the base. We construct comparisons
on the entire half-line of times, including the times at which a
modification is made. We keep track of the failure of local
freeness at the marked section.
Throughout this section $W$ denotes $W_\infty$, the infinite
$p$-typical Witt ring.

\subsection{The return map}

Fix $p$, put $\ell=\log p$ and let $U$ be a locally ringed
space with an automorphism $\varphi$. Let $d$ be a regular
function defining an effective Cartier divisor, and write
$d_i=\varphi^i(d)$ for the pullback by the $i$th power.
The suspension is
\begin{equation}\label{lf:susp}
  \mathfrak S_\varphi(U)=(U\times\R)/\langle \sigma\rangle ,
  \qquad \sigma(x,t)=(\varphi x,t-\ell).
\end{equation}
Use the ordinary product of topological spaces with the inverse
image of $\OO_U$, and descend that sheaf of rings by $\sigma$.
Intervals of length less than $\ell$ give local charts. Write
$r_s[x,t]=[x,t+s]$. In particular $r_\ell[x,0]=[\varphi x,0]$.
Our positive-time comparisons go from the fibre at $t+s$ to the
fibre at $t$.

We describe the sheaves we use by their pullbacks to the cover.
On $n\ell<t<(n+1)\ell$ the sheaf is the inverse image of a
vector bundle $M_n$ on $U$. At $n\ell$ the stalks are those
of $M_n$. Sections across this slice are given by a section on
each side, extending to the slice from that side, with the
left value obtained from the right value by an injection
\[
 j_n:M_n\longrightarrow M_{n-1}.
\]
We require that $d_n^b$ annihilate its cokernel for some finite
$b$, the same at every slice. This condition includes $b=0$.
These are sheaves of modules with a specified direction for the
modifications. Maps are sheaf maps. The description includes the
descent isomorphism for \eqref{lf:susp}.

\begin{theorem}[Integral return]\label{lf:return}
These sheaves are equivalent, compatibly with tensor products,
to pairs
\[
     (M,F),\qquad F:\varphi^*M\lhook\joinrel\longrightarrow M,
      \qquad d_1^b\operatorname{coker}F=0
\]
on $U$, with $M$ a vector bundle. The sheaf $\mathcal E$ of
a pair carries canonical comparisons
\begin{equation}\label{lf:time}
  \alpha_s:r_s^*\mathcal E\longrightarrow\mathcal E
    \quad(s\ge0),\qquad
  \alpha_0=1,\quad
  \alpha_{s+u}=\alpha_s\circ r_s^*\alpha_u .
\end{equation}
They form one sheaf morphism over $\mathfrak S_\varphi(U)
\times\R_{\ge0}$. Its return at $s=\ell$ on the section $t=0$
is $F$. The sheaf is locally free off the image of
$V(d)\times\{0\}$. At a point of that image it is locally free
exactly when the corresponding stalk of $j_0$ is invertible.
\end{theorem}

\begin{proof}
A bundle pulled back to a real interval has the same sections
on $W$ times any nonempty connected open subinterval as it has
on $W\subset U$. Indeed the germ in the stalk at $x\in W$ is
locally constant in time, so restriction to one time is an
inverse to pullback. This also applies to the sheaves of maps
between two such bundles.

By descent, $M_n=(\varphi^n)^*M_0$ with
$j_n=(\varphi^{n-1})^*j_1$. Put $M=M_0$ and $F=j_1$.
Conversely these formulas and the prescribed maps on the slices
construct the sheaf. A sheaf map on the open intervals is
determined by a map of $M_0$ on $U$. Its extension over each
slice is forced by restriction to the right. It exists precisely
when the map commutes with the comparisons. This proves the
equivalence. The maps of tensor products are the tensor products
of the injections, since each injection becomes invertible on
inverting the regular function $d_n$ and the source is locally
free. The description on stalks then proves tensor compatibility.

For the simultaneous comparisons, invert all the $d_i$ in
$\OO_U$, obtaining the sheaf of rings $\mathcal K$. Over
$\mathcal K$ the map $F$ is invertible. Inside
$M\otimes\mathcal K$ put $N_0=M$ and use the recursion
$N_{n+1}=F(\varphi^*N_n)$ in both directions. Thus $M_n$ is
identified with $N_n$ and the maps $j_n$ are the inclusions
$N_n\subseteq N_{n-1}$. On the cover, $\mathcal E$ is the
subsheaf of the pullback of $M\otimes\mathcal K$ whose stalk
at $(x,t)$ is
\[
                  (N_{\lfloor t/\ell\rfloor})_x.
\]
At a slice a germ in the smaller module extends to both
intervals, which verifies the endpoint convention. On the cover,
joint translation $(x,t,s)\mapsto(x,t+s)$ and projection
$(x,t,s)\mapsto(x,t)$ leave the $U$-coordinate unchanged.
Their inverse image coefficient rings thus agree canonically.
The two pullbacks of $\mathcal E$ on the product with
$\R_{\ge0}$ are subsheaves of the same localized sheaf. The first
lies in the second, as can be checked on stalks. This inclusion
is compatible with descent and proves \eqref{lf:time}, also at
$s=0$. On a path from $t$ to $t+s$ the factors are the
modifications at $n\ell\in(t,t+s]$, including the right endpoint
only. Starting at $0$ and taking $s=\ell$ gives $j_1=F$.

If the modification is invertible at a stalk it is invertible
nearby, giving a bundle in a neighbourhood of that slice.
Conversely, in a local free basis on a product neighbourhood,
restriction from the slice to either interval induces the
identity in that basis. Hence $j_n$ must be invertible there.
\end{proof}

The failure of local freeness is forced by this choice of
coefficient sheaf. In fact if $\mathcal E$ is everywhere a vector
bundle, any joint morphism as in \eqref{lf:time} with
$\alpha_0=1$ is everywhere invertible. Pull it back along
$s\mapsto([x,t],s)$ and lift the path of the translating point
to $(x,t+s)$. The two bundles on the parameter half-line are
locally constant over the fixed ring $\OO_{U,x}$. Invertibility
is therefore locally constant in $s$. This argument concerns
ordinary sheaves with the given coefficients. It imposes no
restriction on a geometry with a different structure sheaf.

\subsection{The punctured Fontaine chart}

Let $K$ be a perfectoid field of characteristic zero containing
a compatible system of primitive $p$-power roots. Set
\[
 A=W(\OO_{K^\flat}),\quad
 \epsilon=(1,\zeta_p,\zeta_{p^2},\ldots),\quad
 T=[\epsilon],\qquad d=\Phi_p(T^{1/p}).
\]
Here brackets denote Teichm\"uller lifts, and $\varphi$ is Witt
Frobenius. The kernel of Fontaine's map $\theta:A\to\OO_K$
is $(d)$, and
\begin{equation}\label{lf:theta}
       \theta(d_i)=p\qquad(i\ge1)
\end{equation}
by the sum of the $p$ powers in $\Phi_p$, as in
\cite[Example~3.16]{LFBMS}.
Give $A$ the $(p,[\varpi])$-adic topology for a nonzero
topologically nilpotent $\varpi\in\OO_{K^\flat}$. Take
\[
 U_K=\operatorname{Spa}(A,A)\setminus V(p,[\varpi]).
\]
Both $\varphi$ and its inverse preserve this punctured space.
On the locus $[\varpi]\ne0$ the equation $d=0$ is the closed
Cartier divisor of the untilt, as in \cite[\S\S11.3--11.4]{SW}.
At points with $[\varpi]=0$ in $U_K$, $p$ is invertible and
$d$ is a unit. Indeed the image of $[\varpi]$ in $A/(d)=\OO_K$
is nonzero and divides a power of $p$. Thus $d$ defines
a Cartier divisor on $U_K$.

\begin{corollary}\label{lf:ked}
On $\mathfrak S_\varphi(U_K)$ the category in
Theorem~\ref{lf:return} is equivalent to finite free
$A$-modules $M$ with an integral comparison $F$ invertible
after inverting $d_1$. Equivalently, after inverse Frobenius
pullback these are the effective finite free
Breuil--Kisin--Fargues modules at $d$. For algebraically closed
$K$ they give the effective one-leg objects of the
Fargues equivalence \cite[Theorem~11.4.5]{SW}.
\end{corollary}
\begin{proof}
Kedlaya's extension theorem \cite[Theorem~3.9]{LFKed} identifies
bundles on $U_K$ with finite free $A$-modules by global sections,
including all maps. The regular comparison and its inverse
multiplied by $d_1^b$ therefore extend, and the two identities
saying their composites are multiplication by $d_1^b$ extend
as well. Conversely a matrix invertible over $A[1/d_1]$ has
inverse with a bounded denominator. This gives exactly the
condition on the slice maps. Inverse Frobenius pullback moves
$d_1$ to $d$, giving the convention of
\cite[Definition~11.4.3]{SW}. For algebraically closed $K$
the Fargues equivalence first gives meromorphic comparisons.
Suppose the comparison on $[\varpi]\ne0$ extends regularly
across the leg. Its extension glues with the regular map off
$V(d)$ on $U_K$, since the whole divisor lies in $[\varpi]\ne0$.
Kedlaya's theorem extends the resulting map to the integral
module. Thus the equivalence restricts to the effective objects.
\end{proof}

The extra points with $[\varpi]=0$ are retained for the
extension theorem. Restriction to $[\varpi]\ne0$ gives the
usual mixed-characteristic base. We take exact sequences to be
those exact on the reconstructed integral modules. In the
presence of a group acting on $K$, we use equivariant maps and
require continuity on these modules for the weak topology.
The equivalence respects this extra data by functoriality.

\begin{example}[Extensions on the suspension]\label{lf:ext}
Take $K=\C_p$, and let $L_h$ be the line with comparison
$d_1^h$, $h\ge1$. Forget Galois actions. In the exact category
allowing all finite bounds $b$ one has
\[
 \operatorname{Ext}^1(L_h,L_h)
       \simeq A/d_1^hA
       \simeq A/d^h A
\]
as additive groups, the second isomorphism by $\varphi^{-1}$.
Indeed the underlying module extension splits and the matrix
has diagonal $d_1^h,d_1^h$ and arbitrary upper entry $z\in A$.
The bound $2h$ suffices for its inverse. Changing a lift of
the quotient basis changes $z$ by $d_1^h(\varphi(x)-x)$.
Baer sum adds the upper entries. The map $\varphi-1$ is
surjective on $A$. Modulo $p$ solve $y^p-y=a$ over the
algebraically closed tilt, where every root for integral $a$
is integral by the valuation inequality. Repeat on the error
divided by $p$ and pass to the $p$-adic limit. Thus the upper
entry $1$ already gives a nonsplit extension with joint
positive-time comparisons. The example uses a larger category
than the image of the Wach modules with unit action in
\cite[\S8]{AG}.
\end{example}

\subsection{Reconstruction from a place above each prime}

We now pass from a field to the full cyclotomic chart. Write
$B=\Z[\mu_\infty]$, $G=\operatorname{Gal}(\Q(\mu_\infty)/\Q)$,
$\widehat B_p=\lim_i B/p^i B$ and
\[
 A_p=W(\widehat B_p^\flat),\qquad
 \vartheta_p:A_p\longrightarrow\widehat B_p,\qquad
 d=\Phi_p(T^{1/p}),\qquad T=[(1,\zeta_p,\zeta_{p^2},\ldots)] .
\]
This is the completion at $(p,I)$, with $\psi_p=\varphi$, of
\cite[Theorem~20.1]{AG}. Choose a place $v$ over $p$, with decomposition
group $H_v\subset G$, and write $K_v$ for the completion of
$\Q(\mu_\infty)$ there. Thus $K_v$ is the completion of
$\Q_p(\mu_\infty)$. Its residue field is $\overline{\F}_p$
because the field contains all prime-to-$p$ roots of unity.
It is perfectoid. In fact the valuations of
$\zeta_{p^r}-1$ tend to zero, and Frobenius is onto modulo $p$
since the integers at finite levels are generated over $\Z_p$ by
roots of unity and the tower contains their $p$th roots. Set
$A_v=W(\OO_{K_v^\flat})$ and let $d_v$ be the image of $d$.

For an $H_v$-ring or module $V$, write
\[
 \operatorname{Ind}_{H_v}^{G} V
    =\{f:G\to V\ \text{continuous}\mid f(gh)=h^{-1}f(g)
                   \ \text{for }h\in H_v\}
\]
with left translation and the uniform topology.

\begin{theorem}[One place suffices]\label{lf:place}
There are natural isomorphisms
\[
 \widehat B_p\simeq \operatorname{Ind}_{H_v}^{G}\OO_{K_v},
 \qquad
 A_p\simeq \operatorname{Ind}_{H_v}^{G} A_v
\]
of topological $G$-rings, compatible with the maps $\theta$ and
with Witt Frobenius on the Witt rings.
Evaluation at the identity gives an equivalence between
\begin{enumerate}
\item finite free $A_p$-modules with continuous semilinear
$G$-action and an equivariant integral Frobenius comparison
invertible after inverting $d_1=\varphi(d)$,
\item the $H_v$-equivariant sheaves of
Corollary~\ref{lf:ked} for $K_v$.
\end{enumerate}
The equivalence preserves tensor products and exact sequences.
\end{theorem}

\begin{proof}
An integer $b$ gives the function $g\mapsto (g^{-1}b)_v$.
For a finite cyclotomic level, decomposition of the completed
ring of integers into the product over the places gives precisely
the analogous induction for the finite Galois group. Fixing $i$
and reducing modulo $p^i$, pass to the union of the levels.
The finite local rings of integers inject after reduction into
$\OO_{K_v}/p^i$ by the valuation, and their images exhaust it
by density. A continuous equivariant function into this discrete
ring has finite image and is constant on cosets of some open
normal subgroup. Thus it is defined at a sufficiently large
finite cyclotomic level. Here the image of $H_v$ at that
level is the full decomposition group, by transitivity on
prolongations of a place. This proves the first assertion by
inverse limit.

Both the inverse limit under Frobenius modulo $p$ and the Witt
coordinate construction commute with forming these functions.
For the topology, the kernels of the projections from the tilt
to its factors are the ideals $(\bar d^{p^r})$, by the description
$\widehat B_p/p=\widehat B_p^\flat/(\bar d)$ and bijectivity of
Frobenius on the tilt. The same holds at $v$. The weak topology
on the Witt vectors agrees with the product topology on their
Witt coordinates. Indeed $(p,d)=(p,[\bar d])$, and membership
in $(p^k,[\bar d]^m)$ requires and suffices that coordinate $j$
belong to $(\bar d^{m p^j})$ for $0\le j<k$, by multiplication
by a Teichm\"uller lift over a perfect ring. These ideals form
a neighbourhood basis. Uniform convergence on the compact
group commutes with the inverse limits and products in question.
The formula for $\theta$ on Teichm\"uller elements gives the
claimed compatibility.

There is a continuous section of $G\to G/H_v$. Use a cofinal
sequence of finite Galois groups and choose representatives
of the cosets compatibly, lifting them successively using
surjectivity on the images of $H_v$. Thus after a choice of
section the induced ring is $C(G/H_v,A_v)$, and induction of a
finite free $A_v$-module gives a finite free module of the same
rank over that ring. The ideal $(d)$ corresponds in this
description to the functions valued in $(d_v)$, by the kernel
of $\theta$. It is generated by the constant function $d_v$.
In fact division on the image of multiplication by $d_v$ is
continuous, since
\[
          ((p,d_v)^k:d_v)=(p,d_v)^{k-1}\qquad(k\ge1)
\]
by regularity of $p$ modulo $d_v$ and cancellation of $d_v$.
The same reasoning applies to $d_1$ after Frobenius.

For an equivariant free module $M$ over $A_p$, write $M_v$ for
its base change by evaluation at $1$. The map
\[
    M\longrightarrow\operatorname{Ind}_{H_v}^G M_v,\qquad
    z\longmapsto\big(g\longmapsto (g^{-1}z)_v\big)
\]
is an isomorphism. In bases after choosing the section this is
a continuous matrix, invertible at each point by the group
action. Its inverse is continuous by matrix inversion in the
adic topology. Conversely induction followed by evaluation
recovers the original module with its $H_v$-action. Applying
these formulas to the semilinear Frobenius operators proves
the assertion on comparisons. The preceding ideal calculation
keeps the inverse denominators bounded. Tensor products and
exactness can be checked in the chosen bases, since underlying
short exact sequences of free modules split. Now apply
Corollary~\ref{lf:ked}.
\end{proof}

\subsection{Gluing along the section}

Allow omission of the primes dividing a fixed $N\ge1$. Write
$B'=B[1/N]$ and
\begin{equation}\label{lf:CN}
  \mathcal C_N=B'\times_{\prod_{p\nmid N}\widehat B_p}
                                  \prod_{p\nmid N} A_p .
\end{equation}
This ring glues the lattices on the right of the marked slices.
It does not identify their return maps. For $N=1$ the
substitution $u=T$ of \cite[Theorem~24.2]{AG} realizes
the coefficient systems of Section~\ref{ec:section} on
this ring (with $u$ denoted there by $q$). The descent of
bases characterizing its image is proved in
\cite[Lemmas~24.3--24.4 and Theorem~24.5]{AG}.
Here we give a description at one place over each retained
prime, keeping the semilinear action on the common fibre.

\begin{corollary}\label{lf:glue}
Finite free modules over $\mathcal C_N$ with semilinear
$G$-action and equivariant comparisons on each $A_p$ as in
Theorem~\ref{lf:place} are equivalent to the following data.
\begin{enumerate}
\item A finite free $B'$-module $E$ with semilinear $G$-action.
\item For one $v$ over each $p\nmid N$, an $H_v$-equivariant
sheaf on $\mathfrak S_\varphi(U_{K_v})$ as above, with
reconstructed module $M_v$ and an $H_v$-equivariant identification
\[
     M_v/d_vM_v\simeq E\otimes_{B'}\OO_{K_v}.
\]
\end{enumerate}
Use continuous actions on the charts, and on the discrete
$B'$-module. Morphisms respect the displayed identifications.
\end{corollary}
\begin{proof}
Induce the modules and identifications by Theorem~\ref{lf:place}.
This gives $M_p$ over $A_p$ with
$M_p/dM_p=E\otimes_{B'}\widehat B_p$. Take the fibre product
of $E$ and $\prod M_p$ over the product of these reductions.
A basis of $E$ lifts separately to bases of the $M_p$, since
$d$ is topologically nilpotent in the complete adic ring $A_p$.
These choices exhibit the fibre product as free and show it
has the prescribed base changes. The reverse construction
recovers the original object by the same calculation in a basis.
The assertion on maps follows entry by entry in \eqref{lf:CN}.
\end{proof}

In fact no nonidentity tuple $(\varphi^{n_p})_{p\nmid N}$
with $n_p\in\Z$ preserves $\mathcal C_N$ inside $\prod A_p$.
Take an element supported at one prime $p$ with entry $d$.
If $n_p>0$, its new residue is $p$ by \eqref{lf:theta}. For
$n_p<0$ it is $\Phi_p(\zeta_{p^{1-n_p}})\ne0$. All other
residues vanish. No such element belongs to the diagonal image
of $B'$, since $B'$ injects into each $\widehat B_l$ for
$l\nmid N$. The suspension keeps the translated slices separate.

\subsection{Integral duality for a finite set of returns}

The return at $r\log p$ on the section carries more information
than its degree. Write the reconstructed comparison as
$F_p:\varphi^*M_p\to M_p$. Its determinant generates
$(d_1^{h_p})$ for some $h_p\ge0$. Indeed on the field chart
$d_{v,1}=\varphi(d_v)$ is prime and the determinant divides a
power of it. The ideal calculation of Theorem~\ref{lf:place}
then applies. In the following, $F_p^{(r)}$ denotes the
composite of $F_p,\varphi^*F_p,\ldots,(\varphi^{r-1})^*F_p$,
with the leftmost map applied last. Put
\begin{equation}\label{lf:lattice}
 \Lambda_{p,r}=\operatorname{im}\bigl(\vartheta_p^*F_p^{(r)}\bigr)
             \ \subseteq\ E_p=E\otimes_{B'}\widehat B_p ,
 \qquad \Lambda_{p,0}=E_p .
\end{equation}
The source uses the residue $\vartheta_p\varphi^r$ on $M_p$.
We need no identification of that source with $E_p$.

\begin{theorem}[Finite return duality]\label{lf:duality}
For $n\ge1$ prime to $N$ put $r_p=v_p(n)$ and define
\[
 L(n)=\{x\in E:x_p\in\Lambda_{p,r_p}\ \text{for all }p\mid n\},
 \qquad D(n)=\prod_{p\mid n}p^{r_ph_p}.
\]
The $G$-stable lattice $L(n)$ is finite projective over $B'$ and
\begin{equation}\label{lf:quotient}
 E/L(n)\simeq\bigoplus_{p\mid n} E_p/\Lambda_{p,r_p},
 \qquad
 \operatorname{Fitt}^{B'}_0(E/L(n))=D(n)B' .
\end{equation}
Evaluation gives a perfect $G$-equivariant pairing
\[
 E/L(n)\ \times\ L(n)^\vee/E^\vee
             \longrightarrow D(n)^{-1}B'/B'.
\]
For $n\mid m$ the quotient map on the first factor is adjoint to
the inclusion on the second, with the natural inclusion of targets.
With $\mu$ the M\"obius function, the primitive degree for $n>1$
is
\begin{equation}\label{lf:degree}
 \sum_{a\mid n}\mu(n/a)\log D(a)=
 \begin{cases}
   h_p\log p& n=p^r,\ r\ge1,\\
   0&\text{otherwise}.
 \end{cases}
\end{equation}
\end{theorem}
\begin{proof}
The determinant of the comparison in \eqref{lf:lattice} has
ideal $(p^{rh_p})$ by \eqref{lf:theta}, since its factors
before specialization have ideals $(d_i^{h_p})$ for $1\le i\le r$.
The adjugate shows that $p^{rh_p}E_p\subseteq\Lambda_{p,r}$.
The identification $B'/p^k=\widehat B_p/p^k$ and the Chinese
remainder theorem give the first assertion of
\eqref{lf:quotient} and $D(n)E\subseteq L(n)$. Equivariance
of the comparisons proves stability.

For $k=r_ph_p>0$, lift a matrix of the specialized return modulo
$p^{k+1}$ to a matrix $H_{\rm lift}$ over $B'$. Then the $p$-summand in
\eqref{lf:quotient} has presentation $[H_{\rm lift}\ \ p^k I]$ over $B'$.
At any prime over $p$, $\det H_{\rm lift}$ generates $(p^k)$ because
its reduction modulo $p^{k+1}$ is $p^k$ times a unit. The
adjugate makes the extra columns redundant there. At every
other prime the cokernel is zero. This proves the Fitting
assertion by the multiplicativity of zeroth Fitting ideals
on direct sums. The same presentation and the Chinese
remainder theorem show that $L(n)$ is finitely generated.
Locally over $p$ it is the image of the square matrix $H_{\rm lift}$
of nonzero determinant, hence free, and away from $D(n)$
it is $E$. These descriptions hold on open neighbourhoods
by the unit condition, proving finite projectivity.

Regard the dual lattices in $E^\vee[1/D(n)]$. Evaluation
modulo $B'$ gives the indicated map. Reducing the lift $H_{\rm lift}$
by elementary divisors verifies perfectness locally. Indeed
all its entries belong to a common finite cyclotomic integer
ring with $N$ inverted. Localize this ring at the prime below
the one in question and diagonalize over the resulting discrete
valuation ring. The diagonalization persists upon extension
of scalars, and for a single factor $b$ dividing $D(n)$ the
pairing is
\[
          B'/bB'\ \times\ b^{-1}B'/B'
                 \longrightarrow D(n)^{-1}B'/B'
\]
in the localized notation. Each factor is the full dual of
the other by cancellation. The modules are finitely presented,
so these local tests suffice. The images \eqref{lf:lattice}
decrease with $r$, proving the compatibility by evaluation.
Finally $\log D(n)=\sum_{p\mid n}v_p(n)h_p\log p$, giving
\eqref{lf:degree} by divisor inversion.
\end{proof}

For the Tate line choose $F_p=d_1$ at $v$. Write $h=T-1$
for the local parameter. For
$g\in H_v$ put $a=\chi_p(g)\in\Z_p^\times$ and
$h_a=g(h)=(1+h)^a-1$. Give the semilinear action of $g$
the multiplier
\[
        U_a=\frac{h_a}{ah}\in\Z_p[[h]]^\times .
\]
The binomial series converges on the chart since $h$ is
topologically nilpotent. The identity for $h_a$ follows by
continuity from integer powers. The multipliers satisfy the
cocycle identity, and
$U_a g(d_1)=d_1\varphi(U_a)$ since $d_1=\varphi(h)/h$.
As $\theta(U_a)=1$, the common fibre has its usual basis
fixed by $G$. This comparison uses the local charts of
Corollary~\ref{lf:glue}. The obstruction of
Theorem~\ref{wt:cartier} concerns equivariant maps of
projectives over the full integral order $D$.

On this line all $h_p=1$ and the lattice is $nB'$.
The pairing is multiplication divided by $n$ on two copies of
$B'/nB'$. Indeed for $(n,N)=1$ the natural identification
\[
        (n^{-1}\Z/\Z)\otimes_{\Z} B'=n^{-1}B'/B'
\]
exhibits this pairing as the scalar extension of
\cite[(2.7)]{WP}, with target restricted to the $n$-torsion.
The primitive degrees in \eqref{lf:degree} are the weights
$a_n$ of \cite[(2.6)]{WP} before normalization.
The degree here is the logarithm of the positive generator
supported away from $N$ in \eqref{lf:quotient}. No cardinality
of $B'/nB'$ is used.

\subsection{The Newton filtration from long returns}

We pass from determinants to all the elementary divisors.
This also gives a comparison of graded spaces on two different
fibres of the same integral module.

Let $K=K_v$ or $\C_p$, with residue field $k=\overline{\F}_p$,
and use $A,\theta$ as in Corollary~\ref{lf:ked}. Write
$K_0=W(k)[1/p]$ and $\sigma$ for its Witt Frobenius. The
prime-to-$p$ roots of unity give the canonical copies of $k$
in $\OO_{K^\flat}$ and of $W(k)$ in $\OO_K$, compatible via
$\theta$. There are two specializations of the pair $(M,F)$,
\[
 V=(M\otimes_{A,\theta}\OO_K)[1/p],
 \qquad
 D=(M\otimes_A W(k))[1/p].
\]
In this subsection and the next $D$ denotes the residual
isocrystal, distinct from the integral order in
Section~\ref{wt:order}. Its specialization uses reduction of
the tilt to its residue field.
Since $d_1$ maps to $p$, the reduction of $F$ makes $D$ an
isocrystal. Write $D_a$ for its isoclinic summand of slope
$a$, with the convention that $p\sigma$ has slope $1$.
Let $\lambda_1\le\cdots\le\lambda_m$ be the slopes with
multiplicity. Denote the return lattices in $V$ by
$\Lambda_r$ as in \eqref{lf:lattice} on the field chart, and
their elementary divisor valuations relative to $\Lambda_0$
by $b_1(r)\le\cdots\le b_m(r)$, with $v(p)=1$.
Let $\|\cdot\|_r$ be the sup norm in any basis of $\Lambda_r$,
normalized by $|p|=p^{-1}$.

\begin{theorem}[Long returns]\label{lf:newton}
The increasing filtration
\begin{equation}\label{lf:filter}
  V_{\le a}=\{z\in V:\|z\|_r=O(p^{ra})\}
\end{equation}
has canonical graded comparisons
\[
  \operatorname{gr}_a V \simeq D_a\otimes_{K_0}K .
\]
They are natural, compatible with tensor products and equivariant
for the given actions. The filtration is exact for short exact
sequences of integral objects. Moreover
\begin{equation}\label{lf:period}
 b_i(r)=r\lambda_i+O(1),\qquad
 b_i(r+L)-b_i(r)=L\lambda_i
\end{equation}
for a common positive integer $L$ and all sufficiently large $r$.
\end{theorem}

\begin{proof}
Choose an $A$-basis, let $C$ be the matrix of $F$, and write
$\bar C$ for its reduction to $W(k)$. Put
\[
 A_i=\theta(\varphi^i C),\qquad
 P_r=A_0\cdots A_{r-1},\qquad
 Q_r=\bar C\,\sigma(\bar C)\cdots\sigma^{r-1}(\bar C).
\]
Thus $\|z\|_r=\|P_r^{-1}z\|$ and $\Lambda_r=P_r\OO_K^m$.
We first observe that for every $c\in A$,
\begin{equation}\label{lf:limit}
      \theta(\varphi^i c)-\sigma^i(\bar c)\longrightarrow0 .
\end{equation}
It suffices modulo any power of $p$ to treat finitely many
Teichm\"uller terms. For $x\in\OO_{K^\flat}$ and the constant
lift $u$ of its residue, $x^{p^i}-u^{p^i}=(x-u)^{p^i}$ tends
to zero. The sequence $u^{p^i}$ takes finitely many values.
Continuity of the Teichm\"uller lift for the weak topology
and of $\theta$ proves \eqref{lf:limit}.

By Dieudonn\'e--Manin classification
\cite[Remark~13.4.2]{SW}, choose $S\in\operatorname{GL}_m(K_0)$
with $S^{-1}\bar C\sigma(S)=J$ a sum of the standard cyclic
blocks. Order them by slope. For a common multiple $e$ of
their sizes one has
\[
       J^e=\Delta=\operatorname{diag}(p^{e\lambda_i}).
\]
Write $S_i=\sigma^i(S)$, $B_i=S_i^{-1}A_i S_{i+1}$. The $S_i$
and their inverses are uniformly bounded. Hence $B_i\to J$
and $U_j=B_{je}\cdots B_{je+e-1}\to\Delta$.

We claim that there are invertible matrices $H_j$ over $K$
satisfying
\begin{equation}\label{lf:gauge}
         U_jH_{j+1}=H_j\Delta,\qquad H_j\longrightarrow I .
\end{equation}
Put $H_j=I+X_j$. On a tail of the sequence solve
\[
 X_j-\Delta X_{j+1}\Delta^{-1}
      =(U_j-\Delta)(I+X_{j+1})\Delta^{-1}
\]
in the Banach space of matrices tending to zero, with the
sup norm. The operator on the left has a right inverse of norm
at most one. Entry by entry the equation is $x_j-\alpha x_{j+1}
=y_j$. If $|\alpha|\le1$ take
$x_j=\sum_{i\ge0}\alpha^i y_{j+i}$. Otherwise set the initial
entry on the tail to zero and solve forward by
$x_{j+1}=(x_j-y_j)/\alpha$. Both formulas give sequences
tending to zero with the asserted bound. On a sufficiently
late tail the right side followed by this right inverse is
a contraction on the closed unit ball, since
$\sup_j\|U_j-\Delta\|\|\Delta^{-1}\|<1$ there.
The solution has norm strictly less than one. This proves
\eqref{lf:gauge} on the tail, and invertibility of each $U_j$
allows extension backwards.

For $r=ne+s$, $0\le s<e$, set $R_r=B_{ne}\cdots B_{ne+s-1}$
with the empty product equal to $I$. Telescoping gives
\begin{equation}\label{lf:fact}
 P_r=S H_0\Delta^n H_n^{-1}R_r S_r^{-1},\qquad
 Q_r=S\Delta^n J^s S_r^{-1}.
\end{equation}
Since $R_r-J^s\to0$, the factors flanking $\Delta^n$ and
their inverses are uniformly bounded. Consequently
$\|P_r^{-1}z\|$ is comparable, with fixed constants, to
$\|\Delta^{-n}w\|$ for $w=(SH_0)^{-1}z$.
Thus $V_{\le a}$ is specified by $w_i=0$ for $\lambda_i>a$.
In particular its dimension is the number of slopes at most $a$.

Let $\pi_a$ denote projection to $D_a$ along the other slopes,
extended to $K$. For $z\in V_{\le a}$ take the limit
\begin{equation}\label{lf:graded}
          z\longmapsto\lim_{r\to\infty}\pi_a Q_r P_r^{-1}z .
\end{equation}
Indeed, writing $E_a$ for the coordinate projection to slope
$a$ in the cyclic basis, the expression before taking the
limit is
\[
   S E_a\Delta^n (J^s R_r^{-1}H_n)\Delta^{-n}w .
\]
The middle parenthesis tends to $I$. The error tends to zero
because $\|E_a\Delta^n\|=p^{-nea}$ for a slope $a$ and
$\|\Delta^{-n}w\|=O(p^{nea})$. The limit is $S E_a w$.
This induces the claimed isomorphism on the graded piece.

To check independence of the initial basis and naturality
together, let $f$ be a map of pairs, using primes for the
target, and put $f_i=\theta(\varphi^i f)$ in the chosen bases.
Then $f_0P_r=P'_r f_r$ and
$\bar f Q_r=Q'_r\sigma^r(\bar f)$. The first equality proves
preservation of the filtration. In the target limit applied to
$f_0 z$, replacing $f_r$ by $\sigma^r(\bar f)$ introduces an
error of norm at most
\[
    \|\pi'_a Q'_r\|\cdot\|f_r-\sigma^r(\bar f)\|
                           \cdot\|P_r^{-1}z\|
          =O(p^{-ra})\,o(1)\,O(p^{ra}).
\]
Here the first estimate follows from \eqref{lf:fact}. The
second equality and preservation of slopes prove naturality.
This includes the identity in different bases. Applying a
field automorphism throughout the formula gives the comparison
for the transformed object. Naturality for the isomorphism
from this object given by a semilinear action proves equivariance.
For tensor products the tensor filtration is contained in the
growth filtration by the product norm on pure tensors, and
dimensions agree by addition of slopes. In projecting a tensor
of weights at most $a,b$ to slope $a+b$, the summand of slopes
$a,b$ gives the tensor of the limits. In every other summand
one of the projected expressions tends to zero exponentially,
and the other grows at most at the inverse rate. More precisely,
for a vector of weight at most $a$ the projection to $c\ne a$
of $Q_rP_r^{-1}z$ is $o(p^{r(a-c)})$ if $c>a$, by the same
middle parenthesis in \eqref{lf:fact}, and $O(p^{r(a-c)})$
if $c<a$. This proves tensor compatibility. Finally the graded
functor is exact by semisimplicity of isocrystals and exactness
of reduction on split underlying module sequences. The
filtrations are finite, so this also proves filtered exactness.

For $1\le j\le m$ put $\nu_j=\lambda_1+\cdots+\lambda_j$.
The largest absolute value of a $j$-rowed minor of $P_r$
is $p^{-\sum_{i\le j}b_i(r)}$, by elementary operations over
the valuation ring. The matrix
\[
         Z_{j,r}=p^{-ne\nu_j}\bigwedge\nolimits^j P_r
\]
has norm bounded above and bounded away from zero by
\eqref{lf:fact} and the bounds on both invertible factors.
This proves the first assertion of \eqref{lf:period} by taking
successive differences. The diagonal matrix
$p^{-ne\nu_j}\bigwedge^j\Delta^n$ tends to the projection
$\Pi_j$ onto the coordinates of minimal slope sum. Thus
\[
 Z_{j,r}-
 \bigl(\bigwedge\nolimits^j(SH_0)\bigr)\Pi_j
 \bigl(\bigwedge\nolimits^j(J^s S_r^{-1})\bigr)
                      \longrightarrow0 .
\]
Now $S_r^{-1}=\sigma^r(S^{-1})$ is periodic modulo any fixed
precision, since after clearing denominators finitely many
Witt digits lie in a finite subfield of $k$. Choose a common
period $L$ divisible by $e$ at a precision high enough that
$\|Z_{j,r+L}-Z_{j,r}\|$ is eventually strictly smaller than
the positive lower bound for $\|Z_{j,r}\|$, for every $j$.
The ultrametric inequality gives equality of the two norms.
Taking successive differences again proves the second assertion.
\end{proof}

The comparison \eqref{lf:graded} is on graded spaces. Its proof
uses a choice of $H_0$, and makes no choice of a canonical
splitting of \eqref{lf:filter}. The filtration measures the
Newton slopes at the residue field. The elementary divisors
of the modification at $d_1$ measure the Hodge data at the leg.
For example the matrix
$\left(\begin{smallmatrix}0&d_1\\1&0\end{smallmatrix}\right)$
has orders $0,1$ at the leg and slopes $1/2,1/2$ at the residue
field. Its return valuations are
$\lfloor r/2\rfloor,\lceil r/2\rceil$, displaying the period
in \eqref{lf:period}.

\subsection{Detecting and lifting a common break in finite time}

There is an integral refinement when the Newton polygon meets
the Hodge polygon. We give a criterion involving a single finite
return. The argument uses the exterior power method of the
classical Hodge--Newton theorem for crystals
\cite[Theorems~1.4.1 and 1.6.1]{LFKatz}. Here the comparison
is integral over $A$ and its divisor is $d_1$.

Write $h_1\le\cdots\le h_m$ for the elementary divisor orders
of $C$ at $d_1$ and put $H_j=h_1+\cdots+h_j$. This uses the
discrete valuation ring $A_{(d_1)}$. Indeed $d_1$ is prime,
$\bigcap_n d_1^n A=0$ by separatedness for the weak topology,
and every nonzero element becomes a power of $d_1$ times a
unit in this localization. In particular every $j$-rowed
minor is divisible by $d_1^{H_j}$ already in $A$.

\begin{theorem}[Finite test for a common break]\label{lf:break}
For every $1\le j\le m$ and $r\ge1$,
\[
       \sum_{i\le j} b_i(r)\ \ge\ r H_j,\qquad
       \sum_{i\le j} \lambda_i\ \ge\ H_j ,
\]
with equality for $j=m$. For $1\le j<m$ put
\[
           R_j=1+\max\{j,m-j\}.
\]
The integer
\[
 t_j=\operatorname{rank}_k
       \left(p^{-R_jH_j}\bigwedge\nolimits^j P_{R_j}
                              \bmod\mathfrak m_K\right)
\]
is the number of $j$-element subsets $I$ of $\{1,\ldots,m\}$
with $\sum_{i\in I}\lambda_i=H_j$.
Thus equality of the two polygons at $j$ is equivalent to
$t_j>0$, and also to $\sum_{i\le j}b_i(R_j)=R_jH_j$.
In this case $\sum_{i\le j} b_i(r)=rH_j$ for every $r$.
Any larger return may replace $R_j$, so the single return
of length $m$ works for every $j$. At a strict Hodge break
$h_j<h_{j+1}$ one may always use the second return.
Both bounds are optimal in the indicated classes of local
comparisons.

If $t_j=1$, equivalently if there is equality and
$\lambda_j<\lambda_{j+1}$, there is a unique rank $j$
$A$-direct summand $M'\subset M$ stable under the comparison
whose induced determinant has ideal $(d_1^{H_j})$.
The subobject and quotient have respectively the first $j$
and the remaining Hodge and Newton slopes. On the untilt
\[
   (\theta^*M')[1/p]=V_{\le\lambda_j}.
\]
The corresponding subobject of the suspension is preserved
by every given equivariant action.
\end{theorem}

\begin{proof}
Put $U=d_1^{-H_j}\bigwedge^j C$, an integral matrix, and
$U^{(r)}=U\varphi(U)\cdots\varphi^{r-1}(U)$. Then
\[
          \theta(U^{(r)})=p^{-rH_j}\bigwedge\nolimits^j P_r
\]
by \eqref{lf:theta}. This gives the first inequality and hence,
by Theorem~\ref{lf:newton}, the second. Equality for $j=m$
follows from the determinant.

\smallhead{An exterior map on planes}
Write $q=\binom mj$, set $W_0=k^m$ and let $\widetilde U$
be the reduction of $U$ to $k$. On $\bigwedge^j W_0$ take
the semilinear endomorphism $u(x)=\widetilde U x^{[p]}$,
where $x^{[p]}$ denotes entrywise $p$th power. Since $k$ is
perfect the rank of the displayed reduction for $P_r$ is
$\dim_k\im u^r$. We prove that these images stabilize by $R_j$.

Take Smith bases for the matrix of $C$ specialized to $W(k)$,
with orders $\mu_1\le\cdots\le\mu_m$. The sum of the first $j$
is at least $H_j$ by divisibility of the minors. A strict
inequality gives $u=0$. Otherwise let $a$ and $b$ count orders
strictly below and at most $\mu_j$, respectively. Only the
wedges containing the first $a$ indices and using no index
above $b$ survive reduction. In the input basis let $H$ be
spanned by the last $m-a$ directions and $K'$ by the last
$m-b$, taking inverse Frobenius images of these subspaces.
In the output let $A'\subset B''$ be spanned by the first
$a,b$ directions. The middle block induces a semilinear
isomorphism $\tau:H/K'\to B''/A'$. Define
\[
 \mathcal F(L)=\{y\in B'':y\bmod A'\in
                \tau(((L\cap H)+K')/K')\}\qquad(L\subset W_0).
\]
This operation preserves inclusions. A decomposable wedge
of a $j$-plane $P$ survives precisely if $P+H=W_0$ and
$P\cap K'=0$. Indeed the first condition lets one choose
$a$ basis vectors projecting to a basis of $W_0/H$. The
remaining $j-a$ vectors in $H$ must be independent modulo
$K'$, which is the second condition. The output plane is
then $\mathcal F(P)$.

\smallhead{Two nested sequences}
For $L\subset U_0$ let $J(L,U_0)$ be the span of the wedges
of $j$-planes $P$ with $L\subseteq P\subseteq U_0$.
Its image is zero or
\[
            u J(L,U_0)=J(\mathcal F(L),\mathcal F(U_0)).
\]
To see this, suppose some $P$ survives. Then $U_0+H=W_0$
and $L\cap K'=0$. In $H/K'$ take any $(j-a)$-plane
between the projections of $L\cap H$ and $U_0\cap H$.
Lift it inside $U_0\cap H$, retaining $L\cap H$ and avoiding
$K'$ by extending a basis. Complete to a $j$-plane by a
section of $U_0\to W_0/H$ with values in $L$ on the image
of $L$. This realizes every possible output plane.
Equivalently, a step is nonzero precisely when
\[
 U_0+H=W_0,\quad L\cap K'=0,\quad
 \dim(L\cap H)\le j-a\le\dim(((U_0\cap H)+K')/K').
\]

Until the image becomes zero it is $J(L_r,U_r)$ where
$L_r=\mathcal F^r(0)$ increases and $U_r=\mathcal F^r(W_0)$
decreases. These two sequences stabilize independently,
since equality in either propagates. If the image survives
through $R_j$, then $\dim L_r\le j\le\dim U_r$ up to that
step. The first sequence can have at most $j$ strict steps,
the second at most $m-j$. Both have therefore stabilized
by $R_j-1$. Otherwise the image is already zero at $R_j$.
Its nonzero dimension is
$\binom{\dim U_r-\dim L_r}{j-\dim L_r}$, as is seen in an
adapted basis. This gives a test on subspaces of $k^m$
without forming the exterior power matrix.

If $h_j<h_{j+1}$ and $u\ne0$, the bounds on minors of
sizes $j-1$ and $j+1$, with $H_0=0$, give
$\mu_j\le h_j<h_{j+1}\le\mu_{j+1}$. Thus the first image
is a line. Its second image already decides stability.

\smallhead{Slopes and lifting}
The stable rank is now $t_j$. In the lifting argument we
may still use the iterate $q$, since $q\ge m\ge R_j$.
On reduction to $W(k)$ and inversion of $p$ the slopes of
$U$ are $\sum_{i\in I}\lambda_i-H_j$, all nonnegative.
We verify that the multiplicity of slope zero is the stable
rank. For $1\le l\le t_j$, the $l$th exterior power of every
iterate over $W(k)$ has norm one by reduction modulo $p$.
For $l>t_j$ its $q$th iterate is divisible by $p$, hence the
$r$th by $p^{\lfloor r/q\rfloor}$. In the cyclic basis of
Dieudonn\'e--Manin, the norm of the $r$th iterate is comparable
to $p^{-r\eta}$ for $\eta$ the least slope of this exterior
power, since the base changes and all their Frobenius twists
are bounded with bounded inverses. This proves the assertion.
Nonvanishing of $u^q$ implies nonvanishing of every iterate,
giving all the equality criteria by reduction.

Suppose $t_j=1$. The stable image line in $\bigwedge^j k^m$
is decomposable. Indeed some basis wedge has nonzero image
under $u^q$, and the corresponding column of $U^{(q)}$ satisfies
the Pl\"ucker equations over the fraction field, hence also
after reduction. Choose an $A$-basis of $M$ in which this line
is generated modulo the maximal ideal by the first coordinate
wedge. The upper left entries of $U$ and $U^{(q)}$ are units,
since $u$ is bijective on its stable line. All entries below
the first row of $U^{(q)}$, and those below the top entry in
the first column of $U$, belong to the maximal ideal.

Choose $0\ne\tau\in\mathfrak m_{K^\flat}$ with all these
finitely many entries in $\mathfrak a=(p,[\tau])$. This is
possible by reduction modulo $p$ and taking the valuation
of $\tau$ sufficiently small for this finite set. Every such
$\tau$ defines the same weak topology by the rank-one valuation.
The ring is complete for this ideal and
$\varphi(\mathfrak a)\subseteq\mathfrak a$.
On vectors $(1,x)$ with $x\in\mathfrak a^{q-1}$, apply
$U\varphi$ and divide by the first coordinate, which is a
unit. This defines a map $T$ of the indicated set to itself.
Its $q$th iterate is given by the same normalization of
$U^{(q)}\varphi^q$. For $x-y$ in the $n$th ideal power
coordinatewise, the difference under $T^q$ lies in the
$(n+1)$st power. Indeed all lower numerators have coefficients
in $\mathfrak a$, while denominators are units differing by
an element of $\mathfrak a^n$. Thus $T^q$ has a unique fixed
point, fixed also by $T$. Starting from the first coordinate
wedge, the iterates remain decomposable over the fraction
field and satisfy the Pl\"ucker equations. Their limit has
first coordinate one, so represents a rank $j$ direct summand
$M'$ over $A$ by the affine chart of the Grassmannian.

The fixed line condition gives stability over the fraction
field, hence over $A$ by saturation, and the required
determinant. Conversely the determinant line of any such
summand reduces to the stable line of $u$. Its normalized
generator lies in the indicated set, since its image under
the normalized $q$th iterate has all lower entries in
$\mathfrak a$. Uniqueness follows. This proves equivariance
as well, since the actions preserve $(d_1)$ even if they
change its generator by a unit.

In an adapted basis write
$C=\left(\begin{smallmatrix}C'&B\\0&C''\end{smallmatrix}\right)$.
The matrix $(C')^{-1}B$ is integral by Cramer's rule, since
its numerators are $j$-rowed minors. A column operation
therefore removes $B$ for the calculation of elementary
divisors. The sum for $C'$ is minimal, so these orders are
the first $j$ and those for $C''$ are the remaining ones.
For the Newton slopes use exactness on the residue field and
the determinant of $C'$ to obtain the same conclusion.
The formula on the untilt now follows from the exactness in
Theorem~\ref{lf:newton}.

\smallhead{Sharpness of the return lengths}
For the general bound, take a cyclic permutation of $m$ basis
vectors with one multiplier $d_1$ and all others $1$.
The reduction is one nilpotent block and its $r$th iterate
has rank $\max(m-r,0)$. Thus on the $j$th exterior power
the nilpotence index is $m-j+1$. Interchanging $1$ and
$d_1$ gives $H_j=j-1$. A surviving coordinate wedge must
now contain the unique unit position at each step. For
$r\le m$ this requires $r$ distinct positions in the
original wedge, giving index $j+1$. At a strict Hodge
break, take a transposition with multipliers $1,d_1$
and adjoin $j-1$ unit lines and $m-j-1$ lines of order
one. The first normalized exterior image is a line and
the second is zero. These examples prove optimality.
\end{proof}

The column operation in this proof acts on the source of a
single comparison. A splitting compatible with Frobenius would
require a simultaneous change of the source and target bases.
The theorem supplies a filtration and avoids that additional
requirement.

\begin{proposition}[Splitting and descent]\label{lf:split}
Over $\C_p$ the subobject of Theorem~\ref{lf:break} admits
a complement compatible with the comparison, after forgetting
group actions. Over $K_v$ such a complement need not exist.
\end{proposition}
\begin{proof}
A complementary graph is the graph of a matrix $X$ satisfying
\[
   \varphi(X)-(C')^{-1}X C''=-(C')^{-1}B .
\]
The right hand side is integral as above. The linear map
$X\mapsto(C')^{-1}X C''$ also has integral entries. Indeed
each numerator is a signed product of a $(j-1)$-rowed minor
of $C'$ and an entry of $C''$, hence a $j$-rowed minor of $C$.

Over the algebraically closed tilt of $\C_p$ the polynomial map
$x\mapsto x^{(p)}-Lx$ for any matrix $L$ is onto, with
$x^{(p)}$ denoting coordinatewise $p$th power. It is finite
since the monomials with each exponent less than $p$ generate
the polynomial ring over the algebra of the image coordinates,
by reduction of total degree. Thus its closed image has full
dimension. For integral $L$ and integral target every solution
is integral by the sup norm inequality. Applying this modulo
$p$, then to successive errors divided by $p$, gives a solution
over $A$ by completeness.

For $K_v$ take
\[
                  C=\begin{pmatrix}1&d_1\\0&d_1\end{pmatrix}.
\]
Both polygons have slopes $0,1$. Put $t=\epsilon-1$ in
$K_v^\flat$. Modulo $p$, $d_1$ becomes $t^{p-1}$, so a splitting
would give $x^p-t^{p-1}x=-t^{p-1}$. On writing $x=ty$ we get
\[
                        y^p-y=-t^{-1}.
\]
This is impossible. Indeed $k[t^{1/p^\infty}]$ is dense in
$\OO_{K_v^\flat}$. Its image modulo
$\bar d=t^{(p-1)/p}$ fills $\OO_{K_v}/p$, since the images of
$t^{1/p^n}$ are $\zeta_{p^n}-1$ and the prime-to-$p$ roots
are constants. Lift successively using $\bar d$ itself in the
subring. Hence a solution $y$ could be approximated modulo
$\OO_{K_v^\flat}$ by a finite Laurent polynomial in $t^{1/p^n}$
for some $n$. Its negative powers would have to satisfy the
same equation modulo integral elements, by additivity in
characteristic $p$. Comparing the least exponents first forces
a term of exponent $-1/p$, and then terms of exponents
$-1/p^2,-1/p^3,\ldots$ successively. This contradicts finiteness.
\end{proof}

In particular a splitting after base change to the completed
algebraic closure need not come from a splitting at the original
place, even before imposing equivariance.

\begin{example}[An extension invisible on all return lattices]\label{lf:invisible}
The nonsplitting can be made equivariant, simultaneously at
all primes. In Corollary~\ref{lf:glue} take $N=1$ and
$E=B^2$ with its standard basis fixed by $G$. There is an
extension of the Tate line by the unit object with the very
same lattices $\Lambda_{p,r}$ as their direct sum, which is
nonsplit even on forgetting equivariance and inverting $p$ at
any single place. We use the local classes of
\cite[Theorem~7.1 and \S\S8, 23]{AG}, now over the completed full
cyclotomic field. The larger residue field affects the
obstruction at $2$.

At each $v$ over an odd prime write
$h=T-1$, $P=d_1=\varphi(h)/h$, and put
\[
  R(h)=\frac1h+\frac12,\qquad
  C=\begin{pmatrix}1&\varphi(h)R(h)\\0&P\end{pmatrix}
    =\begin{pmatrix}1&P(1+h/2)\\0&P\end{pmatrix}.
\]
The graph equation modulo $p$ now gives
$y^p-y=-1/t-1/2$. The identical comparison of negative powers
in Proposition~\ref{lf:split} rules out a complement.

For $g\in H_v$ let $a\in\Z_p^\times$ be its cyclotomic
character at $p$ and $h_a=g(h)=(1+h)^a-1$. Define
\[
 W_a=R(h_a)-a^{-1}R(h),\qquad
 f_a=-\sum_{n\ge0}\varphi^n(W_a),\qquad
 G_a=\begin{pmatrix}1&h_a f_a\\0&h_a/(ah)\end{pmatrix}.
\]
In computing these expressions in $\Z_p[[h]]$, the polar
and constant coefficients cancel in $W_a$, so
$W_a\in h\Z_p[[h]]$. The series converges uniformly in $a$
for the $(p,h)$-adic topology, since $\varphi^n(h)$ belongs
to $(p,h)^{n+1}$. These formulas are continuous in $a$ and
specialize to $A_v$ by the indicated value of $h$. In
particular $G_a(0)=I$. The relations
\[
 (\varphi-1)f_a=W_a,\qquad
 f_{ab}=b^{-1}f_a+g(f_b)
\]
follow by telescoping and the corresponding identity for
$W_{ab}$. They give $C\varphi(G_a)=G_a g(C)$ and
$G_{ab}=G_a g(G_b)$ by multiplication. Thus $G_a g$ gives the
required action. The quotient has the usual Tate action
$h_a/(ah)$.

Change the basis on this chart by the constant matrix
$\left(\begin{smallmatrix}1&p/(p-1)\\0&1\end{smallmatrix}\right)$
and put $c=p/(p-1)$. This diagonalizes $C(0)$ with entries
$1,p$. The new upper entry of $C$ is precisely
\[
 P(1+h/2)+(1-P)c
   =\frac{p-(1-(p-1)h/2)P}{p-1}=\frac{X_p}{p-1}
\]
in the notation of \cite[Theorem~7.1]{AG}. A further upper triangular
shear with entry $ch/2$ preserves it, since $\varphi(h)=Ph$.
It cancels the linear term in the upper entry of the unit
action. Indeed after the first shear this entry is
$h_a f_a+c(1-U_a)$, where $U_a=1+(a-1)h/2+O(h^2)$, and
the second adds $c(h_a-hU_a)/2$. The uniqueness calculation
in the proof of \cite[Theorem~7.1]{AG} identifies the normalized unit actions too.

At $p=2$ use $h=T-1$, $P=d_1=2+h$ and
\[
  C=\begin{pmatrix}1&h^2\\0&P\end{pmatrix}.
\]
For $a\in\Z_2^\times$ take the matrix of the unit action with
diagonal $1,U_a$ and upper entry $U_a z_a$, where
$z_a\in h^2\Z_2[[h]]$ solves
\[
      (\varphi-P)z_a=\frac{h_a^2}{\varphi(U_a)}-h^2 .
\]
The right hand side belongs to $P h^2\Z_2[[h]]$. Indeed
after division by $h^2$ it vanishes at $h=-2$, since $h_a=-2$
there and $\varphi(U_a)=1$. On $h^2\Z_2[[h]]$ the operator
$\varphi-P$ maps bijectively to $P h^2\Z_2[[h]]$, by
$(\varphi-P)(hf)=hP(\varphi f-f)$ and the convergent
inverse $-\sum_{i\ge0}\varphi^i$ on $h\Z_2[[h]]$.
The solution depends continuously on $a$, by uniform
convergence and continuity of division on the indicated
principal ideal. The equation gives commutation with Frobenius.
The product of two unit operators has the same form with its
upper entry divisible by $h^2$, so uniqueness gives the group law.

At this place the first residue equation is soluble, since
$k=\overline{\F}_2$. Suppose a splitting exists, giving
$y\in A_v$ satisfying
\[
               \varphi(y)-P y=-h^2 .
\]
Writing $\bar y=t z$ modulo $2$, with $t=\epsilon-1$, gives
$z^2-z=-1$, so $z\in k$. Choose $w\in W(k)$ lifting $z$
with $\varphi(w)-w=-1$ by successive Artin--Schreier
equations over $k$. Then $y'=(y-hw)/2$ is integral and
\[
       \varphi(y')-P y'=(-h^2+hP)/2=h .
\]
Reducing again and writing $\overline{y'}=t z'$ gives
$(z')^2-z'=t^{-1}$, impossible by the negative-exponent
argument of Proposition~\ref{lf:split}.

At any prime, if a graph solution has a positive minimal
denominator exponent $m$, multiply it by $p^m$ and reduce
modulo $p$. The homogeneous solutions are exactly $\F_p t$.
Subtracting a corresponding integer multiple of $h$ from the
numerator lowers the denominator, since $\varphi(h)=Ph$.
This proves nonsplitting also after inverting $p$.

At every place identify the resulting basis modulo $d_v$
with the common basis of $E$. Since $\theta(\varphi^i h)=0$
for every $i\ge0$, all specialized return matrices in these
bases are $\operatorname{diag}(1,p^r)$. Induction from the
place and gluing give the asserted extension, with
$L(n)=B\oplus nB$ for every $n\ge1$. An isomorphism to a
direct sum would carry its slope-zero summand to the unique
one in Theorem~\ref{lf:break}, contradicting nonsplitting.
Thus neither the full family of finite pairings nor the long
return filtration determines the integral modification.
\end{example}

\section{Integral modifications on a norm orbit}\label{or:sec}

We compare the norm flow of Section~\ref{nr:sec} with the
integral suspension of Section~\ref{lf:sec}. A norm will be
used together with its map from $D$, including the monomials
in the subring $P$. The real circle by itself would forget the
coefficient ring and the equation of the leg.

Fix a prime $p$ and a place $\lambda$ over $p$. Use the
central label, and let $\nu_t$ be the seminorm
\eqref{nr:formula} there. Define
\[
 R_\lambda=(D/p)/\ker \nu_0,\qquad
 A_\lambda=W_\infty(R_\lambda),\qquad
 \xi_\lambda=\Phi_p\big([\overline{T^{1/p}}]\big).
\]
Here $[\ ]$ on the right is the $p$-typical Teichm\"uller
lift. The kernels are the same for every $t$. Write
$\varphi$ for Witt Frobenius. For $a\in A_\lambda$ use
$\nu_t(\bar a)$ for the value on its reduction to $R_\lambda$.

\begin{theorem}\label{or:reconstruct}
The pair $(A_\lambda,\xi_\lambda)$ with Frobenius is
canonically the pair $(A_v,d_v)$ of Theorem~\ref{lf:place}
at $v=\lambda$. Moreover,
\begin{enumerate}
\item the ringed circle obtained by transporting $A_\lambda$
by $\varphi$ around $\R/(\log p)\Z$ supports the integral
modifications of Theorem~\ref{lf:return}. On finite free
modules the category with continuous semilinear decomposition group
action for the weak topology, commuting with the comparison,
recovers the equivariant category on the full cyclotomic
chart in Theorem~\ref{lf:place}.

\item At the incoming slice the integer order $h$ of the
determinant of the modification is read from the norm.
For every slice $n\ell$, $\ell=\log p$,
\begin{equation}\label{or:degree}
              -\log\nu_{-n\ell}(\overline{\det j_n})=h\log p .
\end{equation}
Here the determinant is taken in arbitrary integral bases.
In particular the primitive length times the order can be
computed before passing to the characteristic-zero untilt.
\end{enumerate}
\end{theorem}

\begin{proof}
The support quotient of $D/p$ is precisely
\[
     \left(\kappa(\lambda)[z^{1/p^\infty}]\right)^\wedge_{(z)} .
\]
Indeed projection at the label $1$ is onto, and every series
in the displayed ring lifts, coefficient by coefficient, to
the series ring of Lemma~\ref{nr:chart}. The kernel is
exactly that of the least-exponent norm. This ring is already
a complete valuation ring. A nonzero series factors as its
leading monomial times a unit by geometric expansion, since
its exponents below each bound form a finite set.

Under $H_p=\widehat B_p^\flat$, the map to
$\OO_{K_v^\flat}$ sends $z$ to the compatible roots of
unity minus one. Its valuation is $p/(p-1)$ by
\eqref{nr:formula}, in the convention $v(p)=1$ on the
untilt. The coefficient field maps to the residue coefficient
field by $\lambda$. The induced map from the support quotient
is therefore isometric. It is onto. Indeed modulo the image
of $\bar d_p$ it is induced by the map from the union of the
finite cyclotomic rings modulo $p$ to $\OO_{K_v}/p$, which is
surjective by density. The source and target are complete
for the image of $\bar d_p$, so successive lifting gives
surjectivity. Applying Witt vectors gives the first assertion,
including the distinguished element by the Teichm\"uller
description of $T$.

To specify the ringed circle, on each interval between slices
use the constant ring $A_\lambda$ with the coefficient
identification given by pullback by $\varphi$ from $t-\ell$
to $t$. Use finite free locally constant modules there and
the directed injections at the slices as in
Section~\ref{lf:sec}. The proof of Theorem~\ref{lf:return}
applies with $U$ the one-point locally ringed space with ring
$A_\lambda$, a local ring. Equivalently, on the cover these
are finite free modules and their comparison matrices. The
identification with the full chart now follows from
Theorem~\ref{lf:place}. For the seminorms on functions use
$\nu_{-t}$ at $t$, since
$\nu_{-t}(\bar\varphi f)=\nu_{-t+\ell}(f)$.
This reversal accounts for the sign in \eqref{or:degree}.
Thus translation by $s$ in this coefficient convention
corresponds to rescaling the norms by $r_{-s}$. The
coefficient transport here is ordinary Witt Frobenius.
The correction $\eta(p)^{-1}$ in the point-counting chart
fixes $z$ and acts by inverse Frobenius on the residue
field. It preserves the least-exponent norm. Equality of
the actions on norms alone therefore does not identify
the two coefficient actions.

Finally $\xi_\lambda$ is prime since its quotient is the
domain $\OO_{K_v}$. The determinant of $j_0$ divides a power
of $\xi_\lambda$ by the cokernel bound, hence is the product
of a unit and $\xi_\lambda^h$ for some $h\ge0$. At the
$n$th slice the determinant is thus a unit times
$\varphi^n(\xi_\lambda)^h$. Units have reduced norm one,
and
\[
  \overline{\xi_\lambda}=z^{(p-1)/p},\qquad
  \nu_0(\overline{\xi_\lambda})=p^{-1},\qquad
  \nu_{-n\ell}(\bar\varphi^n f)=\nu_0(f).
\]
These three equalities prove the formula.
\end{proof}

The same calculation recovers a polygon. For each size $i$
take the maximum of the $\nu_{-n\ell}$ of the reduced
$i$-minors of $j_n$. Its negative logarithm is independent
of $n$ and of the two bases, by the formula for the
transported norm and Cauchy--Binet in both directions. Set
the value at size zero equal to zero. Over the valuation
ring $R_\lambda$ an entry of least valuation divides all
the others, so elementary elimination gives a diagonal form
with successive entries ordered by divisibility. The
successive differences of the polygon are the negative
logarithms of the norms of these diagonal entries.
The final ordinate is \eqref{or:degree}. The polygon here
is measured on the tilt modulo $p$. The long-return polygon
of Theorem~\ref{lf:newton} uses a different specialization.

\section{Cohomology on an arithmetic open}\label{ec:section}

The common fibre of the cyclotomic comparisons can be supplied
by a variety. The key point for correspondences is integral.
A cycle on the generic fibre need not have smooth closure, and
expressing its class through Chern classes introduces a factorial.
We show that this denominator disappears at every prime of the
given open, including those dividing the factorial. This gives
a realization of pure motives in a restricted category of
systems. The Frobenius operators in this category have separate
domains. They will be used as returns.

\subsection{The coefficient category}

Fix $N\geq1$ and put
\[
 B=\Z[1/N],\qquad S=B[[h]],\qquad u=1+h,\qquad
 S_p=\Z_p[[h]],\qquad P_p=[p]_u=\frac{u^p-1}{u-1}.
\]
Here and in this section $p\nmid N$. Write $\psi_a(u)=u^a$ and
$\varphi=\psi_p$ on $S_p$. We use the construction of
\cite[Theorem~23.2]{AG} over the arithmetic open $\Sp B$.
We recall the descent argument to specify which local
operators remain after primes dividing $N$ are removed.

An object of $\mathcal U_B$ is a finite free $S$-module $M$
with the following operators in any basis.
\begin{enumerate}
\item For $a=r/s\in\Q^\times$ in lowest terms, a semilinear
isomorphism $G_a\psi_a$ over $B[1/(rs)][[h]]$, with
$G_a(0)=1$. They satisfy $G_{ab}=G_a\psi_a(G_b)$ over the
common localization completed in $h$.
\item On $M\otimes_S S_p$, a semilinear operator $C_p\varphi$,
with $\det C_p$ a unit times a nonnegative power of $P_p$.
It commutes with the first operators for $v_p(a)=0$.
\end{enumerate}
Maps are linear maps respecting these data. Tensor products
are taken on the modules with the given semilinear operators.
A local object at $p$ has the same definition over $S_p$
using continuous unit operators for $a\in\Z_p^\times$,
trivial modulo $h$, and only the indicated Frobenius.
Continuity uses the $(p,h)$-adic topology. We call $M/hM$ the
common fibre. The Tate line $\mathbb L$ has matrices
\[
       G_a=[a]_u/a,\qquad C_p=P_p,\qquad
       [a]_u=(u^a-1)/(u-1).
\]
In fact $[a]_u/a$ is a unit over the indicated ring by
binomial expansion, and the identities follow by telescoping.

\begin{lemma}[Descent from the common fibre]\label{ec:glue}
Giving an object of $\mathcal U_B$ is equivalent to giving a
finite free $B$-module $D$ and local objects $M_p$ with
$M_p/hM_p=D\otimes_B\Z_p$ via specified identifications. Maps
are local maps inducing a common map on the fibre. The
equivalence respects tensor products. Evaluation on the common
fibre is faithful and detects isomorphisms.
\end{lemma}

\begin{proof}
Normalize a local basis by a matrix $L_p$ with $L_p(0)=1$ over
$\Q_p[[h]]$ so that $L_pG_a=\psi_a(L_p)$. For one integer
$a>1$ prime to $p$, recursion in degree $j>0$ divides by $a^j-1$.
Commutation makes every other unit matrix in the normalized
coordinates invariant under $\psi_a$, hence constant and equal
to $1$. Frobenius in these coordinates is $A_{p,M}\varphi$, with
$A_{p,M}=C_p(0)$, by the same argument. This proof works even if
only rational units are given. It also proves continuity for
an action of all units given initially without a topology.
Indeed every finite jet of $L_p^{-1}\psi_a(L_p)$ is polynomial
in $a$ over $\Q_p$. For rational units this formula extends
integrally to $\Z_p^\times$ by density, including the inverse
action. For a global system the same normalization over $\Q$
is obtained using $a=2$, and agrees everywhere with the local
normalization by the uniqueness just proved.

For the converse choose a basis of $D$ and lift it locally.
In degrees at most $j$ the matrices $L_p^{\pm1}$ have integral
coefficients for $p>j+1$, by taking $a$ primitive modulo $p$.
Thus there is an $L\in\mathrm{GL}_r(\Q[[h]])$ with $L(0)=1$
and
\[
                L_p^{-1}L\in\mathrm{GL}_r(S_p)
                     \qquad(p\nmid N).
\]
In degree $j$ only finitely many residue classes of the coefficient
modulo $\Z_p$ must be nonzero, including the primes in denominators
of earlier coefficients. Sum their rational representatives with
prime power denominators. In the resulting basis take
\[
           G_a=L^{-1}\psi_a L,\qquad C_p=L^{-1}A_{p,M}\varphi(L).
\]
At each eligible prime these are the original operators up to
the displayed integral basis change. Rational coefficients of
$G_a$ belong to $B[1/(rs)]$ by testing them at all remaining primes.
A local map in normalized coordinates is constant by commutation
with dilation by any integer $a>1$ prime to $p$, for instance
$3$ at $p=2$. Globally use $2$ over $\Q$. Thus if the local
maps agree on the fibre with a common matrix $f_0$, the global
map is represented in the original bases by
$(L')^{-1}f_0 L$. This is a single rational formal matrix integral
at every $p\nmid N$.
This proves full faithfulness of the restriction functor and
faithfulness on the fibre. A matrix invertible modulo $h$ is
invertible over $S$ and its inverse respects the comparisons.
Finally normalization commutes with tensor products by uniqueness.
\end{proof}

\smallhead{Extensions with the same return images}
Give $\mathcal U_B$ the exact structure of sequences exact on the
underlying $S$-modules. These sequences split over $S$. In splitting
bases the operators are block triangular, so the usual pullbacks of
quotients and pushouts of subobjects along morphisms again satisfy
the defining conditions. Put
\[
 \mathcal P^{(N)}=\prod_{p\nmid N}\Z_p,\qquad
 \epsilon_N=
 \begin{cases}
 \Z/2\Z&2\nmid N,\\
 0&2\mid N .
 \end{cases}
\]
With $B$ embedded diagonally and the ends of the extensions fixed,
we have
\[
 \Ext^1_{\mathcal U_B}(\mathbb L,\triv)
 \simeq \big(\mathcal P^{(N)}/B\big)\oplus
             \mathcal P^{(N)}\oplus\epsilon_N .
\]
Here the quotient line has weight one at every retained prime.
In \cite[Theorem~7.1]{AG} it has weight one at a single prime.
The local calculation at a prime of weight one applies unchanged.

Indeed, on the common fibre write $e_0$ for the subline generator
and lift the quotient generator to $e_1$. At each $p$ we have
\[
 C_p(0)=\begin{pmatrix}1&(p-1)s_p\\0&p\end{pmatrix},
 \qquad e_{1,p}=e_1+s_pe_0,\qquad s_p\in\Z_p .
\]
Since $p-1$ is a unit, $e_{1,p}$ is the unique lift on this fibre
over $\Z_p$ on which the return acts by $p$. Replacing $e_1$ by
$e_1+t e_0$ subtracts the same $t\in B$ from every $s_p$.
This accounts for the first summand.

Lift the split frame locally, respecting the two ends. With
$U_a=[a]_u/a$ the matrices take the form
\[
 C_p=\begin{pmatrix}1&x\\0&P_p\end{pmatrix},\qquad
 G_a=\begin{pmatrix}1&U_a z_a\\0&U_a\end{pmatrix},
 \qquad x,z_a\in hS_p .
\]
For $a\in\Z_p^\times$ commutation reads
$(\varphi-P_p)z_a=\psi_a(x)/\varphi(U_a)-x$.
The linear term forces $x\in h^2S_p$. Evaluation at $u=\zeta_p$
shows that $x(\zeta_p)$ is Galois invariant. Its valuation
is at least $2/(p-1)$, so it belongs to $c_p\Z_p$, where
$c_p=p$ for odd $p$ and $c_2=4$.
Write $a_p=x(\zeta_p)/c_p$. The polynomials
\[
 X_p=
 \begin{cases}
 p-\big(1-\tfrac{p-1}{2}h\big)P_p&p>2,\\
 h^2&p=2
 \end{cases}
\]
lie in $h^2S_p$ and take value $c_p$ at the leg.
As in the proof of \cite[Theorem~7.1]{AG},
$(\varphi-P_p)(hf)=hP_p(\varphi f-f)$ and
$-\sum_{j\ge0}\varphi^j$ inverts $\varphi-1$ on $hS_p$.
Thus $\varphi-P_p$ maps $h^2S_p$ bijectively onto $P_ph^2S_p$.
Both $x-a_pX_p$ and the right side of the unit equation
belong to $P_ph^2S_p$ by evaluation at the leg.
A shear therefore reduces $x$ to $a_pX_p$, and the corresponding
unit equations have unique solutions in $h^2S_p$ satisfying
the group law by uniqueness. The residual solutions are $hd_a$
with $d_a\in\Z_p$. The rule $d_{ab}=d_a+a d_b$ gives
$d_a=(a-1)d$ by commutativity, and a shear by $h v$ for
$v\in\Z_p$ shifts $d$ by $v$. Integrality gives $d\in\Z_p$ at odd $p$
and $d\in\frac12\Z_2$ at $2$. In the latter case the coefficient
of $h$ in the upper entry of $G_{-1}$ modulo $2$ detects the
remaining class. The kernel of the incoming linearization at
$u=\zeta_p$ is generated in the source fibre by
$e_{1,p}-a_pc_pe_0$.

Lemma~\ref{ec:glue} glues arbitrary such local extensions and
their end maps by the specified fibre identifications. The
resulting sequence is exact since a lift of the quotient
generator together with the subline generator gives a basis
modulo $h$, hence over $S$. Conversely, after a common change
of lift making the $s_p$ agree, local equivalences fixing the
ends agree on the fibre by uniqueness of the split lifts.
They therefore glue. Addition of the upper entries realizes
Baer sum and adds all the indicated parameters.

For $r\ge1$ the upper entry of $C_p(0)^r$ is $(p^r-1)s_p$.
Its image is always $\Z_p e_0+\Z_p p^r e_1$. For example, take
$s_p=1$ at one retained prime and zero elsewhere, with all local
extension classes zero. Each local extension splits, yet the
family $(s_p)_p$ cannot come from a single element of $B$.
The specialized return images thus miss even this obstruction
to a common splitting.

\subsection{The cohomology objects}

We call $X$ admissible in this section if it is smooth projective
over $B$ and all $H^i_{\rm dR}(X/B)$ are free over $B$.
For any smooth projective variety over $\Q$ this holds for
a model after inverting finitely many primes, by spreading out
and finiteness of the de Rham groups. The condition allows
products and projective bundles by the integral de Rham
formulas \cite{ec:DR}.

\begin{theorem}\label{ec:cohom}
Admissible schemes have contravariant graded cohomology
$\mathcal H^*(X)$ in $\mathcal U_B$, with cup product and
the K\"unneth isomorphism. Its common fibre is integral de Rham
cohomology. For the bounded prism $(S_p,(P_p))$ its local object is
\begin{equation}\label{ec:prism}
 M_p^i(X)=H^i_\Delta
 \left(\widehat{X_{\Z_p[\zeta_p]}}/S_p\right),\qquad
                          u\bmod P_p=\zeta_p .
\end{equation}
The hat means $p$-adic completion. At $h=0$ the return $C_p(0)$
is crystalline Frobenius in the comparison with the given
smooth lift. There is a canonical identification
$\mathcal H^2(\mathbf P^1_B)=\mathbb L$ sending the hyperplane
class on the common fibre to $1$.
\end{theorem}

\begin{proof}
Frobenius on the prism sends $u$ to $u^p$. Indeed $P_p$ is
Eisenstein in $h$, the quotient is $p$-torsion free, the
$(p,P_p)$-adic topology is the $(p,h)$-adic one, and
$\varphi(P_p)=p$ modulo $P_p$. This includes $p=2$.
Each $p$-adic unit acts by a prism automorphism since
$\psi_a(P_p)/P_p=[a]_{u^p}/[a]_u$ is a unit.

We use perfection, base change, crystalline comparison and the
image of Frobenius in \cite[Theorem~1.8]{BS}. The map $h\mapsto0$
is a morphism to the prism $(\Z_p,(p))$. The specialized complex is
the crystalline cohomology of $X_{\F_p}$ over $\Z_p$, since
Frobenius on $\Z_p$ is the identity. Crystalline comparison for
a smooth lift \cite[Corollary~3.8]{ec:BdJ} and proper formal comparison identify
this with de Rham cohomology over $\Z_p$, compatibly with products
and maps.

Here specialization of the cohomology itself has to be justified.
Represent the perfect complex by a bounded minimal complex of free
$S_p$-modules, cancelling unit entries in the differentials. At
$h=0$ the resulting minimal complex over $\Z_p$ has free cohomology
and hence zero differentials. Indeed a bounded free complex with free
cohomology over $\Z_p$ splits as the sum of its cohomology and
contractible pairs, and minimality excludes the pairs.

It remains to exclude differentials divisible by $h$. For this
we calculate the generic ranks. Use the notation of
\eqref{lf:theta} with $K=\C_p$, and put $k=K^\flat$,
algebraically closed by tilting \cite{SW}. In this section
$k$ denotes the tilt, distinct from the residue field in
Theorem~\ref{lf:newton}.
The maps
\begin{equation}\label{ec:twocharts}
 \begin{array}{c|cc}
     & u & P_p\\ \hline
 \iota:S_p\longrightarrow A       &T&\varphi(d)\\
 \iota_-=\varphi^{-1}\iota:S_p\longrightarrow A&T^{1/p}&d
 \end{array}
\end{equation}
are continuous. The second is a map of prisms to $(A,(d))$.
The induced map $S_p/p\to k$ is injective since $h$ goes to
a nonzero element of positive valuation. Consequently
$S_p\to W(k)$ is injective. At level $p^m$ the ring
$(A/p^m)[1/d]$ is $W_m(k)$. This follows modulo $p$ since
$\bar d$ is nonzero of positive valuation, and then on the
successive quotients for the $p$-adic filtration.

Write $D^\bullet$ for our complex after scalar extension by
$\iota_-$ to $W(k)$, and $D_m^\bullet$ for its reduction
modulo $p^m$. The Frobenius linearization is an isomorphism
in the derived category over these rings as $d$ is invertible.
We use two elementary facts about a finite length $W(k)$-module
$L$ with bijective semilinear Frobenius $\varphi_L$. One has
\[
  \varphi_L-1\text{ surjective},\qquad
  \log_p\# L^{\varphi_L=1}=\operatorname{length}_{W(k)} L .
\]
For a vector space over $k$ write $\varphi_L(x)=U x^{[p]}$
in coordinates. The equations
$x^{[p]}=U^{-1}(x+b)$ have $p^{\dim L}$ solutions.
Indeed their leading monomials $x_i^p$ are relatively prime,
giving this quotient dimension, and the Jacobian is invertible.
The fixed vectors span over $k$. A shortest $k$-linear dependence
among $\F_p$-independent fixed vectors could be normalized to
have first coefficient one. Applying Frobenius and subtracting
would then force every coefficient to be in $\F_p$.
The general assertions follow by filtering by powers of $p$,
since the fixed vector functor is exact by surjectivity on
the submodule. If $L$ is free over $W_m(k)$, an invariant basis
modulo $p$ consequently lifts to an invariant basis.

Prismatic base change and \cite[Theorem~1.8(4)]{BS} now give
\begin{equation}\label{ec:etale}
 H^i_{\mathrm{\acute et}}(X_{\C_p}^{\rm an},\Z/p^m)
          \simeq H^i(D_m^\bullet)^{\varphi=1}.
\end{equation}
For the derived fixed points the cokernel on $H^{i-1}$ vanishes
by what we just proved. By finite coefficient comparison for
analytification \cite[Theorems~3.7.2 and 3.8.1]{ec:Huber}
and Artin comparison \cite{ec:Artin} the group on the left has
logarithmic order $m b_i+O(1)$ to base $p$, where $b_i$ is
the Betti number of $X(\C)$. Indeed choose an abstract field
isomorphism $\C_p\simeq\C$ and use a finite cellular complex
and the universal coefficient sequence. On the right the
corresponding length is
\[
 m\,\operatorname{rank}_{W(k)} H^i(D^\bullet)+O(1),
\]
since the $p$-power torsion of $H^i$ and $H^{i+1}$ has bounded
length. This computes the generic rank over $S_p$ by injectivity.
By algebraic de Rham comparison \cite{ec:G} $b_i$ is already the rank of the
minimal complex in degree $i$. Thus all differentials vanish
over the fraction field, hence over $S_p$. In particular the
cohomology modules are free and commute with these base changes.

The determinant of the Frobenius matrix is a unit times a
power of $P_p$ by the image theorem, since $S_p$ is factorial.
In degree $i$ the cokernel is killed by $P_p^i$ by
\cite[Theorem~1.8(6)]{BS}, as cohomology commutes with
Frobenius base change.
The unit operators are obtained by prismatic base change using
the chosen model over $\Z_p$ and the induced action on
$\Z_p[\zeta_p]$. They commute with Frobenius. The composite
map of prisms to $(\Z_p,(p))$ is unchanged by each unit, and
so is the induced map on the special fibre. Thus the unit
action is trivial modulo $h$. Lemma~\ref{ec:glue} gives
continuity and a functorial global object. Cup and exterior
products are compatible by functoriality and base change of
the prismatic algebra. The exterior product comparison is an
isomorphism on the common fibre by the de Rham K\"unneth formula,
thus an isomorphism by Lemma~\ref{ec:glue}.

For $\mathbf P^1$ lift Frobenius by raising the two coordinates
to the $p$th power. It multiplies the hyperplane class by $p$,
so in degree two $C_p(0)=p$. As $P_p(0)=p$, the matrix is
$P_p b$, $b(0)=1$. Changing the local generator by
$\prod_{j\ge0}\varphi^j(b)$ reduces this matrix to $P_p$.
The product converges since
$\varphi^j(h)=(1+h)^{p^j}-1\to0$ in $(p,h)$-adic topology.
The unit equation now forces $G_a=[a]_u/a$, since the ratio
is Frobenius invariant and equal to $1$ at $h=0$. This proves
the identification, unique by faithfulness.
\end{proof}

\begin{corollary}[The return and the untilt]\label{ec:actual}
For each $p\nmid N$, extend $M_p^i(X)$ by the first row
of \eqref{ec:twocharts}. The result is a pair of
Theorem~\ref{lf:return} on the Fontaine chart, with comparison
invertible off $\varphi(d)$. It is the restriction of the
$A_{\rm inf}$-cohomology with Frobenius of Bhatt--Morrow--Scholze.
The full return based at time zero is $j_1=F$. The incoming
modification $j_0=(\varphi^{-1})^*F$ there is the Frobenius
linearization on the actual relative prismatic cohomology
of $\widehat{X_{\OO_{\C_p}}}$ over $(A,(d))$.
\end{corollary}
\begin{proof}
The first matrix has determinant a unit times a power of
$\varphi(d)$. Its inverse Frobenius pullback uses $\iota_-$,
so the assertion follows from prismatic base change and the
freeness just proved. Applying Frobenius pullback again recovers
the first row, so the $A_{\rm inf}$ identification is precisely
\cite[Example~1.9(2), Theorem~17.2]{BS}, by descent from smooth
affines. On the second row, prismatic base change gives the
action of a Galois element $g$ through the action on $A$
and the unit operator for $\chi(g)$, since
$g(T^{1/p})=(T^{1/p})^{\chi(g)}$. Frobenius commutes with
this action, giving the same rule with $T$ on the first row.
To see equivariance of the comparison with $A_{\rm inf}$-cohomology,
transport the comparison by $g$ on the functors on smooth
$\OO_{\C_p}$-algebras. After undoing the Frobenius twist both
comparisons respect the Hodge--Tate structure map. Their ratio
is therefore the identity by the uniqueness criterion
\cite[\S18, Theorem~18.2]{BS}. This argument also removes
dependence of the comparison on the chosen root system.
\end{proof}

\subsection{Integral detection by the geometric generic fibre}

For a local object $M_p$ define
\[
 \mathcal E_{p,m}(M_p)=
   (M_p\otimes_{S_p,\iota_-}W_m(k))^{\varphi=1},\qquad
 \mathcal E_p(M_p)=\varprojlim_m\mathcal E_{p,m}(M_p).
\]
The Frobenius here includes the given comparison. By the
invariant basis argument above these are free modules over
$\Z/p^m$ and $\Z_p$ of the given rank. Invariant bases lift
successively. The functors preserve tensor products, since
tensors of invariant bases are invariant bases.
For \eqref{ec:prism}, \eqref{ec:etale} is now the identification
of $\mathcal E_{p,m}$ with geometric \'etale cohomology, with
products and pullbacks. These cohomology groups are free and
commute with reduction. In particular
$H^i(X(\C),\Z)$ has no $p$-torsion. Indeed the dimension
modulo $p$ is already $b_i$ in every degree.

\begin{lemma}[Saturation]\label{ec:saturation}
Let $f$ be a map between local objects. If
$\mathcal E_p(f)$ is divisible by $p^j$ as a map of $\Z_p$-modules,
then $f$ is divisible by $p^j$ as a map of local objects.
For a map $f$ of global systems and a positive integer $b$,
it follows that $f/b$ is integral over $B$ if
$\mathcal E_p(f)$ is divisible by $b$ at every $p\mid b$,
$p\nmid N$.
\end{lemma}
\begin{proof}
For $j=1$, the reduction of $f$ after scalar extension to
$k$ kills an invariant basis, hence is zero. Injectivity
$S_p/p\hookrightarrow k$ shows that its entries vanish
modulo $p$ in $S_p$. Division respects every required map
by torsion freeness. Iterate. In a global basis test all the
coefficients of the series $f/b$ at each $p\nmid N$.
\end{proof}

\subsection{Integral cycle classes}

The following construction uses the generic cycle itself. We need
neither smooth reduction of the cycle nor a bound on its codimension
in terms of the residue characteristic.

\begin{theorem}\label{ec:cycles}
For admissible $X$ there are canonical maps
\[
  \mathrm{CH}^c(X_\Q)\longrightarrow
     \mathrm{Hom}_{\mathcal U_B}
        \bigl(\mathbb L^{\otimes c},\mathcal H^{2c}(X)\bigr).
\]
On the rational common fibre these are the de Rham cycle maps.
Under $\mathcal E_p$ they give the integral geometric cycle maps,
with the Tate line identified by the hyperplane on $\mathbf P^1$.
A rational cycle gives an integral morphism if and only if its
geometric $p$-adic class is integral for each $p\nmid N$.
\end{theorem}

\begin{proof}
Throughout, equality of maps can be tested on the rational common
fibre by Lemma~\ref{ec:glue} and torsion freeness. We first construct
the Chern classes of vector bundles on the model. Restriction
to a coordinate line identifies $\mathcal H^2(\mathbf P^m)$
with $\mathbb L$ for $m\ge1$ by the projective space formula
on the common fibre. Pullback gives $c_1$ for any generated
line bundle, using a finite generating family. Any line bundle
is a difference of two such bundles in the Picard group by
twisting with an ample bundle. Independence follows from the
ordinary de Rham first Chern class.

For a vector bundle $V$ of rank $r\ge1$, let
$\pi:\mathbf P_X(V)\to X$ parametrize quotient lines and let
$\xi$ be the class of its tautological quotient. The map
\[
 \bigoplus_{j=0}^{r-1}\mathcal H^{i-2j}(X)\otimes\mathbb L^{\otimes j}
      \longrightarrow\mathcal H^i(\mathbf P_X(V)),\qquad
       (x_j)_j\longmapsto\sum_j\pi^*x_j\cup\xi^j
\]
is an isomorphism by the integral de Rham formula
\cite{ec:DR} and Lemma~\ref{ec:glue}. Thus the relation
\[
  \xi^r+\sum_{j=1}^r(-1)^j\pi^*c_j(V)\cup\xi^{r-j}=0
\]
defines morphisms from $\mathbb L^{\otimes j}$ to
$\mathcal H^{2j}(X)$. Taking quotients of total Chern classes
defines them for virtual bundles. The Whitney identity and
independence of a locally free resolution can both be tested
on the rational common fibre. These constructions identify
the classes in de Rham cohomology and under $\mathcal E_p$,
since the same pullbacks and formulas characterize the classes
there. In the latter verification one can work throughout with
integral singular cohomology tensored with $\Z_p$ via the
comparisons in \eqref{ec:etale}, using the same hyperplane
normalization.

For an integral subvariety $Z\subset X_\Q$ of codimension $c>0$
let $\overline Z\subset X$ be its closure. The sheaf
$\OO_{\overline Z}$ admits a finite locally free resolution.
Indeed successively take surjections from sums of negative
ample twists and use the finite global dimensions of the regular
local rings, bounded by $\dim X$, for the last kernel. Thus
\[
           f_Z=(-1)^{c-1} c_c(\OO_{\overline Z})
\]
is defined integrally. On the generic fibre one has
\[
 \mathrm{ch}_j(\OO_Z)=0\quad(j<c),\qquad
 \mathrm{ch}_c(\OO_Z)=[Z]
\]
in rational Chow groups. For instance, remove the singular locus
of $Z$, apply Riemann--Roch to the resulting smooth closed
immersion and use localization, since the removed locus has
codimension $>c$ in $X_\Q$ \cite{ec:Fulton}. Newton's identities
therefore give $f_Z=(c-1)![Z]$ under the rational cycle maps.
In singular cohomology the fundamental class is integral and
the groups with $\Z_p$ coefficients are torsion free. Thus
$\mathcal E_p(f_Z)$ is divisible by $(c-1)!$ at every $p\nmid N$.
Lemma~\ref{ec:saturation} gives the required integral morphism
$f_Z/(c-1)!$. In codimension zero use the units of the open and
closed components. Indeed the components of the regular model
are disjoint and each meets the generic fibre by smoothness.
Rational equivalence and independence of choices follow on
the rational common fibre \cite{ec:DR}. The last assertion
follows by clearing a denominator and applying
Lemma~\ref{ec:saturation} once more.
\end{proof}

\subsection{The geometric syntomic image}

There is a further distinction between a map of the cohomology
objects and a class in a syntomic complex. We give an image
calculation at a geometric place. Fix $p\nmid N$, put
$\mathfrak X=\widehat{X_{\OO_{\C_p}}}$ and use the second
chart of \eqref{ec:twocharts}. Write
\[
     K^\bullet=R\Gamma_\Delta(\mathfrak X/A),\qquad
     \Phi:K^\bullet\longrightarrow K^\bullet
\]
for the prismatic complex and its semilinear Frobenius.
The map below forgets the syntomic structure and retains the
prismatic class with its twist. In degree $i$ let
\[
  M^i=H^i(K^\bullet),\qquad D_c^i=\{v\in M^i:\Phi v\in d^cM^i\},
  \qquad \delta_c^i:D_c^i\to M^i,\quad
              v\longmapsto d^{-c}\Phi v-v
\]
for each integer $c\ge0$. The maps $\delta_c^i$ are $\Z_p$-linear.
The groups in negative degrees are understood to be zero.

\begin{proposition}\label{ec:syntomic}
Let $X$ be admissible and assume in addition that all $H^a(X,\Omega^b_{X/B})$ are free
at $p$. For $c\ge0$ the map
\[
  H^n_{\rm syn}(\mathfrak X,\Z_p(c))
       \longrightarrow H^n(K^\bullet)\{c\}
\]
has image
\[
   \{v e^{\otimes c}:\ v\in H^n(K^\bullet),\quad
                                     \Phi(v)=d^c v\},
\]
where $e$ is the generator of $A\{1\}$ specified below.
More precisely, in this frame the forgetful map induces
an exact sequence of $\Z_p$-modules
\[
 0\longrightarrow\operatorname{coker}\delta_c^{n-1}
 \longrightarrow H^n_{\rm syn}(\mathfrak X,\Z_p(c))
 \longrightarrow\ker\delta_c^n\longrightarrow0 .
\]
Thus $H^{n-1}(K^\bullet)=0$ suffices for injectivity.
In particular the classes of Theorem~\ref{ec:cycles} have
integral geometric syntomic lifts in degree $2c$. If
$H^{2c-1}_{\rm dR}(X/B)=0$ the lifts are unique and
Galois invariant.
\end{proposition}
\begin{proof}
We use the conventions of Bhatt and Lurie
\cite[Proposition~2.6.1, Remark~2.6.2 and Notation~2.6.3]{BL}. On the cyclotomic prism the
generator of the twist is characterized by
$(u-1)e=\log_\Delta(u^p)$ and its Frobenius multiplier is
$P_p^{-1}$. Its unit multiplier is $a/[a]_u$. Indeed it is
one at $h=0$ by functoriality of the twist and commutation
with Frobenius forces the formula as for $\mathbb L$.
Applying $\iota_-$ gives $e$ on $A$ with multiplier $d^{-1}$.

Write $N^j$ for the relative Nygaard filtration on
$\varphi^*K^\bullet$, and use $x\mapsto 1\otimes x$ to
identify the underlying $\Z_p$-complex with $K^\bullet$,
since $\varphi$ on $A$ is invertible. Let
$\iota_j:N^j\to K^\bullet$ be the resulting filtration map
and $\Phi_j:N^j\to K^\bullet$ the divided Frobenius, so
$d^j\Phi_j=\Phi\iota_j$. Apply \cite[Remark~4.4.21, Construction~5.6.1 and Theorem~5.6.2]{BL}
on formal affines and use descent as in \cite[Variant~7.4.12]{BL}.
The source of the twisted Frobenius is
$N^c\otimes_A\varphi^*(A\{c\})$ and its target is
$K^\bullet\otimes_A A\{c\}$. Relative Frobenius takes the
filtered term into $d^c K^\bullet$. On $1\otimes e^{\otimes c}$
the multiplier in the target basis is $d^{-c}$ by
\cite[Remark~2.6.2 and Notation~5.7.5]{BL}. Thus on the
underlying complexes the syntomic complex is the fibre of
\[
                  \Phi_c-\iota_c:N^c\longrightarrow K^\bullet
\]
as $\Z_p$-complexes. The factor $d^{-c}$ in the twist is
precisely the division in $\Phi_c$. In these formulas
$K^\bullet/d$ denotes derived reduction.

\smallhead{A finite bound for the filtration argument}
Choose an upper bound $b$ for the relative dimension of $X$.
For $j\ge b$ the divided map $\Phi_j$ is a quasi-isomorphism.
Indeed on a smooth formal affine over $A/(d)$ the algebra is
$p$-completely smooth of relative dimension at most $b$.
For $I=(d)$ the transition maps of the system $I^{-j}N^j$
are equivalences from that stage on, and relative Frobenius
identifies its derived $(p,I)$-completed direct limit with the
prismatic complex \cite[Corollaries~5.2.15--5.2.16]{BL}.
The terms are derived complete. Trivializing by $d^{-j}$
therefore gives the asserted equivalence on each such affine.
Now descend the equivalence at a fixed level $j$.

The map on $\operatorname{gr}_N^j$ given by $\Phi_j$ modulo
$d$ is injective on cohomology. Indeed, by
\cite[Theorems~1.8(2) and 15.3]{BS} and
\cite[Corollary~5.2.14]{BL}, after trivializing
$(d)^j/(d)^{j+1}$ by $d^j$ it is the map
\[
  R\Gamma(\mathfrak X,\tau_{\le j}\overline\Delta)
       \longrightarrow R\Gamma(\mathfrak X,\overline\Delta),
 \qquad
 \overline\Delta=\Delta_{\mathfrak X/A}\otimes_A^{\mathbf L} A/(d).
\]
Apply Theorem~15.3 of \cite{BS} and its proof via
Theorem~15.2(2) there on smooth formal affines, then take
derived global sections. The truncation is on sheaves, before
global sections.
In the hypercohomology spectral sequence the terms on the
second page are the Hodge groups with line twists, finite free
over $\OO_{\C_p}$ by the extra hypothesis. This base change
can be computed modulo $p^m$ on an affine cover and then by
inverse limit, using freeness also in the next degree.
Their total rank in degree $n$ is the Betti number by
Hodge decomposition in characteristic zero, already the rank
of the abutment by Theorem~\ref{ec:cohom}. Hence all differentials
vanish after inverting $p$, and then integrally by freeness
page by page. The truncated sequence maps injectively into
this one from its second page onwards by the same induction.
The filtrations are finite, proving injectivity.

\smallhead{The image at each stage}
Suppose $x\in H^i(N^j)$ maps to zero under $\iota_j$.
Then $\Phi_j(x)=0$ by $d$-torsion-freeness of $M^i$.
For $j\ge b$ this forces $x=0$. For $j<b$ the graded
injectivity just proved lifts $x$ to $H^i(N^{j+1})$,
where it is still killed by inclusion. Descending induction
on $j$ proves injectivity in every degree at every stage.

The image of $H^i(N^c)$ in $M^i$ is $D_c^i$. Indeed the
identity $d^c\Phi_c=\Phi\iota_c$ gives necessity.
Conversely take $v\in D_c^i$ and start at $N^0$.
For a lift $x_j$ at stage $j<c$ the element
$\Phi_j(x_j)=d^{-j}\Phi v$ has zero reduction modulo $d$.
By graded injectivity $x_j$ lifts one stage further.
Thus the map on degree-$i$ cohomology in the fibre description
is precisely $\delta_c^i$. Its long exact sequence gives the
stated short exact sequence, with the right arrow induced
by inclusion in the given twist frame.

Finally apply the cycle morphism to the generator of
$\mathbb L^{\otimes c}$. Its image $v$ satisfies the required
equation by compatibility with the comparison. The unit
multipliers cancel in $v e^{\otimes c}$, giving Galois
invariance of this image and hence also of a unique lift.
The same cancellation identifies the image for two compatible
root systems, since the maps $\iota_-$ then differ by
precomposition with a unit substitution.
\end{proof}

In general this gives a cycle map to the quotient of geometric
syntomic cohomology by the kernel of the displayed map.
Existence of a geometric lift alone gives neither a preferred
representative nor descent to the formal scheme over $\Z_p$.
We return to the kernel in Theorem~\ref{ec:polygon} after
describing the action of correspondences.

\subsection{Duality and correspondences}

\begin{proposition}\label{ec:dual}
For admissible $X$ of pure relative dimension $d_X$ there is
an integral trace $\mathcal H^{2d_X}(X)\to\mathbb L^{\otimes d_X}$
such that cup product followed by trace is a perfect pairing
of complementary degrees. Its inverse tensor is the corresponding
component of the diagonal class, with the order of factors
specified below.
\end{proposition}

\begin{proof}
Put $d=d_X$ and let $K_i$ denote the $(i,2d-i)$ component of
the class of the diagonal in $X_\Q\times X_\Q$. In the rational
common fibre, writing $K_i=\sum a_j\otimes b_j$ using the
hyperplane generator, the identity is
\[
               x=\sum_j a_j\,\mathrm{Tr}(b_j\cup x).
\]
Indeed multiply the diagonal on the right by the pullback of
$x$ from the second factor and integrate that factor. This
fixes the sign in odd degree.

We verify integral invertibility directly. Write $K_i$ as a
square matrix of size $n$ in local bases. Its determinant is
nonzero at $h=0$ over $\Q_p$ and
\[
     C_{p,i}\varphi(K_i)C_{p,2d-i}^{\,t}=P_p^dK_i.
\]
Write $P_p^{e_j}$ times a unit for $\det C_{p,j}$. Taking
determinants at $h=0$ gives $e_i+e_{2d-i}=dn$. After cancellation,
$\varphi(\det K_i)$ equals $\det K_i$ times a unit. Moreover
$\det K_i\bmod p$ is a nonzero series. Indeed after extension
to $k$ it is nonzero in invariant bases by the integral singular
diagonal formula and Poincar\'e duality over $\Z_p$, using
Theorem~\ref{ec:cycles}. Its order in $h$ modulo $p$ is multiplied
by $p$ under $\varphi$, hence is zero. Thus $K_i$ is invertible
over $S_p$ at every prime in the open, and so over $S$ since
its constant determinant is a unit of $B$.

The inverse matrix gives a pairing in the order
$\mathcal H^{2d-i}\otimes\mathcal H^i\to\mathbb L^{\otimes d}$.
It respects the operators by the matrix identity and its unit
analogues, first inverting $P_p$ and then using torsion freeness.
Pairing against the unit for $i=0$ defines the trace. The cup
description of all the pairings follows on the rational common
fibre. Their geometric $p$-adic description follows by the same
diagonal identity.
\end{proof}

Write $\mathcal U_B[\mathbb L^{-1}]$ for the category with
formal Tate twists. Maps are computed by tensoring both objects
up to nonnegative exponents. Tensoring by $\mathbb L$ is fully
faithful since its unit operators cancel and its Frobenius
multiplier is regular. Use finite graded objects with the sign
$(-1)^{ij}$ in the symmetry. Regard the coefficient line itself
as placed in degree zero when writing twists.

\begin{theorem}[Realization of correspondences]\label{ec:motivic}
Let $X,Y$ be admissible, of pure relative dimensions $d_X,d_Y$.
Every integral correspondence
$Z\in\mathrm{CH}^{d_X+r}(X_\Q\times Y_\Q)$ acts by
\[
  \mathcal H^i(X)\longrightarrow
       \mathcal H^{i+2r}(Y)\otimes\mathbb L^{\otimes(-r)}
       \quad\text{in }\mathcal U_B[\mathbb L^{-1}].
\]
The actions respect composition, exterior products and the diagonal.
They give canonical identifications for different admissible models
of the same generic fibre on a fixed open.

Varying the open, this yields a $\Q$-linear symmetric monoidal
realization of rational Chow motives over $\Q$ in the idempotent
completion of the category of graded systems with twists on
sufficiently small opens. Its rational common fibre is the
usual graded de Rham realization.
\end{theorem}

\begin{proof}
Pull back to the product, cup on the right with the class
of Theorem~\ref{ec:cycles}, and trace the first factor in
the K\"unneth decomposition by Proposition~\ref{ec:dual}.
All identities in the first assertion hold on the rational
common fibre by the ordinary calculus of correspondences
\cite{ec:DR}. Faithfulness proves them in the stated category.
In particular the transpose of a graph gives pullback when
the map extends, and the graphs of the two inverse generic
isomorphisms give mutually inverse maps even when neither
extends.

Explicitly, take systems over varying $B$ with maps over a
common smaller open, identifying maps agreeing after further
restriction. Restriction means extension of the power series
ring to $B'[[h]]$ for a further localization $B'$ and retention
of the indicated primes. It commutes with our construction by
Lemma~\ref{ec:glue}. Rational scalars act since their denominators
may be inverted. Any finite list of smooth projective varieties
over $\Q$ admits admissible models on a common open. In the
convention with correspondences of degree $t-s$ from $h(X)(s)$
to $h(Y)(t)$, assign to $h(X)(s)$ the summands
$\mathcal H^i(X)\otimes\mathbb L^{\otimes(-s)}$ in degree $i-2s$,
and split the images of projectors formally. The preceding
identities and K\"unneth prove the assertion, extending by direct
sum for components of different dimensions.
\end{proof}

The open is significant. For a fixed model, each retained prime
has an integral specialization and the returns of
Corollary~\ref{ec:actual}, with twists interpreted by the same
formal inversion. Passing to the limit over opens retains no
particular prime. Also, faithfulness on the common fibre concerns
maps of systems. It gives no injectivity assertion for cycle maps.
The construction uses smooth projective models and comparison
theorems. It does not construct an absolute cohomology space.

\subsection{Coefficients on the twisted fixed schemes}

There is a direct relation between the fixed schemes of
Section~\ref{fl:sec} and the preceding integral comparisons.
For $M\in\mathcal U_B$ put
\[
    D_M=M/hM,\qquad A_{p,M}=C_p(0)\ \text{on }D_M\otimes_B\Z_p,
    \qquad Q_{p,M}(z)=\det(1-zA_{p,M}).
\]
Here $A_{p,M}$ is an operator. We retain $A_p$ for the
cyclotomic chart of Theorem~\ref{fl:fixed}.

\begin{theorem}\label{ec:fixed}
Let $V$ be separated of finite type over $\F_p$, $q=p^j$
with $j>0$, and choose $\sigma\in G$ with $\sigma_l=q$
for $l\ne p$. The comparison for $j$ returns followed by
$\sigma^{-1}$ restricts on the canonical completed fixed
scheme, after ordinary $G$-invariants, to the linear map
\begin{equation}\label{ec:coefficient}
    A_{p,M}^{\,j}\otimes 1\quad\text{on}\quad
                  D_M\otimes_B T_{p,j}(V).
\end{equation}
This identification is functorial in $M$, compatible with
tensor products over $T_{p,j}(V)$, and independent of
$\sigma_p$. With the coherent correction $\eta(p)$ of
\eqref{fl:correction} the one-step map is $A_{p,M}\otimes F$,
where $F$ is as in Theorem~\ref{fl:trace}. Write $b_j(V,M)$
for the trace of \eqref{ec:coefficient} over $\Z_p$. Then
\begin{align}
 \exp\left(-\sum_{j\ge1} b_j(V,M)\frac{z^j}{j}\right)
     &=Q_{p,M}(z)\star Z(V,z)^{-1} \notag\\
     &=\prod_{x\in |V|_{\rm cl}}
          \det(1-z^{\deg x} A_{p,M}^{\,\deg x}) \notag\\
     &=\lim_{m\to\infty}
         \det\big(1-z(A_{p,M}\otimes F)
                 \mid D_M\otimes_B M_m(V)\big).
        \label{ec:weighted}
\end{align}
If $V=Y_{\F_p}$ for an admissible $Y$, the same series equals
\[
        \prod_i Q_{p,M\otimes\mathcal H^i(Y)}(z)^{(-1)^i}.
\]
\end{theorem}
\begin{proof}
First take $V=\Sp R$. Extend $M$ by $u\mapsto T$ to
$A_p$ and then to $A_p(V)$ of Theorem~\ref{fl:count}.
Use $C_p$ with Witt Frobenius on the coefficients and use
$G_{\tau_p}$ with the scalar action of $\tau\in G$, as in
Corollary~\ref{ec:actual}. The operations commute. The
corrected composite is semilinear over the endomorphism
used to form the fixed scheme. On its ring
$W_\infty(k_p\otimes_{\F_p}R_q)$ this endomorphism is the
identity. Moreover $T$ is the Teichm\"uller lift of the cyclotomic
tilt element. It maps to $[1]=1$ in $W_\infty(k_p)$ since
this element has residue $1$. The extension of $M$ is
therefore canonically the scalar extension of $D_M$.
Every unit matrix reduces to the identity and every
Frobenius matrix in the composite reduces to $A_{p,M}$.
The $G$-action is now on scalars alone. Taking invariants
in a basis of $D_M$ gives \eqref{ec:coefficient}. For the
one-step operator, the remaining scalar action after invariants
is $F$ by Corollary~\ref{fl:iterates}. These
constructions respect restriction to open subschemes,
so apply to the glued finite schemes as well.

Taking the trace gives the identity
\[
    b_j(V,M)=\#V(\F_q)\operatorname{Tr}(A_{p,M}^{\,j}).
\]
The first two equalities in \eqref{ec:weighted} follow by
the ghost convention of Section~\ref{basics} and the closed
point calculation of Theorem~\ref{fl:trace}. For $m\ge j$
the trace of $(A_{p,M}\otimes F)^j$ on the finite module
in the last line is again $b_j(V,M)$ by that theorem.
Taking formal logarithms over $\Q_p$ proves the limit
coefficientwise, and all series lie in $\Z_p[[z]]$ by the
product formula. For $V=Y_{\F_p}$ use the classical
crystalline zeta function formula, recalled in
\cite[\S\S I--II]{KM}.
By Theorem~\ref{ec:cohom} it gives
\[
     \#Y(\F_q)=\sum_i(-1)^i
             \operatorname{Tr}(A_{p,\mathcal H^i(Y)}^{\,j}).
\]
For completeness, one can reduce this equality to geometrically
irreducible varieties in the cited formula. Extend crystalline
coefficients to the Witt field of an algebraic closure and
decompose the special fibre into its geometric connected
components. The scalar extension of the linear iterate is
pullback by the base change of the $p^j$-power Frobenius,
by functorial base change. A component moved by it contributes
neither to the trace nor to the fixed points. A component
preserved by it descends to a geometrically connected smooth
projective variety over $\F_q$, geometrically irreducible
by smoothness. The map there is the $q$-power Frobenius.
Take the first logarithmic coefficient of the crystalline
zeta formula on these components and sum.
The formula over $\Q_p$ suffices as the matrices are
integral. Multiplying by $\operatorname{Tr}(A_{p,M}^{\,j})$
and using the tensor comparisons proves the assertion.
\end{proof}

For example, even for singular $V$ and admissible $X$ one has
\[
  \sum_i(-1)^i b_j(V,\mathcal H^i(X))
            =\operatorname{rk}_{\Z_p}T_{p,j}(V\times_{\F_p}X_{\F_p}).
\]
Thus the eñe multiplication by a cohomological Euler polynomial
has a realization on the finite fixed schemes. The passage from
point counts to alternating traces on a smooth projective fibre
uses the finite field trace formula. No comparison for the
cohomology of the entire real suspension is inferred.

\subsection{Uniqueness of geometric syntomic lifts}
\label{ec:polygon-sec}

The ambiguity of a lift in degree $n$ can be read from
the two polygons in degree $n-1$. We continue to use
the integral formal model at the geometric place, with
the twist frame of Proposition~\ref{ec:syntomic}.
For the rational theory and the difference between ordinary
and nonordinary varieties, see \cite[\S7]{ec:Niz}.

\smallhead{Hodge weights on the two charts}
Assume the hypotheses of Proposition~\ref{ec:syntomic}.
In degree $i$ write $h_1\le\cdots\le h_m$ for the list in
which $j$ occurs $\rk H^{i-j}(X,\Omega^j_{X/B})$ times.
We first show that the linearized Frobenius matrix $C$
on \eqref{ec:prism} has diagonal factors $P_p^{h_\ell}$
over $S_p$ in independent bases of its source and target.

Work first over $A$ via $\iota_-$. The injections on
cohomology into $M^i$ proved above imply that
$H^i(N^j)\to H^i(\gr_N^j)$ is onto, since the next
transition in degree $i+1$ is injective. It follows that
the images
\[
   \mathcal C_j=(d^{-j}\Phi D_j^i+d M^i)/dM^i
                  \ \subseteq\ M^i/dM^i
\]
form the conjugate filtration. Indeed the graded comparison
identifies $\mathcal C_j$ with the image of the sheaf truncation
in degree at most $j$ after taking cohomology. The degeneration
and injectivity in the proof of Proposition~\ref{ec:syntomic}
show that the successive quotients are free of ranks
$\rk H^{i-j}(X,\Omega^j_{X/B})$. The filtration is exhaustive
by stage $b$. Choose an adapted basis and lift the basis
vectors added at stage $j$ to
$y_{j,k}=d^{-j}\Phi x_{j,k}$ with $x_{j,k}\in D_j^i$.
They form a basis of $M^i$ since $A$ is local and $d$
belongs to its maximal ideal.

The image of $\Phi$ is an $A$-module since $\varphi$ is
invertible on $A$. For $v\in\im\Phi\cap d^\ell M^i$,
the residue of $d^{-\ell}v$ lies in $\mathcal C_\ell$.
Subtract a combination of $d^\ell y_{j,k}$ with $j\le\ell$
to gain one order of divisibility. At stage $b$ the whole
of $d^b M^i$ is in the span of the $d^j y_{j,k}$. This
proves that the vectors $d^j y_{j,k}$ form a basis of $\im\Phi$.
The linearization is injective since it is invertible
after inverting $d$. This proves the diagonal assertion
over $A$ with $P_p$ replaced by $d$.

Write $H_j=\sum_{\ell\le j}h_\ell$, with $H_0=0$.
The ideal $I_j(C)$ of $j$-minors in $S_p$ equals
$(P_p^{H_j})$. Indeed $S_p/(P_p)\hookrightarrow A/(d)$
under $\iota_-$, so divisibility descends one power at a
time. At least one normalized minor is a unit since the
map is local. Pivot on an entry generating $I_1(C)$ and
clear its row and column. For the resulting block
$\diag(a,B_1)$ all entries of $B_1$ are divisible by $a$,
so expansion gives $I_{\ell+1}(C)=a I_\ell(B_1)$.
Induction gives the required diagonal form already over $S_p$.
The two charts of \eqref{ec:twocharts} now give elementary
factors $d^{h_\ell}$ on the incoming slice and
$\varphi(d)^{h_\ell}$ on the outgoing slice.

\begin{theorem}[Contact of the polygons]\label{ec:polygon}
Assume the hypotheses of Proposition~\ref{ec:syntomic}.
Fix integers $n\ge1$ and $c\ge0$. In degree $i=n-1$ let
$\lambda_1\le\cdots\le\lambda_m$ be the Newton slopes of
the return, normalized by $v_p(p)=1$, and put
\[
 \Delta_i(c)=\sum_{\ell=1}^m\min(\lambda_\ell,c)
                      -\sum_{\ell=1}^m\min(h_\ell,c).
\]
Then $\Delta_i(c)\ge0$. The geometric forgetful map in
degree $n$ and twist $c$ is injective exactly when
$\Delta_i(c)=0$. This means that a common supporting line
of slope $c$ touches both polygons at the same abscissa.
If $\Delta_i(c)>0$ the kernel maps onto the additive group
of $\overline{\F}_p$. If $\Delta_i(c)=0$ the module
$\ker\delta_c^i$ is free over $\Z_p$ of rank
$\#\{\ell:\lambda_\ell\le c\}$.
\end{theorem}

\begin{proof}
The rank zero case is immediate. Otherwise choose a basis
of the local module in degree $i$ and use the induced basis
on its Frobenius pullback. With respect to these bases
write
\[
 C=U\diag(P_p^{h_\ell})V^{-1},\qquad U,V\in\GL_m(S_p).
\]
Thus $C(0)$ is a single crystalline Frobenius matrix, even
though the factorization uses independent changes of bases.

\smallhead{The equation over the residue field}
Use the same letters for matrices after applying $\iota_-$,
put $d_-=\varphi^{-1}(d)$ and write $s_+=\max(s,0)$.
Every element of $D_c^i$ has a unique expression
\[
      x=\varphi^{-1}(V)\diag(d_-^{(c-h_\ell)_+})\,z,
                    \qquad z\in A^m .
\]
Indeed $\Phi x=C\varphi(x)$, so the divisibility condition
is diagonal in the coordinates $V^{-1}\varphi(x)$.
In the $z$ coordinates the map $\delta_c^i$ is
\[
 z\longmapsto U\diag(d^{(h_\ell-c)_+})\varphi(z)
       -\varphi^{-1}(V)\diag(d_-^{(c-h_\ell)_+})z .
\]
Let $\kappa=\overline{\F}_p$, the residue field of $A$.
The reductions $U_0,V_0$ come from $S_p/(p,h)=\F_p$,
so inverse Frobenius fixes $V_0$. The reduced map is
$L(\mathrm{Frob}_p)$ on $\kappa^m$ for
\[
 L(T)=T U_0\diag(\ind_{h_\ell\le c})
                   - V_0\diag(\ind_{h_\ell\ge c}) .
\]
Smith operations over $\F_p[T]$ induce polynomial additive
automorphisms since Frobenius commutes with the coefficients.
Each nonzero polynomial acts by a finite surjective additive
polynomial on $\kappa$. Thus the residue map is onto exactly
when $\det L(T)\ne0$ as a polynomial. A zero Smith entry
gives a quotient $\kappa$ of $\operatorname{coker}\delta_c^i$.

\smallhead{Lifting even at a singular residue point}
Suppose $\det L\ne0$. Given a right hand side in $A^m$,
reduce modulo $p$ over the complete rank-one valuation ring
$R=A/p=\OO_{\C_p^\flat}$. The resulting $m$ equations in
$m$ variables have a finite nonempty closed fibre by Smith
form, including scheme multiplicities. Over the algebraically
closed fraction field the matrix on the $p$th powers is
invertible. Expressing those powers as affine-linear
combinations gives a finite-dimensional algebra by reduction
of total degree. These are the only two fibres, so the
algebra is a relative global complete intersection and is
flat over $R$ by \cite[Tags
\href{https://stacks.math.columbia.edu/tag/00SP}{00SP} and
\href{https://stacks.math.columbia.edu/tag/00SW}{00SW}]{Stacks}.

The ring $R$ is henselian. Both fibres of this finite type
algebra are finite, so it is quasi-finite. It is a product of an algebra finite over $R$
and one with empty closed fibre by \cite[Tag
\href{https://stacks.math.columbia.edu/tag/04GG}{04GG}(13)]{Stacks}.
The finite factor is nonzero and flat, hence free as a
finite torsion-free module over a valuation ring. Its generic
fibre has a point over the algebraically closed fraction field.
The coordinates are integral over $R$ and thus belong to $R$. This gives a solution modulo
$p$. Lift it arbitrarily, divide the error by $p$ and repeat.
Additivity, $\Z_p$-linearity and completeness give a solution
over $A$. We have proved surjectivity of $\delta_c^i$ without
assuming that the closed fibre is reduced.

\smallhead{The integral kernel}
For zero right hand side, the finite factor above has rank
$p^{\deg\det L}$, since a Smith entry of degree $s$ gives a
one-variable additive polynomial of degree $p^s$. The generic
fibre is étale since the linear coefficient is invertible there.
Every point of the finite factor on that fibre is integral and
the other factor has no $R$-point. Thus the kernel modulo $p$
has $\F_p$-dimension $\deg\det L$. Surjectivity of the map
on $A^m$ lifts every such kernel vector by correcting an error
in $pA^m$. Its integral kernel in the $z$ coordinates is closed
and $p$-saturated. Successive approximation and reduction
modulo $p$ therefore show that lifts of a basis form a
$\Z_p$-basis.

\smallhead{Calculation with the crystalline return}
Set $H(c)=\sum_\ell\min(h_\ell,c)$. Multiplying on the right
by $V$ and extracting the common power in each column gives
\[
  P_p^{-H(c)}\det(TC-P_p^c I_m)\in S_p[T],
  \qquad
  P_p^{-H(c)}\det(TC-P_p^c I_m)
        \bmod(p,h)=\frac{\det L(T)}{\det V_0}.
\]
Setting $h=0$ first gives the integral polynomial
$p^{-H(c)}\det(TC(0)-p^c I_m)$. The valuations of the
eigenvalues of $C(0)$ are the Newton slopes. Indeed $C(0)$
has entries in $\Z_p$, so its semilinear iterates have
matrices $C(0)^r$. The spectral radii of their exterior
powers give the successive slope sums by the cyclic
decomposition in the proof of Theorem~\ref{lf:newton}.

For each eigenvalue $\alpha$ in a splitting field the
minimum coefficient valuation of $T\alpha-p^c$ equals
$\min(v_p(\alpha),c)$. These valuations add, as follows
by reducing the product of individually normalized primitive
polynomials over the residue field. The minimum after the
overall normalization is $\Delta_i(c)$. This proves
nonnegativity and shows that $\det L$ is nonzero exactly
at equality. In that case its degree is the number of slopes
at most $c$, since equality of the two valuations in a
linear factor preserves both terms. The exact sequence of
Proposition~\ref{ec:syntomic} now gives the kernel assertion.

Finally put $N_j=\sum_{\ell\le j}\lambda_\ell$. Then
\[
    \sum_\ell\min(\lambda_\ell,c)
       =\min_{0\le j\le m}\{N_j+(m-j)c\},
\]
and similarly for $H_j$. Since $N_j\ge H_j$ by
Theorem~\ref{lf:break}, the minima are equal precisely
when some minimizing index of the Hodge polygon has
$N_j=H_j$. This proves the supporting line formulation.
\end{proof}

\smallhead{Two finite tests}
Write $\det(I_m-TC(0))=\sum_j a_j T^j$.
The coefficient calculation shows that $\Delta_i(c)=0$ if
and only if some $j$ satisfies
\[
 \#\{\ell:h_\ell<c\}\le j\le\#\{\ell:h_\ell\le c\},
                      \qquad v_p(a_j)=H_j .
\]
Indeed $v_p(a_j)\ge H_j$ by the minors, and the term of
degree $j$ in the normalized polynomial has valuation
$v_p(a_j)+(m-j)c-H(c)$. Endpoints are allowed.

Alternatively, on the norm circle of Section~\ref{or:sec},
the maximum reduced norm of an incoming $j$-minor at the
zero slice is $p^{-H_j}$ by the integral diagonal form.
On the outgoing chart let $C$ now use $\iota$ and put
\[
 \widetilde P_r=\prod_{a=0}^{r-1}\varphi^a C,\qquad
 L_r=\prod_{a=1}^r\varphi^a(d)
\]
with increasing indices from left to right. Then
\[
 \min_{M\text{ a }j\text{-minor of }\widetilde P_r}
      -\log_p\nu_0(\bar M)\ \ge\ (p+\cdots+p^r)H_j .
\]
Indeed every minor is divisible by $L_r^{H_j}$ and
$\nu_0(\bar d)=p^{-1}$. Equality means the normalized
exterior matrix has nonzero reduction modulo $p$ at $z=0$,
since the reduced norm is one exactly on units. At $r=R_j$
for $1\le j<m$ its residue rank is $t_j$ of
Theorem~\ref{lf:break}, by the same reduction of the
normalized product. This determines all the contacts needed
for the test. The endpoint equalities are automatic.

\section{A rank two system with complex multiplication}\label{ec:elliptic}

Take $B=\Z[1/2]$ and let $E$ be the smooth projective model
of
\[
                        y^2=x^3-x
\]
with origin at infinity. Its discriminant is $64$. The
invariant differential $\omega=dx/(2y)$ trivializes the
Hodge line. By relative duality for curves and the Hodge
sequence, $D=H^1_{\rm dR}(E/B)$ is free of rank two and $E$
is admissible. Use the trace for which a point has degree one.

\subsection{Integral matrices in both charts}

Write $R=B[\mathrm i]$ with $\mathrm i^2=-1$ and put
$J(x,y)=(-x,\mathrm i y)$ over $R$. On $D\otimes R$ we have
$(J^*)^2=-1$ and $J^*\omega=\mathrm i\omega$. The second
eigenvalue is $-\mathrm i$ by the cup product. The two
eigenlines descend to $B$ since conjugation takes $J$ to
$J^{-1}$ and interchanges the scalars $\mathrm i,-\mathrm i$.
Use the basis $e_+=\omega$, $e_-$ in the opposite eigenline
with $\mathrm{Tr}(e_+\cup e_-)=1$.

\begin{theorem}\label{ec:CM}
Let $p$ be odd. In a basis of $M_p^1(E)$ lifting $e_+,e_-$
the matrices of Theorem~\ref{ec:cohom} are as follows. Put
$g=[a]_u/a$ for $a\in\Z_p^\times$. For $p\equiv1\bmod4$ one has
\[
  C_p=\begin{pmatrix} (\alpha_p/p)P_p&0\\0&\beta_p\end{pmatrix},
  \qquad G_a=\begin{pmatrix}g&0\\0&1\end{pmatrix},
  \qquad \alpha_p\beta_p=p,\quad\beta_p\in\Z_p^\times.
\]
For $p\equiv3\bmod4$ one has
\[
  C_p=\begin{pmatrix}0&b_p\\-P_p/b_p&0\end{pmatrix},\qquad
  G_a=\begin{pmatrix}\varphi w&0\\0&w\end{pmatrix},
  \qquad b_p\in\Z_p^\times,\qquad
  w=\prod_{j\ge0}\varphi^{2j}\bigl(g/\varphi g\bigr).
\]
Here the constants are read from crystalline Frobenius
$A_{p,E}=C_p(0)$ in the indicated de Rham basis. The determinant
system with the cup orientation is $\mathbb L$. In the first
chart of \eqref{ec:twocharts} the full return $j_1=F$ has
elementary factors $1,\varphi(d)$. At time zero the incoming
modification $j_0=(\varphi^{-1})^*F$ has elementary factors
$1,d$. Its kernel on reduction by $\theta$ is the Hodge line
in the source.
\end{theorem}

\begin{proof}
Base change the prism by the unramified extension of constants
$\Z_p\to\Z_p[\mathrm i]$, using the split \'etale algebra in the
split case. Extend $\varphi$ by $\mathrm i\mapsto\mathrm i^p$
and each $\psi_a$ by the identity on the constants. The
endomorphism $J$ of the curve acts by functoriality over this
prism. In degree one the action of $[-1]$ is $-1$ already
over $S_p$, by faithfulness on the fibre. Hence the projectors
onto the two eigenlines of $J^*$ exist integrally. To label
them, write $\sigma$ for Frobenius of the unramified constants.
The line lifting $e_+$ has eigenvalue $\sigma^{-1}(\mathrm i)$
on the prismatic module. Indeed at $h=0$ it is the
$\sigma$-pullback of the prismatic module that identifies
functorially with crystalline cohomology over the extended
constants \cite[Theorem~1.8(1)]{BS}. On the latter the
eigenvalue of $e_+$ is $\mathrm i$. The two projectors thus
have rank one by reduction at $h=0$ and descend to $S_p$ by
the same conjugation argument as for $D$. Frobenius commutes with
$J^*$ as a semilinear map, so preserves the two lines at split
primes and exchanges them at inert primes. Each unit operator
preserves the two lines.

The cup product in degree one identifies the exterior square
with $\mathbb L$ by Proposition~\ref{ec:dual}, since
$\mathcal H^0(E)$ is the unit. Thus $\det A_{p,E}=p$. Modulo $p$
the pullback of Frobenius kills $\omega$ in de Rham cohomology.
Indeed crystalline Frobenius here is induced by the absolute
Frobenius of $E_{\F_p}$ and its reduction is functorial de Rham
pullback, zero on regular differentials. Consequently the nonzero
entry of the first column of $A_{p,E}$ has valuation one and that
of the second is a unit.

Choose local bases of the two lines lifting $e_+,e_-$, and
let $\tau$ be their Frobenius permutation. The second column
entry is a unit and the determinant is a unit times $P_p$.
Thus the entry in row $\tau(j)$, column $j$, differs from the
stated entry by a unit $v_j$ with $v_j(0)=1$. Changing the
$j$th basis vector by $z_j$ requires
\[
         z_{\tau(j)}=v_j\varphi(z_j),\qquad z_j(0)=1.
\]
Iteration has a unique solution by the contraction of $h$
under powers of $\varphi$. In the resulting bases the cup
coefficient is Frobenius invariant and equals one at the origin,
hence is one. Now write $G_a=\mathrm{diag}(x,y)$. In the split
case the equations give $x=g$, $y=1$ since
$\psi_a(P_p)/P_p=\varphi(g)/g$. In the inert case they give
\[
                    x=\varphi y,\qquad
               \frac{\varphi^2 y}{y}=\frac{\varphi g}{g}.
\]
The product in the statement converges and solves these equations
with constant term one, uniquely. In particular $w\varphi w=g$.

Substitution into the two charts gives the multipliers. After
inverse Frobenius pullback the reduction of the first column
by $\theta$ is zero and the second column has a unit entry.
The source after reduction uses $u\mapsto1$, since it has
the additional Frobenius pullback. This also takes
$\sigma^{-1}(\mathrm i)$ to $\mathrm i$. By de Rham comparison
\cite[Theorem~1.8(3)]{BS} its $+\mathrm i$ line is the line of
regular differentials, also recognizable by functoriality for
$J$ after unramified extension. This proves the assertion.
\end{proof}

The inert return at the common fibre squares to $-p$.
Consequently this rank two system is not a sum of Tate lines,
even up to isogeny. It also has no one dimensional subsystem
on the common rational fibre, since $X^2+p$ is irreducible
over $\Q_p$.

\subsection{The geometric endomorphisms}

One can also ask to realize the extra endomorphisms at the
closed points. To specify the choices, put
\[
  R_\infty=B[\mu_\infty]\subset\C,\qquad
  \eta_p:\Q(\mu_\infty)\hookrightarrow\overline\Q_p
                      \qquad(p\ {\rm odd}).
\]
Choose the embeddings once. Write $J$ at $p$ using the reduction
of $\eta_p(\mathrm i)$ and let $\pi_p$ be the endomorphism of
the special fibre given by raising the coordinates to the
$p$th power. We use its pullback, so the trace on $H^1$ is
$a_p=p+1-\#E(\F_p)$. The following order calculation will allow
integral comparisons even at the characteristic prime.

\begin{lemma}\label{ec:orders}
Write $\mathcal O_p=\mathrm{End}(E_{\overline{\F}_p})[1/2]$.
Identifying the abstract element $\mathrm i$ with $J$, we have
\[
 \begin{array}{ll}
 p\equiv1\bmod4:& \mathcal O_p=R,\quad
          \pi_p=\lambda_p\in\Z[\mathrm i],\quad
          \lambda_p\bar\lambda_p=p,\\[2pt]
 p\equiv3\bmod4:& \mathcal O_p=R\oplus R\pi_p,\quad
          \pi_p^2=-p,\quad \pi_p z=\bar z\pi_p\quad(z\in R).
 \end{array}
\]
In the first case $\alpha_p=\eta_p(\lambda_p)$ and
$\beta_p=\eta_p(\bar\lambda_p)$.
\end{lemma}

\begin{proof}
Use the faithful representation of the rational endomorphism
algebra after extension to $\Q_l$ on the Tate module for
$l\ne p$. The determinant of an isogeny is its degree and the
trace is integral, with Frobenius polynomial $X^2-a_pX+p$
\cite[Chapters~III and V]{ks:Silverman}. The centralizer of
$J$ has rational dimension two. Indeed $J$ has determinant
one, square $-1$ and distinct eigenvalues, so its centralizer
after extension is two dimensional and it already generates a
quadratic algebra.

At a split prime $\pi_p$ commutes with $J$, hence is an integer
of $\Q(\mathrm i)$ of norm $p$. No positive power is rational
since its two valuations above $p$ differ. Every geometric
endomorphism commutes with some positive power of $\pi_p$ by
finite field descent, hence lies in $\Q(\mathrm i)$. Integrality
of endomorphisms and the presence of $J$ give the claimed order.
On crystalline cohomology base changed to the unramified
constants, the linear pullbacks of these endomorphisms act
additively in degree one. Indeed pullback under the group law
is the sum of the two projections by K\"unneth and restriction
to the axes. The same calculation gives additivity for the
geometric \'etale realization. The pullback of $\pi_p$ on
the crystalline group over $\Z_p$ is $A_{p,E}$. Since $J^*$ acts
by the two indicated characters, this proves the formula for
$\alpha_p,\beta_p$.

At an inert prime, pairing $x$ with $-x$ in the quadratic
character sum for $x^3-x$ gives $a_p=0$. Also
$\pi_pJ=-J\pi_p$ by the explicit equations. The four elements
$1,J,\pi_p,J\pi_p$ are independent, as is seen on the two
eigenlines of $J$, and exhaust the rational algebra by the
Tate module dimension bound. Their trace matrix for the pairing
$(x,y)\mapsto\mathrm{Tr}(xy)$ is diagonal with entries
$2,-2,-2p,-2p$. Thus the coefficients of an integral endomorphism
in this basis have no denominators away from $2,p$. At $p$
write it as $a+b\pi_p$. Its norm
\[
                         a\bar a+p b\bar b
\]
is integral. The two nonzero summands have valuations of opposite
parity since $p$ is inert. Thus each is integral and $a,b$ are
integral at $p$, also when one summand vanishes. This proves
the order assertion.
\end{proof}

\subsection{One complex coefficient with integral comparisons}

Put $V=D\otimes_B R_\infty$, with the alternating form
$\Omega(v,w)=v_+w_--v_-w_+$. On $V\otimes_{R_\infty}\C$ use
\[
   \mathcal J(v_+,v_-)=(\bar v_-,-\bar v_+),\qquad
   H(v,w)=-\Omega(v,\mathcal J w)
          =v_+\bar w_++v_-\bar w_-.
\]
Thus $\mathcal J^2=-1$ as required by the quaternion algebra
in the real coefficient obstruction of \cite[Proposition~41.7]{AD}.
We exhibit one choice of this additional structure for all
odd primes.

\begin{theorem}\label{ec:companion}
There are simultaneous choices of unital actions
\[
    \rho_p:\mathcal O_p^{\rm op}\longrightarrow
              \mathrm{End}_{R_\infty}(V)
\]
with $\rho_p(J)=\mathrm{diag}(\mathrm i,-\mathrm i)$.
They commute with $\mathcal J$ at infinity at every complex
embedding of the coefficients. Write $\Pi_p=\rho_p(\pi_p)$.
Then $\Pi_p$ has determinant $p$, multiplies $H$ by $p$ and
has characteristic polynomial $X^2-a_p X+p$.

For each $l\ne 2,p$ the action after $\eta_l$ is isomorphic
over $\OO_{\C_l}$ to the action on integral geometric \'etale
$H^1$ of the special fibre, extended to the same ring.
Under $\eta_p$ the entries of $\Pi_p$ are in $\Z_p$ and there
is a determinant one diagonal change of basis over $\Z_p$
identifying $\eta_p(\Pi_p)$ with $A_{p,E}$. It preserves the Hodge
line. Over the unramified constants the same comparison identifies
the full geometric action on crystalline cohomology. The formula
\begin{equation}\label{ec:compreturn}
            \eta_p(\Pi_p)
                 \begin{pmatrix}P_p/p&0\\0&1\end{pmatrix}
\end{equation}
interpreted columnwise is integral and gives the prismatic
comparison in this new basis, with the same unit operators.
\end{theorem}

\begin{proof}
At split primes take $\Pi_p=\mathrm{diag}(\lambda_p,\bar\lambda_p)$.
At an inert prime take a root $c_p$ of
\[
                       X^2-t_pX+p=0,
 \qquad t_p\in\{1,-1,2,-2\},
\]
chosen as follows. Its absolute trace $|t_p|$ may be either
one or two. Choose the sign so that $b_p/t_p$ is a square
modulo $p$, possible since $-1$ is a nonsquare. The polynomial
has negative discriminant and its roots are in $R_\infty$.
Indeed $\sqrt{2}=\zeta_8+\zeta_8^{-1}$ for
$\zeta_8=\exp(\pi\mathrm i/4)$, and for each odd prime $l$
the quadratic Gauss sum $G=\sum_{x\in\F_l^\times}
(\frac{x}{l})\zeta_l^x$ satisfies
$\bar G=(\frac{-1}{l})G$ and $G\bar G=l$. The latter follows
by summing over the ratio of the two indices, with inner sum
$l-1$ for ratio one and $-1$ otherwise. This gives every
needed square root since $\mathrm i\in R_\infty$. Choose
the root satisfying
$\eta_p(c_p)\equiv t_p\bmod p$. Both roots map to $\Z_p$ by
Hensel's lemma and exactly one has the required reduction.
Put
\[
                  \Pi_p=\begin{pmatrix}0&c_p\\-\bar c_p&0\end{pmatrix}.
\]
Now $c_p\bar c_p=p$, and the matrices satisfy all relations
of the opposite order in Lemma~\ref{ec:orders}. Direct calculation
gives the claimed complex identities, since complex conjugation
commutes with every cyclotomic embedding. For the linear
crystalline comparison choose $z\in\Z_p^\times$ with
$z^2=b_p/\eta_p(c_p)$, again by Hensel's lemma. Conjugation
by $\mathrm{diag}(z,z^{-1})$ carries $\eta_p(\Pi_p)$ to $A_{p,E}$.
It commutes with both $J^*$ and the matrices of the unit
operators, and is fixed by the coefficient Frobenius. This
proves the crystalline and prismatic assertions by
Theorem~\ref{ec:CM} and Lemma~\ref{ec:orders}. At split
primes take $z=1$.

For $l\ne2,p$ the two projectors for $J^*$ split the extended
\'etale lattice as two free lines. Their ranks follow from
$\det J^*=1$ and $(J^*)^2=-1$. At an inert prime $\pi_p^*$
interchanges them by isomorphisms and $\eta_l(c_p)$ is a unit.
Choose a generator $f_-$ of the second and put
$f_+=\eta_l(c_p)^{-1}\pi_p^* f_-$. In this basis $\pi_p^*$
has the required matrix, using its square $-p$. In the split
case any eigenbasis works. If one trivializes the geometric
Tate line, simultaneous rescaling of the two generators by a
unit makes the cup coefficient one, since a unit has a square
root in $\OO_{\C_l}$.
\end{proof}

Here the crystalline action of $\pi_p$ after extending constants
is the linear extension of $A_{p,E}$. Absolute Frobenius on the
extended module additionally acts on the constants. The
endomorphisms of the special fibre are used in their geometric
realizations. They need not lift to the model. In particular
the theorem gives no action of the whole geometric order on
the prismatic module by morphisms of local objects.

The metric $H$ uses the normalized eigenbasis. The ordinary
Hodge metric transferred by periods is diagonal in the same
lines, because $J$ is unitary for the polarization. If its
weights are $h_+,h_->0$, divide it by $\sqrt{h_+h_-}$.
Then the diagonal matrix with entries $(h_-/h_+)^{1/4}$ and
$(h_+/h_-)^{1/4}$ is an isometry from $H$ to that metric,
preserving $\Omega$. This single complex comparison transports
all the actions. We make no arithmetic assertion about its entries.

\subsection{Two restrictions and a failure of uniqueness}

The extension of coefficients and the choice of a place both
matter. Over $\Q(\mathrm i)$ a matrix anticommuting with
$\mathrm{diag}(\mathrm i,-\mathrm i)$ and squaring to $-p$
has off-diagonal entries $b,-p/b$. To commute with $\mathcal J$
one needs $b\bar b=p$, impossible at an inert prime by the parity
of the valuation. Even allowing a fixed diagonal metric of
arbitrary positive weights $h_+,h_-$, a similitude of multiplier
$p$ requires $|b|^2=p h_-/h_+$. At two inert primes their ratio
would make the quotient of the primes a Gaussian norm.
Over cyclotomic coefficients the equation $b\bar b=p$ has
solutions, but a first column divisible by $p$ and a second
column with a unit entry cannot occur at every place above
$p$ in the fixed ordered basis. Composing the chosen embedding
with complex conjugation interchanges the valuations.

\begin{theorem}\label{ec:nonuniqueness}
There are uncountably many systems in $\mathcal U_B$ with
the following properties.
\begin{enumerate}
\item They have common fibre $D$ with the same alternating
form and Hodge line. At each prime they are locally isomorphic
to $\mathcal H^1(E)$ by a map respecting both on the fibre.
\item Their returns at $h=0$ have cyclotomic representatives
with the same positive metric and the geometric comparisons
of Theorem~\ref{ec:companion}.
\item Between any two distinct systems in the family every
map is zero, even up to isogeny and after deleting finitely
many more primes.
\end{enumerate}
\end{theorem}

\begin{proof}
For each inert prime choose $|t_p|=1$ or $2$ independently.
Take the local systems with matrices \eqref{ec:compreturn} and
the indicated unit operators, identifying their displayed
bases at $h=0$ with $e_+,e_-$. Lemma~\ref{ec:glue} produces
a global system. The determinant comparison is the same at
every prime and descends. The local isomorphisms of
Theorem~\ref{ec:companion} give the first assertion. In this
construction the local identification of the fibre with $D$
has changed from the one furnished by crystalline comparison.

There are infinitely many split and infinitely many inert
primes, as follows also by considering odd prime divisors of
$(2m)^2+1$ and a prime divisor congruent to $3$ modulo $4$
of $4m-1$, with $m$ divisible by a prescribed finite set.
Choose one sequence per class for equality outside a finite
set. There are uncountably many classes since each is countable.
A map on any smaller open induces a rational matrix on the
common fibre. It is diagonal by any retained split prime since
$\alpha_p,\beta_p$ have different valuations. At an inert
prime where the sequences differ, a nonzero diagonal
intertwiner would have both entries nonzero and their ratio
would be $\eta_p(c'_p/c_p)$ or its inverse. This cannot be
rational. Otherwise $c'_p/c_p$ itself would be rational and
have complex absolute value one, implying equal absolute
traces. Thus the rational matrix is zero. Faithfulness
finishes the proof.
\end{proof}

\begin{corollary}[Coincidence of integral return lattices]\label{ec:lattices}
For the systems constructed in Theorem~\ref{ec:nonuniqueness} and for
$\mathcal H^1(E)$ itself, all the lattices of
Theorem~\ref{lf:duality} are equal in the fixed frame
$D\otimes_B R_\infty$. More precisely, for odd $n$ and
$r_p=v_p(n)$, put
\[
  \delta_+(n)=\prod_{p\equiv1\ (4)}p^{r_p}
          \prod_{p\equiv3\ (4)}p^{\lfloor r_p/2\rfloor},
  \qquad
  \delta_-(n)=\prod_{p\equiv3\ (4)}p^{\lceil r_p/2\rceil}.
\]
Then
\[
           L(n)=\delta_+(n) R_\infty e_+\oplus \delta_-(n) R_\infty e_- .
\]
All the linking pairings and their transition maps agree in
these frames. On every fixed scheme of Theorem~\ref{ec:fixed}
the corrected linear returns are conjugate by integral
determinant one matrices.
\end{corollary}
\begin{proof}
Use the first chart with the gluing of
Corollary~\ref{lf:glue}. Its section has $T=1$ and the
unit multipliers are one there. Thus the frame on the
section is the scalar extension of the specified common
frame. Since $\vartheta_p(\varphi^i(T))=1$ for every
$i\ge0$, in the local bases lifting this frame the
specialized $r$th return of \eqref{lf:lattice} has matrix
$C_p(0)^r$. This holds on the full cyclotomic chart,
since the matrices use only $T$ and $\Z_p$-coefficients.
At a split prime the two diagonal entries of $C_p(0)$ have
valuations $1,0$. At an inert prime its columns generate
the lattice with basis $e_+,pe_-$ and its square is $-p$.
Diagonal changes by units do not change these images.
Taking their simultaneous inverse image in the common
frame gives the formula since
$R_\infty/p^s=\widehat B_p/p^s$ for odd $p$, with the
notation of \eqref{lf:CN}. In particular $\delta_+(n)\delta_-(n)=n$.
Evaluation into $n^{-1}R_\infty/R_\infty$ and all the
transition maps of Theorem~\ref{lf:duality} are consequently
identical. The final assertion follows from
\eqref{ec:coefficient} by the diagonal conjugacies of
Theorem~\ref{ec:companion}, extended to $T_{p,j}(V)$.
\end{proof}

In the finite test of Theorem~\ref{lf:break} one has
$H_1=0$ and $R_1=2$. At split primes $t_1=1$ and the
slope zero line is generated by $e_-$. At inert primes
$t_1=0$ and both slopes are $1/2$, by the square of the
residue matrix. The lattice equality includes both
behaviours. The conjugacies on the fixed schemes are
chosen separately at each prime, which is essential in
view of Theorem~\ref{ec:nonuniqueness}.

Even the data of Theorem~\ref{ec:nonuniqueness}(1)--(2)
together with all the linking pairings cannot characterize a
motivic system. There are at most countably many
isomorphism classes of rational Chow motives over $\Q$, since
the varieties, cycles and projectors admit finite descriptions
over countable fields. The theorem leaves the canonical
identifications in \eqref{ec:prism} intact. It tests what is
lost on retaining only the local isomorphism classes.

\smallhead{Comparing two inert primes}
For distinct inert primes $p,q$, the simultaneous complex
representatives satisfy
$-\tfrac12\operatorname{Tr}(\Pi_p\Pi_q)=\Re(c_p\bar c_q)$.
Since $|c_q|^2=q$ and $|\Re c_q|=|t_q|/2\le1$, we have
$\Re c_q/\sqrt q\to0$ and $|\Im c_q|/\sqrt q\to1$. Hence
\[
   |t_p|^2=4p-\lim_{\substack{q\to\infty\\ q\ {\rm inert}}}
                        \frac{\operatorname{Tr}(\Pi_p\Pi_q)^2}{q}.
\]
The mixed traces on any cofinite set of inert primes recover
each retained choice of $|t_p|$ in Theorem~\ref{ec:nonuniqueness}.
The product uses the common complex frame. The separate local
comparisons do not supply such a composition.

\subsection{A geometric lift on the cube}

\begin{example}[Split and inert behaviour]\label{ec:CM-cube}
Take $X=E^3$, $n=4$ and $c=2$. All the freeness conditions in
Theorem~\ref{ec:polygon} hold by the curve formulas and
K\"unneth. A geometric syntomic lift of any class in the
image of the forgetful map is unique at split primes and
nonunique at inert primes.
\end{example}
\begin{proof}
In degree three the tensor of the three degree-one groups
contributes eight dimensions, and the permutations of
$(2,1,0)$ contribute twelve. The multiplicities of the
Hodge weights $0,1,2,3$ are $(1,9,9,1)$, yielding
$\sum_\ell\min(h_\ell,2)=29$. At $p\equiv1\bmod4$,
Theorem~\ref{ec:CM} gives slopes $0,1$ on $H^1(E)$.
The Hodge and Newton lists on the cube coincide. At
$p\equiv3\bmod4$ the two slopes are $1/2,1/2$, so all
twenty slopes in degree three are $3/2$. The truncated
Newton sum is then $30$. Thus $\Delta_3(2)$ is respectively
zero and one.

There is also a direct calculation at an inert prime.
On the incoming chart the span of $e_+^{\otimes3}$ and
$e_-^{\otimes3}$ has a Frobenius-stable complement given by
the other tensor words and the other K\"unneth summands.
In this span the coordinates of an element of $D_2^3$
are $(x,d_-^2z)$, where $d_-=\varphi^{-1}(d)$. By
Theorem~\ref{ec:CM}, writing $b=b_p$, the corresponding
map $\delta_2^3$ is
\[
  (x,z)\longmapsto
     \bigl(b^3\varphi(z)-x,\ -d b^{-3}\varphi(x)-d_-^2z\bigr).
\]
Projection on the second coordinate induces a surjection
from the cokernel onto
$A/(d,d_-^2)$, which is nonzero since both generators
are in the maximal ideal.
\end{proof}

For $E^a$ in degree $2c$ with $1\le c\le a$ the same argument
always gives uniqueness at split primes. At inert primes
the Newton list in degree $2c-1$ is constant $c-1/2$.
Since the total weights agree, the truncated sums agree
precisely when no Hodge weight exceeds $c$. The largest
weight is $\min(a,2c-1)$ by K\"unneth, so this occurs
exactly for $c=1$ or $c=a$. These are assertions about
the integral geometric forgetful map. For a rational
syntomic calculation on a supersingular square see
\cite[Example~7.2]{ec:Niz}.

\subsection{Positive traces on the separate closed orbits}

Put $U_p=p^{-1/2}\Pi_p$. Use the return convention of
\eqref{lf:time} on a circle of length $\log p$. The unnormalized
return on the complex coefficient is $\Pi_p$, and the system
with return $U_p$ is unitary. Its character satisfies
\[
  \sum_{m,n}z_m\bar z_n\,\mathrm{Tr}(U_p^{m-n})
     =\mathrm{Tr}\left(\Big(\sum_m z_mU_p^m\Big)
                       \Big(\sum_n z_nU_p^n\Big)^*\right)\ge0
\]
for every finitely supported sequence on $\Z$. The local Euler
polynomial is
\[
    Q_p(Z)=\det(1-Z\Pi_p)=1-a_pZ+pZ^2,\qquad
    -ZQ'_p/Q_p=\sum_{m\ge1}\mathrm{Tr}(\Pi_p^m)Z^m .
\]
Tensoring returns multiplies the corresponding ghost
coordinates. On the Euler polynomials this is Pérez-Marco's
determinant identity \cite[Theorem~7.1]{PM}. For
the Euler product $L^{(2)}(E,s)=\prod_{p\ne2} Q_p(p^{-s})^{-1}$
one obtains
\[
 -\frac{(L^{(2)})'}{L^{(2)}}(E,s)
    =\sum_{p\ne2}(\log p)\sum_{m\ge1}
       \mathrm{Tr}(U_p^m)\,p^{-m(s-1/2)}
                     \qquad(\Re s>3/2),
\]
with absolute convergence by $|\mathrm{Tr}(U_p^m)|\le2$.
For each of the systems in Theorem~\ref{ec:nonuniqueness},
$Q_p$ is also the polynomial $Q_{p,M}$ of
Theorem~\ref{ec:fixed}. Thus all weighted fixed-scheme traces
$b_j(V,M)$ agree for every $V$ there. The positive form above includes the zero iterate
at each prime. It does not yield positivity of a global
explicit formula with the zero iterates removed.

\section{A common vertex for the prime circles}\label{bo:sec}

The complex of Section~\ref{dr:global} can be computed on a
graph with one circle per good prime. Joining the circles
at their origins constrains translation.

Let $B_0=\Z[1/N]$ and $X$ be smooth and proper over $B_0$.
Retain the notation $H=R\Gamma(X,\Omega^\bullet_{X/B_0})$,
$H_p=H^\wedge_p$ and $\phi_p$ of Section~\ref{dr:global}.
Take the circles of the norm construction for $\Sp B_0$,
choosing one place above each $p\nmid N$, with the origin
in \eqref{nr:formula}. Identify these origins to a point
$o$ and give the result $W_N$ the weak topology of a graph.
Thus an open star about $o$ can have separately chosen radii on
the incident edges. Write $i$ for the vertex inclusion and
$j$ for the inclusion of the open complement, the disjoint
union of intervals $(0,\log p)$.

\begin{theorem}\label{bo:global}
There is a functorial complex of sheaves $\mathcal F_X$
on $W_N$ with stalk $H$ at $o$ and constant value $H_p$
on the open edge at $p$. Its two specializations on that
edge are completion $\iota_p$ and $\phi_p\iota_p$. It satisfies
\[
 R\Gamma(W_N,\mathcal F_X)\simeq\mathbf V(X),\qquad
 R\Gamma(W_N,\mathcal F_X)/p^n
           \simeq R\Gamma_{\rm et}(X_p,\Z/p^n),\quad p\nmid N .
\]
On each edge of an admissible $X$ the return on cohomology
is the restriction of the integral comparison of
Theorem~\ref{ec:fixed} to the one-step fixed scheme of the
base after taking the indicated invariants. This description
is independent of the places chosen. Pullbacks in $X$ and
the usual products on the comparison complexes respect
the specializations.
\end{theorem}
\begin{proof}
Write $\mathcal H^\circ$ for the complex constant with
the specified value on each open edge. The two germs at
the vertex give
\[
 i^*Rj_*\mathcal H^\circ\simeq
              \prod_{p\nmid N}(H_p\oplus H_p).
\]
Indeed on each sufficiently small open star the deleted
neighbourhood is the disjoint union of two contractible
intervals per prime. The restriction maps on their cohomology
are the identity in this description. These stars are
cofinal. In particular the product here is essential even
at the stalk.

Set
\[
 \mathcal F_X=
     i_*H \mathop{\times}^{h}_{i_*i^*Rj_*\mathcal H^\circ}
                                      Rj_*\mathcal H^\circ
\]
using $(\iota_p,\phi_p\iota_p)_p$ for the map from the vertex.
This gives the two stalk descriptions and the specified
specializations. Applying derived global sections gives
\[
 H\mathop{\times}^{h}_{\prod_p(H_p\oplus H_p)}
                     \prod_p H_p ,
\]
where the map from the last product is diagonal and products
in this proof omit the deleted primes. Its cofiber on the
diagonal side is $\prod_p H_p$ via the difference of the
two entries. Thus the pullback is exactly the fibre of
$((1-\phi_p)\iota_p)_p$, proving the first assertion by
\eqref{dr:V}. The reduction follows from Theorems~\ref{dr:comparison}
and \ref{drv:main}. The identification of the return is
\eqref{ec:coefficient} with $V=\Sp\F_p$, $j=1$ there,
using Theorem~\ref{ec:cohom}. The maps at the two ends of
each edge are independent of the chosen place over $p$ and compatible with
maps and products by crystalline functoriality.
\end{proof}

Edgewise translation descends to the graph only at time zero.
Indeed the images of $o$ must coincide and hence equal $o$,
whereas $(\log p)\Z\cap(\log q)\Z=0$ for distinct primes by
unique factorization.

\subsection{Translation before identifying the origins}

For admissible $X$ we compute the trace on the disjoint
union of the circles. Set
$A_{p,i}=A_{p,\mathcal H^i(X)}$. Choose an abstract field
embedding $\Q_p\to\C$ at each good prime. Such embeddings
exist by transcendence bases and algebraic closedness and no
continuity is asserted. Over $\C$ each $A_{p,i}$ is invertible
since the determinant on the integral system is a unit times
a power of $P_p$ and $P_p(0)=p$. On the circle of length
$\ell_p=\log p$ use the complex local system whose sections
in the real covering coordinate obey
\[
                  g(b+\ell_p)=A_{p,i}\,g(b).
\]
Here the complex vector space of values is the scalar extension
of the common fibre.
The end at $0+$ uses $\iota_p$, and the end at
$\ell_p-$ uses $\phi_p\iota_p$. On the separate circle
we first complete the degree-$i$ vertex coefficient at
$p$ and extend scalars on both the vertex and the edge
along the chosen embedding. The two maps become $1$ and
$A_{p,i}$. This additional change at each origin is
essential. Pullback of $\mathcal F_X$ alone retains its
integral vertex stalk. With these coefficients the return
on sections is $g(b)\mapsto g(b+\ell_p)$, so acts by
$A_{p,i}$. This convention fixes the sign in the trace.
For a test function $f$ smooth with
compact support in $(0,\infty)$ integrate translation by
$f(t)\,dt$ and denote this operator by $U_{p,i}(f)$.
One may use any smooth positive Hermitian metric on the
bundle to form the space of square integrable sections.

\begin{theorem}\label{bo:trace}
For such $f$, the open-orbit trace for $X$ and the graded
trace on the prime circles agree:
\begin{equation}\label{bo:traceid}
 \sum_{C\ {\rm for}\ X}\operatorname{Tr}U_C(f)
       =\sum_{p\nmid N}\sum_i(-1)^i
                         \operatorname{Tr}U_{p,i}(f).
\end{equation}
Only finitely many circle traces on either side are nonzero.
The right hand side is independent of the chosen embeddings.
\end{theorem}
\begin{proof}
On the fundamental interval the integral kernel from $b'$ to
$b$ is
$\sum_{m\in\Z} f(b'-b+m\ell_p)A_{p,i}^m$. It descends
to a smooth bundle kernel. Hence it is trace class and its
trace is the integral on the diagonal. For example, choose
a complex logarithm of the matrix using Jordan form, trivialize
the bundle by its exponential in the covering coordinate and
use absolute convergence of the two-variable Fourier series
of a smooth periodic kernel. Equivalent norms from smooth
metrics on a compact circle give the same trace. We obtain
\[
        \operatorname{Tr}U_{p,i}(f)=
        \ell_p\sum_{m\ge1} f(m\ell_p)
                       \operatorname{Tr}(A_{p,i}^m).
\]
By Theorem~\ref{ec:fixed} on the rank-one base fixed scheme
and the crystalline calculation there we have
\begin{align*}
 \sum_i(-1)^i\operatorname{Tr}(A_{p,i}^m)
    &=\sum_i(-1)^i b_m(\Sp\F_p,\mathcal H^i(X))\\
    &=\#X_p(\F_{p^m})=\operatorname{rk}_{\Z_p}T_{p,m}(X_p).
\end{align*}
The alternating sum is a rational integer. Multiply by
$(\log p) f(m\log p)$, sum and apply \eqref{ci:traceformula}.
\end{proof}

Thus one description distributes the geometry over the closed
points of $X$. The other keeps only the prime circles and
places the cohomology in the coefficients. The common vertex
in Theorem~\ref{bo:global} uses the integral matrices before
complexification. Equation~\eqref{bo:traceid} is not a trace
on $R\Gamma(W_N,\mathcal F_X)$.

\subsection{Deninger's finite-field cohomology on a prime circle}
\label{bo:den}

The two uses of a return in Theorems~\ref{bo:global} and
\ref{bo:trace} admit a direct comparison. Deninger's construction
over a finite field applies a functor from finite dimensional
Frobenius representations to differential modules on the
multiplicative group \cite[(2.11)--(2.12) and \S4]{Den94}.
We identify its sections in the coordinate of the prime
circle and describe the information retained by taking the
fibre of the generator at one parameter.

Fix $p$, write $L=\log p$, and take an invertible endomorphism
$A$ of a finite dimensional complex vector space $E$. Use
\[
 \mathcal S_A=\{g\in C^\infty(\R,E):g(b+L)=A g(b)\},
       \qquad \Theta=d/db.
\]
Write $\mathcal S_A^{\rm fin}$ for the sections whose translates
span a finite dimensional space. This is a module over
$\mathbb L_p=\C[e^{2\pi i b/L},e^{-2\pi i b/L}]$.
For each eigenvalue $\alpha$ write $E_{(\alpha)}$ for its
generalized eigenspace and set
$N_\alpha=\log(\alpha^{-1}A|_{E_{(\alpha)}})$ by the finite
nilpotent series.

\begin{proposition}\label{bo:denmode}
Deninger's module for return $A$ with its rescaled generator
$\Theta_p$ identifies with $(\mathcal S_A^{\rm fin},\Theta)$.
More explicitly, its decomposition into generalized eigenspaces is
\begin{equation}\label{bo:denblocks}
 \bigoplus_{\rho:\ p^\rho\in\operatorname{Spec}(A)}
  e^{\rho b}\exp(bN_{p^\rho}/L)\,E_{(p^\rho)},
 \qquad
 \Theta\big|_\rho=\rho+L^{-1}N_{p^\rho}.
\end{equation}
This module is dense in $\mathcal S_A$ for the smooth topology.
For every $s\in\C$ there are natural quasi-isomorphisms
of complexes in degrees zero and one
\[
 [\mathcal S_A^{\rm fin}\xrightarrow{\Theta-s}\mathcal S_A^{\rm fin}]
 \ \longrightarrow\
 [\mathcal S_A\xrightarrow{\Theta-s}\mathcal S_A]
 \ \longrightarrow\
 [E\xrightarrow{p^{-s}A-1} E].
\]
The first arrow is inclusion. The second uses evaluation at zero
in degree zero and $g\mapsto\int_0^L e^{-sb}g(b)\,db$ in degree one.
\end{proposition}

\begin{proof}
Choose one $\rho_\alpha$ with $p^{\rho_\alpha}=\alpha$.
On $E_{(\alpha)}$ put $B=\rho_\alpha+N_\alpha/L$.
Multiplication by $e^{-bB}$ makes the sections periodic and
carries $\Theta$ to $d/db+B$. A finite dimensional span of
translates is closed and stable under differentiation. Thus
its members are killed by a common nonzero polynomial in
$\Theta$. On the periodic side this polynomial is invertible
on all but finitely many Fourier modes, since on mode $n$ it
is evaluated at $B+2\pi i n/L$. Conversely a finite sum of
these modes, transported back, has finite dimensional span.
This proves \eqref{bo:denblocks} and density follows by smooth
Fourier convergence. The choice of $\rho_\alpha$ only reindexes
the modes. In \cite[(2.12)]{Den94} the variable is $b/L$,
the inverse monodromy is $A$, and the derivation includes
$\log A_u/(2\pi i)$ for the unipotent part $A_u$. Rescaling
by $2\pi i/L$ gives exactly \eqref{bo:denblocks}. The identification
respects multiplication by periodic Laurent polynomials.

For the first arrow every nonresonant block of $\Theta-s$
is invertible, with inverse $O((1+|n|)^{-1})$ as $|n|$ tends
to infinity. Hence inversion away from resonance preserves
rapidly decreasing sequences as well as finite sequences.
For the second arrow, a solution of $(\Theta-s)u=g$ with
$u(0)=v$ must have
\[
 u(b)=e^{sb}\left(v+\int_0^b e^{-sr}g(r)\,dr\right).
\]
The required boundary condition at $L$ is precisely
$(p^{-s}A-1)v=\int_0^L e^{-sr}g(r)\,dr$. It propagates to all
$b$ by uniqueness. This proves the assertion on kernels and
injectivity on cokernels. The integral is onto $E$ by taking
a bump function in $(0,L)$ of integral one, multiplying by
$e^{sb}$ times any vector, and extending by the return.
\end{proof}

For $A=A_{p,i}$ and $s=0$ the last differential, up to sign,
is the degree-$i$ comparison on one edge in
Theorem~\ref{bo:global} after the indicated scalar changes.
Only the block at $\rho=0$ can contribute to this complex.
Even for $A=1$ the degree-one map on the constant mode is
multiplication by $\log p$. The translation trace uses all
modes. Indeed in the periodic trivialization of the proof,
\[
 \operatorname{Tr}U_{p,i}(f)=
 \sum_{\rho:\ p^\rho\in\operatorname{Spec}(A)}
        \dim E_{(p^\rho)}\int_\R f(t)e^{\rho t}\,dt .
\]
On each mode the unipotent exponential has trace equal to the
dimension, and repeated integration by parts gives absolute
convergence. This is the spectral expansion of the individual
circle term in \eqref{bo:traceid}.

Deninger takes geometric Frobenius on $\ell$-adic cohomology
for $\ell\ne p$ in \cite[\S4]{Den94}. For admissible $X$
the characteristic polynomial of $A_{p,i}$ agrees with
the one in that construction by Theorem~\ref{ec:cohom}
and Katz--Messing \cite[Theorem~1]{KM}. For a cycle of
$r$ geometric connected components, apply the comparison
over $\F_{p^r}$ to one component. The factor $\det(1-zA)$
for the whole cycle is $\det(1-z^r A^r)$ on that component,
by cyclic block elimination, in either theory. Thus the
two modules agree up to isomorphism after semisimplifying
the returns. Equality of characteristic polynomials alone
does not identify their nilpotent operators. The trace in
\eqref{bo:traceid} is insensitive to these operators.

\smallhead{An obstruction to summing over primes}
The distinction between the local trace and a global trace
persists after removing the constant mode at every prime.
In fact one can quantify the obstruction. For the unit coefficient
put $K_p=L^2(\R/\ell_p\Z)$ with its translation invariant measure.
Let $J_p$ be any orthogonal projection on $K_p$ whose kernel
has dimension $o(\ell_p)$ as $p$ tends to infinity. Write
$U_p(f)$ for the scalar translation operator on this circle
and $\widehat f(\xi)=\int_\R f(t)e^{i\xi t}dt$.

\begin{proposition}\label{bo:essential}
For $f\in C_c^\infty(\R)$, using both directions of translation,
\[
  \left\|\bigoplus_{p\nmid N} J_p U_p(f)J_p\right\|_{\rm ess}
          =\sup_{\xi\in\R}|\widehat f(\xi)|,
\]
where the essential norm is distance to the compact operators.
In particular the sum is never compact for $f\ne0$.
\end{proposition}
\begin{proof}
Fourier expansion gives the upper bound. Let $M$ be the
right hand side and choose a bounded open interval $I$ of
positive length on which
$|\widehat f(\xi)-c|<\epsilon$ for a fixed $c$ of modulus
$M$, using continuity and decay. The span of modes with
$2\pi n/\ell_p\in I$ has dimension
$|I|\ell_p/(2\pi)+O(1)$. For every sufficiently large $p$
it contains a unit vector $v_p$ in the range of $J_p$.
Then $\|J_p U_p(f)J_p v_p-cv_p\|\le\epsilon$.
The vectors in different summands are orthogonal, so every
compact operator sends them to a sequence tending to zero.
Letting $\epsilon$ decrease gives the lower bound. Fourier
uniqueness proves the last assertion.
\end{proof}

The orbit lengths ensure local finiteness of the traces in
Theorem~\ref{bo:trace}. Counting modes explains why this does
not give compactness, even for higher rank unitary returns.
On the circle of length $\ell_p=\log p$ let sections satisfy
$u(t+\ell_p)=A_pu(t)$, where $A_p$ is unitary of fixed rank
$d\ge1$. Write $U_p(f)$ for integrated translation on the
corresponding $L^2$ space. Let $J_p$ be an orthogonal
projection of finite codimension $c_p$, put
$B_p=J_pU_p(f)J_p$ and let $n_p(s)$ count its singular values
strictly greater than $s$.

\begin{addedprop}[The number of modes on long circles]\label{bo:modecount}
If $c_p=o(\ell_p)$, then for $s,a>0$ and $f\in C_c^\infty(\R)$,
\begin{align*}
 \lim_{p\to\infty}\frac{n_p(s)}{\ell_p}
 &=\frac{d}{2\pi}\big|\{\xi\in\R:|\widehat f(\xi)|>s\}\big|,\\
 \lim_{p\to\infty}\frac{\operatorname{Tr}|B_p|^a}{\ell_p}
 &=\frac{d}{2\pi}\int_\R|\widehat f(\xi)|^a\,d\xi .
\end{align*}
For arbitrary finite $c_p$ and $f\ne0$, compactness of
$\bigoplus_{p\nmid N}B_p$ requires $c_p/\ell_p\to\infty$.
\end{addedprop}
\begin{proof}
For eigenphases $\theta_{p,j}$ of $A_p$ the uncompressed
singular values are the values of $|\widehat f|$ on the $d$
grids $(2\pi\Z+\theta_{p,j})/\ell_p$. Each positive level set
has measure zero by real analyticity and decay. The Riemann
sums for the counts and moments therefore converge uniformly
in the shifts, using rapid decay for the tails of the moments.
Compression changes the operator by rank at most $2c_p$.
The min--max principle bounds the change in each count by
$2c_p$. Integrating against $a s^{a-1}$ up to
$\|\widehat f\|_\infty$ bounds the change in the moment by
$2c_p\|\widehat f\|_\infty^a$.

For a compact direct sum the compressed counts at fixed
$s>0$ eventually vanish. Thus
\[
 \liminf_{p\to\infty}\frac{c_p}{\ell_p}
 \ \ge\ \frac{d}{4\pi}\big|\{\xi:|\widehat f(\xi)|>s\}\big|.
\]
For nonzero $f$ the right side tends to infinity as $s$
decreases to zero, since the zeros of $\widehat f$ are isolated.
\end{proof}

\subsection{The compact group and its characters}

Adding the omitted places to one degree of the graph
comparison gives a compact group and an exact duality.
Let $L$ be a finite free $B_0$-module. Put
$L_p=L\otimes_{B_0}\Z_p$ for $p\nmid N$, and let $A_p'$
be an endomorphism of $L_p$. For the graph calculation take $L=H^i_{\rm dR}(X/B_0)$
when this group is free, and set $A_p'=1-H^i(\phi_p)$
under $L_p=H^i(H_p)$. For admissible $X$ this is
$1-A_{p,i}$ by Theorem~\ref{ec:cohom}.
Write $L_v^\circ=L\otimes_{B_0}\Q_v$
for $v\mid N$ and $v=\infty$. Form
\[
  \mathcal T(L,A')=
     \left(\prod_{v\mid N\infty}L_v^\circ
              \times\prod_{p\nmid N}L_p\right)\big/L,\qquad
  x\longmapsto ((x_v)_v,(A_p'x_p)_p).
\]
Use continuous characters with values in $\R/\Z$, denoted
by a superscript $\star$. Put $L^\vee=\operatorname{Hom}_{B_0}
(L,B_0)$ and $D_p^\vee=L^\vee\otimes_{B_0}(\Q_p/\Z_p)$, with
$(A_p')^\vee$ the adjoint acting on $D_p^\vee$. The residue
of $y\in L^\vee_\Q=L^\vee\otimes_{B_0}\Q$ in $D_p^\vee$ is denoted by $[y]_p$.

\begin{proposition}\label{bo:dual}
The group $\mathcal T(L,A')$ is compact Hausdorff. Its
character group fits into an exact sequence
\begin{align*}
 0\longrightarrow\bigoplus_{p\nmid N}
        \ker\big((A_p')^\vee\mid D_p^\vee\big)
  &\longrightarrow\mathcal T(L,A')^\star\\
  &\longrightarrow
     \{y\in L^\vee_\Q:[y]_p\in
       (A_p')^\vee D_p^\vee\ \text{for all }p\nmid N\}
         \longrightarrow0.
\end{align*}
If every $A_p'$ is invertible over $\Q_p$ the final group
is all of $L^\vee_\Q$. In this case the compact group can
equivalently be written using $(A_p')^{-1}L_p$ at the good
primes and ordinary diagonal inclusion.
\end{proposition}
\begin{proof}
Discreteness and cocompactness on the omitted places follow
as in Proposition~\ref{def:compact}. The extra product is
compact and the graph of the map from the discrete lattice
is closed, which gives the first assertion.

In a basis use the characters $t\mapsto t\bmod\Z$ at infinity
and $t\mapsto-\{t\}_p\bmod\Z$ at finite places, where the
fractional part represents $\Q_p/\Z_p$ in $\Z[1/p]/\Z$.
The characters of the product of omitted places are
parametrized by tuples of local covectors with these pairings.
Indeed on $\Z_p$ each character kills an open subgroup by
continuity, and the formula on $\Q_p$ follows by compatibility
on $p^{-m}\Z_p$ for all $m$. The annihilator of $L$ on the
omitted places is exactly the diagonal $L^\vee$. In one
coordinate, testing integer arguments first forces the
real coefficient to lie in $B_0$ by the fractional part
formula. Subtract that diagonal coefficient, which annihilates
$B_0$ by the sum of fractional parts. Density of $B_0$ in
the product of the local fields $\Q_v$ for $v\mid N$ forces
the remaining local coefficients to vanish.

A character on the compact product at good primes depends
on finitely many factors since a sufficiently small arc of
$\R/\Z$ contains no nontrivial subgroup. Write its coefficients
as $\beta_p\in D_p^\vee$. The family $(A_p')^\vee\beta_p$
is the reduction of a rational covector $y$ by the Chinese
remainder theorem, unique modulo $L^\vee$. The annihilator
description on omitted places now shows that the characters
of the quotient correspond precisely to the pairs
\[
     (y,(\beta_p)_p),\qquad
       [y]_p=(A_p')^\vee\beta_p,\quad
       (\beta_p)_p\in\bigoplus_{p\nmid N}D_p^\vee .
\]
Here the omitted-place component is the diagonal $y$,
with the signs in the indicated local characters. Projecting
to $y$ proves exactness. Rational invertibility gives
surjectivity on each divisible group and allows the indicated
change of lattice.
\end{proof}

For the reduced first de Rham group of an elliptic curve
the last description gives precisely the lattices of
Corollary~\ref{dr:elliptic}. This is a duality for a
specified compact group. It has no positive definite
Hermitian form built into it.

\clearpage
\part{Absolute geometry and its limits}

\section{Addition on inverse limits of power maps}\label{jt:section}

The suspension of a power map retains multiplication. Can the
simultaneous inverse limit of the power maps serve as the
multiplicative monoid of an arithmetic tilt? We determine exactly
when this construction works on a fixed perfectoid site. The
question is suggested by \cite{SchT}. We ask for an operation on
the given sets of sections, natural for every morphism of algebras.

Let $\mathcal D\subset\Z_{>0}$ be a multiplicatively closed set of
denominators containing $1$.
For a commutative ring $A$ put
\[
 M_{\mathcal D}(A)=\{(x_d)_{d\in \mathcal D}:x_d\in A,\quad
      x_e^{e/d}=x_d\ \text{if }d\mid e\},\qquad
 E_{\mathcal D}=\bigcup_{d\in \mathcal D}d^{-1}\Z_{\ge0}.
\]
Multiplication is componentwise, with the indicated constant zero
and one. A \emph{natural addition} is a natural transformation
$M_{\mathcal D}\times M_{\mathcal D}\to M_{\mathcal D}$ making these monoids commutative unital
rings with their given multiplication, zero and one. No continuity
of the addition is assumed.

\begin{theorem}[The prime selected by addition]\label{jt:main}
Fix a perfectoid field $K$ of residue characteristic $p$. On
perfectoid $K$-algebras with continuous $K$-algebra homomorphisms
the following statements hold.
\begin{enumerate}
\item For $\mathcal D=\{1\}$ the only natural addition is ordinary addition.
\item If $\mathcal D\ne\{1\}$ consists of powers of $p$, the only natural
addition is that of the tilt $A^\flat$ under the canonical
multiplicative identification $M_{\mathcal D}(A)=A^\flat$.
\item If some $d\in \mathcal D$ has a prime divisor $\ell\ne p$, there is
no natural binary operation on $M_{\mathcal D}$ having zero as a two-sided
identity.
\end{enumerate}
All assertions also hold with $A$ replaced by its subring of
power-bounded elements $A^\circ$ in the definition of $M_{\mathcal D}$.
\end{theorem}

\subsection{The obstruction on the torus}

\begin{lemma}\label{jt:roots}
Let $k$ be a field and let $E$ be the nonnegative part of a
localization of $\Z$ inside $\Q$. In the monoid ring
$k[X^E,Y^E]$, any nonzero polynomial with roots of orders
$\ell^j$ for all $j\ge1$, for a prime $\ell$ invertible in $k$,
is a single monomial times a scalar.
\end{lemma}
\begin{proof}
Clear denominators by setting $U=X^{1/N}, V=Y^{1/N}$ for a
suitable $N$. If two distinct powers of $U$ occur, remove the
smallest power and regard the remaining polynomial over
$\overline{k(V)}$. It has a nonzero root of finite multiplicity
$m>0$. For a putative $\ell^j$-th root we can clear the new
denominators by replacing $U,V$ by $U'{}^a,V'{}^a$ for a common
positive integer $a$. Extension of the coefficient field does not
change $m$. Under $U=U'{}^a$ every point over the chosen root
has multiplicity $m$ in characteristic zero and $m p^{v_p(a)}$
in characteristic $p>0$. Indeed the prime-to-characteristic part
of the power map is étale on the torus. Thus $\ell^j\mid m$ for
all $j$, which is impossible. Interchanging $U$ and $V$ proves
the assertion.
\end{proof}

Already on $k[X^{E_{\mathcal D}},Y^{E_{\mathcal D}}]$ the two compatible systems of
roots of $X,Y$ cannot be added naturally when $\mathcal D$ contains a
multiple of such an $\ell$. The first component $P$ of their sum
would satisfy
\begin{equation}\label{jt:axes}
                  P(X,0)=X,\qquad P(0,Y)=Y
\end{equation}
by the two coordinate projections. It would have roots of order
$\ell^j$ since $d^j\in \mathcal D$ for any $d\in \mathcal D$ divisible by $\ell$.
This contradicts Lemma~\ref{jt:roots}. The passage to a completed
ring requires care since a series can reduce to a monomial.

\begin{proof}[Proof of Theorem~\ref{jt:main}, part (3)]
Let $L$ be the completed algebraic closure of $K$, with residue
field $k$, and let $E$ be the nonnegative part of the localization
inverting $p$ and all elements of $\mathcal D$. Take the Gauss completion
\[
                      B=L\langle X^E,Y^E\rangle .
\]
Each series has only finitely many coefficients above any fixed
positive threshold. The norm is multiplicative by reduction of
polynomials to a common denominator and passage to the limit.
The reduction of its unit ball modulo elements of norm $<1$ is
$k[X^E,Y^E]$. The algebra $B$ is perfectoid. Indeed it is uniform,
and Frobenius on the unit ball modulo $p$ in mixed characteristic
is surjective by taking roots of the finitely many terms surviving
modulo $p$. In equal characteristic take roots of the convergent
series term by term.

If an operation existed, its first component $P$ on the two
universal systems would again satisfy \eqref{jt:axes} and admit
roots of all orders $\ell^j$. Write $P=\sum c_{ab}X^aY^b$. Set
\[
 r=\min_{\substack{b>0\\ |c_{ab}|\ge1}} |c_{ab}|^{-1/b}.
\]
This is a nonempty finite minimum since $c_{01}=1$. Choose $u$
of norm $r$ in $L$, possible by divisibility of the value
group. Choose compatible roots and make the substitution
$Y\mapsto uY$ on all powers. Since $0<r\le1$ it is bounded.
The resulting series has norm one. Its reduction contains $X$
and at least one term with positive $Y$-exponent. By multiplicativity
all the substituted roots also have norm one. Their reductions
contradict Lemma~\ref{jt:roots}. This argument works even for an
operation on the full monoid with no boundedness hypothesis.
\end{proof}

\subsection{Rigidity at the remaining prime}

We first prove uniqueness of ordinary addition on perfectoid
algebras. Let $L$ be as above, and write $E=\Z[1/p]_{\ge0}$.
The free variables in $L\langle X^E,Y^E\rangle$ determine the
series $P=X\oplus Y$ for any proposed natural addition.
Naturality under substitution in a third such variable $T$ and
distributivity imply
\[
                         P(TX,TY)=T P(X,Y).
\]
Here each substitution is made on all the compatible roots.
Comparison of monomials gives
\begin{equation}\label{jt:homog}
 P(X,Y)=X+Y+\sum_{\substack{a\in E\\0<a<1}}c_aX^aY^{1-a},
             \qquad c_a\longrightarrow0
\end{equation}
where the last condition means convergence to zero off finite
sets. The two pure coefficients are fixed by \eqref{jt:axes}.
In mixed characteristic, the automorphisms
$X^{1/p^n}\mapsto\zeta_{p^n} X^{1/p^n}$ for a compatible system
of primitive roots fix $X$ and $Y$, hence fix $P$. They eliminate
every mixed term.

In characteristic $p$ the exponents require a different argument.
The expression \eqref{jt:homog} computes the operation on
power-bounded pairs in any perfectoid $L$-algebra, by the
universal substitution and unique $p$-power roots. Indeed
perfectoid algebras in characteristic $p$ are perfect
\cite[Proposition~5.9]{SchPfd}. For the operation on the full
monoid the same formula holds on arbitrary pairs by scaling them
into the unit ball by a nonzero constant and using distributivity.
The series converges on every bounded pair by homogeneity.

\begin{lemma}\label{jt:gauss}
Over $L$ of characteristic $p$, let $h,g\in L\langle T^E\rangle$
have zero constant term and linear coefficient one. Suppose
$g(h(\lambda T))=\lambda T$ in $L\langle T^E\rangle$ for
every sufficiently small nonzero $\lambda\in L$. Then neither
$h$ nor $g$ contains a term of exponent strictly between zero
and one.
\end{lemma}
\begin{proof}
For $0<r\le1$ in the value group put
$s_h(r)=\max_a |[T^a]h|r^a$. This maximum tends to zero with $r$,
by approximation by finite sums, and it is at least $r$.
Define $s_g$ similarly. For $r$ small one has
\[
                  r=s_{g\circ h}(r)=s_g(s_h(r)).
\]
For the second equality scale the input, intermediate and output
variables by elements of norms $r,s_h(r),s_g(s_h(r))$, respectively.
Both normalized series reduce to nonconstant polynomials in
$k[T^E]$. Their composition is nonzero since substitution of a
nonconstant polynomial is injective, as is seen by taking the
largest exponent. Reduction commutes with the composition because
only finitely many terms survive in each series and Frobenius is
bijective. This proves equality of the norms. Consequently
$r\ge s_h(r)\ge r$. A nonzero term of exponent $a<1$ would give
$s_h(r)>r$ for all sufficiently small $r$. The same reasoning
applies to $s_g(r)=r$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{jt:main}]
In equal characteristic put $u=\ominus1$ in $L$ for the proposed
law. Since $u^2=1$ we have $|u|=1$. In the ordinary arithmetic
of $L$ put
\[
                  h(T)=P(T,1)-1,\qquad g(T)=P(T+1,u).
\]
Both series have constant term zero. Both have linear coefficient
one since $(T+1)^{i/p^n}=(T^{1/p^n}+1)^i$ has degree $i/p^n$,
which is $<1$ for every mixed term. On a sufficiently small disc
$h$ has norm at most one. There $g(h(T))=T$ by associativity and
the inverse law, including for the operation on unit balls. More
explicitly one may substitute a small scalar times the universal
variable of the perfectoid unit disc. Lemma~\ref{jt:gauss} now
forces every $c_a$ in \eqref{jt:homog} to vanish.

In both characteristics this determines the law on every
algebraically closed complete extension field of $K$, by the same
argument there and by evaluating the two universal variables on
chosen compatible roots. Scaling handles unbounded inputs. Such
field maps separate elements of every perfectoid $K$-algebra,
by uniformity and the spectral radius formula
\cite[Theorem~1.3.1]{Ber90}, followed by completed algebraic
closure of each residue field. Indeed if all spectral seminorms
vanish on an element, every scalar multiple has spectral radius
zero and is power bounded. Boundedness of $A^\circ$ forces
the element to vanish. Naturality proves (1).

In (2), $\mathcal D$ is cofinal among the powers of $p$. Tilting identifies
the indicated monoid with that of $A^\flat$, and the unit balls
correspond as well. The equivalence of categories of perfectoid
algebras over $K$ and $K^\flat$ transports any competing natural
law to an ordinary addition problem in characteristic $p$
\cite[Theorem~1.7 and Proposition~5.17]{SchPfd}. Part (1) gives
uniqueness, and tilt addition supplies existence.
\end{proof}

\begin{corollary}\label{jt:allplaces}
For a single denominator set $\mathcal D$ to admit natural additions on
the perfectoid sites at two different residue characteristics
one must have $\mathcal D=\{1\}$. In particular simultaneous inversion
of all the integer power maps does not give a ring by this
procedure.
\end{corollary}

\begin{corollary}\label{jt:basechange}
The trichotomy of Theorem~\ref{jt:main} is unchanged if
one replaces the category by perfectoid $K$-algebras
equipped with a map from a fixed nonzero perfectoid
$K$-algebra $A$, and uses morphisms over $A$.
\end{corollary}
\begin{proof}
A geometric point $A\to L$ with $L$ an algebraically
closed complete extension of $K$ exists by the spectral
argument above. Any proposed law restricts to all
perfectoid $L$-algebras, giving the contradiction in case~(3).
In the remaining cases the standard laws are natural.
Uniqueness after restriction to such fields implies
uniqueness on every algebra over $A$, since its geometric
points separate elements and give compatible maps from
$A$ by composition.
\end{proof}

This statement concerns natural operations on the whole
category over the chosen base. Even after passage to any
nonzero perfectoid algebra serving as a new base, an additional
prime prevents addition on this particular functor of sections.
Scholze's Conjecture~13.7 in Lecture~XIII of \cite{SchG}
concerns metrized monoid objects with further axioms in
Gestalten and allows a cover of the base for a compatible
addition. We have no identification of our section functor
with the conjectural monoid or of these changes of perfectoid
base with the covers in that conjecture.

\subsection{The multiplicative operations and the time variable}

Let $S$ be the set of primes dividing some $d\in \mathcal D$.
Use $\Z[S^{-1}]$ for the localization inverting these primes.
Every positive integer supported on $S$ divides an element
of $\mathcal D$, by taking products and powers. Thus $E_{\mathcal D}$ is the
nonnegative part of $\Z[S^{-1}]$, and every system in $M_{\mathcal D}$
extends uniquely to denominators supported on $S$. To read
the component at $b$ use $x_d^{d/b}$ for any $d\in \mathcal D$
divisible by $b$. Any two choices agree by passage to their
product.

\begin{proposition}\label{jt:powers}
On the category of Theorem~\ref{jt:main}, each natural monoid
endomorphism of $M_{\mathcal D}$ preserving zero and one has the form
$x\mapsto x^r$ for a unique positive element $r$ of
\[
  \begin{cases}
     \Z[S^{-1}] &\text{if }\operatorname{char}K=0,\\
     \Z[S^{-1},1/p] &\text{if }\operatorname{char}K=p .
  \end{cases}
\]
Conversely each indicated power acts. This also holds for
the power-bounded elements. In particular for $\mathcal D=\Z_{>0}$
the operations are exactly the positive rational powers.
For any $\mathcal D$, the integer powers do not extend on this
functor to an action by such endomorphisms of the
multiplicative semigroup of real numbers $\ge1$, even
without a continuity requirement.
\end{proposition}
\begin{proof}
For $r=a/b>0$ with $a,b$ positive integers and $b$
supported on $S$, the rule reads
$(x_d)_d\mapsto(x_{bd}^a)_d$, using the extension just
described. In characteristic $p$, inverse $p$th powers
are natural on all the algebras and on their unit balls
by perfection. This supplies every indicated operation.

Let $E$ be the nonnegative part of $\Z[S^{-1},1/p]$ and
$L$ the completed algebraic closure of $K$. Consider the
system $(X^{1/d})_{d\in \mathcal D}$ in $L\langle X^E\rangle$.
Write its image under the operation as $(f_d(X))_d$.
In the corresponding bidisc substitute $XY$ with its
compatible roots. Multiplicativity gives
\[
                     f_d(XY)=f_d(X)f_d(Y).
\]
Comparison of coefficients shows that at most one coefficient
is nonzero and it equals one. Preservation of zero and one
gives $f_d=X^{r_d}$ with $r_d>0$. Compatibility gives
$r_d=r_1/d$.

In mixed characteristic with $p\notin S$ we must exclude
additional $p$-power denominators. Choose compatible
primitive roots $\zeta_{p^j}$ in $L$. There is an isometric
automorphism given on monomials by
\[
 X^{a/(bp^j)}\longmapsto
          \zeta_{p^j}^{\,a b^{-1}\bmod p^j}\,X^{a/(bp^j)}
               \qquad(p\nmid b).
\]
The multiplier is well defined by compatibility of the roots,
and is a character by taking common denominators. This
automorphism fixes every component of the input. Its fixed
monomials are exactly those with exponent in $E_{\mathcal D}$. Hence
$r_1\in\Z[S^{-1}]$ as required.

To evaluate the universal system take any algebraically
closed complete extension field of $L$. For a nonzero system
of power-bounded elements one can supply all powers in $E$.
Only the case $p\notin S$ requires comment. Choose compatible
$p^j$th roots of $x_1$. For each $d\in \mathcal D$ there is exactly
one element whose $p^j$th power is $x_d$ and whose $d$th
power is the chosen $p^j$th root of $x_1$, by B\'ezout
since $(d,p)=1$. Uniqueness gives compatibility. All the
added roots remain bounded by one, so substitution on the
completed ring is defined. The zero system is immediate.
For the full monoid, multiply by a system of nonzero constants
with first component sufficiently small and use multiplicativity
to cancel its image. This is possible since the norm of the
$d$th component is the $d$th root of the norm of the first.
Such fields separate elements over $K$ as above, since the
embedding of $K$ extends to an embedding of $L$ in each
algebraically closed complete extension. Composition multiplies
the exponents. The time $\sqrt p$ would have to act by a
rational power whose square is $p$.
\end{proof}

A suspension avoids this restriction by allowing time to move
the transversal. Only the return map is required to act on the
original chart.

\section{The real place at the fixed section}\label{ar:sec}

\subsection{The section selected by the powers}

There is a second distinguished locus of the ambient geometry.
We use the augmentation $\epsilon:P\to\Z$, $T^a\mapsto1$,
and $\mathfrak a=\ker\epsilon$. It is determined by the power
action before any passage to a real algebra.

\begin{proposition}\label{ar:fixed}
For every $s\in\Gamma$, $s\ne1$, the derived intersection
in $(\Sp P)^2$ over $\Z$ of the diagonal with the graph of
$a_s$ on $\Sp P$ is the augmentation $\Sp\Z$, in degree zero.
This section is disjoint from every $Y(b)$. Its conormal
is $\Q$, on which $\psi_s$ acts by $s$. For every $h\ge1$
there is an isomorphism
\begin{equation}\label{ar:jets}
 P/\mathfrak a^h \ \simeq\
 \Z\times_{\Q}\Q[w]/w^h,\qquad
                  T^a\longmapsto (1,\exp(aw)).
\end{equation}
The map to $\Q$ from the truncated ring reads the constant term.
\end{proposition}
\begin{proof}
Change coordinates on $P\otimes P$ from the two copies of
the group to their ratio and the second copy. The ideal of
the diagonal is the filtered union of free principal ideals
generated by the differences of the ratio at $1/N$ from
one. It is flat. On the graph the generators restrict to
$T^{(1-s)/N}-1$. They are regular and generate $\mathfrak a$,
since multiplication by $1-s$ is bijective on $\Q$. Tensoring
the two-term flat resolution of the diagonal with the graph
proves the derived assertion. On $Y(b)$ the images of
$T^{1/(lb)}-1$ for primes $l$ generate the unit ideal, since
each generates an ideal containing $l$.

At level $N$, put $x_N=T^{1/N}-1$. The successive groups of
the augmentation filtration up to level $h$ there are $\Z$.
Going from $N$ to $mN$ sends $x_N$ to $(1+x_{mN})^m-1$,
hence acts by $m^i$ on the $i$th graded group. On passage to
the filtered colimit that group is $\Q$ for $i>0$, with
generator at level $N$ mapping to $N^{-i}$. This is exactly
the graded map of \eqref{ar:jets}, proving the formula.
\end{proof}

The inverse limit of the real scalar extensions of the
finite jets is $\R[[w]]$. The action $w\mapsto sw$ has a unique extension
to an action of positive real numbers continuous on each
real jet. Indeed positive rationals are dense, and the same
linear formula provides the extension. The involution
$T^a\mapsto T^{-a}$ becomes $w\mapsto-w$. For pullback on
functions we use the inverse dilation $s=e^{-t}$ at positive
time $t$, so the formal coordinate contracts. Thus a monomial
$w^n$ has generator $n$ in the convention $e^{-tN_\infty}$.
We use real points here only after the fixed section and its
rational infinitesimal directions have been constructed. The
calculation takes place on $\Sp P$. Faithful flatness of its
cover by $\Sp D$ does not identify their fixed schemes.

\subsection{The lattice of a Hodge realization}

Let $H$ be a pure real Hodge structure with an involution
$c_\infty$ defined over $\R$ whose complex-linear extension
interchanges $H^{a,b}$ and $H^{b,a}$. This includes Betti
cohomology of a smooth projective variety over $\Q$ with
the involution induced by complex conjugation on the variety.
The Hodge realization is input. The coordinate and its
involution above are common to all such inputs.

Put $v=w^2$. Define a lattice over $\C[[v]]$ with its
dilation action by
\begin{align}
 \mathcal L(H)
   &=\left(\sum_a w^{-a}(F^aH_\C\cap\overline{F^aH_\C})
                              \C[[w]]\right)^\iota ,
                                           \label{ar:lattice}\\
 \iota f(w)&=c_\infty f(-w). \nonumber
\end{align}
All sums are taken in $H_\C((w))$. Proposition~\ref{adn:jets}
will identify the quotients of this lattice with the jets
of Deninger's Rees sheaves in the coordinate obtained
from the fixed augmentation. We shall compare the effects of
forming tensor products and duals before and after the passage
from Hodge structures to these lattices.

For each unordered Hodge
type with $a\le b$, use the space $H^{a,b}\oplus H^{b,a}$
if $a<b$, and just $H^{a,a}$ otherwise. Split this space
into eigenspaces for $c_\infty$ of signs $\varepsilon=\pm1$.
Define
\begin{equation}\label{ar:d}
 d(a,\varepsilon)=\min\{n\in\Z:n\ge-a,\ (-1)^n=\varepsilon\}.
\end{equation}
On that eigenspace the lattice starts at $w^{d(a,\varepsilon)}$
and proceeds in steps of two. This follows by reading the two
filtrations in \eqref{ar:lattice} on each Hodge type. Thus
$\mathcal L(H)$ is finite free of rank $\dim H$ over
$\C[[v]]$. The action on a finite jet is the one induced by
the formal completion in Proposition~\ref{ar:fixed}, allowing
a finite pole at zero.

For $t>0$ the trace means the sum over homogeneous pieces, or
equivalently the limit of traces on the finite quotients by
$v^m$. List the triples $(a_i,b_i,\varepsilon_i)$ with
the dimensions of the corresponding sign spaces as
multiplicities, and put $d_i=d(a_i,\varepsilon_i)$. Then
\begin{equation}\label{ar:heat}
 K_H(t)=\operatorname{Tr}(e^{-tN_\infty}\mid\mathcal L(H))
         =\sum_i\frac{e^{-td_i}}{1-e^{-2t}} .
\end{equation}
For a trivial line this is the trace on the even jets of the
fixed section. It also equals half the sum of the traces of
the contraction and its composite with inversion on all jets.

\subsection{Comparison with Deninger's Rees sheaves}\label{adn:sec}

There are two involutions in the comparison. Complex conjugation
on $H_\C$ with fixed space $H$ is antilinear. The real Frobenius
$c_\infty$ is complex linear on $H_\C$ and commutes with this
conjugation. Following \cite[\S\S2--4]{DenGII}, put
\[
 \gamma^r H=H\cap F^rH_\C,\qquad
 V^rH=(\gamma^rH)^{(-1)^r}\oplus
                 (\gamma^{r+1}H)^{(-1)^{r+1}},
\]
where the superscripts on parentheses denote $c_\infty$-eigenspaces.
The complexification of $\gamma^rH$ is
$F^rH_\C\cap\overline{F^rH_\C}$, since this intersection is
stable under conjugation and has real part $\gamma^rH$.
The filtration $V$ incorporates the sign of each coefficient.

Let $\xi_\R$ be Deninger's algebraic Rees sheaf for
$(H_\C,\gamma^\bullet H_\C,c_\infty)$ on the complex affine
line with coordinate $v$. Let $\xi_\R^\omega$ be his real analytic
sheaf for $(H,\gamma^\bullet H,c_\infty)$ on the quotient of
the real line by $w\mapsto-w$, with coordinate $v=w^2$.
In the following formulas $(\xi)_0$ means a stalk, and its
quotient by $v$ is the fibre.

\begin{proposition}[Comparison on jets]\label{adn:jets}
For $m\ge1$ there are natural isomorphisms, compatible with
time, truncation and the maps induced by multiplication,
\[
 \frac{(\xi_\R)_0}{v^m(\xi_\R)_0}
   \ \simeq\
 \frac{\mathcal L(H)}{v^m\mathcal L(H)}
   \ \simeq\
 \left(\frac{(\xi_\R^\omega)_0}{v^m(\xi_\R^\omega)_0}\right)
                 \otimes_\R\C .
\]
Thus the completed stalks after complexification agree with
$\mathcal L(H)$. On the fibre at $v=0$ the identification is
\begin{equation}\label{adn:graded}
 \mathcal L(H)/v\mathcal L(H)
   \simeq\bigoplus_{r\in\Z}\gr^r_V H_\C,\qquad
 e^{-tN_\infty}\big|_{\gr^r_V}=e^{rt}.
\end{equation}
The locally finite part of the completion for the dilations
is exactly the module of algebraic global sections of $\xi_\R$.
\end{proposition}
\begin{proof}
Before squaring the coordinate, the algebraic Rees module is
$M=\sum_r w^{-r}\gamma^r H_\C\,\C[w]$. The algebraic sheaf
after squaring has global sections $M^\iota$. Its stalk
modulo $v^m$ is $M^\iota/v^mM^\iota$, since the latter is
supported at zero. Averaging over $\iota$ identifies it with
$(M/w^{2m}M)^\iota$. The same construction for analytic germs
uses convergent real series and real coefficients before
complexification. In a basis adapted to $\gamma$, each
summand before invariants is a monomial $w^{-r}$ times the
polynomial, convergent or formal ring. All three give the
same quotient by $w^{2m}$, with truncation relative to the
generator $w^{-r}$. This proves the isomorphisms, independently
of the adapted basis. The maps of products come from the same
multiplication on Laurent series in all three descriptions.

At exponent $-r$ the fibre is the quotient
\[
 (\gamma^r H_\C)^{(-1)^r}/(\gamma^{r+2}H_\C)^{(-1)^r}
                      \simeq V^rH_\C/V^{r+1}H_\C .
\]
Indeed the other eigenspace in the definition of $V^r$ cancels.
The contraction $w\mapsto e^{-t}w$ induces $v\mapsto e^{-2t}v$
and acts by $e^{rt}$ at exponent $-r$. Finally, if the
dilates of a formal section span a finite dimensional space,
some nonzero polynomial in one fixed contraction with $t>0$
annihilates it. The numbers $e^{-nt}$ for $n\in\Z$ are
distinct, so only finitely many exponents can occur. The
converse is immediate.
\end{proof}

Multiplication by $v^j$ adds $2j$ to the exponent.
Consequently the finite trace is
\[
 \operatorname{Tr}\left(e^{-tN_\infty}\mid
                \mathcal L(H)/v^m\mathcal L(H)\right)
 =\frac{1-e^{-2mt}}{1-e^{-2t}}
             \sum_r e^{rt}\dim\gr^r_V H .
\]
The limit for $t>0$ is Deninger's real fixed point contribution
\cite[eqs.~(11)--(12) and Proposition~4.1]{DenGII}. Its
denominator comes from the successive powers of the squared
coordinate, and its numerator is the trace on the fibre.
This comparison is on the open half-line. The subtraction at
time zero is specified in \eqref{ar:T}.

For the determinant we use the analytic flow of
\cite[\S3 and eq.~(7)]{DenGII}. Its infinitesimal generator
$\Theta$ is $-N_\infty$, since the pullback substitutes
$e^{-t}w$ for $w$. Thus $s-\Theta=s+N_\infty$.
Deninger's factors on p.~78 of \cite{DenGII} are
$2^{-1/2}\Gamma_\R$ and $\tfrac12\Gamma_\C$ in the conventions
of Proposition~\ref{ar:gamma} below. This accounts for the
scalar $2^{\dim H/2}$ in \eqref{ar:det}. Each exponent has
the same multiplicity on the polynomial module and on the
completed lattice, by the last assertion of the proposition.
Hence the spectral zeta functions agree in their domain of
absolute convergence.

\subsection{Information retained by the fixed fibre}

The shifts in \eqref{ar:d} record only the smaller Hodge
index and a parity correction. The weight allows one to
recover the larger index as well.

\begin{corollary}\label{adn:recover}
For fixed weight $k$, the function $K_H(t)$ on $t>0$
determines the isomorphism class of $H$ as a real Hodge
structure with $c_\infty$. No rational structure or
polarization is included in this assertion.
\end{corollary}
\begin{proof}
Set $q=e^{-t}$. The Laurent polynomial
$A(q)=(1-q^2)K_H(t)$ is determined by its values for
$0<q<1$. Every pair of types $(a,k-a),(k-a,a)$ with
$a<k/2$ contributes
$(1+q)q^{-a}h^{a,k-a}$, where $h^{a,b}=\dim_\C H^{a,b}$.
For odd $k$ division by $1+q$ therefore suffices.
For $k=2b$ write
\[
 q^b A(q)=u+zq+(1+q)\sum_{j\ge1}h^{b-j,b+j}q^j .
\]
The multiplicities $u,z$ on the diagonal have respective
signs $(-1)^b$ and $-(-1)^b$. Evaluation of the polynomial
on the right at $0$ and $-1$ gives $u$ and $u-z$. Subtraction
and division now recover all the remaining dimensions.

For $a<k-a$ the composite of conjugation and $c_\infty$
is an antilinear involution of $H^{a,k-a}$. Choose a basis
of its real form. On these vectors $c_\infty$ agrees with
conjugation, so adjoining their conjugates gives a model of
the pair determined up to isomorphism by its dimension.
On the diagonal use a real eigenbasis. This proves the claim.
\end{proof}

The weight assumption matters. Real lines of types $(0,0)$
and $(1,1)$, both with sign $+1$, give identical invariant
lattices with dilation. Even with the weight fixed, the
argument starts from a known archimedean trace. It does
not supply that trace from the finite returns.

\subsection{Duality and its finite correction}

A tensor product of two simultaneous Hodge filtrations need
not equal the simultaneous filtration of the tensor product.
There is a second possible loss when one passes to invariants
under the involution at the ramified coordinate $v=w^2$.
The two contributions can be measured together. The tensor
equivalence of \cite[Proposition~2.2(a)]{DenGII} applies
to filtered objects for which the involution acts by $(-1)^a$
on the graded piece of index $a$. Here the comparison starts
with the tensor product of the original Hodge structures,
before intersecting filtrations and imposing this parity.

\begin{theorem}\label{ar:dual}
Set $H^\dagger=H^\vee(1)$, with $\R(1)$ of type $(-1,-1)$
and sign $-1$. There are natural injections of lattices with
finite-length cokernel
\begin{align}
 \mathcal L(H)\otimes_{\C[[v]]}\mathcal L(K)
      &\lhook\joinrel\longrightarrow\mathcal L(H\otimes K),
                                                    \label{ar:tensor}\\
 \mathcal L(H^\dagger)&\lhook\joinrel\longrightarrow
        \operatorname{Hom}_{\C[[v]]}
            (\mathcal L(H),\mathcal L(\R(1))).       \label{ar:dualinc}
\end{align}
In the notation of \eqref{ar:d} put
\[
 e_i=\min\{n\ge b_i+1:(-1)^n=-\varepsilon_i\},\qquad
                   m_i=(d_i+e_i-1)/2.
\]
The elementary divisors of \eqref{ar:dualinc} are $v^{m_i}$.
Denote its cokernel by $Q_\infty(H)$. The weights of $N_\infty$
on this finite-dimensional vector space are
\begin{equation}\label{ar:weights}
       1-d_i+2j,\qquad 0\le j<m_i .
\end{equation}
Its dimension is
\begin{equation}\label{ar:length}
 \sum_{a<b}(b-a+1)\dim_\C H^{a,b}
       +\sum_a\dim_\C(H^{a,a})^{c_\infty=-(-1)^a}.
\end{equation}
Consequently \eqref{ar:dualinc} is an isomorphism exactly
for sums of real Tate structures with their Tate signs.
\end{theorem}
\begin{proof}
Multiplication of Laurent series gives \eqref{ar:tensor} since
$\min(a+a',b+b')\ge\min(a,b)+\min(a',b')$.
After inverting $v$ and adjoining $w$ the map is an isomorphism
on ordinary Laurent spaces. This proves injectivity and finite
length. The same multiplication followed by evaluation defines
\eqref{ar:dualinc}. In a frame of the Tate line its target
takes values in $w\C[[v]]$.

Choose eigenbases in each paired Hodge space and their dual
bases with the Tate twist. The initial exponents of the dual
twist are $e_i$, since the two Hodge indices become
$-b_i-1,-a_i-1$ and the sign changes. The corresponding
Hom generator has exponent $1-d_i$. The inclusion takes this
generator times $v^{m_i}$ as its image on the $i$th line.
Indeed $d_i+e_i\ge b_i-a_i+1$ and is odd, so $m_i$ is a
nonnegative integer. This proves \eqref{ar:weights}.
For $a<b$ the two signs occur equally often. For one pair
of opposite signs the sums of the two $d_i$ and of the two
$e_i$ are $1-2a$ and $2b+3$, giving total length $b-a+1$.
For $a=b$ one obtains zero for the Tate sign and one for the
other sign. This proves \eqref{ar:length}.
\end{proof}

There is an analogous length formula for \eqref{ar:tensor}.
If $\delta(H)=\sum_i d_i$, that length is
\begin{equation}\label{ar:tenslen}
  \frac{\dim K\,\delta(H)+\dim H\,\delta(K)
                       -\delta(H\otimes K)}{2}.
\end{equation}
Indeed use the determinant of \eqref{ar:tensor}. Over
$\C((w))$ its matrix is obtained from a constant change of
basis by multiplying columns by the source monomials and
dividing rows by the target monomials. Its $w$-valuation
is the numerator, and the valuation of $v$ is two.
Thus the tensor structure is generally lax. Even if one
forgets the inclusion, a dilation-equivariant perfect duality
with the same lattices would force equality of their
determinant weights and hence zero correction.

For example, for the first cohomology of an elliptic curve
over $\Q$ the initial indices are $0,1$. The dual twist has
indices $3,2$ paired in that order. Both elementary divisors
are $v$. The quotient has weights $1,0$. This computation
uses no choice of an ordinary prime and is unchanged for the
curve of Section~\ref{ec:elliptic}.

\subsection{A two-variable realization with perfect duality}

One can retain a perfect pairing while accounting for the
correction in Theorem~\ref{ar:dual}. Take the completed
product of two copies of the augmentation section over
$\C$. In logarithmic coordinates its ring is
$S=\C[[x,y]]$. Let $N$ be generated by the diagonal torus
$D_\lambda:(x,y)\mapsto(\lambda x,\lambda^{-1}y)$ and
$J:(x,y)\mapsto(y,-x)$. Thus $J^2=D_{-1}$ and $J$ inverts
the torus. This is the normalizer of the diagonal torus
in $\operatorname{SL}_2(\C)$. The formulas use only scaling
on the two formal lines, their interchange, and inversion
on one line. The variables have separate dilations before
passage to invariants. We assign weight $1/2$ to each for
the common positive dilation.

\begin{theorem}\label{ar:double}
For real Hodge structures as above, with morphisms commuting
with the involutions, there is a symmetric monoidal realization
on the two-variable formal chart with its $N$-action, given by
\begin{equation}\label{ar:rees}
  \mathcal B(H)=\bigoplus_{a,b}x^{-a}y^{-b}H^{a,b}S
             \ \subset\ H_\C\otimes_\C S[1/(xy)].
\end{equation}
The torus acts on variables only, and $J$ acts also by
$c_\infty$ on coefficients. The evaluation
\[
  \mathcal B(H)\otimes_S\mathcal B(H^\dagger)
          \longrightarrow \mathcal B(\R(1))
\]
is perfect. With $w=xy$ and $v=w^2$ there are natural
identifications
\[
 S^N=\C[[v]],\qquad \mathcal B(H)^N=\mathcal L(H)
\]
compatible with dilation, multiplication and evaluation.
Under them \eqref{ar:dualinc} is the natural map from the
invariants of the internal Hom to the Hom of the invariants.
\end{theorem}
\begin{proof}
The rings and modules can be read on finite jets, or by
equality of coefficients of formal series. Under $J$ the
summand indexed by $(a,b)$ goes to the summand indexed by
$(b,a)$, with the sign from the $y$-exponent. The relation
$J^2=D_{-1}$ holds since $c_\infty^2=1$. The monomials in
\eqref{ar:rees} multiply by adding the two indices separately,
as do Hodge types in tensor products. They therefore give a
tensor isomorphism. The type $(a,b)$ pairs with the twisted
dual type $(-a-1,-b-1)$, so evaluation in paired bases is
the ordinary dual pairing times $xy$. In a frame of the
Tate line this generates the Tate lattice over $S$. The
minus sign on $xy$ under $J$ cancels the Tate sign. This
proves perfectness, including the equivariance.

Taking torus invariants retains precisely the equal exponents
$x^n y^n$. In type $(a,b)$ those present satisfy $n\ge-a$
and $n\ge-b$. This is precisely the simultaneous filtration
in \eqref{ar:lattice}. Now $J$ acts on $xy$ by a minus sign,
so its invariants give the desired lattice. On an equal
monomial the total weight is $n$. The comparison of the
two Hom objects is the map induced by this same evaluation.
\end{proof}

This also explains the two contributions in \eqref{ar:length}.
Before taking $J$-invariants the defect per basis vector of
one ordered type has length $|a-b|$ over $\C[[w]]$, by
comparing the exponents $1+\min(a,b)$ and $1+\max(a,b)$.
For $a<b$ the involution exchanges the two defects of a
pair, so the invariant part has complex dimension $b-a$
per pair. Taking invariants is exact by averaging.
There remains the comparison from invariant Hom to Hom of
invariants. On the sign $\varepsilon=(-1)^a$ both start at
$w^{a+1}$. On the opposite sign the former starts at $w^{a+2}$
and the latter at $w^a$, contributing one unit of length
over $\C[[v]]$. On a diagonal type only this last contribution
can occur. Thus perfect duality on this formal chart and
the regularized factor on
the invariant line are compatible. No choice of a
polarization is needed for the comparison.

\begin{remark}
This is a calculation with a two-variable Rees module. The
quotient by $N$ can be interpreted simply as the category of
equivariant modules on the indicated formal chart. Its use
gives neither a comparison between arbitrary analytic stacks
and this category nor a construction of $H$ from the finite
fibre functors. These are separate issues.
\end{remark}

\subsection{The gamma factor and the finite determinant}

We use the conventions
$\Gamma_\R(s)=\pi^{-s/2}\Gamma(s/2)$ and
$\Gamma_\C(s)=2(2\pi)^{-s}\Gamma(s)$.
The archimedean determinant formula has precedents in
Deninger \cite{DenG,DenGII} and in Connes and Consani \cite{CCG}.
We need its normalization in the present coordinate, and in
particular its behaviour under the imperfect pairing above.

\begin{proposition}\label{ar:gamma}
The real local factor with the Tate sign convention is
\begin{align}
 L_\infty(H,s)
   &=\prod_i\Gamma_\R(s+d_i)
     =2^{\dim H/2}
       \det\nolimits_\zeta\left(
            \frac{s+N_\infty}{2\pi}\ \bigg|\ \mathcal L(H)
                                \right)^{-1},         \label{ar:det}\\
 \frac{L_\infty(H^\dagger,s)}
      {\prod_i\Gamma_\R(s+1-d_i)}
   &=\det\left(\frac{s+N_\infty}{2\pi}\ \bigg|\
                                Q_\infty(H)\right).   \label{ar:detdual}
\end{align}
The second determinant is an ordinary polynomial.
\end{proposition}
\begin{proof}
A paired type $a<b$ contributes
$\Gamma_\R(s-a)\Gamma_\R(s-a+1)=\Gamma_\C(s-a)$
per pair by duplication. A diagonal type contributes
$\Gamma_\R(s-a)$ or $\Gamma_\R(s-a+1)$ according as its sign
is $(-1)^a$ or its negative. These are precisely the usual
factors. For one tower the spectral zeta function is
$\pi^z\zeta(z,(s+d_i)/2)$, first for $s+d_i>0$ real and
$\operatorname{Re}z>1$. The inverse determinant is the
exponential of its derivative at zero. Using
$\zeta(0,x)=1/2-x$ and
$\zeta'(0,x)=\log\Gamma(x)-\frac12\log(2\pi)$
\cite[\S25.11]{DLMF} gives
$2^{-1/2}\Gamma_\R(s+d_i)$. This proves \eqref{ar:det}
by continuation. Finally use
$\Gamma_\R(z+2)/\Gamma_\R(z)=z/(2\pi)$ exactly $m_i$ times
and apply \eqref{ar:weights}.
\end{proof}

The denominator of \eqref{ar:detdual} is the factor for the
formal Hom lattice. The ratio compares two lattices at the
same parameter. Its finite correction admits a reflection
identity of its own.

\begin{corollary}[Residue pairing]\label{ar:residue}
Let $T=\mathcal L(\R(1))$ and
\[
  P_H(s)=\det\left(\frac{s+N_\infty}{2\pi}\ \bigg|\
                                Q_\infty(H)\right).
\]
Evaluation gives a perfect linking pairing over $\C[[v]]$
\[
 Q_\infty(H)\times Q_\infty(H^\dagger)
                           \longrightarrow T[1/v]/T .
\]
Taking the coefficient of $w^{-1}$ gives a perfect complex
bilinear pairing valued in $\R(1)_\C$. The weights of two
homogeneous elements pairing nontrivially under this coefficient
map sum to $-1$. Consequently
\begin{equation}\label{ar:reflection}
      P_{H^\dagger}(s)=
        (-1)^{\dim_\C Q_\infty(H)}P_H(1-s).
\end{equation}
\end{corollary}
\begin{proof}
Put $A=\mathcal L(H)$ and $B=\mathcal L(H^\dagger)$,
and write $M^*=\operatorname{Hom}_{\C[[v]]}(M,T)$.
The twisted double dual identifies with $H$.
After inverting $v$, evaluation identifies $B[1/v]$ with
$A^*[1/v]$ and $A[1/v]$ with $B^*[1/v]$. The two quotients
are $A^*/B$ and $B^*/A$. Thus evaluation of lifts modulo
$T$ is well defined. In the paired bases of
Theorem~\ref{ar:dual} the corresponding cyclic summands of
positive length have length $m_i$ on both sides. Their
generators pair to
\[
       w^{1-d_i}w^{1-e_i}=w v^{-m_i}
\]
in a frame of the Tate line. This identifies each summand
with the full dual of the other into $T[1/v]/T$.
On multiplying the two generators by $v^j,v^k$ with
$0\le j,k<m_i$, the coefficient of $w^{-1}$ is one precisely
for $j+k=m_i-1$ and zero otherwise. This gives perfectness
over $\C$ and the weight sum. Replacing each weight
$\lambda$ by $-1-\lambda$ gives \eqref{ar:reflection}.
\end{proof}

For the first cohomology of an elliptic curve this gives
\[
       P_H(s)=\frac{s(s+1)}{(2\pi)^2},\qquad
       P_{H^\dagger}(s)=\frac{(s-1)(s-2)}{(2\pi)^2}.
\]
The reflection in \eqref{ar:reflection} concerns the finite
correction alone. A functional equation for a global zeta
function would require additional information.

\subsection{The tensor correction as an eñe product}\label{ar:tensor-section}

Let $Q(H,K)$ denote the cokernel of \eqref{ar:tensor}. We can
recover both its elementary divisors and its character.
The distinction matters because a length does not specify
which factors occur in the local gamma function.
Put
\[
 {\cal F}_H(q,Z)=\prod_i(1-q^{d_i(H)}Z)
             \ \in\ 1+Z\Z[q,q^{-1}][[Z]].
\]
We take the eñe product in $Z$ and use the ghosts $w_n$
of Section~\ref{basics}, as in \cite[\S2.1]{AG}.

\begin{proposition}\label{ar:tensor-character}
For $n\ge1$ we have
\[
 w_n\left(\frac{{\cal F}_{H\otimes K}}
                  {{\cal F}_H\star{\cal F}_K}\right)
   =(1-q^{2n})\operatorname{Tr}
                \bigl(q^{nN_\infty}\mid Q(H,K)\bigr),
\]
where the quotient uses ordinary division of formal series.
In particular
\[
 \frac{L_\infty(H\otimes K,s)}
      {\prod_{i,j}\Gamma_\R(s+d_i(H)+d_j(K))}
 =\det\left(\frac{s+N_\infty}{2\pi}\,\bigg|\,Q(H,K)\right)^{-1}.
\]
\end{proposition}
\begin{proof}
The ghost of $1-q^dZ$ is $q^{nd}$. The towers in
\eqref{ar:heat} for the target of \eqref{ar:tensor} start at
$d_i(H\otimes K)$ and those for the source start at
$d_i(H)+d_j(K)$. Subtract their characters, first with
$0<q<1$, and multiply by $1-q^{2n}$. This gives the claimed
Laurent polynomial identity. Dividing by $1-q^2$ at $n=1$
and then letting $q$ tend to one gives \eqref{ar:tenslen}.
For the determinant, each quotient weight $k$ contributes
$\Gamma_\R(s+k)/\Gamma_\R(s+k+2)=2\pi/(s+k)$, by the
character identity and the recurrence used in
Proposition~\ref{ar:gamma}.
\end{proof}

\smallhead{Elementary divisors}
Write $d_i(H)=-a+e$ with $e=0,1$ on a sign line of the
type $a\le b$, and similarly $d_j(K)=-c+e'$ on the type
$c\le d'$. If one type is diagonal, the factor on this
pair of sign lines is $v^{ee'}$. Indeed the lower Hodge
indices add and the two parities add modulo two.

For $a<b$ and $c<d'$ put $u=\min(b-a,d'-c)$. Choose one
basis vector in each of $H^{a,b}$ and $K^{c,d'}$ and adjoin
their images under the involutions. The tensor splits into
the parallel and crossed Hodge pairs, with smaller indices
$a+c$ and $a+c+u$. When the gaps agree the crossed type is
diagonal and has both signs. In product sign $(-1)^{a+c+\epsilon}$
with $\epsilon=0,1$ the initial exponents in the target are
\[
 -a-c+\epsilon,\qquad -a-c-u+((u+\epsilon)\bmod 2).
\]
In each factor take the sum and difference of the two basis
vectors. Expanding their products in the parallel and crossed
bases and dividing by the target monomials gives, up to units,
the two matrices
\[
 \begin{pmatrix}1&v\\
 v^{\lfloor u/2\rfloor}&-v^{\lfloor u/2\rfloor+1}\end{pmatrix},
 \qquad
 \begin{pmatrix}1&1\\
 v^{\lceil u/2\rceil}&-v^{\lceil u/2\rceil}\end{pmatrix}.
\]
Each has a unit pivot. The two remaining elementary divisors
are $v^{\lfloor u/2\rfloor+1}$ and $v^{\lceil u/2\rceil}$,
giving total length $u+1$ per pair of multiplicity lines.
For $H=K=H^1(E)$ of an elliptic curve the quotient weights
are $-1,0$, so the gamma ratio is $(2\pi)^2/(s(s-1))$.

\section{An arithmetic distribution on positive time}\label{ar:distribution}

The finite periodic loci and the jets at the fixed section
give a joint formula on the half-line. The subtraction at time
zero is part of the formula. Its coefficient matters for
comparison with the completed zeta function.

Let $V$ be smooth and projective over $\Z[1/N]$. Let
$H^i$ denote its real Betti cohomology with the Hodge
structure and involution above. Write
\[
 K_V(t)=\sum_i(-1)^i K_{H^i}(t),\qquad
 b_V=\sum_i(-1)^i\dim H^i,
\]
\[
 Z^*(V,s)=
 \prod_{p\nmid N}Z(V_p,p^{-s})
        \prod_i L_\infty(H^i,s)^{(-1)^i}.
\]
Thus we use the zeta function of the indicated open model,
with no factors assigned at deleted primes. On smooth compactly
supported functions $f$ on $[0,\infty)$ put
\begin{align}
 \mathcal T_V(f)={}&
 \sum_{\substack{p\nmid N\\j\ge1}}
     (\log p)\operatorname{rk}_{\Z_p}T_{p,j}(V_p)\,
                   f(j\log p)                           \notag\\
 &+\int_0^\infty\left(f(t)K_V(t)
                -\frac{b_V f(0)e^{-2t}}{1-e^{-2t}}\right)dt
           +\frac{\gamma+\log\pi}{2}\,b_V f(0).
                                                 \label{ar:T}
\end{align}
Here $\gamma$ is Euler's constant. The sum is locally finite
and the integrand is bounded at zero by \eqref{ar:heat}.

\begin{theorem}\label{ar:euler}
For $\operatorname{Re}s$ sufficiently large the distribution
\eqref{ar:T} can be evaluated at $f(t)=e^{-st}$ by absolute
convergence of its sum and subtracted integral, and
\[
           \mathcal T_V(e^{-s\,\cdot})
               =-\frac{d}{ds}\log Z^*(V,s).
\]
For $V=\Sp\Z$ this gives
\[
 \sum_{p,j\ge1}(\log p)p^{-js}
   +\int_0^\infty\frac{e^{-st}-e^{-2t}}{1-e^{-2t}}\,dt
   +\frac{\gamma+\log\pi}{2}
    =-\frac{d}{ds}\log\bigl(\Gamma_\R(s)\zeta(s)\bigr),
         \qquad\operatorname{Re}s>1 .
\]
\end{theorem}
\begin{proof}
Use a finite affine cover with a uniform bound $d$ on the
number of ambient coordinates. The number of points is at
most $C p^{dj}$ for a fixed $C$. Thus $\operatorname{Re}s>d+1$
suffices for absolute convergence of the differentiated
finite-place sum. At infinity take also
$\operatorname{Re}(s+d_i)>0$ for every tower. Now differentiate
\eqref{fl:zeta} and use Theorem~\ref{fl:count}. For a real
tower with initial index $d_i$ the classical digamma integral
gives
\[
  -\frac{\Gamma_\R'}{\Gamma_\R}(s+d_i)=
  \frac{\gamma+\log\pi}{2}+
  \int_0^\infty \frac{e^{-(s+d_i)t}-e^{-2t}}{1-e^{-2t}}\,dt.
\]
This follows also by expanding the denominator and summing
the difference of the reciprocal linear factors
\cite[\S5.7]{DLMF}. Summing with signs gives the result.
\end{proof}

This computation has two separate inputs from the power
geometry. The finite multiplicities are ranks on the
Galois-corrected fixed schemes. For functions supported
away from zero their weighted sum is the trace in
\eqref{ci:traceformula}, also the graded trace
\eqref{bo:traceid} when $V$ is admissible. The archimedean multiplicities
are dimensions on the formal neighbourhood of the fixed
augmentation. The weight $\log p$ is also obtained by the
length calculation on the marked double intersections.
For the trivial coefficient, inversion and the powers determine
all the exponents at infinity. The scale $2\pi$ in the
determinant is the usual Tate normalization, compatible with
the circle of circumference one in \cite[Theorem~3.3 and
(4.1)]{WP}, with its self-dual Gaussian. For general coefficients
the Hodge filtration and the real involution are still needed.

The identity \eqref{ar:T} computes geometric contributions
in a half-plane of absolute convergence. It does not identify
them with a trace on the cohomology of a single space.
That additional assertion would require a comparison with
a global complex and control of the term at time zero.

\subsection{One boundedness test for the global trace}

We specialize to the unit coefficient. In this subsection $H(z)$
denotes the Laplace transform of a test density $h$. We write
$H^i$ for the Hodge realizations used above. Regard $\mathcal T=\mathcal T_{\Sp\Z}$ as a distribution
on the line supported on $[0,\infty)$ by restricting test functions
to this half-line. Put
\[
 R={\bf1}_{t\ge0}(e^{t/2}+e^{-t/2})\,dt-e^{-t/2}\mathcal T .
\]
The two smooth densities on the positive half-line correspond
to the poles at $1$ and $0$. We will use just one nonnegative
smooth test function $h$ supported in $[0,1]$. Take the infinite
convolution of the probability densities
\[
   \frac{e^{-u}{\bf1}_{[0,a_n]}(u)}{1-e^{-a_n}},
      \qquad a_n=2^{-n},\quad n\ge1 .
\]
The probability measure exists as the law of the sum of the
independent variables since their upper bounds sum to one.
Its Laplace transform is
\[
 H(z)=\int h(u)e^{-zu}\,du
    =\prod_{n\ge1}\frac{1-e^{-(1+z)a_n}}
                        {(1+z)(1-e^{-a_n})}.
\]
Each factor is $1+O_K(a_n)$ uniformly on a compact set $K$,
by integrating $e^{-zu}-1$. The product has no zero for
$\Re z>-1$. On a bounded vertical strip the product after
the first $k$ terms is bounded by the exponential of a constant
times $\sum_{n>k}a_n$, by the probability interpretation.
The first $k$ terms give decay of order $k$ as $|\Im z|\to\infty$.
Fourier inversion therefore gives the asserted smooth density.

\begin{theorem}\label{ar:test}
Let $G=R*h$ and let $\beta$ be the supremum of
$\Re\rho-1/2$ over the nontrivial zeta zeros. Then
\[
 \limsup_{t\to\infty}\frac{\log(1+|G(t)|)}{t}=\beta .
\]
The following conditions are equivalent.
\begin{enumerate}
\item The Riemann hypothesis holds.
\item $G$ is bounded on $t>1$.
\item The restriction of $R$ to $t>0$ extends to a distribution
of positive type on $\R$.
\end{enumerate}
The extension in the last condition is free to change the
distribution at zero and on the negative half-line.
\end{theorem}
\begin{proof}
Write $\xi(s)=s(s-1)\Gamma_\R(s)\zeta(s)/2$.
Theorem~\ref{ar:euler} gives, with $s=z+1/2$,
\[
 \int_0^\infty e^{-zt}G(t)\,dt
           =H(z)\frac{\xi'(s)}{\xi(s)},\qquad \Re z>1/2.
\]
Convolution is justified by compact support of $h$ and the
absolute estimates in that theorem, including the first-order
subtraction at zero. The smooth function $G$ is supported on
$[0,\infty)$. If the displayed limsup in the statement were
less than $\beta$, its Laplace integral would be holomorphic
in a half-plane containing some pole of the right side.
The residue at $\rho-1/2$ is the multiplicity times
$H(\rho-1/2)\ne0$. This proves the lower bound.

For the other direction use the functional equation and
the classical zero description of $\xi$
\cite[\S\S25.4, 25.10]{DLMF}. Recall that $\xi$ is entire
of order at most one. Indeed for $\Re s\ge1/2$ the formula
\[
 \zeta(s)=s/(s-1)-s\int_1^\infty (u-\lfloor u\rfloor)u^{-s-1}\,du
\]
bounds $(s-1)\zeta(s)$ polynomially. The gamma integral bounds
$|\Gamma(s/2)|$ by $\Gamma(\Re s/2)$ and reflection handles
the other half-plane. Stirling's formula gives the required
order. Hadamard factorization thus gives
\[
 \frac{\xi'(s)}{\xi(s)}
       =b+\sum_\rho\left(\frac1{s-\rho}+\frac1\rho\right),
       \qquad \sum_\rho|\rho|^{-2}<\infty
\]
with zeros repeated according to multiplicity. On the inversion
line $\Re z=1$ we have $\Re s=3/2$. Since $\Re\rho\le1$,
\[
 |s-\rho|\ge\tfrac12,\qquad
 \frac{|\rho|}{|s-\rho|}
       \le 1+\frac{|s|}{|s-\rho|}\le 1+2|s|.
\]
Consequently the paired summands satisfy
\[
 \sum_\rho\left|\frac{1}{s-\rho}+\frac{1}{\rho}\right|
   = |s|\sum_\rho\frac{1}{|\rho|\,|s-\rho|}
   \le |s|(1+2|s|)\sum_\rho|\rho|^{-2}.
\]
Since $H$ decreases rapidly on this line, multiplying the
bound by $|H(z)|$ gives an integrable majorant. We may
therefore invert the paired summands term by term.
For each $\rho$ the inverse transform of $H(z)/(s-\rho)$ is
\[
 \int_0^1 h(u)\,\ind_{\{u\le t\}}
                      e^{(\rho-1/2)(t-u)}\,du
\]
by convolution. For $t>1$ this equals
$H(\rho-1/2)e^{(\rho-1/2)t}$, while $h(t)/\rho$ vanishes
for each $\rho$ and $b h(t)$ vanishes as well. Hence
\begin{equation}\label{ar:expansion}
 G(t)=\sum_\rho H(\rho-1/2)e^{(\rho-1/2)t}.
\end{equation}
The coefficients are absolutely summable by the strip bound.
This proves the upper bound since $\beta\ge0$ by reflection.
It proves boundedness under the Riemann hypothesis, and
the lower bound and reflection prove the converse.

For the last equivalence, the same inversion works with
any $k\in C_c^\infty(\R)$ in place of $h$, using the bilateral
transform and $t>\sup\operatorname{supp}k$. Taking
$k(u)=f(-u)$ for a test function supported in positive time
and evaluating at $t=0$ gives
$R(f)=\sum_\rho\int f(t)e^{(\rho-1/2)t}\,dt$.
On the critical line this sum defines a distribution on
the whole line by rapid decay on compactly supported tests.
It is of positive type, since evaluation on $f*\widetilde f$,
where $\widetilde f(t)=\overline{f(-t)}$, sums squared
absolute values.

Conversely, let $S$ be such an extension. Write $h=h_1*h_2$
by separating odd and even indices in its construction.
Both factors are smooth by the same Fourier estimate and
their support bounds add to one. For $t>1$,
$G(t)=S(h(t-\cdot))$. With $\tau_t k(u)=k(u-t)$ the test
inside this pairing is
$(\tau_t\widetilde h_1)*\widetilde h_2$, since the factors
are real. Apply Cauchy--Schwarz for the positive form
$S(f*\widetilde g)$. The diagonal term for
$\tau_t\widetilde h_1$ is independent of $t$, and the other
one is fixed. This proves boundedness.
\end{proof}

In particular the test for $t>1$ is insensitive to any
distribution supported at the origin. Its arithmetic input
can be written without zeros, directly from \eqref{ar:T}:
\[
 G(t)=\int_0^1 h(u)\left(e^{(t-u)/2}+e^{-(t-u)/2}
          -\frac{e^{-(t-u)/2}}{1-e^{-2(t-u)}}\right)du
       -\sum_{p,j\ge1}\frac{\log p}{p^{j/2}}h(t-j\log p).
\]

\subsection{The correction at time zero}

In fact positivity, if available, singles out a least
extension. This tests the subtraction used in \eqref{ar:T}.

\begin{proposition}\label{ar:least}
Suppose an extension of positive type in Theorem~\ref{ar:test}
exists. Let $\check R(f)=R(f(-\cdot))$. Then $R+\check R$
is the least such extension in the order of positive type.
All the others are obtained by adding a distribution supported
at zero whose Fourier transform is a nonnegative polynomial.
\end{proposition}
\begin{proof}
By the theorem write $\rho=1/2+i\gamma$ and let $m_0$ be
the multiplicity at the centre, allowing zero. Pairing the
Hadamard factors gives
\[
  \frac{\xi'(1/2+z)}{\xi(1/2+z)}
      =\frac{m_0}{z}+\sum_{\gamma>0}\frac{2z}{z^2+\gamma^2}.
\]
Indeed the two sides can differ only by a constant and both
are odd. Consequently, as distributions including the origin,
\[
 R=m_0{\bf1}_{t\ge0}\,dt+
       \sum_{\gamma>0}2{\bf1}_{t\ge0}\cos(\gamma t)\,dt .
\]
For the convergence integrate twice by parts against a test
function. The boundary term after the first integration
vanishes, and the bound for each cosine integral is
$(|f'(0)|+\|f''\|_1)/\gamma^2$ on the half-line. The same
estimate works on exponentially damped tests, so the two
sides have the same Laplace transform for $\Re z>1/2$.
Uniqueness follows from Fourier inversion after damping.
Thus the reflection sum has the positive spectral measure
$\sum_\gamma\delta_\gamma$, with multiplicity, in the
convention $S(f)=\int\widehat f(\lambda)\,d\mu(\lambda)$,
$\widehat f(\lambda)=\int f(t)e^{i\lambda t}dt$.

Any other extension is Hermitian by polarization, hence agrees
on negative time too. The difference is supported at zero
and therefore is a finite linear combination of derivatives
of the point mass. In the spectral convention this adds
$P(\lambda)\,d\lambda$ for a real polynomial $P$, absorbing
the Fourier normalization. If $P$ were negative somewhere,
one could choose a nonzero smooth frequency test supported
in a small interval of negativity avoiding the discrete
ordinates. Its inverse Fourier transform would have strictly
negative squared norm for this extension. This test is
legitimate since the two spectral terms are tempered and
smooth compactly supported time tests are dense in Schwartz
space. Conversely any nonnegative $P$ adds a distribution
of positive type. This proves minimality.
\end{proof}

The proof identifies the correction only after assuming
existence. Changing the subtraction by a point mass can
alter the polynomial part of the spectrum, but cannot
alter the boundedness test.

\subsection{Deninger's polarization and the trace of one averaged operator}
\label{den:polar}

We now ask what part of a cohomological trace formula would
suffice for the unit coefficient. We use Deninger's proposed
cup product, trace and Hodge operator in dimension one
\cite[Conjecture~2 and the discussion following it]{DenHP}.
We impose a Hilbert space condition on one average of the
flow. This extra analytic condition will let us deduce the
multiplicities from the arithmetic distribution. No determinant
formula or prior identification of eigenvalues is required.

Let $E^0=\C$, $E^2=\C(-1)$ and let $E^1$ be a complex vector
space. Suppose a group $\Phi_t$, $t\in\R$, acts linearly in
each degree, by $1$ in degree zero and $e^t$ in degree two.
Assume a bilinear alternating product
$E^1\times E^1\to E^2$, written $x\cup y$, equivariant for
this group. Fix a linear identification $\epsilon:E^2\to\C$.
The polarization hypothesis is that there exists an antilinear
isomorphism $J:E^1\to E^1$ commuting with $\Phi_t$ for which
\[
          (x,y)=\epsilon(x\cup Jy)
\]
is a positive definite Hermitian form, linear in the first
entry. Assume $t\mapsto\Phi_t x$ is continuous for this norm.
We then have
\[
  (\Phi_t x,\Phi_t y)=e^t(x,y),\qquad
                   U_t=e^{-t/2}\Phi_t\big|_{E^1}.
\]
Thus $U_t$ extends to a strongly continuous unitary group on
the Hilbert completion $\mathcal K$. In infinitesimal terms,
for the generator $\Theta$ of $\Phi_t$ in degree one,
\[
     (\Theta x,y)+(x,\Theta y)=(x,y)
              \qquad(x,y\in\operatorname{Dom}\Theta).
\]
The group hypothesis supplies a skew-adjoint realization of
$\Theta-1/2$ by Stone's theorem. Skew symmetry on a subspace
alone would require a domain argument.

For a smooth compactly supported test $f$, write
$\Phi^j(f)=\int f(t)\Phi_t|_{E^j}\,dt$, taking the strong
integral on the completion in degree one. Denote the
alternating sum of the three ordinary traces by $L(f)$
when the middle operator is trace class. Retain the single
function $h$ and its Laplace transform $H$ used in
Theorem~\ref{ar:test}. For $b>1$ put
\[
      f_b(t)=e^{-t/2}h(b-t),\qquad
      A=\int_\R h(u)U_{-u}\,du.
\]
Then $\Phi^1(f_b)=U_b A$. The minus sign of the middle
degree gives the exact comparison
\begin{equation}\label{den:sign}
      L(f_b)-\mathcal T(f_b)
          =G(b)-\operatorname{Tr}(U_b A)
\end{equation}
whenever $A$ is trace class. Indeed the two even degrees
integrate $h(b-t)(e^{-t/2}+e^{t/2})$, and $f_b$ is supported
strictly inside positive time.

\begin{theorem}[Trace comparison for a single test and its translates]
\label{den:window}
Assume the polarized data above exist, $A$ is trace class,
and the comparison holds in mean at every frequency, in
the sense that
\begin{equation}\label{den:mean}
  \lim_{B\to\infty}\frac1B\int_1^B
           (L(f_b)-\mathcal T(f_b))e^{-i\alpha b}\,db=0
                      \qquad(\alpha\in\R).
\end{equation}
Then the Riemann hypothesis holds. The self-adjoint generator
$D_1$ defined by $U_t=e^{itD_1}$ has discrete spectrum,
with each ordinate $\gamma$ occurring with the multiplicity
of $1/2+i\gamma$ as a zeta zero and no further spectrum.
In particular $\Phi^1(f)$ is trace class for every
$f\in C_c^\infty(\R)$ and
\begin{align}
  L(f)&=\mathcal T(f)
                  &&\text{if }\operatorname{supp} f\subset(0,\infty),
                   \label{den:lefschetz}\\
  \operatorname{Tr}\left(\int_\R f(t)U_t\,dt\right)
       &=(R+\check R)(f)
                  &&\text{for all }f\in C_c^\infty(\R).
                   \label{den:least}
\end{align}
Conversely, assuming the Riemann hypothesis, such abstract
polarized data exist.
\end{theorem}

\begin{proof}
The trace on the right of \eqref{den:sign} is bounded by
the trace norm of $A$ and continuous by finite rank
approximation. Put $M(B)=\int_0^B G(b)\,db$. Taking only
$\alpha=0$ in \eqref{den:mean} gives $M(B)=O(1+B)$.
In particular, this estimate involves a signed integral.
By integration by parts and the proof of Theorem~\ref{ar:test},
\[
  z\int_0^\infty e^{-zb}M(b)\,db
      =H(z)\frac{\xi'(1/2+z)}{\xi(1/2+z)}
                \qquad(\Re z>1/2).
\]
The left side extends holomorphically to $\Re z>0$. Since
$H$ is nonvanishing there, $\xi$ has no zero to the right
of the critical line. Reflection proves the first assertion.
For this step it would even suffice to bound the absolute
value of the integral in \eqref{den:mean} at $\alpha=0$
by $O_\varepsilon(e^{\varepsilon B})$ for each $\varepsilon>0$.

By spectral calculus $A=H(iD_1)$. On any compact interval
$I$ the number $\min_{\lambda\in I}|H(i\lambda)|$ is
strictly positive. Hence $A$ is bounded below on the
spectral subspace of $I$, which must be finite dimensional
by compactness of $A$. Exhausting the line by such intervals
gives an orthonormal eigenbasis and a locally finite spectrum.
If $m(\lambda)$ denotes the multiplicity, then
\[
     \operatorname{Tr}(U_b A)
          =\sum_\lambda m(\lambda) H(i\lambda)e^{ib\lambda},
 \qquad
     \sum_\lambda m(\lambda)|H(i\lambda)|<\infty.
\]
On the other hand \eqref{ar:expansion} now gives an absolutely
convergent series of the same form for $G(b)$, $b>1$,
with the multiplicities of the zeros. Multiply \eqref{den:sign} by
$e^{-ib\alpha}$ for any real $\alpha$ and average over
$1<b<B$ with divisor $B$. Condition \eqref{den:mean}
makes the limit zero. Termwise averaging is justified by
the two absolute bounds. Only the frequency $\alpha$
survives and $H(i\alpha)\ne0$, proving equality of
multiplicities.

The diagonal entries of $\Phi^1(f)$ are now
$\int f(t)e^{(1/2+i\gamma)t}dt$. They are absolutely summable
by rapid decay and $\sum_\rho|\rho|^{-2}<\infty$,
so the diagonal operator is trace class.
Proposition~\ref{ar:least} gives \eqref{den:least} including
time zero. Apply it to $e^{t/2}f(t)$ supported in positive
time and use the definition of $R$ to obtain
\eqref{den:lefschetz}.

For the converse take an orthonormal basis indexed by the
zeros with multiplicities. Pair the opposite ordinates,
pairing any central copies among themselves by evenness of
$\xi(1/2+z)$. On each ordered pair $v,w$ let $U_t$ act by
$e^{i\gamma t},e^{-i\gamma t}$ and put
\[
      Jv=w,\qquad Jw=-v,\qquad \epsilon(v\cup w)=1.
\]
Extend $J$ antilinearly and the product by alternation and
bilinearity, with different pairs orthogonal for the product.
On the algebraic span these data give the stated inner product
and equivariance for $\Phi_t=e^{t/2}U_t$. On completion,
$A$ is trace class by the decay of $H$, and
\eqref{ar:expansion} gives equality in \eqref{den:sign}
with both sides zero.
\end{proof}

In particular one can test the first implication without
any operator. The Riemann hypothesis is equivalent to
\[
   \left|\int_0^B G(b)\,db\right|
         = O_\varepsilon(e^{\varepsilon B})
           \qquad\text{for every }\varepsilon>0.
\]
Necessity follows from Theorem~\ref{ar:test}, and sufficiency
uses the same Laplace transform of $M$ as above. The other
frequencies in \eqref{den:mean} serve to identify the
representation, beyond locating the zeros.

The theorem also distinguishes two questions about the origin. General
positive extensions allow the polynomial ambiguity of
Proposition~\ref{ar:least}. An ordinary trace satisfying the
hypotheses above forces the least extension, even though
the tests in \eqref{den:mean} avoid zero. The compactness
used here is a global requirement. For example, on the sum
of the scalar prime circles with their translation action,
$A$ acts as the identity on the constants of every circle
since $H(0)=1$. This already prevents compactness before
any cohomological construction. Even deleting all those
constants leaves essential norm one. Apply
Proposition~\ref{bo:essential} to $h(-t)$, using
$\sup_\xi|\widehat h(\xi)|=1$.

This abstract converse starts with the zeros.
Section~\ref{den:inverse-flow} gives a construction from
arithmetic matrices. The abstract converse gives no functor
on arithmetic schemes and no identification with the
integral complexes of Sections~\ref{drv:sec} and
\ref{bo:sec}. A geometric proof along Deninger's lines
would have to supply the polarization and a trace comparison
independently of these zeros.

\subsection{The Weil form and the middle degree}\label{den:weil}

The preceding comparison has a test-function formulation
in the notation of SHTUKA~III. We give the calculation
including the origin, since a point mass there would add
a multiple of the ordinary $L^2$ norm. For $f\in C_c^\infty(\R)$ put
\[
  c_f=f*\widetilde f,\qquad
  F_f(z)=\int_\R f(u)e^{zu}\,du,\qquad
  \widehat f(\lambda)=F_f(i\lambda),\qquad \psi=\Gamma'/\Gamma .
\]
Thus $c_f(t)=\int f(u+t)\overline{f(u)}\,du$.
Use $R$ as in Theorem~\ref{ar:test} and set
$\check R(g)=R(g(-\cdot))$ independently of any positivity
assumption.

\begin{proposition}\label{den:weilformula}
Unconditionally the form $\mathcal W(f)=(R+\check R)(c_f)$
agrees with the arithmetic expression in
\cite[(1.1), Proposition~7.1]{WP}. Explicitly,
\begin{align*}
 \mathcal W(f)
 &=2\Re\left(F_f(1/2)\overline{F_f(-1/2)}\right)
       -2\Re\sum_{p,j\ge1} (\log p)p^{-j/2}c_f(j\log p)\\
 &\quad+\int_\R
  \left(\Re\psi\left(\tfrac14+\tfrac{i\lambda}2\right)-\log\pi\right)
                    |\widehat f(\lambda)|^2\,\frac{d\lambda}{2\pi}.
\end{align*}
Under the hypotheses of Theorem~\ref{den:window} it also satisfies
\[
           \mathcal W(f)=\|U(f)\|_{\rm HS}^2,\qquad
           U(f)=\int_\R f(t)U_t\,dt .
\]
\end{proposition}
\begin{proof}
The two exponential densities in $R$ give the first term
by convolution on the line. The prime term follows from
$c_f(-t)=\overline{c_f(t)}$. For the jets use
$c_f(t)=\int|\widehat f(\lambda)|^2e^{-i\lambda t}
\,d\lambda/(2\pi)$. The multiplier in the reflection sum
of the negative archimedean contribution is
\[
 -\gamma-\log\pi
 -2\int_0^\infty
       \frac{e^{-t/2}\cos(\lambda t)-e^{-2t}}{1-e^{-2t}}\,dt
   =\Re\psi\left(\tfrac14+\tfrac{i\lambda}2\right)-\log\pi .
\]
This is the digamma identity used for Theorem~\ref{ar:euler}.
Near zero the absolute integrand is bounded by
$C(1+|\lambda|)$, and for $t\ge1$ it is bounded by
$Ce^{-t/2}$. These bounds justify the interchange.
Reversing the Fourier sign as in \cite[(7.2)]{WP} has no effect
on the integral because the multiplier is even.
Finally $U(c_f)=U(f)U(f)^*$ by unitarity, so
\eqref{den:least} gives the Hilbert--Schmidt norm formula.
\end{proof}

There is a distinction between the Hilbert space of this
form and the space on which the trace is taken. Compare
Suzuki's description of the Weil space and his discussion
of spectral multiplicities \cite[\S6]{den:Suzuki}.

\begin{corollary}\label{den:middle}
Under the hypotheses of Theorem~\ref{den:window}, let
$\mathcal K_\lambda$ denote the eigenspaces of $D_1$ and
$m_\lambda=\dim\mathcal K_\lambda$. The completion of the
test functions modulo the null space of $\mathcal W$ is
isometric by $f\mapsto U(f)$ to the space
\[
 \left\{\bigoplus_\lambda a_\lambda
            \operatorname{id}_{\mathcal K_\lambda}:
       \sum_\lambda m_\lambda|a_\lambda|^2<\infty\right\}
             \subset\operatorname{HS}(\mathcal K).
\]
Here the index runs over distinct eigenvalues. Translation
$f(u)\mapsto f(u-b)$ acts on the displayed space by left
multiplication by $U_b$. In particular the representation
on this completion has one dimension per distinct frequency.
\end{corollary}
\begin{proof}
The isometry and the action are immediate from the proposition
and spectral calculus. To check density take $h$ from
Theorem~\ref{ar:test}, so $\widehat h(\lambda)\ne0$ for every
real $\lambda$. In the closed image, average the translates
of $U(h)$ by
\[
           \frac1B\int_0^B e^{-i\lambda b}U_b U(h)\,db .
\]
This integral is a limit of sums in Hilbert--Schmidt norm.
On the block of frequency $\mu$ the coefficient tends to
zero for $\mu\ne\lambda$ and equals $\widehat h(\lambda)$
for $\mu=\lambda$. Convergence in norm follows by domination
by $m_\mu|\widehat h(\mu)|^2$ in the squared norm sum.
Thus the image contains every block projection. Finite
linear combinations are dense.
\end{proof}

The multiplicities enter as squared norms of projections.
In particular, an isometry of a scalar test-function space
does not by itself furnish the separate vectors in a multiple
eigenspace.

\subsection{The flow associated with the inverse Laplacians}
\label{den:inverse-flow}

We retain the unit coefficient. Write
$A_{\rm III}(z)=2\xi(1/2+z)$ for the centred function of
\cite[Lemma~4.1]{WP}, and $A_h$ for
the average denoted by $A$ in \eqref{den:sign}. Recall the
finite approximation of \cite[(6.2), (6.4)]{WP}. Put
$J_N=N\lceil\log_2 N\rceil$ and
\[
  \mathcal A_N(Y)=\frac1N\sum_{|j|\le J_N} a_{N,j}Y^j,
  \qquad A_N(w)=\mathcal A_N(e^{w/N}).
\]
The coefficients $a_{N,j}=a_{N,-j}$ are computed from
return counts of a walk on a cycle at three consecutive
times for each $|j|$. They are positive for $N\ge3$, so
$\mathcal A_N(1)>0$. By \cite[Lemmas~6.2 and 6.3]{WP},
$A_N$ converges locally uniformly to $A_{\rm III}$ with
error $O(N^{-2})$ on each fixed disc. For the reciprocal
pairs of roots of $\mathcal A_N$ put
\[
  B_N=B_N^{\rm inv}=\diag\left(\frac{1}{N^2(2-\alpha-\alpha^{-1})}
                                   \right)_{\{\alpha,\alpha^{-1}\}} .
\]
This is the diagonal inverse Laplacian of \cite[(7.11)]{WP}.
Use the full divisor, taking one entry per reciprocal root pair
and counting multiplicities. At $-1$ one takes half
the Laurent multiplicity. Put
\[
 \mathfrak e_N=\|B_N\|_1-\operatorname{Tr}B_N,\qquad
 K_N=\diag\bigl(s_1(B_N),s_2(B_N),\ldots\bigr),
\]
where the singular values decrease and the list is padded by zeros.
By \cite[Proposition~7.6 and Theorem~8.6]{WP}, the following limits exist
independently of the arithmetic exclusion of \cite[Proposition~8.1]{WP}.
\[
 K_N\longrightarrow K\quad\text{in trace norm},\qquad
 \mathfrak e_N\longrightarrow\mathfrak e_\infty
 =\sum_{A_{\rm III}(w)=0}r_w\frac{(\Re w)^2}{|w|^4}.
\]
The sum runs over distinct zeros of multiplicity $r_w$. The positive
diagonal of $K$ has $r_w$ copies of $|w|^{-2}$ for each pair
$\{w,-w\}$. We have $A_{\rm III}(0)>0$ by \cite[Lemma~4.1]{WP},
so there is no central term.

\begin{proposition}\label{den:inverse-comparison}
On $\mathcal H=(\ker K)^\perp$ let $D=K^{-1/2}$ with its spectral
domain. Put $D_1=D\oplus(-D)$ on $\mathcal H\oplus\mathcal H$.
Then $U_t=e^{itD_1}$ gives polarized data as in
Section~\ref{den:polar} and $A_h=H(iD_1)$ is trace class.
For these data the following are equivalent.
\begin{enumerate}
\item $\mathfrak e_\infty=0$.
\item $\operatorname{Tr}(U_b A_h)=G(b)$ for every $b>1$.
\item The mean comparison \eqref{den:mean} holds.
\end{enumerate}
\end{proposition}
\begin{proof}
Use the even degrees of Section~\ref{den:polar}. In degree one
take $\Phi_t=e^{t/2}U_t$ and, in the diagonal basis, put
\[
 J(x,y)=(-\bar y,\bar x),\qquad
 \epsilon\bigl((x,y)\cup(x',y')\bigr)
   =\sum_j(x_jy'_j-y_jx'_j).
\]
The product converges by Cauchy--Schwarz and scales by $e^t$.
The antilinear $J$ commutes with the flow and gives the usual
Hermitian product, linear in the first variable. Strong continuity
follows by dominated convergence. Write $\lambda_j=k_j^{-1/2}$
for the positive eigenvalues of $D$, repeated according to the
positive entries $k_j$ of $K$. Rapid decay gives
\[
 \|A_h\|_1\le 2\operatorname{Tr}(K)
       \sup_{\lambda\in\R}|\lambda^2 H(i\lambda)|<\infty .
\]

If (1) holds, every $w$ in \cite[(7.15)]{WP} is purely imaginary.
Each pair then contributes $r_w$ copies of each signed ordinate.
Since $H(z)=\int h(u)e^{-zu}\,du$, \eqref{ar:expansion} gives
for $b>1$
\[
 \operatorname{Tr}(U_b A_h)
 =\sum_j\sum_{\sigma=\pm1}
     e^{i\sigma b\lambda_j}H(i\sigma\lambda_j)
 =\sum_{A_{\rm III}(w)=0}r_w e^{bw}H(w)=G(b).
\]
Both series are absolutely convergent. By \eqref{den:sign}, (2) implies (3). Conversely (3) implies the Riemann hypothesis
by Theorem~\ref{den:window}, hence (1) by \cite[(7.15)]{WP}.
\end{proof}

To check the normalization at the origin, define, before imposing
the vanishing condition,
\[
 R_K=2\sum_j\ind_{t\ge0}\cos(\lambda_j t)\,dt .
\]
As in Proposition~\ref{ar:least}, two integrations by parts bound each
cosine integral against $g$ by
$(|g'(0)|+\|g''\|_{L^1(0,\infty)})/\lambda_j^2$.
Since $\sum_j\lambda_j^{-2}=\operatorname{Tr} K$, the distribution
exists, also on exponentially damped tests. For $\Re z>1/2$,
\[
 \mathcal L R_K(z)=\sum_j\frac{2z}{z^2+\lambda_j^2},
 \qquad
 \mathcal L R(z)=\frac{\xi'(1/2+z)}{\xi(1/2+z)}
\]
by direct integration and Theorem~\ref{ar:euler}. If the defect
vanishes, logarithmic differentiation of \cite[(8.5)]{WP} gives equality.
Laplace uniqueness then gives $R_K=R$ including the origin,
and reflection gives \eqref{den:least}.

\begin{proposition}\label{den:inverse-scalar}
For the operator $K$ above, without assuming the arithmetic exclusion,
\[
 \frac{4}{27}\mathfrak e_\infty
 \ \le\
 \operatorname{Tr}\bigl(K(I+K)^{-1}\bigr)
       -\frac{\xi'(3/2)}{2\xi(3/2)}
 \ \le\ \frac43\mathfrak e_\infty .
\]
The middle expression is
$\tfrac12(\mathcal L R_K(1)-\mathcal L R(1))$. Thus equality
at $z=1$ suffices for the full comparison for this flow.
\end{proposition}
\begin{proof}
The even positive kernel of \cite[Lemma~4.1]{WP}, gives nonnegative
Taylor coefficients for $A_{\rm III}$. Its values at $1/2$ and $3/2$
are $1$ and $\pi/3$. The nonconstant terms have degree at least two,
so $9(1-A_{\rm III}(0))\le\pi/3-A_{\rm III}(0)$.
For $|w|\le3/2$ it follows that
\[
 |A_{\rm III}(w)-A_{\rm III}(0)|
 \le\pi/3-A_{\rm III}(0)<A_{\rm III}(0).
\]
Consequently $\|K\|\le4/9$ and eventually $\|K_N\|\le1/2$.

For an entry $b$ of $B_N$ set $a=|b|$. Direct subtraction gives
\[
 \frac{a}{1+a}-\Re\frac{b}{1+b}
 =(a-\Re b)\frac{1-a}{(1+a)|1+b|^2}.
\]
For $a\le1/2$ the last factor lies between $4/27$ and $4/3$ by
$1-a\le |1+b|\le1+a$. Sum over the entries using conjugation
symmetry. The sum
of $a/(1+a)$ tends to $\operatorname{Tr}(K(I+K)^{-1})$ since
$x/(1+x)$ is $1$-Lipschitz on the nonnegative half-line.
For the other sum use \cite[(7.13)]{WP}, with $A_N$ as there,
\[
 \det(I+tB_N)=
 \frac{A_N\bigl(2N\operatorname{arsinh}(\sqrt t/(2N))\bigr)}{A_N(0)}
 \longrightarrow\frac{A_{\rm III}(\sqrt t)}{A_{\rm III}(0)}
\]
locally uniformly near $t=1$, with the positive branch at $1$.
The limit is nonzero there after shrinking the neighbourhood.
Logarithmic differentiation at $1$ gives the limit
$\xi'(3/2)/(2\xi(3/2))$ for
$\operatorname{Tr}(B_N(I+B_N)^{-1})$. This proves the bounds.
\end{proof}

The scalar comparison uses the specific singular values of the
inverse Laplacians. The construction retains all multiplicities.
An identification with a cohomology theory would require a
separate geometric argument.

\subsection{The negative index and the correction at the origin}
\label{den:extension}

The calculation in Proposition~\ref{den:weilformula} allows us to
measure the failure of positivity before using the arithmetic
exclusion of SHTUKA~III. For the same centred function put
\[
 Z=\{w:A_{\rm III}(w)=0\},\qquad
 r_w=\ord_w A_{\rm III},\qquad S=R+\check R .
\]
Here and below sums over $Z$ count each point once and display
its multiplicity. For $g\in C_c^\infty(\R)$ we have
\begin{equation}\label{den:linear}
 S(g)=\sum_{w\in Z} r_w F_g(w).
\end{equation}
Indeed, by Proposition~\ref{den:weilformula} and
\cite[Proposition~7.1]{WP} the two sides agree on $f*\widetilde f$.
Polarization gives agreement on $f*\widetilde h_0$ for arbitrary
tests $f,h_0$. Let $h_0$ tend to the identity for convolution
through real even smooth approximate identities. Rapid decrease
in the strip $|\Re w|\le1/2$ and $\sum_w r_w |w|^{-2}<\infty$
give continuity of the sum in the test function topology.

Call a distribution $S'$ Hermitian if
$S'(\widetilde g)=\overline{S'(g)}$. Its negative index is the
supremum of the dimensions of complex subspaces on which
$f\mapsto S'(f*\widetilde f)$ is negative definite.
A Hermitian extension of $R|_{(0,\infty)}$ agrees with $S$ off
the origin. Thus
\[
 S'=S+\sum_{j=0}^d c_j\delta_0^{(j)},\qquad
 c_j=(-1)^j\overline{c_j},\qquad
 P(\lambda)=\frac{1}{2\pi}\sum_{j=0}^d c_j(i\lambda)^j .
\]
The polynomial $P$ is real on the real axis. It need not be even.

\begin{theorem}\label{den:index}
Let $k$ count the distinct quartets
$\{w,-w,\bar w,-\bar w\}$ with $w\in Z$ and $\Re w\ne0$,
allowing $k=\infty$. Then
\[
 \operatorname{ind}_-(S')=
 \begin{cases}
  2k,&P\ge0\text{ on }\R,\\
  \infty,&P<0\text{ somewhere}.
 \end{cases}
\]
The answer is unchanged on imposing $F_f(1/2)=F_f(-1/2)=0$,
on restricting supports to any fixed open right half-line,
or on imposing both conditions. If $k$ is finite, $S$ is the
least Hermitian extension of finite negative index in the
order of positive type.
\end{theorem}

\begin{proof}
Set $w^\dagger=-\bar w$. Fourier inversion at zero and
\eqref{den:linear} give
\[
 S'(f*\widetilde f)=
 \sum_{w\in Z}r_w F_f(w)\overline{F_f(w^\dagger)}
 +\int_\R P(\lambda)|F_f(i\lambda)|^2\,d\lambda .
\]
Consider the map taking the two families of evaluations into
\[
 \ell^2(Z,r)\oplus L^2(\R,|P|\,d\lambda).
\]
We prove density with both pole evaluations zero. For $w$
off the imaginary axis take the smooth kernel with transform
$A_{\rm III}(z)/(z-w)^{r_w}$ from the proof of
\cite[Lemma~7.3]{WP}. Cut it off smoothly on increasing
intervals, then apply $\partial_t^2-1/4$. The pole evaluations
are now exactly zero. The double exponential tail estimates for
the kernel and its derivatives give convergence of the transforms
with every polynomial weight in $|\Im z|$, uniformly in the
strip. After division by the limiting value at $w$, which is
nonzero, the limit in the direct sum has the form $(e_w,g_w)$
with $e_w$ the coordinate vector at $w$.

Translation by $b$ followed by multiplication by $e^{-bw}$
acts on the direct sum by the multipliers $e^{b(v-w)}$
and $e^{b(i\lambda-w)}$, bounded for each fixed $b$. It fixes
$e_w$ and multiplies the second norm by $e^{-b\Re w}$. Letting
$b\Re w\to+\infty$ puts $(e_w,0)$ in the closure of the image. We may
therefore remove all off-axis coordinates. On the remaining
space the assertion is Fourier density in $L^2$ of the measure
\[
  \sum_{i\gamma\in Z} r_{i\gamma}\delta_\gamma+|P(\lambda)|\,d\lambda .
\]
This measure is tempered. Schwartz functions are dense for its
$L^2$ norm, and Fourier transforms of compact smooth functions
are dense in the Schwartz topology. Multiplication by
$-\lambda^2-1/4$ is an automorphism of Schwartz space, so tests
of the form $(\partial_t^2-1/4)f$ still suffice.

The form on the direct sum is bounded. Its discrete part exchanges
the coordinates in each two-point orbit of $\dagger$ and fixes the
imaginary axis. There are no real zeros by \cite[Lemma~4.1]{WP}.
Each quartet therefore gives two exchanges, each contributing
one negative dimension. The second summand has the sign of $P$
and supplies infinitely many negative dimensions on any interval
where $P<0$. Density preserves the index, since a finite negative
definite Gram matrix remains so under a sufficiently small
perturbation. Translating all the tests of a finite basis by the
same amount preserves their correlations and the two zero
conditions. This proves the support assertion. Finally, finite
index forces $P\ge0$, and then $S'-S$ is of positive type.
\end{proof}

The factor two has an arithmetic interpretation. For the rational
Hankel matrices
\[
 H_{N,d}=\bigl(\operatorname{Tr}((B_N^{\rm inv})^{i+j+1})
                                      \bigr)_{0\le i,j\le d}
\]
of \cite[Theorem~13.5]{WP}, the map $w\mapsto-1/w^2$ identifies
each quartet with a single conjugate pair. Writing $\nu_-$ for the
number of strictly negative eigenvalues, we obtain for $P\ge0$
and $d_N\to\infty$, $d_N=o(\log N)$,
\[
 \operatorname{ind}_-(S')=2\lim_{N\to\infty}
     \nu_-\bigl(H_{N,d_N}+N^{-1}\operatorname{Id}\bigr).
\]

\subsection{The growth exponent on moving intervals}
\label{den:growthsection}

We keep the same density $h$ throughout. A single value of $G$
can be small through cancellation. The local norms of $G$ give a
limit in place of the upper limit in Theorem~\ref{ar:test}.

\begin{theorem}\label{den:localgrowth}
For $1\le a\le\infty$ and
$I_T=[T-\tfrac12\log T,T+\tfrac12\log T]$ one has
\[
 \lim_{T\to\infty}\frac{\log(1+\|G\|_{L^a(I_T)})}{T}
     =\beta=\sup_{w\in Z}\Re w .
\]
The same result holds on subtracting any family of measurable
functions bounded uniformly on the respective intervals.
\end{theorem}
\begin{proof}
By \eqref{ar:expansion} the function
\[
 S_h(t)=\sum_{v\in Z} r_v H(v)e^{vt},\qquad t\in\R ,
\]
agrees with $G$ for $t>1$. Since $\sum_v r_v|H(v)|<\infty$,
we have $|S_h(t)|\ll e^{|t|/2}$ and $|S_h(t)|\ll e^{\beta t}$
for $t\ge0$. This gives the upper bound.

Fix $w\in Z$ with $\Re w\ge0$ and write $r=r_w$. Take the
division kernel of \cite[Theorem~5.1]{WP} at $w-1/2$ and
multiply it by $e^{-x/2}$. The asymptotic and reflection in
\cite[Lemma~4.1]{WP} give a kernel $k_w$ satisfying
\[
  \int_\R k_w(x)e^{zx}\,dx=\frac{A_{\rm III}(z)}{(z-w)^r},
       \qquad |k_w(x)|\ll_w \exp(-e^{2|x|}).
\]
Termwise integration, justified by the same summability and this
bound, gives
\[
 \int_\R k_w(x)S_h(T+x)\,dx
   =r H(w)\frac{A_{\rm III}^{(r)}(w)}{r!}e^{wT}.
\]
Division to the full multiplicity makes the coefficient nonzero,
since $H(w)\ne0$. For $|x|>\tfrac12\log T$ the integral costs
at most a constant times
\[
 e^{T/2}\int_T^\infty e^{-y}y^{-3/4}\,dy
         \ll e^{-T/2}T^{-3/4},
\]
by the substitution $y=e^{2|x|}$. On the remaining interval
Hölder's inequality gives $\|G\|_{L^a(I_T)}\gg_{w,a}e^{T\Re w}$
for large $T$. Take the lower limit for this fixed $w$, then the
supremum. If $\beta>0$ the lower bound for each $\Re w>0$
persists under a uniformly bounded subtraction. For $\beta=0$
the upper bound suffices.
\end{proof}

In particular this exponent agrees with that of the finite prime
grids in \cite[Theorem~13.6]{WP}, whether or not a point of $Z$
attains the supremum. Shorter intervals can be treated by
interpolating only the points to the right of a fixed vertical
line.

\begin{proposition}\label{den:shortgrowth}
The conclusions of Theorem~\ref{den:localgrowth} hold for
$[T-\ell,T+\ell]$ with fixed $\ell>0$, and also for
$0<\ell=\ell_T\le1$ with $\log(1/\ell)=o(\log T)$.
\end{proposition}
\begin{proof}
The upper bound is immediate. Suppose $\beta>0$ and fix
$0<\delta<\Re w$ for $w\in Z$. We first give the zero density
estimate needed for interpolation. For some $\eta>0$,
\begin{equation}\label{den:density}
 \sum_{\substack{v\in Z,\ \Re v>\delta\\|\Im v|\le Y}} r_v
                       \ll_\delta Y^{1-\eta}\qquad(Y\ge2).
\end{equation}
Put $X=\lfloor Y^{\delta/8}\rfloor$,
$Z_0=\lceil Y^{1+\delta/8}\rceil$. For $s=\sigma+it$ in
$1/2+\delta/2\le\sigma\le2$, $Y/2\le t\le3Y$,
Euler--Maclaurin summation gives
\[
 \zeta(s)=\sum_{n\le Z_0} n^{-s}+O_\delta(Z_0^{1-\sigma}/Y).
\]
Indeed, at even order $k>1+8/\delta$ the remainder is
$O_\delta(Z_0^{1-\sigma}(Y/Z_0)^k)$, and the integral and endpoint
terms are within the stated bound. Thus
\[
 Q(s)=\zeta(s)\sum_{m\le X}\mu(m)m^{-s}-1
     =\sum_{X<n\le XZ_0}a_n n^{-s}+O_\delta(Y^{-1/2})
\]
with $|a_n|\le\tau(n)$ by Möbius inversion, where $\tau$ is the
divisor function. For a dyadic block $n\asymp M$, integration in
$t$ bounds the squared $L^2$ norm by
\[
 \ll (Y+M\log(2M))\sum_{n\asymp M}|a_n|^2n^{-2\sigma}
 \ll_\delta (Y+M\log(2M))M^{-\delta/2}
 \ll_\delta Y^{1-\delta^2/16}\log Y .
\]
Here the off-diagonal terms use
$|\log(n/n')|^{-1}\ll M/|n-n'|$ and $2|uv|\le |u|^2+|v|^2$.
The remaining bounds follow from $\tau(n)^2\ll_\delta n^{\delta/2}$
and $X/2\le M\le XZ_0$. Summing costs at most two further
logarithms. Integrate also in $\sigma$. Each selected zero
$s=1/2+v$ of height in $[Y,2Y]$ has $Q(s)=-1$, so the area
integral of $|Q|^2$ on the disc of radius $\delta/4$ about it is
$\gg_\delta1$. The discs lie in our rectangle and overlap at most
$O(\log Y)$ times with multiplicities, by the local Jensen estimate
in the proof of \cite[Theorem~14.3]{WP}. Summing dyadically and
using conjugation proves \eqref{den:density} with
$\eta=\delta^2/32$.

Choose $1-\eta<q<a_0<1$. Form the product over distinct $v\in Z$
with $\Re v>\delta$ and $v\ne w$,
\[
 P_*(z)=\prod_v(1-z/v).
\]
By \eqref{den:density}, $\sum_v|v|^{-q}<\infty$, so the product
converges locally uniformly, $P_*(w)\ne0$ and
$|P_*(z)|\le\exp(C|z|^q)$. Take $b_j=cj^{-1/a_0}$ with
$c>0$ chosen so that $\sum_{j\ge1} b_j=1$. The entire function
\[
 B(z)=\prod_{j\ge1}\frac{\sinh(b_jz)}{b_jz}
\]
has only imaginary zeros. Each factor is bounded by
$e^{b_j|\Re z|}\min(1,1/|b_jz|)$, using its integral
representation for the first bound. Counting the factors with
$b_j|z|\ge2$ gives $|B(z)|\le C e^{|\Re z|-c'|z|^{a_0}}$.

For $0<\ell\le1$ the product $P_*(z)B(\ell z)$ is the transform
$F_{g_\ell}(z)$ of a smooth kernel supported on $[-\ell,\ell]$.
Indeed, invert on the imaginary axis and shift the contour to
the right for $x>\ell$ and to the left for $x<-\ell$.
The bound just proved beats $\exp(C|z|^q)$ and gives rapid decay
for each fixed $\ell$. On the imaginary axis, absorbing
$C|z|^q$ into half the decay by maximizing
$C u^q-(c'/2)(\ell u)^{a_0}$ over $u\ge0$ gives
\[
 \|g_\ell\|_\infty
 \le C\ell^{-1}\exp\bigl(C'\ell^{-a_0q/(a_0-q)}\bigr)=e^{o(T)} .
\]
The modulus of $F_{g_\ell}(w)$ is bounded below uniformly by
continuity on $0\le\ell\le1$ and $\Re w>0$. Integrating
$G(T+x)$ against $g_\ell(x)$ now gives
\[
 r_w H(w)e^{wT}F_{g_\ell}(w)+O(e^{\delta T+o(T)}).
\]
All other terms with $\Re v>\delta$ vanish, and the remaining
error follows from $\sum_v r_v|H(v)|<\infty$. Hölder's inequality
gives the lower exponent $\Re w$. Taking the supremum proves the
result, including bounded subtractions as before. A fixed
$\ell>1$ follows by inclusion for the lower bound.
\end{proof}

\subsection{A single absolute mean}
\label{den:meansection}

Retain the polarized data of Section~\ref{den:polar} and suppose
that $A=H(iD_1)$ is trace class. For $b>1$ put
\[
 \Delta(b)=L(f_b)-\mathcal T(f_b)
          =G(b)-\operatorname{Tr}(U_b A)
\]
as in \eqref{den:sign}. Write $J_T=[T-l_T/2,T+l_T/2]$ with
$l_T\to\infty$ and $l_T=o(T)$.

\begin{theorem}\label{den:localmean}
The comparison \eqref{den:mean} is equivalent to the single
condition
\begin{equation}\label{den:absolute-mean}
 d_*:=\liminf_{T\to\infty}\frac1{l_T}\int_{J_T}|\Delta(b)|\,db=0.
\end{equation}
In particular it suffices to have this approximation along one
sequence of intervals. More generally, if $d_*<\infty$ then
$\beta=0$ and the spectrum of $D_1$ is discrete. Write
$m_\zeta(\alpha)$ and $m_D(\alpha)$ for the multiplicities of
$1/2+i\alpha$ as a zero and of $\alpha$ as an eigenvalue,
respectively, using zero at missing points. Then
\[
 \begin{split}
 c_\alpha&=H(i\alpha)\bigl(m_\zeta(\alpha)-m_D(\alpha)\bigr),
                \qquad |c_\alpha|\le d_*,\\
 \lim_{T\to\infty}\frac1{l_T}\int_{J_T}|\Delta(b)|^2\,db
   &=\sum_\alpha |c_\alpha|^2 ,
 \end{split}
\]
where the sum is over the union of the two frequency sets.
In particular $d_*<\min_{|\alpha|\le M}|H(i\alpha)|$ implies
equality of every multiplicity through height $M$.
\end{theorem}
\begin{proof}
The trace in $\Delta$ is bounded by $\|A\|_1$. If $\beta>0$,
Proposition~\ref{den:shortgrowth} with $a=1$ and $\ell=1$
forces exponential growth of the integral over the central
subinterval of $J_T$, hence $d_*=\infty$. For $l_T=\log T$,
Theorem~\ref{den:localgrowth} alone suffices.

Suppose $d_*<\infty$. Then $\beta=0$ and reflection gives the
critical line. As in Theorem~\ref{den:window}, the positive
minimum of $|H(i\lambda)|$ on compact intervals and compactness
of $A$ imply finite rank of the corresponding spectral projections.
Using \eqref{ar:expansion} and the trace norm of $A$ we obtain
$\Delta(b)=\sum_\alpha c_\alpha e^{i\alpha b}$ with
$\sum_\alpha |c_\alpha|<\infty$. For fixed $\alpha$ the average of
$e^{-i\alpha b}\Delta(b)$ tends to $c_\alpha$ uniformly in
the centre of intervals contained in $(1,\infty)$ as their lengths
grow. Indeed each nonconstant exponential has this mean tending
to zero, and absolute convergence controls the tails. This proves
$|c_\alpha|\le d_*$. Apply the same argument to the absolutely
convergent double series for $|\Delta|^2$ to obtain the second
formula. The bound through height $M$ follows by integrality.

If $d_*=0$ every coefficient vanishes, giving \eqref{den:mean}
and all the conclusions of Theorem~\ref{den:window}. Conversely
\eqref{den:mean} gives \eqref{den:lefschetz}, so $\Delta(b)=0$
for all $b>1$.
\end{proof}

\begin{example}\label{den:fixedwidth}
Intervals of fixed length suffice for detecting positive growth
but can miss a change in multiplicities. Given data with
$\Delta=0$, add two copies of every frequency $2\pi k/P$,
$k\in\Z$, for $P>1$. Pair opposite frequencies and pair the
two zero modes as in Theorem~\ref{den:window}. The new average
is still trace class, and the added trace is
\[
 2\sum_{k\in\Z}H(2\pi i k/P)e^{2\pi i k b/P}
       =2P\sum_{n\in\Z}h(b-nP)
\]
by Fourier series. It vanishes on arbitrarily late intervals of
any fixed length smaller than $P-1$. Thus a lower limit of
absolute means on such intervals can be zero even with the
additional spectrum.
\end{example}

\subsection{Approximation of translated traces by finite matrices}
\label{den:translatedsection}

The finite matrices determine the averaged flow uniformly on
growing intervals of translation, even before the trace is
identified with the arithmetic distribution. The ordering in
Theorem~8.6 of \cite{WP} matters here, since we compare the
operators themselves.

For each positive entry $k_{N,j}$ of $K_N$ set
$\lambda_{N,j}=k_{N,j}^{-1/2}$ and use $\lambda_j$ for the
limiting list from Proposition~\ref{den:inverse-comparison}.
Both lists are increasing in the weak sense. On two copies of
$\ell^2(\NN)$ define $Q_{N,f}(b)$ for $f\in C_c^\infty(\R)$ by
the diagonal entries
\[
 e^{i\sigma b\lambda_{N,j}}F_f(i\sigma\lambda_{N,j}),
                  \qquad \sigma=\pm1 ,
\]
using zero on the padding. Define $Q_f(b)$ in the same way
with $\lambda_j$ in place of $\lambda_{N,j}$. Thus $Q_f(b)$
is the extension by zero of $U_b U(f)$ on the double.
The bound
\[
 \|Q_{N,f}(b)\|_1\le 2\operatorname{Tr}(K_N)
       \sup_{\lambda\in\R}|\lambda^2 F_f(i\lambda)|
\]
is uniform in $N$ and $b$, and holds also for the limit.

\begin{theorem}\label{den:translated}
There exists $\kappa>0$ such that for every $a>0$, with
$L=\log N$,
\begin{equation}\label{den:translated-rate}
 \sup_{|b|\le\exp(\kappa L/\log L)}
         \|Q_{N,f}(b)-Q_f(b)\|_1\ll_{f,a}L^{-a}.
\end{equation}
More generally the supremum for $|b|\le B_N'$ tends to zero
whenever $B_N'\ge1$ and $\log B_N'=o(\log N)$.
Neither statement requires vanishing of the defect.
\end{theorem}

\begin{proof}
For fixed $b$, trace norm convergence already follows by applying
the two Lipschitz functions
$x\mapsto e^{i\sigma b/\sqrt x}F_f(i\sigma/\sqrt x)$, with value
zero at zero, to the ordered diagonals. Rapid decay of $F_f$ and
its derivative on the imaginary axis gives Lipschitz constants
$O_f(1+|b|)$ on the common bounded range. For
\eqref{den:translated-rate} we need a finer comparison of the
low frequencies.

\smallhead{Matching the roots}
Write $A_N$ for the finite transform in \cite[(6.4)]{WP}.
Use the proof of \cite[Theorem~14.3]{WP} with
\[
 R_0=c_0L,\qquad \rho_N=\exp(-\eta L/\log L)
\]
for sufficiently small positive $c_0$ and $\eta$. We detail the
change of radius. For $|z|\le3R_0$ and $|\Re z|\ge2$
the outer estimate of that proof gives
$|A_N(z)-A_{\rm III}(z)|<|A_{\rm III}(z)|$ by choosing $c_0$
small. On $|\Re z|\le2$, at distance at least $\rho_N$ from $Z$,
the Blaschke product and Harnack estimate there give
\[
 \begin{split}
 \log|A_{\rm III}(z)|
 &\ge -\pi|\Im z|/4-C(1+|\log\rho_N|)\log(2+|\Im z|)\\
 &\ge -(3\pi c_0/4+C\eta+o(1))L .
 \end{split}
\]
Indeed the local count of zeros in that argument is
$O(\log(2+|\Im z|))$, and each removed factor has modulus
at least $\rho_N/16$. Choose $3\pi c_0/4<1/2$, then $\eta$
so that the total coefficient is less than one. By \cite[(6.5)--(6.6)]{WP},
uniformly on the inner strip,
\[
 A_N(z)\left(\frac{\sinh(z/(2N))}{z/(2N)}\right)^2
            =A_{\rm III}(z)+O(N^{-2}).
\]
The error is now $o(|A_{\rm III}(z)|)$ outside the indicated
discs, and on $|z|\le3R_0$ the extra factor differs from one
by $O(R_0^2/N^2)$. This gives the strict comparison there.

Take the union of discs about the points of $Z$ in $|z|\le3R_0$
of a common generic radius between $\rho_N$ and $2\rho_N$.
Every component meeting $|z|\le R_0$ has diameter
$O(\rho_N R_0\log R_0)$ by the zero count. It lies inside
$|z|\le2R_0$ for large $N$, so all its boundary curves satisfy
the strict comparison. Rouché's theorem on each such component
matches the zeros with multiplicity. There are no further zeros
of either transform in $|z|\le R_0$. Opposite components are
distinct for large $N$, since $0\notin Z$ and their diameters
tend to zero. Thus we can respect negation in the matching.

\smallhead{From roots to ordered frequencies}
For a reciprocal pair of roots of the Laurent polynomial in
\cite[(6.4)]{WP}, write $\alpha=e^{w_N/N}$ using the
principal logarithm, so $|\Im w_N|\le\pi N$. Its frequency is
\[
 \lambda_N=\bigl|2N\sinh(w_N/(2N))\bigr|
             \ge (2/\pi)|w_N|
\]
by the sine bound on $[-\pi/2,\pi/2]$. If $w_N$ was matched to
$w$, Taylor expansion gives
\[
 \bigl|\lambda_N-|w|\bigr|\le\varepsilon_N,\qquad
 \varepsilon_N=C\bigl(\rho_N R_0\log R_0+R_0^3/N^2\bigr).
\]
Every unmatched positive frequency in either list is at least
$2R_0/\pi$. Suppose one of the two $j$th ordered values is
below $R_0/2$. Its first $j$ entries have distinct partners,
counting repeated entries separately. The other $j$th value is
therefore at most the first plus $\varepsilon_N$, and hence is
below $2R_0/\pi$ as well. Reversing the argument proves that
these two values differ by at most $\varepsilon_N$.

There are $O(R_0\log R_0)$ such indices, each contributing
$O_f((1+|b|)\varepsilon_N)$ to the trace norm by differentiation
in the real frequency. Choose $0<\kappa<\eta$. In the stated
range of $b$ their total is $O_{f,a}(L^{-a})$ for every $a>0$.
On the remaining indices, rapid decay gives the bound
$O_{f,a}(R_0^{-a})$ by summing $\lambda^{-2}$ on the two lists.
This proves \eqref{den:translated-rate}.

For the last assertion first fix $R_0$ with boundary avoiding
$Z$. Near each of its finitely many enclosed zeros $w$, the
local error $O_{R_0}(N^{-2})$ of $A_N$ and the factorization
of $A_{\rm III}$ at $w$ give displacement $O_{R_0}(N^{-2/r_w})$.
Use disjoint discs about the distinct zeros to fix the numbers
of partners. The same ordering argument now gives convergence
of the low-frequency contribution uniformly for $|b|\le B_N'$,
since every $B_N' N^{-2/r_w}$ tends to zero. The tail bound is
independent of $b$ and $N$. Let $R_0$ grow after taking the
upper limit in $N$.
\end{proof}

\begin{corollary}\label{den:finite-mean}
Put $f(t)=h(-t)$ and $T_N(b)=\operatorname{Tr}Q_{N,f}(b)$.
For the intervals $J_T$ of Theorem~\ref{den:localmean}, choose
integers $N(T)\to\infty$ with $\log T=o(\log N(T))$. Then
\[
 \mathfrak e_\infty=0
 \quad\Longleftrightarrow\quad
 \liminf_{T\to\infty}\frac1{l_T}\int_{J_T}
             |G(b)-T_{N(T)}(b)|\,db=0 .
\]
The implication from the mean to vanishing holds for arbitrary
choices of the available levels $N(T)$. When the defect
vanishes and $T+l_T/2\le\exp(\kappa L/\log L)$ with
$L=\log N(T)$, the absolute mean is $O_a(L^{-a})$ for every
$a>0$.
\end{corollary}
\begin{proof}
As $F_f(i\lambda)=H(i\lambda)$, the limiting trace is
$\operatorname{Tr}(U_b A_h)$. Under vanishing this equals
$G(b)$ for $b>1$ by Proposition~\ref{den:inverse-comparison}.
Theorem~\ref{den:translated} gives the claimed bounds, taking
the supremum out to $T+l_T/2$.
Conversely all finite traces are uniformly bounded. If
$\mathfrak e_\infty>0$, the defect formula and reflection give
$\beta>0$. Proposition~\ref{den:shortgrowth} on the central
interval of length two forces the displayed means to tend to
infinity for any choice of $N(T)$.
\end{proof}

\subsection{The effect of a conductor cutoff on the mean}\label{den:cutoff-section}

The prime term of \eqref{ar:T} uses all prime powers with
their exact weights. To compare it with a finite conductor
calculation, recall the radial basis $(v_m)_{m\ge1}$ of
\cite[(46.2), Theorem~46.3]{AD}. Write $H_0v_m=(\log m)v_m$
and let $P_{\rm pp}$ be projection onto the vectors $v_{p^j}$
for $j\ge1$. With $\Lambda(1)=0$, the operators of that paper
are given on this basis by
\[
 D_Mv_m=\left(\log m-\!\!\sum_{\substack{d\mid m,\ d<m\\2\le d\le M}}
                 \Lambda(d)\right)v_m,\qquad
 D_\infty v_m=\Lambda(m)v_m.
\]
The following calculation concerns their restrictions to prime
powers. For the unprojected operator and a test of fixed
support diameter see \cite[Proposition~46.4a]{AD}.

\begin{proposition}\label{den:cutoff}
For $\sigma=\Re s>1/2$ and $M\ge1$,
\[
 \|P_{\rm pp}(D_M-D_\infty)e^{-sH_0}\|_1
    =\sum_{\substack{p^k>M\\ k\ge1}}
        \frac{(\log p)p^{-(k+1)\sigma}}{1-p^{-\sigma}}
     \ \longrightarrow\ 0\qquad(M\to\infty).
\]
At $\sigma=1/2$ the trace norm is infinite for every finite
$M$. For the density $h$ of Theorem~\ref{ar:test} set
\[
 E_M(t)=\operatorname{Tr}\bigl(P_{\rm pp}(D_M-D_\infty)
                         e^{-H_0/2}h(t-H_0)\bigr).
\]
Then, uniformly for $M\ge1$ as $t\to\infty$,
\[
 E_M(t)=\frac12\int_{-\infty}^{t-2\log M}h(u)\,du+o(1).
\]
\end{proposition}
\begin{proof}
At $p^j$ the excess is $\log p$ times the number of $k$
with $1\le k<j$ and $p^k>M$. Sum over $j\ge k+1$ first.
The majorant $\sum_p(\log p)p^{-2\sigma}/(1-p^{-\sigma})^2$
is finite for $\sigma>1/2$. For $\sigma=1/2$ the terms with
$k=1$ already diverge by \cite[(7.5)]{WP}, applied on
disjoint intervals of constant logarithmic length.

The square contribution is
$\sum_{p>M}(\log p)p^{-1}h(t-2\log p)$.
By \cite[(7.5)]{WP} the measures with masses $(\log p)/p$
at $\log p-t/2$ tend to Lebesgue measure on each bounded
interval. The restriction to $\log p-t/2>\log M-t/2$
is uniform in the endpoint. Indeed one can partition
$[-1/2,0]$ into finitely many intervals of arbitrarily small
limiting mass and use uniform continuity of $h$ there after
the change of variable $u=-2(\log p-t/2)$. This gives the
factor $1/2$. For $j\ge3$, the support forces $p\le e^{t/3}$,
$j=O(t)$ and $p^{-j/2}\le e^{(1-t)/2}$. These terms together
are $O_h(t^3e^{-t/6})$.
\end{proof}

Using $P_{\rm pp}D_M$ for the prime term changes $G(t)$ to
$G(t)-E_M(t)$ because that term is subtracted in $R$.
Thus for fixed $M$ the change in the zero-frequency average
tends to $-1/2$. Taking $M\ge e^{t/2}$ removes the leading
error. The cutoff here is distinct from the size of the
inverse Laplacians in Section~\ref{den:inverse-flow}.

\subsection{The arithmetic trace for the unit coefficient}

We now use the arithmetic exclusion of
\cite[Proposition~8.1]{WP}. This is the step that identifies
the trace of the particular flow constructed above.

\begin{corollary}\label{den:arithmetic-trace}
Assume the exclusion of a common excess in
\cite[Proposition~8.1]{WP}. The flow of
Proposition~\ref{den:inverse-comparison} satisfies
\[
 \operatorname{Tr}(U_b A_h)=G(b)\quad(b>1),\qquad
 \operatorname{Tr}U(f)=(R+\check R)(f)
                       \quad(f\in C_c^\infty(\R)).
\]
In particular $L(f)=\mathcal T(f)$ for tests supported in
positive time. The spectrum of $D_1$ consists of the signed
ordinates of the nontrivial zeta zeros with their multiplicities.
For every $f\in C_c^\infty(\R)$,
\[
  \mathcal W(f)=\|U(f)\|_{\rm HS}^2
       =\lim_{N\to\infty}\|Q_{N,f}(0)\|_{\rm HS}^2 .
\]
\end{corollary}
\begin{proof}
The first assertion of \cite[Theorem~8.4]{WP}, deduced there
from \cite[Corollary~8.3]{WP}, gives $\mathfrak e_N\to0$.
Apply Proposition~\ref{den:inverse-comparison} to get the
pointwise identity. Theorem~\ref{den:window} gives the two
trace formulas and the multiplicities. The last display
follows from Proposition~\ref{den:weilformula} and
Theorem~\ref{den:translated}, since trace norm convergence
implies Hilbert--Schmidt convergence.
\end{proof}

The finite operators here use the singular values of the
inverse Laplacian on reciprocal pairs. The phase matrices
in \cite[(8.4)]{WP} use the phases of all roots. The proofs
identify their limiting squared norms without identifying
the finite operators. The arithmetic input to the corollary
already implies unitarity of the spectral characters in
SHTUKA~III. Its role here is to identify the trace of a
specified representation.

\section{Translation on suspension cohomology}\label{end:sec}

We end by locating a remaining obstruction in the example
of the base itself. It is tempting to interpret a real flow
on a space as a spectral action on the ordinary cohomology
of its suspension. This would give the wrong action here.

\begin{proposition}\label{end:constant}
Let $L$ be a complex with a discrete $\Gamma$-action. On
the suspension cochains with coefficient $L$ constant in
the real direction, every real translation induces the
identity in the derived category. In particular
\[
  H^i\mathbf U(\Sp\Z)=
    \begin{cases}
       \Z & i=0,\\
       \displaystyle\prod_p\Z_p & i=1,\\
       0 & \text{otherwise}.
    \end{cases}
\]
The real translation action on these groups in that
presentation is trivial.
\end{proposition}
\begin{proof}
Translation by $u$ on the real cover is equivariantly
homotopic to the identity via translation by $bu$,
$0\le b\le1$. Alternatively the equivariant quasi-isomorphism
from constant to singular cochains is invariant under every
translation. Take derived invariants to get the first assertion.
For the computation use \eqref{drv:square}. The lower map is
an isomorphism on $H^0$ onto $\prod_p\Z_p$, and the lower left
term has just one more group, $\prod_p\Z_p$ in degree one.
This follows directly from the fibre of $1-F$ on
$W_\infty(\F_p)=\Z_p$ in Lemma~\ref{drv:asw}. The long exact
sequence of the pullback gives the result.
\end{proof}

Compare the three actions now available. On a prime circle
the integral sheaf of Section~\ref{or:sec} has comparison
maps, with a possible change of lattice at every return.
On joining the origins one obtains
$R\Gamma(W_N,\mathcal F_X)=\mathbf V(X)$, but the
translations do not preserve the joined origins. On the
unjoined prime circles the integrated translation operators
give the graded trace \eqref{bo:traceid}. That trace agrees
with the open-orbit calculation and gives the finite term
in \eqref{ar:T}. These distinctions persist even when the
coefficient is the unit object.

\subsection{What a comparison of the two flows must preserve}

We record explicitly which possible identifications the
preceding calculations rule out. A continuous equivariant
map on the nonfixed norm locus exists for the base
(Theorem~\ref{dp:extension}). Its restriction to a prime
packet cannot induce an equivalence on sheaves by an ordinary
homeomorphism. Indeed the only opens of the target packet are
the empty set and the packet itself. Even the restriction of
a continuous complex function on that space to one periodic
orbit is constant. By contrast the time coordinates of
Section~\ref{dp:orientation} admit all Fourier modes. The
parametrized suspension and its return map therefore matter
when calculating traces.

Nor can one replace all characters by their connected
components and keep a trace over every period. In the example
$V=\mathbb A^1_{\F_p}$, the generic point would add one more
circle of length $\log p$ at each place. After normalized
averaging the contribution at $j\log p$ would become
$(p^j+1)\log p$ in place of $p^j\log p$. The open-orbit
condition in Theorem~\ref{ci:open} removes exactly that
extra term.

A different loss occurs when one passes to ordinary
cohomology. Proposition~\ref{bo:denmode} identifies the
complex for the local return at $s=0$ with the fibre of
$\Theta$ at zero. It discards the other frequencies of the
finite-field differential module. Keeping the full smooth
module at every prime and taking the Hilbert direct sum
has a complementary defect. By Proposition~\ref{bo:essential}
its integrated operators have positive essential norm for
every nonzero smooth test supported in positive time.
A global trace would have to account for relations between
the different places or supply a different trace construction.
The two obstructions apply to the particular operations
analyzed here.

\subsection{Three comparison problems}

\smallhead{The base and changes of addition}
An extension to the setting envisaged in
\cite{SchG,SchT,SchS} would have to compare the norm
spaces with a base on which changing the additive structure
is local in the appropriate sense. Theorem~\ref{jt:main}
excludes a particular natural law on systems of compatible
roots. It leaves open a construction after a cover of a
more general object. A concrete test on the cyclotomic
part is to recover both the limits in \eqref{nr:formula}
and the line of the untilt in Theorem~\ref{or:reconstruct},
functorially under change of the coefficient algebra.

\smallhead{Descent of the leg and of the differentials}
The completed prisms in \eqref{intro:prism} agree for every
choice of lattice. The common Cartier ideal does not descend
under the given $G$-action. A candidate for a global leg must
either explain the extra square-zero group of
Theorem~\ref{pr:class} or specify how it is removed.
Likewise, ordinary relative differentials for the Witt
counit on normal charts recover the usual differential
module, while their fpqc sheafification on flat affines
vanishes (Proposition~\ref{dr:fpqc}). A replacement should
retain the relative Cartier extension and its variation
from Section~\ref{ks:global}, including the distinction
between a family and all its geometric fibres in
Theorem~\ref{ks:clopen}.

\smallhead{A trace with duality}
A spectral construction would have to retain an effective
time action and an appropriate trace after descent. It
should recover \eqref{bo:traceid} away from time zero,
the invariant jets and the subtraction in \eqref{ar:T} at
the real place, and the duality correction
\eqref{ar:detdual}. The perfect pairing before invariants
in Theorem~\ref{ar:double} is one local condition. The
adjoint pairing of Corollary~\ref{dr:adjoint} is another.
We have no global dualizing object giving both pairings
and a positive Hermitian form on the relevant spectral
part. For general coefficients we still require a Hodge
realization as input.

For the unit coefficient, Corollary~\ref{den:arithmetic-trace}
identifies the arithmetic trace on a polarized Hilbert space
obtained from the inverse Laplacians. Proposition~\ref{end:constant}
excludes the action on ordinary suspension cohomology as its
source. A cohomological realization must explain both the
similitude factor $e^t$ of the pairing and the effective
translation action after descent. It must also retain the
individual vectors of a multiple eigenspace. Passing to the
scalar completion of the Weil form retains their total weight
but gives only one dimension per distinct frequency
(Corollary~\ref{den:middle}).

\clearpage
\phantomsection

\end{document}